\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Universal singularities, unfoldings and monodromy at minimal tensor border rank}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{question}{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\ev}{\operatorname{ev}}
\newcommand{\OGr}{\operatorname{OGr}}
\newcommand{\bR}{\underline{\operatorname{R}}}
\newcommand{\OO}{\mathcal O}
\newcommand{\kk}{K}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\depth}{\operatorname{depth}}
\newcommand{\edim}{\operatorname{edim}}

\newcommand{\SA}{\operatorname{SA}}
\newcommand{\cX}{\mathcal X}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fc}{\mathfrak c}
\newcommand{\fp}{\mathfrak p}

\newcommand{\Sing}{\operatorname{Sing}}

\newcommand{\C}{\mathbb C}
\DeclareMathOperator{\ord}{ord}\DeclareMathOperator{\lct}{lct}
\title[Universality at minimal tensor border rank]{Universal singularities, unfoldings and monodromy at minimal tensor border rank}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
We realize every faithful coherent module on a pointed affine complex
scheme by conormal torsion in the Jacobian scheme of a cubic orbit
closure, up to smooth equivalence and exactly for transverse finite
local pairs. One involution gives Murphy's law for fixed Jacobian
schemes. Embedded components occur in every codimension $r\ge2$ with
smooth reduced support, answering Aluffi's question. We realize all
finitely presented local groups, finite connected transverse dual
complexes and isolated hypersurface dg singularity categories. Flat
orbit families preserve unfoldings, primitive forms and Frobenius
manifolds. We reduce strong monodromy for ideals to factorial terminal
double points, preserving pole and root multiplicities. Both cubics
have minimal ordinary and Waring border rank. For three-tensors of
minimal border rank $N\ge9$, a second family has exponentially many
branches and Cohen--Macaulay defect $\lfloor(N-3)^2/8\rfloor$ at the
same point.
\end{abstract}
\maketitle
{\fontsize{9}{9.5}\selectfont\vspace*{-12pt}\tableofcontents}
\clearpage

\section{Main results}

A concise cubic in $N$ variables has ordinary and Waring border rank
at least $N$. We study individual orbit closures
$X=\overline{\GL_N\cdot P}$ for which both $P$ and the marked boundary
point $Q$ attain that minimum and have invertible contractions.
The main theorems show that these rank restrictions permit universal
scheme, module, categorical and topological structure.

The enclosing geometry can simultaneously satisfy strong regularity
conditions. Near $Q$, every principal construction makes $X$ a normal
factorial terminal hypersurface germ of multiplicity two. For any
specified integers $k,q\ge0$, it can have $k$-rational singularities
and a $q$-connected local regular locus. The complexity is recorded
in intrinsic structures inside the singularity and in its transverse
category.

We use pointed smooth equivalence generated by common pointed smooth
comparisons. For coherent pairs the module must pull back along the
comparison. Such comparisons give isomorphic completed local rings,
with the corresponding modules, after adjoining smooth variables on
each side. All orbit closures have their reduced scheme structure.
The full Jacobian singular scheme is denoted $\mathfrak S(X)$;
its reduction is $\Sing(X)_{\rm red}$.

\subsection{Every coherent module through an intrinsic operation}

Let $S=\mathfrak S(X)$ have smooth reduction $Z$ and nilradical
$\mathcal N$. Its canonical conormal module is
$C_S=\mathcal N/\mathcal N^2$. Over $\OO_Z$ define
\[
 \mathcal U_S=\ker(C_S\longrightarrow C_S^{\vee\vee}),
 \qquad D_{\rm tor}(S)=V(\operatorname{Ann}_{\OO_Z}\mathcal U_S).
\]
The module $\mathcal U_S$ is precisely the torsion of $C_S$.
Both it and its full annihilator scheme are intrinsic to $S$.

Theorem~\ref{thm:coherent-universality} proves that, for every
pointed affine complex scheme $(Y,y)$ and faithful coherent
$\OO_Y$-module $M$, there are cubics with all the rank and enclosing
properties above such that
\[
  (D_{\rm tor}(\mathfrak S(X)),\mathcal U_{\mathfrak S(X)};Q)
                \sim_{\rm sm}(Y,M;y).
\]
One may require $\mathcal N^3=0$ throughout. Taking $M=\OO_Y$
gives full scheme universality; retaining general $M$ transports
the whole module and all its Fitting ideals under the same smooth
comparisons. An arbitrary nonzero coherent module is covered by
taking its full annihilator support as $Y$.

The construction has a short algebraic core. Present $M$ over a
polynomial ring $R_0$ by a matrix $A_0:R_0^a\to R_0^b$ and set
\[
 R=R_0[u,v],\qquad
 A=[A_0\ \ uI_b\ \ vI_b],\qquad
 H=\begin{pmatrix}0&A\\ A^T&0\end{pmatrix}.
\]
Then $\operatorname{coker}H=M\oplus\operatorname{coker}A^T$,
where $uM=vM=0$. The second summand is torsion-free: if a fractional
vector $t$ has $A^Tt$ integral, then $ut$ and $vt$ are integral,
and the two independent variables force $t$ to be integral.
Thus the desired module is exactly the intrinsic torsion.

Every symmetric matrix $H(x)$ is realized as a conormal presentation
by the potential
\[
 F(x,z,a)=\tfrac12z^TH(x)z+
                     \sum_{|\alpha|=3}a_\alpha z^\alpha.
\]
The $a$ derivatives kill every cubic in $z$. The singular scheme
therefore has smooth reduction $z=0$, cube-zero nilradical, and
conormal module $\operatorname{coker}H$. Smooth compatibility
transfers its torsion and full annihilator scheme through pointed
smooth comparisons. The theorem gives a construction of polynomial
arithmetic cost and an explicit circuit bound.

\subsection{Exact local algebra and module deformation theory}

For a finite-dimensional local commutative complex algebra $A$ and
a finite faithful $A$-module $M$,
the smooth factors in the preceding comparison can be cancelled
for the pair at once. Theorem~\ref{thm:artin-module-theory}
recovers an intrinsic transverse Artin pair isomorphic to $(A,M)$.
Every admissible transversal gives the same isomorphism class.

This is an exact extraction of finite algebra and module data.
It preserves the Yoneda algebra $\Ext_A^*(M,M)$, the dg algebra
$\mathbf R\operatorname{End}_A(M)$, its higher operations, and
the entire module deformation groupoid over Artinian coefficient
algebras. It also preserves the simultaneous flat deformation
groupoid of the algebra and its module. These conclusions refer to
the extracted pair and follow by transport of its actual
isomorphism. Arbitrary nilpotence in $A$ is recovered from a singular
scheme whose own nilradical has cube zero.

\subsection{Every isolated hypersurface category in an intrinsic transversal}

Let $f\in\mathbb C\{x_1,\ldots,x_n\}$ have an isolated critical
point at zero, with $f(0)=0$. Theorem
\ref{thm:categorical-universality} constructs a restricted
orbit germ with an intrinsic isolated transverse factor $Z$ and
\[
 \widehat\OO_{Z,0}\simeq
 \frac{\mathbb C[[x,a_1,b_1,\ldots,a_m,b_m]]}
                    {(f+\sum_i a_ib_i)},\qquad m\ge3.
\]
Its canonical differential $\mathbb Z$-graded singularity category
satisfies
\[
 \mathcal C^\perp(X,Q)
   :=\mathcal D_{\rm sg}^{\rm dg}(\widehat\OO_{Z,0})
   \simeq\mathcal D_{\rm sg}^{\rm dg}(\mathbb C[[x]]/(f)).
\]
The equivalence preserves morphisms, compositions, stable
maximal Cohen--Macaulay modules and derived endomorphism algebras.
The theorem uses the dg form of Kn\"orrer periodicity
\cite{Dyckerhoff}. Analytic cancellation makes the transverse
factor intrinsic to the orbit germ.

Hua--Keller's categorical Mather--Yau theorem
\cite[Theorem~5.9]{HuaKeller} gives
\[
 HH^0_{\mathbb C}(\mathcal C^\perp(X,Q))
                   \simeq\mathbb C[[x]]/(f,\partial f).
\]
For a fixed source embedding dimension, the transverse category
therefore determines the source hypersurface ring. The grading is
essential: the corresponding invariant of the two-periodic category
with a specified potential is the Milnor algebra. Section
\ref{sec:categories} keeps the two conventions explicit.

For $\ell\ge3$, choosing $f=x^\ell$ transports the one-variable minimal
$A_\infty$ model into the transverse matrix-factorization category.
It has $m_2(e,e)=0$, all higher products below arity $\ell$ vanish,
and $m_\ell(e,\ldots,e)=\pm1$.
Consequently the first essential higher operation has unbounded
arity even within these terminal, arbitrarily highly connected
orbit germs. The one-variable computation is due to
Dyckerhoff~\cite[Theorem~5.8]{Dyckerhoff}; the construction
realizes it inside the stated tensor class.

\subsection{Topology, full schemes and the common transfer}

The same transfer has several independent consequences. Every
reduced affine germ occurs as a reduced singular locus. Every
finitely presented group occurs as the local regular-locus
fundamental group of $S=\Sing(X)_{\rm red}$, with rational and
even integral cubics. Simple connectivity and the existence of
a connected finite cover of degree greater than one are
undecidable for these local regular loci. Every nonempty finite
connected simplicial complex is homeomorphic to the minimal dlt
dual complex of an intrinsic isolated transverse factor of $S$.
The group and dual-complex realization theorems use the
prescribed-singularity results cited in their proofs. The categorical
construction above uses a transverse factor of $X$ itself.

For full nonreduced schemes, the conormal module also yields a
canonical maximal-rank flattening locus realizing every affine
scheme with a cube-zero nilradical and linear circuit overhead.
This construction and the module theorem retain
the complete defining ideal under the same smooth comparisons.

Their common input is a circuit theorem. Given a polynomial $f$
with $f(0)=df(0)=0$, it produces an individual cubic orbit germ
smoothly equivalent to
\[
 H_{f,m}=\{f+\sum_{i=1}^m a_ib_i=0\},
 \qquad
 \mathfrak S(H_{f,m})\simeq\Spec\mathbb C[x]/(f,df).
\]
The hyperbolic planes impose the enclosing regularity properties.
The derivative equations remove their coordinates exactly, so the
whole Jacobian scheme survives. For a circuit with $t$ gates in
$n$ variables, imposing $k$-rationality and $q$-connectivity requires
\[
                  N=O((n+t+k+q+1)^4).
\]

\subsection{Fixed schemes, embedded components and unfoldings}

A single involution $\sigma$ suffices to realize every pointed
affine complex scheme up to smooth equivalence. The fixed locus
$X^\sigma$ is smooth, while the fixed scheme of the Jacobian locus
$\mathfrak S(X)^\sigma$ has the prescribed singularity type
(Theorem~\ref{thm:involution-universality}). Without a symmetry the
square of the nilradical can already carry universal topology
(Corollary~\ref{cor:layer-topology}). In particular we answer
Aluffi's question on embedded components
\cite[Example~3.1]{R13GAluffiSingular}. Every codimension $r\ge2$
occurs even with smooth reduced support
(Proposition~\ref{prop:aluffi-embedded}).

The construction also preserves parameters. Given an algebraic
unfolding $f(b,x)$ based at a critical zero, we obtain a flat
family of actual orbit closures with transverse equation
\[
                        f(b,x)+\sum_{i=1}^m a_ic_i=0
\]
over the given base (Theorem~\ref{geo:thm:relative-host}). The
parameter comparison gives four consequences.
\begin{enumerate}
\item Finite coherent diagrams with marked projectors and arrows
are recovered on a transversal, including nonflat families
(Theorem~\ref{geo:thm:coherent-family}). The deformation spaces
of the extracted modules realize every affine scheme germ up to
smooth factors (Theorem~\ref{sing:thm:module-murphy}).
\item The derived critical locus of a suitable transverse function
realizes the shifted cotangent space of every quasi-smooth derived
germ (Theorem~\ref{sing:thm:shifted}).
\item For isolated critical points the construction preserves
the Brieskorn lattice, Gauss--Manin system and higher residue pairing
with explicit suspension factors. It realizes every corresponding
primitive-form Frobenius manifold, including its flat metric
(Theorem~\ref{sing:thm:frobenius}).
\item For any embedded ideal germ $\mathfrak a$ on a smooth base,
the transverse equation has local Bernstein--Sato polynomial
$(s+1)b_{\mathfrak a}(s+m)$. The same translation preserves pole
orders and determines every local congruence count. Thus the strong
topological and local Igusa monodromy conjectures for ideals reduce
to this class of terminal tensor orbit germs
(Theorem~\ref{arith:thm:monodromy}).
\end{enumerate}

\subsection{Branching and depth}
A second family measures the singularities of the orbit closure itself.
For $p\ge2$, $s\ge1$ and $N\ge2p+s+3$ there are concise
$N\times N\times N$ tensors $T,T'$ of border rank $N$ such that
$Z=\overline{\GL_N^3\cdot T}$ contains $T'$ and, at that point,
\[
 \#\{\text{formal branches}\}=e(\OO_{Z,T'})=2^p,\qquad
 \dim\OO_{Z,T'}-\depth\OO_{Z,T'}=ps.
\]
The nonnormal locus has codimension $s+1$. The two parameters allow
exponentially many branches and quadratic defect at the same point.
Maximizing the defect in this family gives $\lfloor(N-3)^2/8\rfloor$
for every $N\ge9$ (Theorem~\ref{thm:qd-tensor} and
Corollary~\ref{cor:qd-optimized}). The deficiency modules recover
the strata on which branches meet
(Proposition~\ref{prop:deficiency}).

The smoothability input is sharp. For cyclic terminal quotients in
characteristic zero the largest initial range of terminal dimensions is
$1\le r\le m$ in degree $m\ge5$ and $k\ge4$ variables, and
$1\le r\le m+2$ for $k=3$ and $m\ge12$
(Corollary~\ref{cor:fixed-sharp}).

\section{The cubic encoding used in the construction}
\label{sec:encoding}

\subsection{The smoothability input for the cubic transfer}

The next lemma is the case of one cubic in the last degree.
Theorem~\ref{thm:terminal-range-quot} treats modules of terminal
dimension up to the terminal degree.

\begin{lemma}[One terminal cubic]
\label{lem:one-terminal-smoothing}
Let $\kk$ be an algebraically closed field, let
$S=\kk[x_1,\ldots,x_b]$, and let $W\subset S_3$ be a hyperplane.
Then
\[
 A_W=S/(W+S_{\geq4}),\qquad
 h(A_W)=(1,b,\tbinom{b+1}{2},1),
\]
is smoothable.  Its length is $D=\binom{b+2}{2}+1$.
\end{lemma}
\begin{proof}
Choose $b+2$ affine hyperplanes $\ell_i=0$ in general position:
any $b$ linear parts are independent and no $b+1$ hyperplanes
meet.  For each $b$-subset $I\subset[b+2]$, let $P_I$ be their
intersection and set
\[
 L_I=\prod_{j\notin I}\ell_j,
 \qquad l_I=L_I/L_I(P_I).
\]
There are $B=\binom{b+2}{2}$ such points.  The polynomials $l_I$
have degree two and $l_I(P_J)=\delta_{IJ}$, so evaluation at the
$P_I$ is an isomorphism on $S_{\leq2}$.

The cubic polynomials
\[
 g_K=\prod_{j\notin K}\ell_j,
 \qquad |K|=b-1,
\]
form a basis of the kernel of evaluation on $S_{\leq3}$ at these
$B$ points.  They vanish at every $P_I$, and their gradients obey
\[
 (dg_K)_{P_I}=
 \begin{cases}
 L_I(P_I)\,d\ell_j,&I=K\cup\{j\},\\
 0,&K\not\subset I.
 \end{cases}
\]
For each $I$ the covectors $d\ell_j$, $j\in I$, are independent.
Differentiating a linear relation therefore proves independence
of the $g_K$.  Their number is $\dim S_3$, which gives the basis
assertion.  This is the elementary hyperplane interpolation
construction of Chung--Yao~\cite{ChungYao1977}.

Add one point $Q$ off all the hyperplanes.  Evaluation on
$S_{\leq3}$ at these $D=B+1$ points is surjective, since each
$g_K(Q)\ne0$.  Evaluation on $S_{\leq2}$ remains injective.
On the open set of ordered reduced configurations with these two
properties, quotienting by the degree-at-most-two image gives
the last-layer map
\[
 \Phi:(P_1,\ldots,P_D)\longmapsto
 \ker\left(S_3\longrightarrow
   \kk^D/\operatorname{ev}(S_{\leq2})\right)
 \in\mathbb P(S_3^*).
\]
The annihilator of $\operatorname{ev}(S_{\leq2})$ is spanned by
$\lambda$ with $\lambda_I=-l_I(Q)$ and $\lambda_Q=1$;
all its entries are nonzero.

A cotangent vector annihilating $d\Phi$ is represented by a
polynomial $h$ in the kernel of the full evaluation on
$S_{\leq3}$.  Indeed its cubic part belongs to
$W=\Phi(P_1,\ldots,P_D)$, and
the lower interpolation correction is unique.  Moving one base
point $P_I$ and differentiating its interpolation identity gives
$\lambda_I(dh)_{P_I}=0$.  Consequently $(dh)_{P_I}=0$ for every
$I$.  Write $h=\sum_Kc_Kg_K$ and use the displayed independent
gradients at each $P_I$; every $c_K$ vanishes.  Thus $d\Phi$ is
surjective at this configuration.  Both parameter space and target
are smooth, so $\Phi$ is dominant.

For each configuration in the domain, filter its reduced coordinate
algebra $\kk^D$ by the images of $S_{\leq j}$.  Its associated
graded algebra is $A_W$ for the last-layer hyperplane $W=\Phi(P)$.
The Rees construction is a flat degeneration from this reduced
algebra to $A_W$.  Finally the algebras $A_W$ form a flat family
over $\mathbb P(S_3^*)$.  The inverse image of the smoothable
Hilbert-scheme component is closed and contains the dense image
of $\Phi$, so it is the whole projective space.
\end{proof}

\subsection{The quantitative encoding used below}

A bilinear diagram consists of finitely many finite-dimensional
vector spaces and specified bilinear maps between them, with
independent changes of basis at the vertices.  Repeated occurrences
of a space are allowed.  Fix its dimension template, use the
labelled-port replacement of Proposition~\ref{ago:prop:diagram},
and let $P$ be the sum of its labelled factor dimensions and $h$
their number.

\begin{proposition}[Quantitative bilinear-diagram transfer]
\label{prop:encoding-interface}
The diagrams of this template admit an explicit affine-linear
encoding by concise symmetric cubics in
\[
 N=O\bigl((1+P+h^2)^4\bigr)
\]
variables.  Every encoded cubic has ordinary and Waring border
rank $N$ and an invertible contraction.  The encoding preserves
and reflects individual orbits and orbit-closure containment and
gives common smooth comparisons at all corresponding
orbit-closure points.  Its construction has polynomial arithmetic
cost and, for rational data, polynomial binary cost in the template
and the full rational coefficient list.
\end{proposition}
\begin{proof}
The complete geometric encoding is proved in
Propositions~\ref{ago:prop:labelled-cubic} and
\ref{ago:prop:diagram}, Lemma~\ref{lem:marker}, and
Theorem~\ref{thm:symmetric-transfer}.  We record its chain and
size estimate here so its use in the function-germ construction
has a single explicit input.

First replace repeated factors by labelled input and output ports,
joined to their reference spaces by fixed nondegenerate pairings.
The pairing stabilizer is exactly the original vertex base-change
action, with a scalar kernel acting trivially on the data.
Labelled quadratic marker planes then recover every port
intrinsically.  Sorting the $2h$ required lower bounds and choosing
distinct plane dimensions greedily adds at most $2h$ coordinates
per plane.  Thus the marker space $E$ satisfies
\[
 \dim E\leq1+P+4h^2.
\]
Its cubic lives on $E\oplus Q^*$, where
$Q\subseteq\Sym^2 E$.  Its variable count $b$ is therefore
$O((\dim E)^2)$.  The marker makes this cubic concise and
irreducible for every data value, with a fixed coefficient $1$.
The proper reconstruction and homogeneous-fibre lemmas in those
proofs give the claimed common smooth comparisons at this stage.

For this marked cubic $F$, form its terminal algebra $A_F$ of
Hilbert function $(1,b,\binom{b+1}{2},1)$ and its idealization
$A_F\ltimes A_F^*$.  The algebra is smoothable by
Lemma~\ref{lem:one-terminal-smoothing} and
Lemma~\ref{lem:smoothable}.
Its Frobenius cubic is $3\phi(a^2)$ on $A_F\oplus A_F^*$, of
dimension
\[
 N=2\left(\binom{b+2}{2}+1\right)=O((\dim E)^4).
\]
The inverse-system local-product theorem and the Frobenius cubic
cover in the symmetric-transfer proof give the second common
smooth comparison and the orbit assertions.  Contraction by the
unit is the invertible Frobenius pairing, and smoothability gives
both border ranks equal to $N$.

All structural tables are fixed integers or fixed factorial
fractions.  The fixed coefficient frames the terminal algebra
without division by a data-dependent coefficient.  Its
multiplication table, and hence $3\phi(a^2)$, depends affinely
on the data.  The dimensions and all dense coefficient lists
are polynomial in the template size; their coefficient heights
are polynomial in the rational input height.  This proves the
stated cost bounds.
\end{proof}

\providecommand{\circuitGa}{\mathbb G_a}
\providecommand{\circuitGm}{\mathbb G_m}
\providecommand{\circuitMCM}{\operatorname{MCM}}
\providecommand{\circuitMax}{\mathfrak m}
\providecommand{\circuitPS}[1]{[\![#1]\!]}
\section{Circuit-size hypersurface universality and identity testing}
\label{sec:circuit}
\subsection{Conventions and the encoding input}

Geometric statements are over an algebraically closed field $\kk$ of
characteristic zero.  All orbit closures are reduced.  A common smooth
comparison of pointed varieties consists of smooth maps, at the chosen
point, from a third pointed variety to both.  A chain of such comparisons
implies an isomorphism of completed local rings after adjoining formal
variables on both sides.  We do not cancel these variables in general.
For complexity statements, the coefficients and output tensors are
rational, while the orbit geometry is taken after extension to
$\overline{\mathbb Q}$.

The quantitative encoding input is
Proposition~\ref{prop:encoding-interface}. For the labelled
factor sum $P$ and number $h$, it gives
\begin{equation}\label{eq:input-size}
 \dim E\leq1+P+4h^2.
\end{equation}
The intermediate marked cubic has $b=O((\dim E)^2)$ variables,
and its smoothable Frobenius realization has dimension
\begin{equation}\label{eq:output-size}
 L=2\left(\binom{b+2}{2}+1\right)=O((\dim E)^4).
\end{equation}
For the marker and local comparisons see
Lemma~\ref{lem:marker} and Appendix~\ref{sec:local-transfer}. All structural coefficients
are fixed integers or
factorial fractions, and the output depends affinely on the variable
diagram entries.

For every nonzero polynomial $F\in\circuitMax^2$ the hypersurface
\begin{equation}\label{eq:suspension}
 Y_F=\{tu=F(X)\}
\end{equation}
is an individual orbit closure of an explicit solvable linear group,
with the origin in the orbit closure.  We recall and sparsify its
representation in Section~\ref{sec:sparse}.  The isolated-hypersurface cancellation lemma
says that if a finite-type
complete local ring $A$ is smoothly equivalent to an isolated singular
hypersurface ring $B$, then $A\simeq B\circuitPS{z_1,\ldots,z_r}$ for
some $r\geq0$.  Over $\mathbb C$ the corresponding analytic assertion
holds; this is Lemma~\ref{susp:lem:cancellation}.
Its proof uses the intrinsic reduced singular locus and the
inverse-function theorem over the complete coefficient ring.  It is
invoked only when the hypersurface singularity is isolated.

We count a division-free arithmetic circuit in topological order as
\begin{equation}\label{eq:circuit}
 y_i=q_i(x_1,\ldots,x_n,y_1,\ldots,y_{i-1}),\quad
 1\leq i\leq s,\qquad f=y_s.
\end{equation}
Each gate is an addition, scalar multiplication, multiplication of two
earlier inputs, or a constant gate.  Thus $\deg q_i\leq2$ and each
$q_i$ has a bounded number of monomials.  Copy gates may be added, and
we take $s\geq1$.  Numerical constants are part of the input.  General
arithmetic complexity counts field operations; a separate bit
complexity statement is made below for rational identity testing.
In that statement a circuit is a finite indexed gate list with an
explicit list of its input variables.  Each rational scalar is given
by a signed binary numerator and a positive binary denominator.
The binary input length includes all gate types, predecessor indices,
variable labels and scalar encodings.  Unused variables can first be
discarded for identity testing, so their declaration cannot hide an
exponentially large output parameter.

\subsection{A polynomial circuit normal form}

\begin{lemma}[Circuit stabilization]\label{lem:stabilization}
For the circuit~\eqref{eq:circuit}, introduce $s$ multiplier
variables $z_i$ and put
\begin{equation}\label{eq:lagrangian}
 F_0(x,y,z)=y_s+\sum_{i=1}^s z_i\bigl(y_i-q_i(x,y_{<i})\bigr).
\end{equation}
There is a polynomial automorphism of the affine space of dimension
$n+2s$ taking $F_0$ to
\begin{equation}\label{eq:normal}
 f(x)+\sum_{i=1}^s w_i v_i.
\end{equation}
Both directions of the automorphism have straight-line descriptions
of size polynomial in $n+s$.  The polynomial $F_0$ has degree at most
three and $O(s)$ monomials, counted before cancellations.
\end{lemma}
\begin{proof}
Set $w_i=y_i-q_i(x,y_{<i})$.  This is a triangular polynomial
automorphism of the $(x,y)$ coordinates: its inverse is the recursion
$y_i=q_i(x,y_{<i})+w_i$.  Write its last output as $Y_s(x,w)$.
Since $Y_s(x,0)=f(x)$, there are polynomials $a_i(x,w)$ such that
\[
 Y_s(x,w)-f(x)=\sum_iw_i a_i(x,w).
\]
For an explicit choice, first set $w_{i+1},\ldots,w_s$ to zero,
then subtract the result of additionally setting $w_i$ to zero.
Divide this $i$th difference by $w_i$ and sum the telescoping
differences.  This is polynomial division by a known factor, not a
rational change of coordinates.  Then $v_i=z_i+a_i(x,w)$ is a second
triangular polynomial automorphism, and direct substitution proves
\eqref{eq:normal}.

The divided differences also have small straight-line descriptions.
Propagate triples $(A,B,\Delta)$ with $A-B=w_i\Delta$ through the
original circuit.  Addition propagates the differences by addition;
for multiplication use
\[
 A_1A_2-B_1B_2=(A_1-B_1)A_2+B_1(A_2-B_2).
\]
This costs $O(s)$ gates for each $i$, hence $O(s^2)$ altogether.
The triangular inverse uses the same expressions.  Finally each
summand of~\eqref{eq:lagrangian} has bounded support and degree
at most three.  No dense expansion of $f$ or of the automorphism is
required to construct $F_0$.
\end{proof}

Assume now that $f(0)=0$ and $df(0)=0$.  Evaluate the gates at zero,
obtaining $c_i=Y_i(0,0)$, and compute $z_i^0$ backwards from
\begin{equation}\label{eq:critical-multipliers}
 \mathbf1_{i=s}+z_i^0-
 \sum_{j>i}z_j^0\,\partial_{y_i}q_j(0,c_{<j})=0.
\end{equation}
This is a triangular linear recursion.  The point $(0,c,z^0)$ is
critical for $F_0$: the multiplier derivatives are precisely the
gate equations, the $y$ derivatives are~\eqref{eq:critical-multipliers},
and the remaining $x$ derivatives equal those of $f$ under the
polynomial coordinate change.  Put
\begin{equation}\label{eq:centered}
 F(x,Y,Z)=F_0(x,c+Y,z^0+Z).
\end{equation}
Then $F\in\circuitMax^2$, $\deg F\leq3$, and its support has $O(s)$ terms:
a translation expands each degree-at-most-three monomial into at most
eight terms.  The coefficient of $Z_iY_i$ is $1$, because $q_i$
does not involve $y_i$; hence $F\ne0$, including when $f$ is the
zero polynomial.  The normal-form automorphism takes $(0,c,z^0)$ to
$(0,0,0)$, since $z_i^0=-a_i(0,0)$.  Thus it is an isomorphism of
the pointed polynomial germs after centering.

\begin{remark}[Classical stabilization and quantitative content]
Stevens proves that every polynomial is stably equivalent to a
polynomial of degree three \cite[Corollary~3.2]{Stevens}; his
Lemma~3.1 gives explicit polynomial changes of coordinates, and
Remark~3.3 discusses coupled terms.  The lemma above is a
circuit-indexed version with one hyperbolic pair per gate.  The new
quantitative conclusion below comes from combining this formulation
with a sparse representation and the minimal-border-rank transfer.
\end{remark}

The rigid incidence marker and balanced sparse variant below give
the stronger circuit estimates of Theorem~\ref{thm:quartic-circuit};
the preceding distinct-dimension encoding remains a valid interface.

\subsection{A sparse Taylor representation}\label{sec:sparse}

Let $F$ be a nonzero polynomial of degree at most three in $m\geq1$
variables $X_1,\ldots,X_m$.  Fix a support envelope of $h$ monomials
containing its support; zero coefficients in this envelope are retained.
Let
\[
 \mathcal D=\{\alpha\in\mathbb Z_{\geq0}^m:
       \alpha\leq\beta\text{ for some envelope exponent }\beta\}.
\]
Here the inequality is coordinatewise.  Then $0\in\mathcal D$ and
\begin{equation}\label{eq:downset}
 |\mathcal D|\leq8h,
\end{equation}
because $\prod_j(\beta_j+1)\leq2^{|\beta|}\leq8$ for
$|\beta|\leq3$.

Put $H_m=\circuitGa^m\rtimes\circuitGm$, with
$\lambda a\lambda^{-1}=a/\lambda$.  On the vector space with
coordinates $t,X_j,c_\alpha$ ($\alpha\in\mathcal D$), let
\begin{align}
 t&\longmapsto t,&X&\longmapsto X+at,&
 c_\alpha&\longmapsto
   \sum_{\alpha+\gamma\in\mathcal D}
          \frac{a^\gamma}{\gamma!}c_{\alpha+\gamma},
 \label{eq:additive}\\
 t&\longmapsto\lambda t,&X&\longmapsto X,&
 c_\alpha&\longmapsto\lambda^{|\alpha|-1}c_\alpha.
 \label{eq:torus}
\end{align}
The downset property makes the binomial-composition proof of the
additive group law unchanged.  Torus conjugation gives $a/\lambda$.
Thus these formulas define a rational representation.

\begin{lemma}[Sparse orbit closure]\label{lem:sparse-orbit}
For
\[
 w_F=(1,0,(\partial^\alpha F(0))_{\alpha\in\mathcal D}),
\]
the orbit closure $\overline{H_mw_F}$ is the closed graph of
\begin{equation}\label{eq:graph}
 tu=F(X),\qquad c_0=u,\qquad
 c_\alpha=t^{|\alpha|-1}\partial^\alpha F(X)
       \quad(\alpha\ne0).
\end{equation}
If $F\in\circuitMax^2$, the origin belongs to this orbit closure.
\end{lemma}
\begin{proof}
Every derivative whose exponent is outside $\mathcal D$ vanishes
identically.  Taylor expansion therefore proves equivariance of the
displayed graph under~\eqref{eq:additive}--\eqref{eq:torus}.
The open set $t\ne0$ is precisely the orbit of $w_F$: $t$ selects
the torus coordinate, and $X$ selects the translation coordinate.
This orbit is free.  The polynomial $tu-F(X)$ is irreducible for
$F\ne0$: as a polynomial linear in $u$ over $\kk[t,X]$, its
coefficients $t$ and $-F$ are coprime, and it is irreducible over
the fraction field.  Thus the graph is irreducible and that open
orbit is dense.  It is a closed embedding because the displayed
coordinates include $t,X,u$.  If $F\in\circuitMax^2$, all nonzero coordinates
of $w_F$ have positive torus weight, so $\lambda\to0$ gives the
origin.  This also explains why nonzero $F$ is a necessary hypothesis
for the graph formula.
\end{proof}

\begin{proposition}[Small sparse structural diagram]
\label{prop:sparse-diagram}
The representation in Lemma~\ref{lem:sparse-orbit} has an explicit
bilinear-diagram encoding that preserves and reflects all orbits and
degenerations and has common smooth comparisons at every corresponding
orbit-closure point.  Its number of vertices and operations is
$O(m+h)$, its total vertex dimension is $O(m+h)$, and its total port
dimension is $O(m+h^2)$.  All structural coefficients are $0,1,-1$.
\end{proposition}
\begin{proof}
Start with a scalar unit vertex $K_0$ and its multiplication, a line
$L$, and, for $1\leq j\leq m$, a two-dimensional space $V_j$ with
basis $e_{j,0},e_{j,1}$.  Mark the vectors $e_{j,1}$ by operations
$K_0\otimes K_0\to V_j$ and the quotient maps
$K_0\otimes V_j\to L$ taking $e_{j,0}$ to the chosen basis of $L$
and $e_{j,1}$ to zero.  The unit action is forced to be $1$, and
the structural stabilizer on these spaces is exactly
\begin{equation}\label{eq:blocks}
 g_L=\lambda,\qquad
 g_{V_j}=\begin{pmatrix}\lambda&0\\b_j&1\end{pmatrix}.
\end{equation}
This is $H_m$.  Add the dual spaces $V_j^*$ and $L^*$ with their
nondegenerate evaluation pairings into $K_0$, and $L^2$ with its
tensor-product isomorphism from $L\otimes L$.  These maps force the
indicated dual and tensor-square actions.

Let $\xi_0$ denote the common vector in the dual quotient lines and
$\xi_j$ the other basis vector of $V_j^*$.  For each envelope exponent
$\beta$, choose a list of three factors: $\beta_j$ copies of $V_j^*$
for every $j$, and $3-|\beta|$ copies of $L^*$.  Form the tensor
product of the first two factors as a new vertex of dimension at most
four, using its tensor-product isomorphism.  Multiply this vertex and
the third factor onto the space
\[
 S_\beta=\operatorname{span}
 \{\xi_0^{3-|\alpha|}\xi^\alpha:\alpha\leq\beta\},
 \qquad \dim S_\beta\leq8.
\]
The multiplication identifies the quotient-line symbols with the
same $\xi_0$.  It is surjective and has coefficients $0,1$.
It is equivariant for~\eqref{eq:blocks}, because all those
quotient lines transform in the same way.  Consequently it forces
the output action uniquely, and every element of $H_m$ preserves it.
This argument also covers repeated factors, constant monomials,
and monomials of degrees one and two.

Take one space
\[
 S=\operatorname{span}
   \{\xi_0^{3-|\alpha|}\xi^\alpha:\alpha\in\mathcal D\}
\]
and mark each inclusion $K_0\otimes S_\beta\to S$.
Their images span $S$, so they determine its action uniquely;
the prescribed actions agree on their intersections.  Finally mark
the isomorphism $L^2\otimes S\to D$.  The identification with the
Taylor coordinates is
\begin{equation}\label{eq:normalization}
 (c_\alpha)\longmapsto
 \ell^2\otimes\sum_{\alpha\in\mathcal D}
        \frac{(-1)^{|\alpha|}c_\alpha}{\alpha!}
                  \xi_0^{3-|\alpha|}\xi^\alpha.
\end{equation}
For an additive element, $\xi_j\mapsto\xi_j-b_j\xi_0$;
expansion gives exactly~\eqref{eq:additive}.  On the torus,
$\xi_0$ has weight $-1$ and $\xi_j$ weight zero, so the twist by
$L^2$ gives weight $|\alpha|-1$.  All structural stabilizers have
therefore been accounted for; there is no further freedom on $S$ or $D$.

Add data operations from $K_0\otimes K_0$ to each $V_j$, with value
$(t,X_j)$, and to $D$, with value~\eqref{eq:normalization}.
The repeated $t$ coordinates define a fixed invariant linear
subspace.  Thus the data representation restricted to this subspace
is precisely~\eqref{eq:additive}--\eqref{eq:torus}.

For completeness, write $P$ for the product of the vertex general
linear groups and $\sigma$ for the fixed structural tuple.  Project
the orbit closure of $(\sigma,w)$ to its structural coordinates and
restrict to the inverse image of $P\sigma=P/H_m$.  This is an open
neighbourhood of every $(\sigma,w')$ in question: $P\sigma$ is open
in its own reduced orbit closure.  Pullback along the smooth torsor
$P\to P/H_m$ identifies this open orbit-closure piece with
$P\times\overline{H_mw}$.  One can see the equality scheme-theoretically
on reduced structures by pulling back the dense orbit: smooth
pullback preserves reducedness in characteristic zero and is open,
so its closure is the product with the reduced fixed-fibre orbit
closure.  Projection from this product gives the common smooth
comparison.  The same fibre description proves both orbit and
degeneration reflection.  In particular this is a statement about
the whole closure germ, not only an orbit parametrization.

There are $O(m+h)$ vertices and operations.  Apart from $S,D$, of
dimension at most $8h$, every vertex has dimension at most eight.
Each of the $h$ inclusions into $S$ contributes $O(h)$ port dimension;
all other operations together contribute $O(m+h)$.  This proves the
claimed bounds.  The structural monomial and pairing tables have
the claimed coefficients; only the data identification has the
fixed factorial denominators in~\eqref{eq:normalization}.
\end{proof}

\subsection{Rigid incidence markers and a quartic size bound}
\label{sec:quartic}

The distinct dimensions in the earlier quadratic marker are sufficient
to label its components, but are not necessary.  A fixed asymmetric
intersection tree labels them using only linearly many additional
coordinates.  Keeping the sum of squared port dimensions throughout the
construction then improves the circuit bound from an eighth power to
a fourth power.

\begin{lemma}[A rigid quadratic marker]
\label{lem:rigid-marker}
Let $A_1,\ldots,A_h$ be labelled positive-dimensional spaces, with
$a_i=\dim A_i$, and let $M$ be a sum of trilinear tensor spaces using
three distinct labels in each summand.  Repeated summands are given
distinct ports, as in Proposition~\ref{ago:prop:diagram}.
There is an explicit quadratic space $Q\subseteq\Sym^2E$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item the stabilizer $H_Q\subseteq\GL(E)$ preserves every $A_i$ and
its restriction to $\bigoplus_i A_i$ is exactly
$\prod_i\GL(A_i)$;
\item $Q$ contains every coordinate square, and contains a fixed
nondegenerate quadratic form;
\item $M\cap EQ=0$, and $M$ and $EQ$ are $H_Q$-stable;
\item
\[
 \dim E=O\!\left(1+h+\sum_i a_i\right),\qquad
 \dim Q=O\!\left(1+h+\sum_i a_i^2\right).
\]
The group $H_Q$ is a connected smooth group which is a split unipotent
extension of a product of general linear groups.
\end{enumerate}
All structural coefficients are integers of bounded height.
\end{lemma}
\begin{proof}
Adding an unused one-dimensional labelled factor has no effect on the
parameter space or its orbits.  We may therefore assume $h\geq2$.
Make a tree with backbone $c_0-c_1-\cdots-c_h$, with a leaf $d_i$
attached to $c_i$ for $1\leq i\leq h$.  Attach to $c_0$ three
additional paths, of lengths one, two and three.  Their vertices are
disjoint except for $c_0$.  The tree has $2h+7$ vertices and $2h+6$
edges.  It is rigid: $c_0$ is its unique vertex of degree four; its
three simple path branches have distinct lengths; the remaining
branch contains a vertex of degree three because $h\geq2$.
The vertices $c_i$ and then their leaves $d_i$ are recovered successively
along that branch.  Thus every vertex and every edge is fixed by
every tree automorphism.

Give the edge $\{c_i,d_i\}$ the vector space $A_i$.  Give each other
edge $e$ a one-dimensional space $L_e$.  Write $W_e$ for either kind
of edge space.  Give each vertex $v$ a private one-dimensional space
$Z_v$, and add one further line $\kk t_0$.  Set
\[
 E=\kk t_0\oplus\bigoplus_e W_e\oplus\bigoplus_v Z_v,
 \qquad U_v=Z_v\oplus\bigoplus_{e\ni v}W_e,
 \qquad Q=\kk t_0^2+\sum_v\Sym^2U_v.
\]
All these are coordinate subspaces.  In particular
\[
 \dim E=\sum_i a_i+3h+14.
\]

The square locus $\{[w]:w^2\in Q\}$ is exactly the disjoint isolated
point $[t_0]$ together with the projective spaces $\mathbb P(U_v)$.
Here is a direct verification, including the absence of extra
components.  Every nonzero coordinate of $w$ outside $t_0$ is assigned
either to a vertex or to an edge of the tree.  A cross monomial is in
$Q$ precisely when the assigned vertex/edge subsets meet.  Because
the characteristic is not two, $w^2\in Q$ forces these subsets to meet
pairwise.  Pairwise intersecting vertices and edges in a tree have a
common vertex: a singleton forces this immediately; in its absence,
three pairwise intersecting edges without a common vertex would make
a triangle.  All coordinates of $w$ therefore belong to one $U_v$.
A nonzero $t_0$ coordinate forbids every other coordinate.
The equations here are squarefree coordinate products, so this is
also the reduced coordinate-subspace scheme, not just a set-theoretic
description.

Each $U_v$ has a private coordinate, so no component is contained in
another.  The nonzero intersections are precisely
$U_v\cap U_w=W_{\{v,w\}}$ for adjacent vertices; all other pairwise
intersections vanish.  Thus the graph of projective-component
intersections is the displayed rigid tree.  The component $[t_0]$ is
the unique zero-dimensional irreducible component, since every
$U_v$ has dimension at least two.  It follows that $H_Q$ preserves
every $U_v$, every $W_e$, and $\kk t_0$.  Conversely any invertible
linear map preserving this data preserves $Q$.

More explicitly, such a map acts independently by an arbitrary
element of $\GL(W_e)$ on each edge space, by a nonzero scalar on
$t_0$ and on each private quotient $U_v/\bigoplus_{e\ni v}W_e$,
and may add an arbitrary vector of $\bigoplus_{e\ni v}W_e$ to a
chosen generator of $Z_v$.  These are all its entries.  This proves
the group assertion and shows that its action on $M$ is exactly
the desired product of general linear groups.  It also shows that
the corresponding homogeneous-space frame constructions have
Zariski local sections: choose frames on the recovered intersections,
then choose lifts of frames of the private line quotients.

Each $U_v$ contains at most one $A_i$.  Hence every monomial in $EQ$
contains either two coordinates from the same $U_v$ or $t_0^2$,
whereas every monomial in $M$ has one coordinate from each of three
different $A_i$.  This proves $M\cap EQ=0$.  Stability follows from
the preserved subspaces.  Finally $Q$ contains all coordinate squares,
so their sum is a fixed nondegenerate form.  The tree has bounded
degree, only two vertices contain each $A_i$, and all other spaces
are lines.  Consequently
\[
 \dim Q\leq 1+\sum_v\binom{\dim U_v+1}{2}
     =O\!\left(1+h+\sum_i a_i^2\right),
\]
as required.
\end{proof}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{rigid-tree-marker.pdf}
\caption{The intersection tree for three labelled factors. Vertices index
the components $\mathbb P(U_v)$ of the square locus. The edge
$c_i-d_i$ has intersection $A_i$; every other edge has a line as its
intersection. The additional isolated square-locus point $[t_0]$ is
not part of the tree. Distinct anchor lengths fix the root and then
every component, regardless of the dimensions of the $A_i$.}
\label{fig:rigid-tree}
\end{figure}

\begin{proposition}[Transfer controlled by squared port dimensions]
\label{prop:quadratic-port-transfer}
Fix a bilinear-diagram template and apply its labelled-port
replacement.  Let $A_1,\ldots,A_h$ be the labelled factor spaces and
put
\[
 B=1+h+\sum_{i=1}^h(\dim A_i)^2.
\]
There is an explicit affine-linear encoding by concise symmetric
cubics in $N=O(B^2)$ variables which preserves and reflects orbits
and orbit-closure containment and gives common smooth comparisons
at all corresponding orbit-closure points.  Every output has
ordinary and Waring border rank $N$ and an invertible contraction.
The arithmetic cost is polynomial in the explicit template and data;
for rational data the binary cost is polynomial in their encoding.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:rigid-marker} in place of the
distinct-dimension marker of Proposition~\ref{ago:prop:labelled-cubic}.
For a basis $q_0,\ldots,q_{R-1}$ of $Q$, with $q_0$ the sum of all
coordinate squares, form
\[
 C+x=\sum_{j=0}^{R-1}y_jq_j+x\quad(x\in M)
 \qquad\hbox{on }E\oplus Q^*.
\]
We check every input to that local-comparison proof.  The coordinate
squares recover the $Q^*$ directions uniquely from vanishing double
directional derivatives.  The nondegeneracy of $q_0$ makes the
proper-incidence fibre a reduced point by the same tangent
calculation.  The recovered principal data have stabilizer
\[
 \Hom(Q^*,E)\rtimes(H_Q\times\mathbb G_m).
\]
The shears give exactly the full summand $EQ$.  By the marker lemma,
the residual orbit and its reduced closure are respectively
\[
 EQ\times\left(\prod_i\GL(A_i)\right)x,
 \qquad
 EQ\times\overline{\left(\prod_i\GL(A_i)\right)x}.
\]
The additional projective scalar is absorbed by simultaneous scalar
action on all $A_i$, exactly as before.  The homogeneous-fibre
comparison therefore proves the orbit assertions and the common
smooth comparisons.  The pairing comparison in
Proposition~\ref{ago:prop:diagram} is unchanged.

The intermediate cubic has
$b=\dim E+\dim Q=O(B)$ variables.  It is concise and irreducible
and has a fixed nonzero coefficient and fixed derivative pivots,
by precisely the coordinate-square argument of
Lemma~\ref{lem:marker}.  The one-terminal smoothing lemma and
symmetric-transfer theorem consequently give
\[
 N=2\left(\binom{b+2}{2}+1\right)=O(B^2)
\]
with all the asserted rank and contraction properties.
No data-dependent division is introduced.  The tree, its quadratic
monomials, the fixed derivative pivots and the algebra multiplication
tables have polynomial-size dense lists and fixed integer or fixed
factorial-fraction coefficients.  The output coefficients depend
affinely on the input coefficients.  This also proves the binary
statement.
\end{proof}

\begin{lemma}[Balanced gluing of the sparse Taylor module]
\label{lem:balanced-taylor}
For a fixed envelope of $h\geq1$ monomials of degree at most three
in $m$ variables, the sparse structural diagram of
Proposition~\ref{prop:sparse-diagram} can be chosen so that its
labelled ports satisfy
\[
 \#\{\hbox{ports}\}+\sum_{\text{ports }A}(\dim A)^2
       =O(m+h^2).
\]
Its stabilizer, represented data module, and common smooth
comparisons are unchanged.
\end{lemma}
\begin{proof}
Retain the spaces $V_j$, the scalar and character lines, and the
spaces $S_\beta$ from that proof.  The latter have dimension at most
eight.  Only replace the direct collection of inclusions
$S_\beta\hookrightarrow S$.

Choose a balanced binary tree whose $h$ leaves are the envelope
monomials.  At a node with leaf set $J$ put
\[
 S_J=\sum_{\beta\in J}S_\beta
  =\operatorname{span}\{\xi_0^{3-|\alpha|}\xi^\alpha:
                    \alpha\leq\beta\text{ for some }\beta\in J\}.
\]
Each $S_J$ is invariant under the prescribed solvable-group action,
because its exponent set is a union of downsets.  Mark the two
inclusions of its child spaces by scalar-input bilinear operations.
Their images jointly span $S_J$, so the two child actions uniquely
force its action, and their prescribed actions agree on the
intersection.  Induction from the leaves proves that the structural
stabilizer remains exactly the original solvable group.  The root
is the original $S$.  Keep its final character twist and data map.
The homogeneous-fibre proof of the common smooth comparison applies
without change.

If a node has $r$ leaves, then $\dim S_J\leq8r$.
For a recursively halved binary tree,
\[
 \sum_{\text{nodes }J}|J|^2=O(h^2).
\]
For example induction gives the bound $3h^2$, since the two child
sizes are $\lfloor h/2\rfloor$ and $\lceil h/2\rceil$.
Each node space occurs in at most three inclusion operations, and
the root and leaves each have only a bounded number of additional
occurrences.  Thus their squared labelled-port dimensions sum to
$O(h^2)$.  The remaining tensor-product spaces have dimension at
most four or eight; their number is $O(h)$.  Every occurrence of a
$V_j$ has dimension two, and the total number of these occurrences
is $O(m+h)$.  Scalar lines have $O(m+h)$ occurrences as well.
Reference and dual copies contribute only a constant multiple of
the corresponding squared dimensions.  There are $O(m+h)$ labels.
These facts give the displayed bound.  All new inclusions have
coefficients zero or one.
\end{proof}

\begin{theorem}[Quartic circuit-size universality]
\label{thm:quartic-circuit}
Under the hypotheses of the corresponding transfer statements,
fix $k\geq0$ with the same parameter convention.
For a polynomial in $n$ variables given by a division-free circuit
of $t$ gates, the exact Jacobian transfer admits the stronger
dimension bound
\[
 N=O\bigl((n+t+k+1)^4\bigr)
\]
in place of the exponent eight.  The reduced singular-locus and
presentation-dependent obstruction-cone constructions for $r$
equations in $n$ variables, given by a joint circuit of $t$ gates,
admit
\[
 N=O\bigl((n+r+t+k+1)^4\bigr).
\]
For a regular function on a smooth variety locally presented by $c$
equations in $M$ ambient variables, with a joint circuit of $t$
gates for the equations and a polynomial lift of the function,
the bound is $N=O((M+c+t+k+1)^4)$.
All geometric conclusions and all arithmetic and qualified rational
binary complexity statements are unchanged.  The integer $k$ is
fixed or charged by its value.

For a circuit in $n$ variables with $s\geq1$ gates after padding,
the more precise circuit bound is
\[
 N=O\bigl((n+s^2)^2\bigr).
\]
In particular, the counting reduction of
Theorem~\ref{thm:counting} can be made with
$N=O((n+c+k+1)^4)$ for a Boolean formula with $n$ variables and
$c$ clauses.
\end{theorem}
\begin{proof}
The centred circuit potential of Lemma~\ref{lem:stabilization}
has degree at most three, $m=n+2s$ variables and an envelope of
$h=O(s)$ monomials.  It is nonzero even if the original circuit
computes zero.  Lemma~\ref{lem:balanced-taylor} gives squared
port budget $B=O(m+h^2)=O(n+s^2)$.
Proposition~\ref{prop:quadratic-port-transfer} gives the precise
bound.  This changes only the structural encoding, so the exact
polynomial stabilization and every common smooth comparison in
the circuit theorem are retained.

The Jacobian theorem pads to $s=O(t+k+1)$ and then applies the
circuit theorem.  Its exact elimination of the hyperbolic
coordinates, enclosing hypersurface properties and quadratic-rank
formula are therefore unchanged.  The squared and unsquared
multiplier potentials use $O(t+r+1)$ gates on $n+r$ variables;
substitute this count in the same bound for the reduced-locus and
obstruction-cone statements.  The Boolean construction has
$O(n+c+1)$ variables and gates, proving its assertion.
In the smooth-source presentation, the multiplier potential uses
$M+c$ variables and $O(t+c+1)$ gates, giving its bound in the same
way.
All new structural operations have fixed rational coefficients and
polynomial-size descriptions.  Consequently the original centring
qualification for rational bit complexity remains exactly the same;
this argument does not evaluate arbitrary exponentially large
constant subcircuits.
\end{proof}

\begin{remark}[Empty and zero input conventions]
All asymptotic constants are absolute for these fixed construction
templates.  Padding ensures $s\geq1$ (and in the Jacobian theorem
$s\geq\max\{2,k+1\}$), so the precise circuit bound is never an
$O(0)$ assertion.  The gate potential is nonzero even when $f=0$.
If a source has no variables, an unused input coordinate may be
adjoined to meet the circuit theorem's $n\geq1$ convention; this
only adds a smooth factor and changes none of the stated comparisons
or quadratic ranks.  An empty sparse envelope is made nonempty by
adjoining a zero-coefficient constant monomial.  The corresponding
uniform sparse bound is $O((1+m+h^2)^2)$, hence
$O((m+h+1)^4)$.  Empty lists of multiplier equations are allowed:
their potential is zero and the preceding zero-input case applies.
\end{remark}

\begin{remark}[Scope of the improvement]
This is a quantitative improvement of the established constructions,
not a change of their equivalence relation or their scheme scope.
In particular the full Jacobian scheme still realizes zero-fibre
Jacobian schemes and the specified obstruction cones, while arbitrary
affine singularity types are realized in its reduction.  No optimality
of the fourth power is asserted.
\end{remark}

\begin{corollary}[Sparse cubic transfer]\label{cor:sparse}
For a fixed envelope of $h$ monomials of degree at most three in
$m$ variables there is an affine-linear encoding of all
$F\in\circuitMax^2$ in that envelope into concise symmetric cubics $P_F$
in
\[
 L=O((1+m+h^2)^2)=O((m+h+1)^4)
\]
variables.  There is a fixed target cubic $Q$ in the same space.
Every output and $Q$ has ordinary and Waring border rank $L$ and
$Q\in\overline{\GL_LP_F}$.  For $F\ne0$, the target orbit germ
is smoothly equivalent to $(Y_F,0)$.  The initial output and all its
coefficients can be written with polynomial arithmetic cost in
$m+h$.  Rational input coefficients of bit length at most $b$ give
an explicit rational output of polynomial bit length and polynomial
Turing construction cost in $m+h+b$.
\end{corollary}
\begin{proof}
Use the balanced structural variant of
Lemma~\ref{lem:balanced-taylor} and the rigid-marker transfer
of Proposition~\ref{prop:quadratic-port-transfer}.
Their squared port budget is $B=O(1+m+h^2)$, so
\[
 L=O((1+m+h^2)^2)=O((m+h+1)^4).
\]
For an empty envelope, adjoining a zero-coefficient constant
monomial gives the same statement.  These are replacements only
of the structural diagram and its marker; their stabilizers,
represented data, and common smooth comparisons are unchanged.
The source vector depends affinely on $F$, and the target is the
encoding of zero data for this fixed structural template.
Lemma~\ref{lem:sparse-orbit} identifies the required orbit germs.

The monomial lists, pairings, port copies and multiplication tables
all have polynomial size.  Their coefficients are fixed integers
or factorial fractions of bounded degree.  The marker has a fixed
coefficient equal to $1$, so its terminal chart never requires
division by a variable input coefficient.  Terminal multiplication
and its idealization Frobenius cubic are affine-linear in the input
data.  More explicitly, if $\mathcal F$ denotes the intermediate
marker cubic, its fixed coefficient of $y_0e_0^2$ is $1$.
The operator $p_0=\tfrac12\partial_{y_0}\partial_{e_0}^2$ pairs
to $1$ with $\mathcal F$.  Frame the terminal algebra by $1$, all
degree-one and degree-two monomials, and the class $\omega$ of $p_0$.
Products of total degree at most two are monomial products; those
of degree three equal $\langle p,\mathcal F\rangle\omega$;
products of positive-degree factors of total degree at least four
vanish.  The differential factors here are at most $3!=6$.
For its idealization $A\ltimes A^*$ take the canonical Frobenius
functional $(a,\phi)\mapsto\phi(1)$.  Its cubic is exactly
\[
 C(a,\phi)=3\phi(a^2),
\]
so writing its coefficients uses only the preceding multiplication
table, additions and fixed small integer factors.  No matrix inverse
or root extraction used to prove the orbit comparison is needed to
compute this cubic.  Their rational coefficients therefore have
polynomial bit length: each is a sum of polynomially many fixed rational multiples
of input coefficients, with the fixed multipliers themselves of
polynomial bit length.  Enumerating the dense cubic coefficient list,
of size $\binom{L+2}{3}$, still costs polynomial time in $m+h+b$.
\end{proof}

\subsection{Circuit-size universality and its precise scope}

\begin{theorem}[Circuit-size hypersurface transfer]
\label{thm:circuit}
Let a division-free circuit of $s\geq1$ gates in $n\geq1$ variables
compute $f\in\circuitMax^2$.  There is an explicit construction, using
polynomially many arithmetic operations in $n+s$, of two concise
symmetric cubics $P,Q$ in
\[
 L=O((n+s^2)^2)=O((n+s)^4)
\]
variables, both of ordinary and Waring border rank $L$, such that
$Q\in\overline{\GL_LP}$ and the orbit germ at $Q$ is smoothly
equivalent to the hypersurface germ
\begin{equation}\label{eq:circuit-slice}
 Z_f=\left\{f(x)+\sum_{i=1}^s w_i v_i-tu=0\right\}
 \quad\text{at }0.
\end{equation}
This includes the zero polynomial, because the intermediate cubic
$F$ is nonzero.  If $f=0$ has an isolated singularity at the origin,
then for some $r\geq0$ there is an actual isomorphism
\begin{equation}\label{eq:circuit-product}
 \widehat\OO_{\overline{\GL_LP},Q}\simeq
 \left(
 \frac{\kk\circuitPS{x,w,v,t,u}}
      {(f+\sum_iw_iv_i-tu)}\right)\circuitPS{z_1,\ldots,z_r}.
\end{equation}
Over $\mathbb C$ the analogous analytic product exists.
All statements also hold in the corresponding family of smoothable
local Gorenstein algebra laws of socle degree four.
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:stabilization} and the centering
\eqref{eq:centered}.  The resulting nonzero cubic has
$m=n+2s$ variables and an envelope of $h=O(s)$ monomials, even
when some coefficients cancel.  Constructing the gate values and
critical multipliers needs polynomial arithmetic cost, as do the
translation and the bounded-degree coefficient collection.  Apply
Corollary~\ref{cor:sparse}.  The polynomial coordinate change
identifies its suspension with~\eqref{eq:circuit-slice}.
If $f$ is isolated, this stabilized hypersurface is isolated as well,
since its gradient sets all hyperbolic variables to zero.  The
isolated-hypersurface cancellation input gives
\eqref{eq:circuit-product} and its analytic counterpart.
The algebra-law assertion follows from the same established
idealization comparison, before passing to the Frobenius cubic.
\end{proof}

\begin{corollary}[Transverse invariants]\label{cor:invariants}
Under the isolated-singularity hypothesis of
Theorem~\ref{thm:circuit}, the transverse slice has the same
Milnor algebra and Tjurina algebra as $f$.  Its stable category of
maximal Cohen--Macaulay modules is equivalent, by iterated Kn\"orrer
periodicity, to that of the hypersurface $f=0$.  The corresponding
assertion for the entire orbit germ retains the smooth variables
in~\eqref{eq:circuit-product}.  No equivalence of ordinary
singularity categories after deleting those variables is asserted.
\end{corollary}
\begin{proof}
The derivatives with respect to $w_i,v_i,t,u$ kill exactly these
variables, leaving respectively the gradient ideal of $f$ and
$(f,\partial f)$.  Kn\"orrer periodicity
\cite[Theorem~3.1]{SUSPKnorrer} applies successively to
the $s+1$ hyperbolic pairs; a sign in one pair is removed by scaling
one of its variables.  Its application here is to the displayed
complete transverse hypersurface ring.
\end{proof}

The arithmetic qualification in Theorem~\ref{thm:circuit} matters.
For a general rational circuit, gate values at zero can have
exponentially many bits, for example under repeated squaring of a
constant.  The theorem does not claim polynomial bit complexity for
that general centering operation.  When every gate vanishes at zero,
the forward constants vanish and the backwards linear recursion has
polynomial-bit coefficients: the derivative of a multiplication gate
is zero there, and the remaining derivatives come from additions and
scalar multiplications.  In particular its coefficient bit lengths
are bounded by a polynomial in circuit size and input bit length.
The next construction enforces a stronger version of this condition
for every rational identity-testing input.

\subsection{A polynomial-time identity-testing reduction}

For a reduced pointed variety $(X,q)$ which is singular at $q$, write
\[
 \operatorname{scodim}(X,q)
   =\dim\OO_{X,q}-\dim\OO_{\Sing(X)_{\mathrm{red}},q}.
\]
The singular locus means the intrinsic nonregular locus, with reduced
induced structure.  This number is invariant under common smooth
comparisons in characteristic zero: regularity is equivalent under
a smooth local map and the inverse image of the singular locus is
the singular locus; the local dimensions on both sides acquire the
same relative dimension.  The same statement follows from the
Jacobian ideals after formal smooth base change.  We will use this
invariant without any isolation assumption or cancellation of formal
variables.

\begin{lemma}[Zero-centred homogenization]
\label{lem:homogenization}
Given a rational division-free circuit of size $s$ in $n$ variables
for $g$, one can construct, in deterministic polynomial bit time,
a division-free circuit of size $S=O(s^2+1)$ in $n+1$ variables
computing $h=G^2$, where $G$ is a homogeneous polynomial of positive
syntactic degree and
\[
 G(x,v)=v^D g(x/v),\qquad G\equiv0\Longleftrightarrow g\equiv0.
\]
Every gate of this circuit vanishes at the origin.  Its last gate is
a square of an earlier gate.  Its rational scalar coefficients have
bit lengths bounded by those of the input, up to fixed constants.
\end{lemma}
\begin{proof}
Give every original variable the formal degree $1$ and replace each
constant input $c$ by $cv$, of formal degree $1$.  At a multiplication
gate add the formal degrees.  At an addition gate with input degrees
$d_1,d_2$, put $d=\max(d_1,d_2)$, multiply each input by
$v^{d-d_i}$ when necessary, and add them.  Scalars may equivalently
be retained as scalar-multiplication gates.  A zero exponent entails
no new gate.  All nonconstant powers of $v$ are formed by binary
exponentiation from $v$; no constant-one data gate is needed.

The formal degrees are at most $2^{O(s)}$ and have $O(s)$ bits.
Each required power has an $O(s)$-gate straight-line description,
so at most $O(s^2)$ gates are added.  Induction through the circuit
gives $G=v^Dg(x/v)$ with a positive formal degree $D$, even when
some gates compute zero polynomials.  All intermediate polynomials
are homogeneous of positive degree, hence vanish at the origin.
No new numerical coefficients other than $0,1,-1$ are needed.
The original rational coefficients are copied, not evaluated in
large arithmetic expressions.  Finally append the square gate.
Homogenization is injective on polynomials, as is also seen by
specializing $v=1$, proving the identity equivalence.  If the input
has no arithmetic gate, a copy gate supplies the stipulated format.
\end{proof}

Apply~\eqref{eq:lagrangian} to this $S$-gate circuit for $h$.
All gate values at zero are zero.  Since the last gate is a square
and its input vanishes at zero, its differential is zero.  The
recursion~\eqref{eq:critical-multipliers} therefore gives exactly
\[
 z^0=(0,\ldots,0,-1).
\]
The centred cubic is especially simple:
\begin{equation}\label{eq:pit-cubic}
 F_h=q_S(x,v,y_{<S})+
               \sum_{i=1}^S Z_i\bigl(y_i-q_i(x,v,y_{<i})\bigr),
\end{equation}
where $q_S$ is the square of one earlier gate.  It is a nonzero
cubic in $m=n+1+2S$ variables, lies in $\circuitMax^2$, and has $O(S)$
monomials.  Its rational coefficients are just the local gate
coefficients and their negatives, with bounded multiplicities on
collection.  This avoids evaluating either $g$ or large constants.

\begin{theorem}[Identity testing in minimal-border-rank orbit germs]
\label{thm:PIT}
There is a deterministic polynomial-time transformation of a rational
division-free arithmetic circuit for $g$ in $n$ variables, of size
$s$ and total binary input length $b$, into two explicit rational
symmetric cubic tensors $P,Q$ of dimension
\[
 L=O((n+s^2+1)^4)
\]
and an integer $S=O(s^2+1)$, with the following properties over
$\overline{\mathbb Q}$:
\begin{enumerate}
\item Both tensors are concise and have ordinary and Waring border
rank $L$, and $Q\in\overline{\GL_LP}$.
\item With $X=\overline{\GL_LP}$, the point $Q$ is singular and
\begin{equation}\label{eq:pit-gap}
 \operatorname{scodim}(X,Q)=
 \begin{cases}
  2S+1,&g\equiv0,\\
  2S+2,&g\not\equiv0.
 \end{cases}
\end{equation}
\item The output can be given as the full rational coefficient lists
of $P$ and $Q$, of length $2\binom{L+2}{3}$, in fixed monomial
bases.  Their coefficient bit lengths and the time to produce those
lists are polynomial in $n+s+b$.  For a fixed circuit wiring and
fixed syntactic support template, the target $Q$ is fixed and the
source coefficients depend affinely on the circuit's scalar labels.
\end{enumerate}
Thus rational polynomial identity testing reduces in deterministic
polynomial time to distinguishing the two indicated local
singular-locus codimensions for individual orbit closures of concise
cubics of minimal Waring border rank.
\end{theorem}
\begin{proof}
Construct $G,h$ by Lemma~\ref{lem:homogenization} and form
\eqref{eq:pit-cubic}.  Its support envelope is computed from the
gate syntax, retaining all zero coefficients; this requires no
identity test.  Apply Corollary~\ref{cor:sparse}.  The size,
coefficient and time bounds follow from that corollary, the bounded
degree of $F_h$, and the coefficient bounds just established.
The marker and terminal charts are fixed, so all output entries are
computed exactly as rational numbers without generic-point choices.
For a fixed wiring, syntactic homogenization depends on formal degrees
and not on numerical scalar values; the same envelopes, structural
maps and target can consequently be used for every such value.

The orbit germ is smoothly equivalent to the hypersurface
\[
 Z_h=\left\{G(x,v)^2+\sum_{i=1}^S a_i b_i-tu=0\right\}
 \quad\text{at }0,
\]
which has dimension $n+2S+2$.  Its Jacobian equations set all
$a_i,b_i,t,u$ to zero and leave the ideal
$(G^2,2G\partial G)$ in the $n+1$ variables $(x,v)$.
If $G=0$, its reduced singular locus is the entire affine space in
those variables, of local dimension $n+1$.  If $G\ne0$, the radical
of this ideal is exactly $\sqrt{(G)}$: one inclusion follows from
all generators being divisible by $G$, and the other from the
presence of $G^2$.  Since $G$ is nonzero homogeneous of positive
degree, its zero locus contains the origin and has local dimension
$n$ there.  Subtracting from $\dim Z_h$ gives respectively $2S+1$
and $2S+2$.  These are dimensions at the specified origin; no
generic point or ambient secant singularity is involved.
Both loci are singular there because all gradient coordinates
vanish.  Invariance under the common smooth comparison gives
\eqref{eq:pit-gap} at the designated tensor $Q$.
\end{proof}

\begin{remark}[What the reduction does and does not decide]
The theorem does not give an algorithm for the invariant on the
right; it places polynomial identity testing inside that geometric
decision problem.  No deterministic polynomial-time identity test,
arithmetic circuit lower bound, or complexity-class separation is
claimed.  The identity-testing examples are generally nonisolated,
so their local-ring assertion is common smooth comparison, not the
one-sided product in~\eqref{eq:circuit-product}.  The result is
about singularities of individual tensor orbit closures.  It gives
no corresponding assertion for the ambient secant variety.
\end{remark}

\section{Function germs and their Jacobian schemes}
\label{sec:jacobian}

The circuit construction transfers one hypersurface equation.
This section records its consequences once, including the exact
Jacobian scheme and the local properties of the enclosing orbit.
The reduced and nonreduced universality statements then follow
by choosing two different multiplier potentials.

\subsection{Smooth comparisons and singular loci}

\begin{lemma}[Restriction of smooth comparisons]
\label{lem:smooth}
Let $\pi:(U,u)\longrightarrow(X,x)$ be a morphism of pointed reduced
varieties over an algebraically closed field of characteristic zero,
smooth at $u$.  After shrinking around the chosen points,
\begin{equation}\label{eq:sing-pullback}
 \Sing(U)_{\mathrm{red}}
 =U\times_X\Sing(X)_{\mathrm{red}},
\end{equation}
and the induced map on these reduced singular loci is smooth.
Consequently common smooth comparisons, and chains of them, restrict
to smooth equivalences of the reduced singular loci at singular points.
They preserve Hilbert--Samuel multiplicity and the number of minimal
primes of the completed local rings of these reduced singular loci.
They also preserve the codimension of the singular locus in the
enclosing germ.
\end{lemma}
\begin{proof}
Regularity ascends under a smooth morphism and descends along the
faithfully flat local homomorphism at $u$.  Thus the nonregular loci
have the same underlying set in~\eqref{eq:sing-pullback}.
The right-hand side is reduced: it is smooth over the reduced scheme
$\Sing(X)_{\mathrm{red}}$.  Equality follows because both sides have
the reduced induced structure.  The restricted map is smooth by base
change.  Applying this to both maps of a common comparison proves the
assertion concerning singularity types.

At closed points with the same algebraically closed residue field,
a smooth map of relative dimension $d$ gives
\[
 \widehat{\OO}_{U,u}\simeq
 \widehat{\OO}_{X,x}[[t_1,\ldots,t_d]].
\]
The same assertion holds for the restricted map in
\eqref{eq:sing-pullback}.  For a complete local ring $(A,\mathfrak m)$,
the associated graded ring of $A[[t_1,\ldots,t_d]]$ for its maximal
ideal is $\operatorname{gr}_{\mathfrak m}(A)[t_1,\ldots,t_d]$.
Its Hilbert series is multiplied by $(1-T)^{-d}$, so its
Hilbert--Samuel multiplicity is unchanged.  The minimal primes of
$A[[t_1,\ldots,t_d]]$ are precisely the extensions of the minimal
primes of $A$: the extended primes have domain quotients, and their
finite intersection is the nilradical.  This proves the assertion
about formal branches.  Both the enclosing dimension and the
singular-locus dimension increase by $d$, so their difference is
unchanged.  Apply these observations to each map in the chain.
\end{proof}

\begin{lemma}[Hypersurfaces and higher rationality under smooth maps]
\label{lem:properties}
Suppose that two singular complex algebraic germs have a chain of
common smooth comparisons.  If one is a hypersurface germ of
multiplicity two whose quadratic initial form has rank $a$, then so
is the other, with the same rank $a$.
For every integer $k\geq0$, the property of having $k$-rational
singularities is also invariant under these comparisons.
\end{lemma}
\begin{proof}
Smooth pullback preserves local complete intersections.  This
property also descends along a faithfully flat smooth local map.
The embedding codimension $\operatorname{edim}(A)-\dim A$ is
unchanged under adjoining formal variables.  A singular local
complete intersection of embedding codimension one is a hypersurface.
It can be realized near the point as one equation in a smooth
ambient variety: remove ambient equations with independent linear
terms, and use a minimal local presentation.
An isomorphism between complete local hypersurface rings lifts to
an isomorphism of their minimal formal power-series presentations.
It takes one defining equation to a unit multiple of the other.
The quadratic initial forms therefore differ by a nonzero scalar
and an invertible linear substitution.  Adjoining formal variables
adds zero directions to this quadratic form.  This proves the first
assertion, including the preservation of its rank.

We recall the definition used in~\cite{MustataPopa}.  If
$\mu:\widetilde X\to X$ is a resolution, isomorphic over the regular
locus, and $E=(\mu^{-1}\Sing X)_{\mathrm{red}}$ has simple normal
crossings, then $X$ is $k$-rational if the natural maps
\[
 \Omega_X^p\longrightarrow
 R\mu_*\Omega_{\widetilde X}^p(\log E)
 \quad(0\leq p\leq k)
\]
are isomorphisms.  This condition is local and is preserved and
reflected by an \emph{\'{e}tale} cover, by flat base change and faithful
flatness.  For a product with a smooth affine space, the canonical map
in degree $p$ decomposes as the direct sum, for $a+b=p$, of the maps
in degree $a$ on $X$ tensored with the locally free sheaf of
$b$-forms on the affine space.  Proper flat base change applies to
the product resolution.  Thus $k$-rationality ascends to the product;
it descends by considering the summand $a=p,b=0$ and faithful
flatness.  A smooth morphism is locally an \emph{\'{e}tale} morphism
to such a product.  This proves invariance under smooth maps and
hence under their common comparisons.
\end{proof}

For a pure-dimensional hypersurface $V$ of dimension $D$, denote by
$\mathfrak S(V)$ its intrinsic Jacobian singular scheme, defined by
$\operatorname{Fitt}_D(\Omega_V)$.  In a smooth ambient space this
is the scheme cut out by the equation and all its first derivatives.
This notation keeps it distinct from $\Sing(V)_{\mathrm{red}}$.

\begin{lemma}[Singular schemes under smooth maps]
\label{lem:scheme-pullback}
If $U\to V$ is smooth of relative dimension $e$ between
pure-dimensional hypersurface germs, then
\[
 \mathfrak S(U)=U\times_V\mathfrak S(V).
\]
The induced morphism between these possibly nonreduced schemes is
smooth.  Thus chains of common smooth comparisons of hypersurface
germs restrict to common smooth comparisons of their actual
Jacobian singular schemes.
\end{lemma}
\begin{proof}
The assertion is local for the \emph{\'{e}tale} topology.  There a
smooth map is a projection from a smooth affine-space factor and
\[
 \Omega_U\simeq\pi^*\Omega_V\oplus\OO_U^e.
\]
Fitting ideals commute with base change, and
$\operatorname{Fitt}_{D+e}(M\oplus\OO^e)
=\operatorname{Fitt}_D(M)$.  This proves the scheme equality, and
the restricted morphism is smooth by base change.
\end{proof}

\subsection{One transfer theorem for function germs}

For a regular function germ $f$ on a smooth complex variety $U$, with
$f(u)=0$ and $df(u)=0$, define its \emph{zero-fibre Jacobian scheme} by
\[
 \mathcal T(f):=V\bigl(f,\operatorname{im}
    (T_U\xrightarrow{\,df\,}\OO_U)\bigr).
\]
In smooth coordinates its ideal is $(f,\partial_1f,\ldots,\partial_nf)$.
The equation $f$ is part of this ideal.  It cannot in general be
deleted, including for isolated critical points.  For an isolated
hypersurface singularity its local ring is the Tjurina algebra.

\begin{theorem}[Jacobian transfer with controlled enclosing singularities]
\label{thm:jacobian-transfer}
Let $f\in\mathbb C[x_1,\ldots,x_n]$ satisfy $f(0)=df(0)=0$, and
suppose it is computed by a division-free arithmetic circuit of
$t$ gates.  Fix an integer $k\geq0$.  There are concise symmetric
cubics $P,Q\in\Sym^3(\mathbb C^N)^*$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item both cubics have ordinary and Waring border rank exactly $N$
and have an invertible contraction;
\item $Q\in X:=\overline{\GL_N\cdot P}$ and, for a padded circuit
size $s=O(t+k+1)$ with $s\geq\max\{2,k+1\}$, there are common
smooth comparisons
\begin{equation}\label{eq:central-comparisons}
 (X,Q)\sim_{\mathrm{sm}}(H_{f,s+1},0),\qquad
 (\mathfrak S(X),Q)\sim_{\mathrm{sm}}(\mathcal T(f),0),
 \quad
 H_{f,m}:=\left\{f(x)+\sum_{i=1}^m a_i b_i=0\right\};
\end{equation}
the second comparison is a comparison of schemes with their full
nilpotent structures;
\item near $Q$, $X$ is a normal factorial terminal hypersurface of
multiplicity two with $k$-rational singularities.  If the quadratic
part of $f$ has rank $\rho$, the quadratic rank of $(X,Q)$ is
$\rho+2s+2$.
\end{enumerate}
Using the strengthened circuit encoding of
Theorem~\ref{thm:quartic-circuit}, one may take
\begin{equation}\label{eq:central-size}
 N=O\bigl((n+t+k+1)^4\bigr).
\end{equation}
The construction has polynomial arithmetic cost.  For rational
input circuits all of whose gates vanish at the origin, it has
polynomial binary complexity in the circuit encoding and in the
\emph{value} of $k$.  The theorem includes $f=0$.

Reducing the second comparison in
\eqref{eq:central-comparisons} gives
$(\Sing(X)_{\mathrm{red}},Q)\sim_{\mathrm{sm}}
(\mathcal T(f)_{\mathrm{red}},0)$.
\end{theorem}
\begin{proof}
Pad the given circuit with copy gates until
$s\geq\max\{2,k+1\}$.  The circuit theorem,
Theorem~\ref{thm:circuit}, supplies the cubics and a smooth
comparison with
\[
 \left\{f(x)+\sum_{i=1}^s a_i b_i-tu=0\right\}.
\]
Changing the sign of $u$ gives $H_{f,s+1}$ and proves the first
comparison and~\eqref{eq:central-size}.  In the defining ideal
of its singular scheme, the derivatives with respect to $a_i,b_i$
eliminate those coordinates.  Hence there is an exact scheme
isomorphism
\begin{equation}\label{eq:jacobian-elimination}
 \mathfrak S(H_{f,m})
 \simeq \Spec\frac{\mathbb C[x]}{(f,\partial_1f,\ldots,\partial_nf)}
 =\mathcal T(f).
\end{equation}
Lemma~\ref{lem:scheme-pullback} transfers this identity through
the common smooth comparisons.  Reductions commute with smooth
base change, giving the last assertion.

Write $m=s+1$.  The quadratic form of $H_{f,m}$ is the orthogonal
sum of the quadratic part of $f$ and $m$ hyperbolic planes, so its
rank is $\rho+2m\geq6$.  Lemma~\ref{lem:properties} transfers
its multiplicity and quadratic rank to $(X,Q)$.  The lower rank
bound persists at nearby singular points.  A hypersurface with
quadratic singularities of rank at least five is locally factorial
and terminal; we use the local statement in
\cite[\S1.1, Propositions~1.1--1.3 and the paragraph after
Proposition~1.3]{Pukhlikov}.  Thus these properties, including
normality, hold near $Q$.

For $f\ne0$, the nonisolated Thom--Sebastiani theorem gives
\begin{equation}\label{eq:minimal-exponent}
 \widetilde\alpha_{H_{f,m},0}
 =\widetilde\alpha_{f,0}+m>m
\end{equation}
\cite[Theorem~0.8]{SaitoMicrolocal},
\cite[equation~(10)]{JungKimSaitoYoon}.
For $f=0$ the minimal exponent is $m$, since the equation is a
nondegenerate quadratic form in $2m$ variables with a smooth factor.
In both cases $m\geq k+2$, so the exponent is strictly greater than
$k+1$.  The hypersurface criterion
\cite[Theorem~E]{MustataPopa} gives $k$-rationality, which
passes through the common smooth comparisons by
Lemma~\ref{lem:properties}.

The arithmetic and binary complexity statements are those of the
circuit construction and Corollary~\ref{cor:sparse}.  Padding
uses $O(k+1)$ copy gates.  If all original gates vanish at zero,
the padded gates do as well, so the centring calculation has
polynomial bit complexity.  No polynomial bit bound is asserted
for unrestricted rational circuits, whose gate values at zero
can have exponentially many bits.
\end{proof}

\begin{corollary}[Regular functions on smooth algebraic germs]
\label{cor:regular-function}
The scheme assertion of Theorem~\ref{thm:jacobian-transfer},
with its enclosing and minimal-border-rank conditions, holds for every regular
function germ $f:(U,u)\to(\mathbb A^1,0)$ on a smooth complex
algebraic germ, provided $df(u)=0$.
More precisely, there are cubics as in that theorem with
$(\mathfrak S(X),Q)\sim_{\mathrm{sm}}(\mathcal T(f),u)$.
\end{corollary}
\begin{proof}
After shrinking and choosing an affine embedding, write $U$ near
$u$ as the smooth complete intersection
$h_1=\cdots=h_c=0$ in an affine space.  A principal-open embedding
can be made closed by adding an inverse coordinate.  Lift $f$ to
an ambient polynomial $p$ and put
\[
 F(x,z)=p(x)+\sum_{j=1}^c z_jh_j(x).
\]
Because $df(u)=0$ on $T_uU$, there is a unique $z^0$ satisfying
$dp(u)+\sum_jz_j^0dh_j(u)=0$.  Thus $(u,z^0)$ is a zero-valued
critical point of $F$.

The zero-fibre Jacobian scheme of $F$ is isomorphic near
$(u,z^0)$ to $\mathcal T(f)$.  To check the assertion algebraically,
invert a nonzero $c\times c$ minor of the Jacobian of $h$.
The equations $\partial F/\partial z_j=h_j=0$ put $x$ on $U$.
The $c$ ambient derivative equations belonging to this minor then
solve uniquely for $z$ as regular functions of $x$.  The remaining
derivative equations state that $dp$ vanishes on $T_U$, which is
exactly $df=0$.  On $U$, the final equation $F=0$ becomes $f=0$.
These are eliminations by an invertible matrix, so the identity
holds scheme-theoretically, including nilpotents.
Translate $(u,z^0)$ to the origin and apply
Theorem~\ref{thm:jacobian-transfer} to $F$.
In local coordinates normal to $U$, the multiplier construction
adjoins $c$ hyperbolic pairs to $f$.  Thus, if the Hessian of $f$
on $T_uU$ has rank $\rho_f$, the quadratic rank of the final
hypersurface germ is $\rho_f+2c+2s_F+2$, where $s_F$ is the
padded circuit size used for $F$.
\end{proof}

\begin{remark}[Locality, presentations, and complexity]
The preceding corollary concerns algebraic regular function germs;
it makes no algebraization assertion for arbitrary analytic germs.
For an explicit local complete-intersection presentation in $M$
ambient variables, with $c$ chosen equations and polynomial lift
$p$ given by a joint circuit of size $t$, the construction uses a
polynomial in $M+c+t+k+1$ number of arithmetic operations and has
$N=O((M+c+t+k+1)^4)$.  The matrix minor and the marked critical
multiplier are part of this arithmetic calculation.  A binary bound
requires the same height control on centring as in the theorem.
\end{remark}

\begin{corollary}[Rationality after one hyperbolic plane]
\label{cor:one-pair-rational}
For every nonzero complex polynomial germ $f\in(x_1,\ldots,x_n)^2$,
the hypersurface $\{f(x)+ab=0\}$ has rational singularities at
the origin.  Consequently the rationality assertion in
Theorem~\ref{susp:thm:main} requires no isolated-singularity
hypothesis over $\mathbb C$.
\end{corollary}
\begin{proof}
The nonisolated formula~\eqref{eq:minimal-exponent} with $m=1$
gives $\widetilde\alpha_{f+ab,0}>1$.  The case $k=0$ of the
hypersurface criterion in~\cite[Theorem~E]{MustataPopa} says
precisely that this hypersurface has rational singularities.
Rationality passes through the common smooth comparisons by
Lemma~\ref{lem:properties}.  The condition $f\ne0$ remains
essential for the one-pair orbit model in
Theorem~\ref{susp:thm:main}.
\end{proof}

\section{Reduced singular loci and their local topology}

\subsection{Universal local groups}

For a complex germ $(S,q)$, write $\pi_1^{\mathrm{reg}}(S,q)$ for
the fundamental group of its regular locus in a sufficiently small
conical neighbourhood. Thus the whole singular set is removed.
Section~\ref{sec:topology} gives the precise stable local
interpretation and proves its invariance under smooth factors.

\begin{theorem}[Universal local fundamental groups]
\label{thm:groups}
Let $G$ be a finitely presented group and let $k\geq0$ be an integer.
There exist an integer $N$ and rational symmetric cubics
$P,Q\in\Sym^3(\mathbb Q^N)^*$ with the following properties, taken
after extension to $\mathbb C$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $P$ and $Q$ are concise, have ordinary and Waring border rank
exactly $N$, and each has an invertible contraction.
\item $Q\in X:=\overline{\GL_N\cdot P}$.  Near $Q$, $X$ is a normal
factorial terminal hypersurface with $k$-rational singularities, and
its multiplicity at $Q$ is two.
\item With $S=\Sing(X)_{\mathrm{red}}$, there is an analytic germ
isomorphism
\begin{equation}\label{eq:actual-product}
 (S,Q)\simeq(Z_G,0)\times(\mathbb C^d,0)
\end{equation}
for some $d\geq0$ and an isolated normal three-dimensional algebraic
singularity $(Z_G,0)$ defined over $\mathbb Q$, with
$\pi_1(\operatorname{link}(Z_G,0))\simeq G$.
\end{enumerate}
Consequently $S$ is normal near $Q$, its own reduced singular locus
is smooth of codimension three in $S$ near $Q$, and
\[
 \pi_1^{\mathrm{reg}}(S,Q)\simeq G.
\]
The cubics may be chosen to have integer coefficients.
\end{theorem}

The group realization composes the isolated-threefold theorem of
Kapovich--Koll\'ar~\cite{KapovichKollar} with the reduced-germ
transfer below. The proof includes the rational marked-point and
algebraization details, followed by an analytic cancellation lemma
that recovers the actual product in~\eqref{eq:actual-product}.

\subsection{One construction for all reduced affine germs}

\begin{theorem}[Universal reduced singular loci]
\label{thm:universality}
Let $(Y,y)$ be any pointed reduced complex affine variety, and let
$k\geq0$ be an integer.  There are an integer $N$ and concise
symmetric cubics $P,Q\in\Sym^3(\mathbb C^N)^*$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $P$ and $Q$ have ordinary and Waring border rank exactly $N$,
and each has an invertible contraction;
\item $Q\in X:=\overline{\GL_N\cdot P}$, and
$(\Sing(X)_{\mathrm{red}},Q)$ is smoothly equivalent to $(Y,y)$;
\item near $Q$, $X$ is a normal factorial terminal hypersurface
with $k$-rational singularities.  Its multiplicity at $Q$ is two.
\end{enumerate}
In particular the reduced germ $Y$ need not be equidimensional,
Cohen--Macaulay, normal, or a local complete intersection.

Quantitatively, suppose $Y=V(f_1,\ldots,f_r)_{\mathrm{red}}\subseteq
\mathbb A^n$, $y=0$, $f_j(0)=0$, and the equations have a joint
division-free arithmetic circuit with $t$ gates.  By Theorem~\ref{thm:quartic-circuit}, one may take
\begin{equation}\label{eq:size}
 N=O\bigl((n+r+t+k+1)^4\bigr).
\end{equation}
More precisely, if $s=O(t+r+k+1)$ is the padded circuit size of
\eqref{eq:potential}, chosen with $s\geq\max\{2,k+1\}$,
then the quadratic rank of $(X,Q)$ is exactly $2s+2$ and
\begin{equation}\label{eq:target-codimension}
 \operatorname{codim}_Q\bigl(\Sing(X)_{\mathrm{red}},X\bigr)
 =n-\dim_0Y+2s+1.
\end{equation}
The bound~\eqref{eq:size} is an arithmetic bound.  For rational
input whose circuit gates all vanish at the chosen origin, the
construction has polynomial binary complexity in the circuit
encoding and in $k$.
\end{theorem}

The core result is the exact scheme transfer in
Theorem~\ref{thm:jacobian-transfer}. For a function germ $f$
with $f(0)=df(0)=0$, the circuit construction produces an orbit germ
smoothly equivalent to
\[
 H_{f,m}=\left\{f(x)+\sum_{i=1}^m a_ib_i=0\right\},
 \qquad
 \mathfrak S(H_{f,m})\simeq
       \operatorname{Spec}\frac{\mathbb C[x]}{(f,df)}.
\]
The hyperbolic planes give the enclosing factorial, terminal and
higher-rational properties. The derivative equations eliminate
all their coordinates exactly. Smooth base change then transports
the whole Jacobian scheme, including its nilpotents.

Two potentials give the principal universality consequences.
The potential $\sum_jz_jf_j^2$ has reduced Jacobian scheme
$Y\times\mathbb A^r$, proving Theorem~\ref{thm:universality}.
The potential $\sum_jz_jf_j$ has Jacobian scheme
\[
 \operatorname{Spec}
 \frac{\mathbb C[x,z]}{(f_j,\ \sum_jz_j\partial_i f_j)},
\]
the dual obstruction cone of the chosen presentation. This proves
Theorem~\ref{thm:obstruction}. The presentation dependence
and nilpotent structure are retained explicitly. The same method
handles regular algebraic functions on arbitrary smooth germs by
local Lagrange-multiplier elimination.

\subsection{Undecidability and counting complexity}

\begin{theorem}[Undecidable local topology]
\label{thm:undecidable}
Fix $k\geq0$.  Consider inputs consisting of $N$ and full integer
coefficient lists of $P,Q$, with all the geometric conclusions in
Theorem~\ref{thm:groups}; in particular
$S=\Sing(\overline{\GL_N\cdot P})_{\mathrm{red}}$ is normal near
$Q$ and $\Sing(S)_{\mathrm{red}}$ is smooth of codimension three.
There is no algorithm deciding either of the following questions:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Is a sufficiently small local regular locus of $(S,Q)$ simply
connected?
\item Does that local regular locus have a connected finite-sheeted
cover of degree greater than one?
\end{enumerate}
Equivalently, (ii) asks whether
$\pi_1^{\mathrm{reg}}(S,Q)$ has a nontrivial finite quotient.
The same statements hold for rational coefficient input.
\end{theorem}

The proof supplies a total computable realization of finite group
presentations. It uses algebraic local calculations, finite
semialgebraic models and an enumerated isomorphism search, so the
undecidability is transferred through an actual terminating
procedure. No polynomial bound in presentation length is asserted.
Corollary~\ref{cor:fixed-orbit} fixes the orbit germ and a finite
model once and for all, leaving only the input loop variable.
The group-theoretic inputs are the Novikov--Boone and Adian--Rabin
theorems and the finite-quotient theorem of
Bridson--Wilton~\cite{Boone,Novikov,Rabin,BridsonWilton}.

Theorem~\ref{thm:counting} gives a polynomial-time reduction
from $\#\mathrm{3SAT}$ to the Hilbert--Samuel multiplicity of the
reduced singular locus and to its number of formal branches. A
cone with $\#\mathrm{SAT}+1$ rational lines is encoded by a small
zero-centred circuit. These hardness statements use full rational
coefficient lists as output. The enclosing orbit germ still has
multiplicity two. The circuit theorem also retains the reduction
from polynomial identity testing to a singular-locus codimension.

\subsection{The whole transverse dual complex}

When $S$ is a product of an isolated singularity with a smooth
factor, its isolated transverse factor is intrinsic. Theorem
\ref{thm:dual-complex} allows every nonempty finite connected
simplicial complex $C$ as the homeomorphism type of the minimal
dlt dual complex of this factor, with Cartier canonical class.
Its resolution dual complex has homotopy type $C$. The point
dual complex of the enclosing terminal orbit germ is contractible.
This uses Koll\'ar's prescribed-dual-complex theorem and the
contractibility theorem of de~Fernex--Koll\'ar--Xu
\cite{KollarDual,dFKX}.

In a separate construction for rationally acyclic $C$, the transverse factor and $S$ can
both be rational. Every finitely presented rationally superperfect
group also occurs as the local regular-locus group of such a
rational $S$, with smooth singular stratum of codimension at least
four. These realizations have complex coefficients; the integer
realization and computability claims above concern the separate
group theorem.

Corollary~\ref{cor:rational-fixed-loops} gives one rational
$S$ whose stable local regular locus has no connected finite cover
of degree greater than one, while null-homotopy of input loops in
a fixed finite model is undecidable. This combines the rational
realization with a superperfect group of Bridson having no finite
quotients and unsolvable word problem~\cite{BridsonProfinite}.

\section{Universal reduced singular loci and counting complexity}
\label{sec:counting}

An individual orbit germ cannot have arbitrary singularity type:
the formal-branch obstruction in Proposition~\ref{ago:prop:obstruction}
already excludes reduced germs with branches of different dimensions.
Its reduced singular locus has a different scope.  We prove that every
reduced affine singularity type occurs there, even when the enclosing
orbit germ is a factorial terminal hypersurface with prescribed
higher rationality.  We then give a polynomial-time reduction from
counting satisfying assignments to its Hilbert--Samuel multiplicity.

Throughout this section, $\Sing(X)_{\mathrm{red}}$ denotes the reduced
closed subvariety supported on the nonregular locus of $X$.
It is distinct from the possibly nonreduced Jacobian singular scheme.
The universality statement concerns the former.  For the higher
rationality assertions we work over $\mathbb C$.  The elementary
construction and common smooth comparisons work over any algebraically
closed field of characteristic zero.  Rational complexity inputs are
interpreted geometrically after extension to $\mathbb C$.
Factoriality of a germ means that its local ring is a unique
factorization domain; a factorial neighbourhood is locally factorial.

\subsection{Realizing every reduced affine germ}

\begin{lemma}[An arbitrary zero set as a reduced singular locus]
\label{lem:potential}
Let $f_1,\ldots,f_r\in\kk[x_1,\ldots,x_n]$ vanish at the origin,
put $I=(f_1,\ldots,f_r)$, and let
$Y=V(I)_{\mathrm{red}}$.  With new coordinates $z_1,\ldots,z_r$, set
\begin{equation}\label{eq:potential}
 f(x,z)=\sum_{j=1}^r z_j f_j(x)^2.
\end{equation}
For any $m\geq1$, the hypersurface
\begin{equation}\label{eq:quadratic-model}
 H_m=\left\{f(x,z)+\sum_{i=1}^m a_i b_i=0\right\}
\end{equation}
has
\begin{equation}\label{eq:reduced-locus}
 \Sing(H_m)_{\mathrm{red}}
 =Y\times\mathbb A^r\times\{0\}^{2m}.
\end{equation}
At the origin its multiplicity is two and its quadratic rank is
$2m$.  If $d=\dim_0Y$, then
\begin{equation}\label{eq:codimension}
 \operatorname{codim}_0\bigl(\Sing(H_m)_{\mathrm{red}},H_m\bigr)
 =n-d+2m-1.
\end{equation}

If $I$ is radical, the scheme-theoretic singular locus, after
eliminating the $a_i,b_i$, is a nilpotent thickening of
$Y\times\mathbb A^r$.  Its nilradical has power $r+1$ equal to zero.
This exponent is sharp as a bound depending only on $r$.
\end{lemma}
\begin{proof}
The derivatives with respect to $a_i,b_i$ eliminate all these
coordinates.  In $\kk[x,z]$ the remaining singular ideal is
\begin{equation}\label{eq:jacobian}
 J=\left(f_j^2\ (1\leq j\leq r),\quad
       2\sum_jz_j f_j\frac{\partial f_j}{\partial x_\ell}
       \ (1\leq\ell\leq n)\right).
\end{equation}
The equation $f$ already belongs to the ideal generated by the
$f_j^2$.  Hence
\[
 (f_1^2,\ldots,f_r^2)\subseteq J\subseteq I\kk[x,z],
 \qquad
 \sqrt J=(\sqrt I)\kk[x,z].
\]
This proves~\eqref{eq:reduced-locus} without assuming $I$ is
radical.  Since $f_j(0)=0$, the polynomial $f$ has order at least
three.  The quadratic initial form in~\eqref{eq:quadratic-model}
is exactly $\sum_i a_i b_i$.  The hypersurface has dimension
$n+r+2m-1$ and its reduced singular locus has local dimension $d+r$,
giving~\eqref{eq:codimension}.

If $I$ is radical, the nilradical of $\kk[x,z]/J$ is $I\kk[x,z]/J$.
Every product of $r+1$ generators of $I$ repeats a generator, so
$I^{r+1}\kk[x,z]\subseteq(f_1^2,\ldots,f_r^2)\subseteq J$.
For sharpness take $f_j=x_j$.  Then
$J=(x_j^2,z_jx_j:1\leq j\leq r)$, a monomial ideal, and
$x_1\cdots x_r\notin J$.  The nilradical has exact nilpotence
index $r+1$.  No equality with the reduced singular scheme is
asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:universality}]
Choose an affine embedding with $y=0$ and equations $f_j(0)=0$.
Form the squared multiplier potential
$f(x,z)=\sum_jz_jf_j(x)^2$ of
Lemma~\ref{lem:potential}.  Its joint circuit uses $t$ original
gates and $O(r+1)$ additional gates.  Its order at the origin is
at least three.

Apply Theorem~\ref{thm:jacobian-transfer} with the prescribed
$k$, using a padded circuit of size $s=O(t+r+k+1)$.
This gives the cubics, all the ambient properties in (i) and (iii),
and the bound~\eqref{eq:size}.  The same theorem transfers the
reduction of the zero-fibre Jacobian scheme.  By
Lemma~\ref{lem:potential}, this reduction is exactly
$Y\times\mathbb A^r$.  Its projection to $Y$ is smooth, which
proves (ii).

The quadratic part of $f$ is zero.  The rank assertion follows
from the central theorem, and
\eqref{eq:target-codimension} follows from
\eqref{eq:codimension} and Lemma~\ref{lem:smooth}.
If the input gates vanish at zero, so do all the appended gates;
the central theorem therefore supplies the asserted binary bound.
\end{proof}

\begin{remark}[Reduced and full intrinsic loci]
\label{rem:murphy}
Vakil's formulation of Murphy's law uses equivalence of pointed schemes
generated by smooth morphisms~\cite[\S1]{Vakil}.
Theorem~\ref{thm:universality} realizes every reduced complex affine
germ as a reduced singular locus. For example, $V(xy,xz)$ has branches
of dimensions two and one, and is realized inside a normal factorial
orbit germ. The full scheme and coherent-module realizations are
Theorems~\ref{thm:intrinsic-full-universality} and
\ref{thm:coherent-universality}.
\end{remark}

\subsection{Counting assignments in a reduced singular locus}

\begin{lemma}[A homogeneous union of lines encoding assignments]
\label{lem:boolean-cone}
Let $\varphi$ be a Boolean formula in conjunctive normal form with
$n$ variables and $c$ clauses, each of length at most three.
The variable list is explicit and is included in the input encoding.
There is an explicitly constructed homogeneous system of $2n+c+1$
polynomial equations of degrees at most four in
$x_1,\ldots,x_n,w,v$, with $O(n+c)$ terms, whose reduced zero set
$Y_\varphi$ is a union of exactly
\begin{equation}\label{eq:line-count}
 M_\varphi=\#\operatorname{SAT}(\varphi)+1
\end{equation}
distinct lines through the origin.  All equations and all gates of
a circuit of size $O(n+c+1)$ for them vanish at the origin.
Moreover
\begin{equation}\label{eq:multiplicity-cone}
 e(\OO_{Y_\varphi,0})=M_\varphi.
\end{equation}
\end{lemma}
\begin{proof}
For a positive literal in variable $i$ use its false-value factor
$v-x_i$, and for a negative literal use $x_i$.  Let $C_j(x,v)$ be
the product of these factors for the $j$th clause.  Its degree is
the length of that clause.  Take the equations
\begin{align}
 x_i(x_i-v)&=0 &&(1\leq i\leq n),\label{eq:boolean}\\
 w(w-v)&=0,\label{eq:selector}\\
 wC_j(x,v)&=0 &&(1\leq j\leq c),\label{eq:clauses}\\
 (v-w)x_i&=0 &&(1\leq i\leq n).\label{eq:dummy}
\end{align}
An empty clause, if present, uses $C_j=1$ and the equation $w=0$;
this can also be dealt with separately.  Each polynomial has at
most eight terms except for an immaterial constant bound, and all
coefficients have bounded bit length.

On the chart $v\neq0$, divide coordinates by $v$.  Equations
\eqref{eq:boolean}--\eqref{eq:selector} force each
$x_i/v$ and $w/v$ to be zero or one.  If $w/v=1$, the clause
equations require a satisfying assignment of $\varphi$ and
\eqref{eq:dummy} is automatic.  If $w/v=0$, equations
\eqref{eq:dummy} force every $x_i/v=0$, giving one extra
point independently of $\varphi$.  On $v=0$, the Boolean equations
give $x_i^2=w^2=0$, hence every coordinate is zero set-theoretically.
Thus the projectivization of the reduced zero set consists of the
$M_\varphi$ distinct rational points just described.  Its affine
cone is the claimed union of lines.  This proves the assertion
about the reduced set; radicality of the displayed ideal is not
required.

The coordinate ring of a reduced union of $M_\varphi$ distinct
lines through zero is standard graded of dimension one, and its
projective scheme consists of $M_\varphi$ reduced points.  Its
Hilbert function is therefore eventually the constant $M_\varphi$.
Summing graded dimensions up to degree $d$ gives
$M_\varphi d+O(1)$, which proves
\eqref{eq:multiplicity-cone}.  Each line remains an irreducible
formal branch after completion.

Finally all factors in the displayed equations are linear forms
vanishing at the origin, apart from the dispensable empty-clause
constant.  Form each linear difference using a scalar label $-1$
and an addition, and multiply the factors.  This constructs a
joint circuit of size $O(n+c+1)$ in which every gate vanishes at
zero.  There is no evaluation of large constants.
\end{proof}

\begin{theorem}[Counting hardness at minimal border rank]
\label{thm:counting}
Fix an integer $k\geq0$.  Consider the following promised exact
computation problem.  The input consists of the full rational
coefficient lists of symmetric cubics
$P,Q\in\Sym^3(\mathbb Q^N)^*$ with these properties:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $P,Q$ are concise, have ordinary and Waring border rank $N$
over $\mathbb C$, and each has an invertible contraction;
\item $Q\in X=\overline{\GL_N(\mathbb C)\cdot P}$;
\item $(X,Q)$ is a factorial terminal hypersurface germ with
$k$-rational singularities and multiplicity two.
\end{enumerate}
The requested output is the Hilbert--Samuel multiplicity
\begin{equation}\label{eq:counting-oracle}
 e\bigl(\OO_{\Sing(X)_{\mathrm{red}},Q}\bigr).
\end{equation}
This problem is $\#\mathrm P$-hard under deterministic polynomial-time
one-query reductions with polynomial-time postprocessing.  More
precisely, a $3$-CNF formula $\varphi$ in $n$ variables with $c$
clauses produces such an input with
\begin{equation}\label{eq:counting-size}
 N=O((n+c+k+1)^4),\qquad
 e\bigl(\OO_{\Sing(X)_{\mathrm{red}},Q}\bigr)
 =\#\operatorname{SAT}(\varphi)+1.
\end{equation}
The number of minimal primes of
$\widehat{\OO}_{\Sing(X)_{\mathrm{red}},Q}$ is the same integer,
so exact counting of these formal branches is $\#\mathrm P$-hard
under the same promises.
\end{theorem}
\begin{proof}
Construct the homogeneous equations of
Lemma~\ref{lem:boolean-cone} without enumerating their solutions.
There are $r=2n+c+1$ equations in $n+2$ variables, with degree at
most four, bounded coefficient height, and a joint circuit of size
$O(n+c+1)$ whose gates vanish at zero.  Apply
Theorem~\ref{thm:universality} to this presentation of
$Y_\varphi$.  Its proof does not require the displayed ideal to be
radical, since Lemma~\ref{lem:potential} identifies its radical
with the reduced singular locus.  The resulting $P,Q$ satisfy all
three promises and the dimension bound in
\eqref{eq:counting-size}.

We spell out the binary complexity.  Equations
\eqref{eq:boolean}--\eqref{eq:dummy} are produced using
$O(n+c)$ operations and bounded integer coefficients.  Appending
$r$ squares, $r$ multiplier products and their addition chain
gives the potential~\eqref{eq:potential} using
$s=O(n+c+k+1)$ gates, including the required copy padding.
Every gate still vanishes at the origin.  In the centring recursion,
the derivatives of a multiplication gate at zero vanish, while
those of an addition or signed-copy gate lie in $\{0,1,-1\}$.
The recursion sums signed path contributions in an acyclic graph
with $s$ vertices.  Their absolute values are at most exponential
in $s$ and therefore have $O(s)$ bits.  The sparse centred cubic
has $O(s)$ monomials with polynomial-size rational coefficients.
Corollary~\ref{cor:sparse} then gives the full cubic coefficient
lists by polynomially many rational operations using fixed
integer structural tables and a fixed nonzero marker coefficient.
No data-dependent inverse, algebraic-number choice, or exponentially
large evaluated constant is used.  The number of output coefficients
is $O(N^3)$, hence polynomial in the input length for fixed $k$.
If $k$ is included as an extra parameter, the bound is polynomial
in its value.

The reduced singular locus is smoothly equivalent to $Y_\varphi$.
Lemma~\ref{lem:smooth} and
Lemma~\ref{lem:boolean-cone} give both equalities in
\eqref{eq:counting-size} and the formal-branch assertion.
One oracle call followed by subtraction of one computes
$\#\operatorname{SAT}(\varphi)$.  Counting satisfying assignments
of $3$-CNF formulas is $\#\mathrm P$-complete; see the standard
counting framework in~\cite{Valiant,CreignouHermann}.
This proves hardness.  We do not assert membership of the orbit
invariant problem in $\#\mathrm P$.
\end{proof}

\begin{corollary}[Singularity of the reduced singular locus]
\label{cor:second-singular}
Under the promises of Theorem~\ref{thm:counting}, deciding
whether
\[
 Q\in\Sing\bigl(\Sing(X)_{\mathrm{red}}\bigr)
\]
is $\mathrm{NP}$-hard.  Deciding whether
$\Sing(X)_{\mathrm{red}}$ is regular at $Q$ is
$\mathrm{coNP}$-hard.
\end{corollary}
\begin{proof}
The union of lines $Y_\varphi$ is regular at the origin exactly
when it consists of its single dummy line, that is, exactly when
$\varphi$ is unsatisfiable.  With two or more distinct lines its
local ring has at least two minimal primes, so it is not regular.
Regularity is preserved and reflected by smooth comparisons.
The same polynomial transformation therefore reduces
satisfiability and unsatisfiability to the two stated decision
problems.
\end{proof}

\begin{remark}[Counting and identity testing]
The counting theorem concerns a different invariant from
Theorem~\ref{thm:PIT}: it computes the multiplicity of the
\emph{reduced singular locus}, whereas the identity-testing
construction distinguishes two singular-locus codimensions.
The enclosing orbit germs constructed here all have multiplicity
two.  No algorithm for polynomial identity testing, Boolean
satisfiability or counting assignments follows from these reductions.

\end{remark}

\section{Exact singular schemes from obstruction cones}
\label{sec:obstruction}

Reduced universality does not identify an arbitrary nonreduced
scheme with an actual singular scheme.  A related potential does,
however, realize a standard scheme carrying all the nilpotent
information of the chosen presentation.  This is the dual
obstruction cone of the perfect obstruction theory supplied by
those equations, as in Jiang--Thomas
\cite[\S2, equation~(2.7) and Proposition~2.8]{JiangThomas}.

\begin{theorem}[Presentation-dependent obstruction cones]
\label{thm:obstruction}
Let
\[
 Y=\Spec\mathbb C[x_1,\ldots,x_n]/(f_1,\ldots,f_r),
 \qquad f_j(0)=0,
\]
be any pointed affine scheme, possibly nonreduced.  Fix this
presentation and define the scheme
\begin{equation}\label{eq:obstruction-cone}
 C_f=
 \Spec\frac{\mathbb C[x_1,\ldots,x_n,z_1,\ldots,z_r]}
 {\bigl(f_j,\ \sum_{j=1}^rz_j\partial f_j/\partial x_\ell
       :1\leq j\leq r,\ 1\leq\ell\leq n\bigr)}.
\end{equation}
For every $k\geq0$ there are concise symmetric cubics $P,Q$ in
$N$ variables, each of ordinary and Waring border rank exactly $N$
and with an invertible contraction, such that
$Q\in X=\overline{\GL_N\cdot P}$ and
\[
 (\mathfrak S(X),Q)\sim_{\mathrm{sm}}(C_f,(0,0))
\]
as germs of schemes, including their nilpotent structures.  Near
$Q$, $X$ is again a normal factorial terminal hypersurface of
multiplicity two with $k$-rational singularities.

If the $f_j$ have a joint division-free arithmetic circuit of size
$t$, one can take $N=O((n+r+t+k+1)^4)$.  For rational circuits
whose gates vanish at the origin, the construction has polynomial
binary complexity in the circuit encoding and in the value of $k$.

Writing $R=\OO_Y$, the cone is intrinsically associated with the
\emph{chosen presentation} by
\begin{equation}\label{eq:symmetric-cone}
 C_f=\Spec_Y\Sym_R\operatorname{coker}
 \left(R^n\xrightarrow{(\partial f_j/\partial x_\ell)}R^r\right).
\end{equation}
It has its canonical zero section $Y\to C_f$ and projection
$C_f\to Y$, whose composite is the identity on $Y$.
\end{theorem}
\begin{proof}
Use the unsquared multiplier potential
$F(x,z)=\sum_jz_jf_j(x)$.  Its multiplier derivatives are $f_j$;
its remaining derivatives are $\sum_jz_j\partial_\ell f_j$.
Since $F\in(f_1,\ldots,f_r)$, these equations also imply $F=0$.
Thus, scheme-theoretically,
\begin{equation}\label{eq:exact-critical}
 \mathcal T(F)=C_f,
 \qquad
 \mathfrak S\left(\left\{F+\sum_{i=1}^ma_ib_i=0\right\}\right)
 =C_f\times\{0\}^{2m}.
\end{equation}
The displayed relations are precisely the relations of the symmetric
algebra in~\eqref{eq:symmetric-cone}.  Setting $z=0$ and
retaining $x$ give its canonical zero section and projection.

The potential has no constant or linear term and a circuit of size
$O(t+r+1)$.  Apply Theorem~\ref{thm:jacobian-transfer}.
Its exact scheme comparison is the required comparison with $C_f$,
and it supplies all the geometric, rank and complexity bounds.
Centred input gates remain centred under the appended products and
additions, giving the stated binary version.
\end{proof}

\begin{remark}[Dependence on the obstruction theory]
The cone in \eqref{eq:symmetric-cone} is the dual obstruction
cone for the two-term perfect obstruction theory
$[\OO_Y^r\to\Omega_{\mathbb A^n}|_Y]$ supplied by the equations.
For a general, especially non-lci, $Y$, changing that presentation
can change the cone.  For example, adding a redundant zero equation
adjoins a free multiplier coordinate.  The theorem realizes this
specified cone as an actual singular-scheme type; it does not
assert exact singular-scheme universality for $Y$ itself.  The
canonical section and retraction are maps of $C_f$ and $Y$; no
descent of those marked maps to $\mathfrak S(X)$ is asserted merely
from their smooth equivalence.
\end{remark}

\begin{remark}[Dual-number control]
For $Y=\Spec\mathbb C[x]/(x^2)$, the potential $F=zx^2$ gives
\[
 C_f=\Spec\mathbb C[x,z]/(x^2,xz).
\]
Its reduction is the $z$-line, and its nonzero nilradical $(x)$ is
square-zero and supported at the origin of that line.  The zero
section is exactly the original dual-number scheme.  Already
$zx^2+ab$ has singular ideal $(x^2,xz,a,b)$; additional hyperbolic
pairs impose the stronger ambient properties without changing
this singular scheme after eliminating those pairs.
\end{remark}

\section{Arbitrary local groups and undecidable topology}
\label{sec:topology}

The reduced singular-locus theorem also transfers topology that is
invisible to multiplicity.  The relevant invariant removes the entire
singular locus of the reduced germ.  It is preserved by a smooth
factor.  Combining this observation with the realization theorem of
Kapovich--Koll\'ar gives arbitrary finitely presented groups, even when
the reduced singular locus is normal and its own singular locus is
smooth of codimension three.  The rational realization can be made
computable, yielding undecidability statements for this restricted
class of cubic orbit closures.

\subsection{The regular locus and cancellation of smooth factors}

For a pointed normal complex algebraic germ $(T,t)$, write
\[
 \pi_1^{\mathrm{reg}}(T,t)
 :=\pi_1\bigl(U\cap T_{\mathrm{reg}}\bigr),
\]
where $U$ is a sufficiently small Euclidean ball in an affine
embedding and a
base point in its connected regular part is chosen.  We use this
group up to isomorphism, so changes of base point cause no ambiguity.
Compatible local conic structure makes the local inverse system
of homotopy types constant for sufficiently small radii.  We use this
stable local homotopy type and group.  Product neighbourhoods under a
smooth comparison give another stabilizing cofinal system.  We do
not assign this homotopy type to arbitrary small neighbourhoods,
which could have additional holes unrelated to the germ.

\begin{lemma}[Local regular topology under smooth comparisons]
\label{lem:regular-topology}
The local homotopy type of the regular locus of a normal complex
algebraic germ is unchanged by a pointed smooth morphism.  In
particular, $\pi_1^{\mathrm{reg}}$ is invariant under chains of common
smooth comparisons.  If $(T,t)$ is an isolated normal singularity,
then $\pi_1^{\mathrm{reg}}(T,t)$ is the fundamental group of its link.
\end{lemma}
\begin{proof}
A smooth morphism is analytically, near a chosen complex point, a
projection from a product with a polydisc.  Regularity of the product
holds precisely over the regular locus of the base.  Thus a cofinal
system of product neighbourhoods has regular part
\[
 (U\cap T_{\mathrm{reg}})\times\Delta^d.
\]
Projection is a homotopy equivalence.  The local homotopy types in
this assertion exist by compatible semialgebraic conic structure:
apply Hardt triviality to the squared-distance map on the pair
$(T,\Sing(T)_{\mathrm{red}})$, and triangulate a small link
compatibly with its singular subset
\cite{Hardt,HLTV,BPR}.  Germ isomorphisms identify cofinal
local inverse systems.  The systems of balls and product
neighbourhoods used here stabilize with homotopy-equivalent
inclusions, so their stable homotopy types agree.  This proves the
assertion for one smooth map and hence for any common comparison or
finite chain.
For an isolated singularity the regular part of a sufficiently small
representative is its punctured representative, which retracts onto
the link.  Normality ensures that these local regular parts are
connected.
\end{proof}

We will also need an actual analytic product, rather than only stable
equivalence.  The following cancellation is limited to comparison
with an isolated singular germ; it does not assert general
cancellation for singular analytic spaces.

\begin{lemma}[Cancellation against an isolated singular germ]
\label{lem:cancel}
Let $A$ and $B$ be reduced local complex analytic algebras, and
suppose that $B$ is singular and its reduced singular locus consists
of its closed point.  If
\begin{equation}\label{eq:stable-product}
 A\{u_1,\ldots,u_b\}\simeq B\{v_1,\ldots,v_a\},
\end{equation}
then $a\geq b$ and
\[
 A\simeq B\{w_1,\ldots,w_{a-b}\}.
\]
Here braces denote convergent power-series extension.
\end{lemma}
\begin{proof}
Let $C$ be the reduced local analytic algebra of the singular locus
of $A$.  Taking reduced singular loci in
\eqref{eq:stable-product} gives
\[
 C\{u_1,\ldots,u_b\}\simeq\mathbb C\{v_1,\ldots,v_a\}.
\]
In particular $C$ is regular, $a\geq b$, and the images $h_j$ of the
$u_j$ in $B\{v\}$ have linearly independent linear parts in the $v$
coordinates after reduction modulo the maximal ideal of $B$.
Choose $a-b$ linear forms $\ell_{b+1}(v),\ldots,\ell_a(v)$ which
complete these linear parts to a basis.

Write $B=\mathbb C\{x_1,\ldots,x_e\}/I$ and lift the $h_j$ to
convergent series in $(x,v)$.  The map fixing $x$ and taking $v$ to
$(h_1,\ldots,h_b,\ell_{b+1},\ldots,\ell_a)$ has an invertible
Jacobian at the origin.  The analytic inverse-function theorem makes
it a local analytic automorphism.  It fixes $I\subseteq\mathbb C\{x\}$,
so it induces an automorphism over $B$.  Quotienting by the images
of $u_1,\ldots,u_b$ now gives the asserted isomorphism.
\end{proof}

\subsection{Arbitrary groups in a normal reduced singular locus}

\begin{proof}[Proof of Theorem~\ref{thm:groups}]
Kapovich--Koll\'ar construct, for every finitely presented $G$, an
isolated normal three-dimensional complex algebraic singularity
with link group $G$ \cite[Theorem~1 and \S6]{KapovichKollar}.
Their \S3.6 states that these examples can be defined over
$\mathbb Q$.  We record why one may also preserve a rational marked
point and obtain an affine scheme germ.  The projective
simple-normal-crossing variety of their Theorem~31 is defined over
$\mathbb Q$ and geometrically connected.  The hyperplane sections
and blow-ups in their \S6 can be performed over $\mathbb Q$: general
sections can be chosen with rational coefficients, and point
blow-ups can be performed on finite closed sets, or equivalently on
full Galois orbits of geometric points.  If necessary one chooses
two disjoint such sets in each component orbit; the curve conditions
in their Theorem~37(5) are unchanged after extension to $\mathbb C$.
These operations preserve geometric connectedness.  Thus the
resulting surface $E$ is projective, geometrically reduced and
geometrically connected over $\mathbb Q$.

The construction underlying their Theorem~37 places $E$ as a
Cartier divisor in an algebraic variety $Y$ over $\mathbb Q$, normal
near $E$, with $\OO_E(-E)$ ample
\cite[Proposition~4 and Theorem~8]{KollarContraction}.
Replace $Y$ by a normal projective compactification of a
neighbourhood of $E$; this preserves the divisor and its normal
bundle.  The algebraic
contraction criterion gives a contraction over $\mathbb Q$ to a
normal algebraic space: apply
\cite[Proposition~2.2]{SchroerContractions} over the excellent
Dedekind domain $\mathbb Q[t]$, with the whole compactification in
the closed fibre $t=0$.  This criterion is Artin's
Corollary~6.10, and does not require the contracted space to be a
scheme.  The map is an isomorphism away from $E$ and has
$\OO_{X_0}=r_*\OO_Y$, so it factors over $\mathbb Q$ and is normal
near the image point $x$.  Properness, geometric connectedness and
geometric reducedness give $H^0(E,\OO_E)=\mathbb Q$; the map
$E\to\{x\}$ therefore embeds $\kappa(x)$ into $\mathbb Q$, proving
$\kappa(x)=\mathbb Q$.

Finally a separated algebraic space has an étale scheme
neighbourhood of this point with the same residue field.  For a
direct construction, take a separated affine étale covering and
apply the Nisnevich presentation in
\cite[Proposition~2.7(2)]{DeshmukhHall}.  The rational point lifts
to a rational point of that scheme.  An étale morphism induces an
isomorphism of the complex analytic germs at these points, so the
isolated normal threefold germ and its link group are preserved.
An affine neighbourhood followed by a rational translation gives
the required pointed affine germ.  We take this germ to be
singular; if a realization of the trivial group were smooth, the
three-dimensional ordinary double point provides a singular
realization with the same group.

Apply Theorem~\ref{thm:universality} to $(Z_G,0)$ and $k$.
Its rational construction gives (i)--(ii) and a chain of common
smooth comparisons between $(S,Q)$ and $(Z_G,0)$.  Analytically each
smooth comparison is a product with a polydisc.  Combining the finite
chain gives an isomorphism
\[
 \OO_{S,Q}^{\mathrm{an}}\{u_1,\ldots,u_b\}
 \simeq
 \OO_{Z_G,0}^{\mathrm{an}}\{v_1,\ldots,v_a\}
\]
for suitable $a,b$.  Lemma~\ref{lem:cancel} gives
\eqref{eq:actual-product}.  Normality follows from this product.
Its reduced singular locus is $\{0\}\times\mathbb C^d$, of
codimension three, and Lemma~\ref{lem:regular-topology} gives
the group assertion.

Finally multiply both cubics by a common nonzero integer clearing
their denominators.  Over $\mathbb C$, any nonzero scalar multiple
of a cubic lies in its $\GL_N$ orbit.  Scalar multiplication
preserves the orbit closure and is an automorphism taking $Q$ to
its scaled point.  All asserted properties are therefore preserved.
\end{proof}

\begin{remark}[Which local topology is universal]
\label{rem:topology-scope}
The invariant is the topology of the regular locus of $S$, obtained
by removing all of $\Sing(S)$.  When $d>0$ in
\eqref{eq:actual-product}, this removes
$\{0\}\times\mathbb C^d$, not just the marked point.  An ordinary
punctured germ or its link need not preserve its fundamental group
after adjoining smooth factors.  Also, the enclosing terminal germ
is $X$, while the unrestricted group belongs to the regular locus
of its reduced singular locus $S$.
\end{remark}

\subsection{Computable realization and decision problems}

\begin{lemma}[Computing a presentation of the local group]
\label{lem:compute-group}
There is an algorithm which, given rational polynomial equations
for a pointed normal complex algebraic germ with rational marked
point, returns a finite presentation of its local regular-locus
fundamental group.  It also returns a finite simplicial complex
homotopy equivalent to a sufficiently small local regular locus.
No complexity bound is asserted.
\end{lemma}
\begin{proof}
Translate the marked point to the origin.  Compute the reduced
singular locus $T$ algebraically.  If the origin is regular, a small
representative is contractible, and the answer is the trivial group.
Otherwise regard the variety and $T$ as real semialgebraic sets by
using real and imaginary coordinates, and put $\rho(x)=\|x\|^2$.
Compatible Hardt triviality gives, for some positive rational
$\epsilon$, a semialgebraic homeomorphism
\begin{equation}\label{eq:hardt}
 \{0<\rho\leq\epsilon\}\cap S
 \simeq (0,\epsilon]\times L_\epsilon,
 \qquad L_\epsilon=S\cap\{\rho=\epsilon\},
\end{equation}
commuting with $\rho$ and carrying $T$ to
$(0,\epsilon]\times(L_\epsilon\cap T)$.
The notation $S$ here denotes the input variety.
The compatible local-triviality assertion is Hardt's theorem
\cite{Hardt}; the version preserving finitely many specified
subsets is stated explicitly in
\cite[Theorem~4.2]{BasuArrangements}.  Compatible triangulation is
recalled in \cite[\S2.1]{HLTV}; see also
\cite[\S\S5.7--5.8]{BPR}.

For clarity, mere existence suffices to obtain an algorithm, without
a claimed efficient implementation of these theorems.  Enumerate
positive rational $\epsilon$ and finite semialgebraic graph formulas
with real-algebraic coefficients for the map in
\eqref{eq:hardt}.  Real quantifier elimination decides whether
each formula defines a bijection between the stated sets, is
continuous with continuous inverse, commutes with projection, and
respects $T$.  Continuity is an epsilon--delta first-order condition.
If an existing trivialization initially uses real coefficients,
treat its finitely many coefficients as parameters: validity is a
first-order formula over $\mathbb Q$.  Transfer between real closed
fields supplies a valid choice in the real algebraic numbers.
Thus the search terminates.  Real quantifier elimination and
arithmetic of real algebraic numbers are effective
\cite[Chapters~2 and~14]{BPR}.

In the same way, enumerate finite simplicial complexes $K$, a
subcomplex $A$, and semialgebraic homeomorphisms
\[
 (|K|,|A|)\simeq(L_\epsilon,L_\epsilon\cap T).
\]
Quantifier elimination verifies each candidate, and compatible
triangulation guarantees termination.  The complement
$|K|\setminus|A|$ deformation retracts onto the full subcomplex of
$\operatorname{sd}K$ spanned by barycentres of simplices not in $A$.
Indeed $\operatorname{sd}A$ is a full subcomplex; on its complement,
discard and renormalize the barycentric coordinates of its vertices,
using the straight-line interpolation for the deformation retraction.
This gives a finite complex homotopy equivalent to the local regular
locus.  Its edge generators outside a spanning tree and its triangle
relations give a finite group presentation.  Normality ensures
connectedness.  Every step is effective, although no useful running
time is claimed.
\end{proof}

\begin{proposition}[Recursive rational realization]
\label{prop:effective}
For each fixed $k\geq0$, there is a total computable map taking a
finite group presentation to full integer coefficient lists of
cubics $P,Q$ satisfying Theorem~\ref{thm:groups} for that group.
\end{proposition}
\begin{proof}
Enumerate finite lists of rational polynomial equations vanishing
at the origin.  Retain their reduced germs that are singular,
three-dimensional, normal, and have isolated singularity at zero.
These are algorithmic algebraic conditions.  More explicitly,
radicals and the singular locus are computed by polynomial-ideal
algorithms; local dimension and the isolated-singularity condition
are decidable.  In dimension three with isolated singularity, all
nonmaximal localizations are regular.  Serre's conditions for
normality therefore reduce to depth at least two at the maximal
ideal.  This depth is computable from a finite free resolution over
the ambient polynomial ring: after tensoring with the residue field,
the highest nonzero Tor group gives the local projective dimension,
and the Auslander--Buchsbaum formula gives depth.

For each retained candidate compute a presentation of its local
regular-locus group by Lemma~\ref{lem:compute-group}.  Dovetail
these calculations with searches for isomorphisms between their
presentations and the input presentation.  Isomorphism of finitely
presented groups is recursively enumerable: one can enumerate
Tietze transformations, or mutually inverse generator maps together
with finite derivations verifying relations and the two compositions.
This uses no algorithm deciding group isomorphism.  The rational
marked realizations in Theorem~\ref{thm:groups} guarantee that
one search succeeds.  The search thus terminates for every input.

Apply the explicit rational construction of
Theorem~\ref{thm:universality} to the successful germ and clear
denominators as above.  Rational polynomial equations have finite
division-free circuits and all required arithmetic is computable.
This proves total computability.  It does not bound the sizes of the
equations found, the search time, or the resulting $N$ by a
polynomial in the group-presentation length.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:undecidable}]
Compose a hypothetical algorithm with the total computable map of
Proposition~\ref{prop:effective}.  Question (i) would decide
triviality of an arbitrary finitely presented group, contradicting
the Adian--Rabin consequence of the Novikov--Boone theorem
\cite{Rabin}; see also the explicit construction in
\cite[\S3.1]{BridsonWilton}.  Connected finite covers of a
connected manifold correspond to finite-index subgroups of its
fundamental group.  A proper finite-index subgroup exists if and
only if a nontrivial finite quotient exists, by taking its normal
core.  Question (ii) would therefore contradict
\cite[Theorem~A]{BridsonWilton}.  All inputs produced by the
reduction satisfy the stated promises.
\end{proof}

\begin{corollary}[Undecidable null-homotopy on one fixed orbit germ]
\label{cor:fixed-orbit}
For each fixed $k\geq0$ there is one fixed pair of integer cubics
$P,Q$ with all the promises of Theorem~\ref{thm:groups}, and one
fixed finite connected simplicial complex $K$ homotopy equivalent to
its local regular locus, for which no algorithm decides whether a
given based edge loop in $K$ is null-homotopic.  Only the edge loop
varies; the orbit closure, marked point and complex are fixed.
\end{corollary}
\begin{proof}
Choose a finitely presented group with unsolvable word problem,
whose existence is the Novikov--Boone theorem
\cite{Boone,Novikov}.  Apply
Theorem~\ref{thm:groups} and
Lemma~\ref{lem:compute-group}.  A choice of representing edge
loops for a finite generating set converts words effectively to
edge loops in the fixed complex.  An algorithm for null-homotopy
would solve the word problem in that group.
\end{proof}

\begin{remark}[Algorithmic scope]
The undecidability concerns topology of the local regular locus of
the reduced singular locus.  It is not an undecidability assertion
for orbit membership or tensor rank.  Nor does it assert that a
finite presentation of the group cannot be computed: that is
precisely what Lemma~\ref{lem:compute-group} supplies.  From the
rational orbit data, equations for the orbit closure can themselves
be computed by eliminating the matrix entries in the polynomial
orbit map; allowing all matrices has the same image closure since
$\GL_N$ is dense.  Standard singular-locus algorithms then provide
the input to that lemma.  What is undecidable is the indicated
property of the computed group.  The finite covers in the theorem
are topological covers of the local complex manifold, equivalently
finite analytic covers with their induced complex structure.  No
comparison with an algebraic strict-henselian local fundamental
group is required here.
\end{remark}

\subsection{Arbitrary singular loci inside highly connected regular loci}
\label{sec:connected-hosts}

The regular part of the enclosing orbit germ and the regular part of its
reduced singular locus have very different possible topology.  The latter
can have any finitely presented fundamental group.  The former can
simultaneously be made arbitrarily highly connected.  The extra requirement
costs only linearly many padding gates before the quartic circuit transfer.
All local homotopy types below use the stabilizing system of small balls of
Lemma~\ref{lem:regular-topology}; no assertion is made for arbitrary
neighbourhoods of the point.

\begin{lemma}[Avoiding a complex analytic subset]
\label{lem:avoidance}
Let $M$ be a smooth complex manifold and let $Z\subset M$ be a closed
complex analytic subset of complex codimension at least $c\geq1$.
Then $M\setminus Z\to M$ induces isomorphisms on $\pi_i$ for
$i\leq2c-2$ and a surjection on $\pi_{2c-1}$, with the usual
interpretation of $\pi_0$.  The same conclusion holds for a relatively
closed analytic subset in an open subset of $M$.
\end{lemma}
\begin{proof}
Stratify $Z$ by smooth real strata of codimension at least $2c$.
On a relatively compact neighbourhood of a compact map under consideration,
one may use a finite Whitney stratification.  Approximate sphere maps and
homotopies by smooth maps transverse to every stratum, keeping fixed any
closed subset already disjoint from $Z$.  A transverse map of dimension
strictly less than $2c$ misses every stratum.  This gives surjectivity for
sphere dimensions at most $2c-1$.  Applying the relative version to a
null-homotopy of dimension $i+1<2c$ gives injectivity for $i\leq2c-2$.
The same argument with paths gives the assertion about components.
This is the standard relative transversality argument; singular strata
cause no change because their dimensions are only smaller.
\end{proof}

\begin{theorem}[Connectivity of a hyperbolic suspension]
\label{thm:suspension-connectivity}
Let $f:(\mathbb C^n,0)\to(\mathbb C,0)$ be a holomorphic function germ,
and let $m\geq2$.  Set
\[
 H_{f,m}=\left\{f(x)+\sum_{j=1}^{m}a_jb_j=0\right\}.
\]
The local regular homotopy type of $(H_{f,m},0)$ is
$(2m-3)$-connected.  If $f\ne0$ as a germ, it is
$(2m-2)$-connected.  Both statements concern the complement of the
\emph{entire} singular locus, including in the nonisolated case.
\end{theorem}
\begin{proof}
Fix a sufficiently small $r>0$ and then choose $\epsilon>0$ such that
$f$ is defined on $B_\epsilon\subset\mathbb C^n$ and
\begin{equation}\label{eq:small-box}
 \sup_{x\in B_\epsilon}|f(x)|<r^2/4.
\end{equation}
Use the representative
\[
 W=H_{f,m}\cap\{x\in B_\epsilon,\ |a|<r,\ |b|<r\},
 \qquad U=W\cap\{a\ne0\},\quad V=W\cap\{b\ne0\},
\]
where the two latter norms are Euclidean norms on $\mathbb C^m$.
Both $U$ and $V$ lie in $W_{\mathrm{reg}}$.

We first compute the homotopy types of these two open subsets.
Projection of $U$ to $(x,a)$ has image
\[
 B=\{(x,a):x\in B_\epsilon,\ 0<|a|<r,
                         \ |f(x)|<r|a|\}.
\]
The solution of $a\cdot b=-f(x)$ with smallest Hermitian norm is
\[
 b_{\min}(x,a)=-\frac{f(x)\overline a}{|a|^2}.
\]
All other solutions differ from it by a vector in $\ker(a\cdot-)$,
orthogonal to $b_{\min}$.  The allowed solutions therefore form a
nonempty open convex ball in that affine hyperplane.  Straight-line
contraction in each fibre gives a deformation retraction of $U$ onto
the section $b=b_{\min}$, identified with $B$.
By~\eqref{eq:small-box}, radial deformation of $a$ to length
$r/2$ stays in $B$: both its original length and $r/2$ are strictly
larger than $|f(x)|/r$.  Hence
\begin{equation}\label{eq:charts-sphere}
 U\simeq B_\epsilon\times S^{2m-1}\simeq S^{2m-1},
 \qquad V\simeq S^{2m-1}.
\end{equation}

Next, $U\cap V=U\setminus Z$, where
\[
 Z=\{(x,a,b)\in U:b=0,\ f(x)=0\}.
\]
The manifold $U$ has complex dimension $n+2m-1$.
If $f=0$, then $Z$ has dimension $n+m$, hence codimension $m-1$.
If $f\ne0$, its zero set has dimension $n-1$ (with its reduced
underlying set), so $Z$ has dimension $n+m-1$ and codimension $m$.
Lemma~\ref{lem:avoidance} and
\eqref{eq:charts-sphere} show that $U\cap V$ is
$(2m-4)$-connected in all cases and $(2m-2)$-connected if $f\ne0$.
In particular it is path-connected for $m\geq2$.
Van Kampen's theorem makes $U\cup V$ simply connected.
The Mayer--Vietoris sequence then gives
\[
 \widetilde H_i(U\cup V;\mathbb Z)=0
 \quad\begin{cases}
  i\leq2m-3,&\text{always},\\
  i\leq2m-2,&f\ne0.
 \end{cases}
\]
Hurewicz's theorem, applied successively starting with simple
connectivity, gives the corresponding vanishing of homotopy groups.

The remaining points of $W_{\mathrm{reg}}$ are
\[
 A=W_{\mathrm{reg}}\cap\{a=b=0\}
  =\{x:f(x)=0,\ df(x)\ne0\}\times\{0\}^{2m}.
\]
This is empty if $f=0$; otherwise it is a relatively closed smooth
complex submanifold of $W_{\mathrm{reg}}$ of codimension $2m$.
The equality $W_{\mathrm{reg}}\setminus A=U\cup V$ and
Lemma~\ref{lem:avoidance} show that adding $A$ does not change
any homotopy group in either asserted range.

Finally choose these boxes with $r\to0$ and $\epsilon\to0$.
They form a cofinal system of neighbourhoods.  To pass from them to
the stable local regular homotopy type, sandwich a box between two
sufficiently small distinguished balls.  The inclusion of the
smaller regular ball into the larger one induces isomorphisms on
homotopy groups by compatible local conic structure, and factors
through the highly connected regular part of the box.  Its homotopy
groups in the stated range must therefore vanish.  This use of a
cofinal system does not require the boxes themselves to be conically
stable, and does not assign the invariant to arbitrary neighbourhoods.
\end{proof}

\begin{proposition}[Sharpness on ordinary quadratic singularities]
\label{prop:connectivity-sharp}
Both bounds in Theorem~\ref{thm:suspension-connectivity}
are sharp.  For $f=0$ the first nonzero reduced integral homology
group of the local regular locus is
$H_{2m-2}\simeq\mathbb Z$; for $f(x)=x^2$ in one variable it is
$H_{2m-1}\simeq\mathbb Z/2\mathbb Z$.
\end{proposition}
\begin{proof}
A nondegenerate quadratic form in $N$ complex variables is linearly
equivalent to $\sum_{j=1}^N z_j^2$.  Its punctured cone retracts
onto its unit link.  Write $z=x+iy$ with $x,y\in\mathbb R^N$.
The link equations become
\[
 |x|=|y|=1/\sqrt2,\qquad x\cdot y=0.
\]
Thus the link is the space of orthonormal two-frames in
$\mathbb R^N$, or equivalently the unit tangent sphere bundle
$S(TS^D)$ with $D=N-1$.  Its sphere-bundle sequence has fibre
$S^{D-1}$ and base $S^D$.
In the first possible nonzero reduced homology degree, the
integral Gysin sequence gives
\[
 H_{D-1}(S(TS^D);\mathbb Z)
   \simeq\operatorname{coker}
      \bigl(\mathbb Z\xrightarrow{\,1+(-1)^D\,}\mathbb Z\bigr).
\]
Here the map is multiplication by the Euler number of $TS^D$,
which is $\chi(S^D)=1+(-1)^D$.  All lower reduced homology groups
vanish.  For $f=0$ the quadratic form has $N=2m$, giving
$D=2m-1$ and the group $\mathbb Z$ in degree $2m-2$.
Any extra free $x$ coordinates are a smooth factor and leave the
local regular homotopy type unchanged.  For $f=x^2$ one has
$N=2m+1$, so $D=2m$ and the group is $\mathbb Z/2\mathbb Z$
in degree $2m-1$.  These nonzero groups preclude improving either
asserted connectivity bound.
\end{proof}

\begin{corollary}[Jacobian transfer with a highly connected host]
\label{cor:connected-jacobian-transfer}
In Theorem~\ref{thm:jacobian-transfer}, prescribe in addition
an integer $q\geq0$.  All conclusions, including the exact
zero-fibre Jacobian scheme, may be retained while requiring the local
regular locus of $(X,Q)$ to be $q$-connected.  One may choose
\[
 s\geq\max\left\{2,k+1,\left\lceil\frac{q+1}{2}\right\rceil\right\},
 \qquad s=O(t+k+q+1),\qquad
 N=O\bigl((n+t+k+q+1)^4\bigr).
\]
The arithmetic and binary complexity statements remain those of
the central theorem, with $q$ also charged by its value.
More precisely, its chosen local regular locus is
$(2s-1)$-connected, and $(2s)$-connected if $f\ne0$.
\end{corollary}
\begin{proof}
Append sufficiently many copy gates before applying the central
theorem.  Its model is $H_{f,s+1}$, to which
Theorem~\ref{thm:suspension-connectivity} applies.
Lemma~\ref{lem:regular-topology} transfers the full local regular
homotopy type through the common smooth comparisons.  Copy gates
preserve the vanishing-at-zero hypothesis needed for polynomial
binary complexity.  The quartic estimate is
Theorem~\ref{thm:quartic-circuit} with this larger value of $s$.
\end{proof}

\begin{corollary}[Universal reduced singular loci with highly connected hosts]
\label{cor:connected-universality}
Fix integers $k,q\geq0$.  Every reduced complex affine germ $(Y,y)$
occurs, up to common smooth comparisons, as
$(\Sing(X)_{\mathrm{red}},Q)$ for an individual concise cubic orbit
closure as in Theorem~\ref{thm:universality}, while the local
regular locus of $(X,Q)$ is $q$-connected.  The enclosing germ is
still a factorial terminal hypersurface of multiplicity two with
$k$-rational singularities, and both $P,Q$ have ordinary and Waring
border rank exactly $N$.
For $r$ equations in $n$ variables given by a joint circuit of size
$t$, one may take
\[
 N=O\bigl((n+r+t+k+q+1)^4\bigr).
\]
In particular, Theorem~\ref{thm:groups} may simultaneously
prescribe an arbitrary finitely presented group
$\pi_1^{\mathrm{reg}}(\Sing(X)_{\mathrm{red}},Q)$ and a
$q$-connected local regular locus of $(X,Q)$, while preserving its
normal reduced singular locus, smooth codimension-three singular
stratum, and rational coefficients.
The fixed-$q$ undecidability and counting results retain the same
extra promise.
\end{corollary}
\begin{proof}
Use the same squared multiplier potential
$\sum_j z_jf_j^2$ as in Lemma~\ref{lem:potential}, and apply
Corollary~\ref{cor:connected-jacobian-transfer}.
Its zero-fibre Jacobian reduction is unchanged, as are all
arguments concerning its reduced singular locus.  The extra cost
is $O(q+1)$ copy gates.  Applying this observation to the inputs
and reductions already used in the group, undecidability and
counting theorems proves the stronger statements.
\end{proof}

\begin{remark}[Scope]
This is a simultaneous realization statement, not an assertion
that arbitrary topology occurs in the regular part of a terminal
hypersurface.  The two spaces whose topology is prescribed are
different: $X_{\mathrm{reg}}$ and
$(\Sing(X)_{\mathrm{red}})_{\mathrm{reg}}$.
The elementary suspension-connectivity estimate is the topological
input; the universality and quartic realization inside individual
minimal-border-rank cubic orbit closures use the preceding transfer
theorems.  No comparison between analytic finite coverings and
punctured strict henselizations is required.
Classical connectivity results for hypersurface links, for example
\cite[Theorem~2.5 and Remark~2.8]{LeLinks}, concern the whole
link.  In the nonisolated case the regular part of that link is a
different space.  The proof above treats that space directly and
is not a claim of a new general link-connectivity theorem.
\end{remark}

\section{Full scheme universality through the canonical conormal module}
\label{sec:intrinsic-fitting}

Let $(S,s)$ be a pointed finite-type complex scheme with nilradical
$\mathcal N$, and put
\[
 C_S=\mathcal N/\mathcal N^2,
 \qquad \nu(S,s)=\dim_{\mathbb C}(C_S\otimes\mathbb C_s).
\]
The module is canonically defined over $\OO_{S_{\rm red}}$.
For $\nu=\nu(S,s)\ge1$, define the full pointed scheme
\begin{equation}\label{eq:intrinsic-fitting}
 D(S,s)=V\!\left(\operatorname{Fitt}_{\nu-1}(C_S)\right)
                                      \subseteq S_{\rm red}
\end{equation}
near $s$. The module and the index are both intrinsic. Locally
$C_S$ has $\nu$ generators. For a presentation
$R^a\xrightarrow{H}R^\nu\to C_S\to0$, the displayed ideal is
the ideal of entries of $H$. Wedging its relations with $\nu-1$
basis vectors gives
\begin{equation}\label{eq:exterior-annihilator}
 \bigwedge^\nu C_S\simeq R/I_1(H).
\end{equation}
Consequently $D(S,s)$ is the full support of the intrinsic top
exterior power, which is invertible on that support.

The same scheme represents the maximal-rank flattening condition:
a map $T\to S_{\rm red}$ factors through it exactly when
$C_S|_T$ is locally free of rank $\nu$. Indeed
$\operatorname{Fitt}_{\nu}(C_S)=\OO$ near $s$, so the Fitting
criterion and base change give this assertion, including nonreduced
$T$ \cite[Lemmas~31.9.5--31.9.7]{StacksFitting}.

\begin{lemma}[Smooth compatibility]
\label{lem:fitting-smooth}
For a pointed smooth map $(U,u)\to(S,s)$ at closed complex points,
\[
 C_U\simeq C_S\otimes_{\OO_{S_{\rm red}}}\OO_{U_{\rm red}},
 \qquad \nu(U,u)=\nu(S,s),
\]
and, when this value is positive,
\[
 D(U,u)=U_{\rm red}\times_{S_{\rm red}}D(S,s).
\]
The induced map is smooth. Smoothness of the reduction and any
nilpotence bound $\mathcal N^e=0$ also ascend and descend through
common pointed smooth comparisons.
\end{lemma}
\begin{proof}
The base change $U\times_S S_{\rm red}$ is smooth over a reduced
complex scheme and hence reduced. Its defining ideal is the
nilpotent ideal $\mathcal N_S\OO_U$, so it is exactly $U_{\rm red}$
and $\mathcal N_U=\mathcal N_S\OO_U$. Flatness identifies the
quotient by the square with the stated base change. Taking the
closed-point fibre preserves $\nu$. Fitting ideals commute with
base change by tensoring a presentation and taking the same minors
\cite[Lemma~15.8.4(3)]{StacksFitting}; this proves the full-scheme
identity and its smoothness. The remaining assertions follow from
descent of smoothness and from faithfully flat detection of the
vanishing of $\mathcal N^e$.
\end{proof}

\begin{lemma}[Diagonal conormal presentations]\label{lem:fitting-potentials}
Suppose $Y=V(f_1,\ldots,f_r)$ and $f_i(0)=0$. The two potentials
\[
 F_0=\sum_{i=1}^r\big((1+a_i)z_i^3+f_i(x)z_i^2\big),
 \qquad F_1=F_0+\sum_{i<j}w_{ij}z_i z_j
\]
have zero-fibre Jacobian schemes $S_0,S_1$ with smooth reduction
and intrinsic loci $D(S_i,0)=Y\times\mathbb A^r_a$ at the origin.
In $S_1$ the locus also imposes $w=0$. In both cases the nilradical
is $N=(z)$, with $N^{2r+1}=0$ for $S_0$ and $N^3=0$ for $S_1$.
Over the respective reduced rings $\mathbb C[x,a]$ and
$\mathbb C[x,a,w]$, the conormals have symmetric presentation
matrices with diagonal $2f_i$ and off-diagonal entries $0$ and
$w_{ij}$, respectively.
\end{lemma}
\begin{proof}
The parameter derivatives kill $z_i^3$ and, for $F_1$, also $z_i z_j$
when $i\ne j$. This gives the two bounds. Setting $z=0$ leaves a
polynomial ring. Modulo $(z)^2$ only the $z$-derivatives contribute
relations, giving the displayed matrices. Their entries vanish at the
origin and generate the required Fitting ideals.
\end{proof}

\begin{theorem}[Intrinsic full scheme universality at minimal border rank]
\label{thm:intrinsic-full-universality}
Fix $k,q\ge0$. Every pointed complex affine scheme $(Y,y)$ of
finite type occurs as
\begin{equation}\label{eq:full-unmarked-transfer}
 (D(\mathfrak S(X),Q),Q)\sim_{\rm sm}(Y,y),
 \qquad X=\overline{\GL_N\cdot P},
\end{equation}
where $P,Q$ are concise cubics in $N$ variables, both have ordinary
and Waring border rank exactly $N$, both have an invertible
contraction, and $Q\in X$. Simultaneously, near $Q$, the orbit germ
is a normal factorial terminal hypersurface of multiplicity two
with $k$-rational singularities and a $q$-connected local regular
locus. The reduction of $\mathfrak S(X)$ is smooth and its
nilradical has cube zero.

Suppose $Y$ has $r\ge1$ equations in $n$ variables, computed by a
joint division-free circuit of $t$ gates after translating $y$ to
zero. Then one may take
\begin{equation}\label{cor:linear-cubezero}
                  N=O((n+t+r+k+q+1)^4),
\end{equation}
with conormal fibre dimension $O(\sqrt r)$ and polynomial arithmetic
cost. For rational input whose gates vanish at the marked origin,
the cubics are rational and the binary cost is polynomial, with
$k,q$ charged by their values. An empty equation list may be
replaced by a single zero equation.
\end{theorem}
\begin{proof}
Write $Y=V(f_1,\ldots,f_r)$ with its full scheme structure, where
$f_i(0)=0$. Set
\[
 p=\lceil\sqrt r\rceil,\qquad s=\lceil r/p\rceil,
\]
and place the equations in a $p\times s$ array $(f_{ij})$, filling
unused entries with zero. Introduce variables $u_1,\ldots,u_p$,
$v_1,\ldots,v_s$, parameters $w_{ii'}$, $w'_{jj'}$ for distinct
indices within each group, and one parameter $a_\mu$ for each
distinct cubic monomial in
\[
 \mathcal B=\{u_i^3,v_j^3,u_i^2v_j,u_iv_j^2:i,j\}.
\]
There are $p+s+2ps$ such monomials. Define
\begin{align*}
 F={}&\sum_{i,j}f_{ij}(x)u_iv_j
       +\sum_{i<i'}w_{ii'}u_iu_{i'}
       +\sum_{j<j'}w'_{jj'}v_jv_{j'}
       +\sum_{\mu\in\mathcal B}a_\mu\mu.
\end{align*}
In the full zero-fibre Jacobian ring, the $w,w'$ derivatives kill
products of distinct variables in the same group. Every cubic
monomial either contains such a product or lies in $\mathcal B$.
The $a$ derivatives therefore kill all cubic monomials in $(u,v)$.
All the Jacobian equations lie in $(u,v)$, and quotienting by that
ideal gives the polynomial ring $R=\mathbb C[x,w,w',a]$.
Thus $(u,v)$ is exactly the nilradical, its cube is zero, and
the reduction is smooth.

Modulo $(u,v)^2$, the complete conormal relation matrix is symmetric,
has zero diagonal, cross-block entries $f_{ij}$, and within-block
off-diagonal entries $w_{ii'}$ and $w'_{jj'}$. Every entry vanishes
at the marked origin, so $\nu=p+s$. Hence its intrinsic Fitting
ideal is exactly
\[
 \operatorname{Fitt}_{\nu-1}(C_S)
       =(f_1,\ldots,f_r,w_{ii'},w'_{jj'}),
\]
and its full locus is $Y\times\mathbb A^{|\mathcal B|}$.
No radical of the original ideal has been taken.

The potential is nonzero, and its value and differential vanish at
the marked origin. Apply
Corollary~\ref{cor:connected-jacobian-transfer} and then
Lemma~\ref{lem:fitting-smooth}. The resulting smooth comparisons
preserve the conormal Fitting locus, smooth reduction and cube-zero
bound, as well as giving all the ambient and rank conditions.
This proves~\eqref{eq:full-unmarked-transfer}.

Finally $ps=O(r)$ and $p^2+s^2=O(r)$. The potential therefore
has $n+O(r)$ variables and $t+O(r)$ gates. The quartic circuit
bound proves~\eqref{cor:linear-cubezero}. All new coefficients
are in $\{0,1\}$ and every new nonconstant gate can vanish at the
origin, so the rational binary assertion follows from the same
transfer theorem.
\end{proof}

\begin{corollary}[Murphy's law for an intrinsic conormal locus]
\label{cor:intrinsic-murphy}
For every fixed $k,q$, the full germs in
\eqref{eq:full-unmarked-transfer} realize every finite-type
complex singularity type in the smooth-equivalence sense of
Murphy's law. Every finite local complex algebra and every
algebraizable complete local complex algebra occur after formal
smooth stabilization. Their represented pointed formal-map
functors are the maximal-rank flatness functors of these canonical
conormal modules, up to formal smooth factors.
\end{corollary}
\begin{proof}
Apply the theorem to arbitrary $Y$, using Vakil's smooth-equivalence
convention~\cite[\S1]{Vakil} over $\mathbb C$.
At closed complex points, a smooth local morphism becomes a
power-series extension after completion. The universal property
of the Fitting locus identifies its formal maps with the indicated
flatness functor. Power-series extensions give its formal smooth
factors.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[The size of a universal cubic]\label{q:size}
For fixed $k,q$, what is the least $N$ sufficient in
Theorem~\ref{thm:intrinsic-full-universality} for all inputs with
$n+r+t\le L$? In particular, can one achieve $N=O_{k,q}(L)$
while keeping the smooth reduction, cube-zero nilradical,
multiplicity two and both minimal border ranks? A linear bound
would realize an arithmetic circuit with bounded average cost in
ambient variables per gate, including the passage to a smoothable
algebra.
\end{question}

\section{Intrinsic coherent modules and their deformation theory}
\label{sec:coherent-modules}

The full conormal module carries more information than its Fitting
loci.  Its torsion canonically recovers an arbitrary coherent module,
together with its full annihilator scheme.  For an Artinian input,
smooth factors can be cancelled for the scheme and module at once.
The resulting intrinsic transverse pair retains the entire module
deformation functor and derived endomorphism algebra.

\subsection{A canonical module on a canonical full scheme}

Let $(S,s)$ have smooth reduction $Z=S_{\rm red}$ near $s$, and let
$\mathcal N$ be its nilradical.  As before, write
$C_S=\mathcal N/\mathcal N^2$.  All duals below are over $\OO_Z$.
Define
\begin{equation}\label{eq:intrinsic-module-pair}
 \mathcal U_S
   =\ker\bigl(C_S\longrightarrow C_S^{\vee\vee}\bigr),
 \qquad
 D_{\rm tor}(S)
   =V\!\left(\operatorname{Ann}_{\OO_Z}\mathcal U_S\right).
\end{equation}
The first module is exactly the torsion submodule of $C_S$ over the
smooth reduction.  Indeed, a finite torsion-free module over a domain
embeds in a finite free module after choosing a basis over the fraction
field and clearing denominators.  Its bidual map is consequently
injective, whereas every map from a torsion module to the domain
vanishes; see also \cite[Lemma~15.24.2]{StacksReflexive}.
Thus \eqref{eq:intrinsic-module-pair} is intrinsic and
$\mathcal U_S$ is a faithful coherent $\OO_{D_{\rm tor}(S)}$-module.
We consider the pointed pair only when $s\in D_{\rm tor}(S)$.

A smooth morphism of pointed coherent pairs
$(Y',M';y')\to(Y,M;y)$ means a pointed smooth morphism
$p:Y'\to Y$ together with an isomorphism $M'\simeq p^*M$.
Pointed smooth equivalence of pairs is generated by common such
comparisons.  The module, and not merely its support, is part of
this notion.

\begin{lemma}[Smooth compatibility of the intrinsic coherent pair]
\label{lem:torsion-smooth}
Let $(U,u)\to(S,s)$ be pointed and smooth, with $S_{\rm red}$ smooth.
Then
\[
 \mathcal U_U\simeq
 \mathcal U_S\otimes_{\OO_{S_{\rm red}}}\OO_{U_{\rm red}},
 \qquad
 D_{\rm tor}(U)=
 U_{\rm red}\times_{S_{\rm red}}D_{\rm tor}(S)
\]
near the marked points.  These identities define a smooth morphism
of coherent pairs.  In particular, pointed smooth comparisons of
$S$ induce pointed smooth comparisons of the full pairs
$(D_{\rm tor}(S),\mathcal U_S)$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:fitting-smooth} identifies $C_U$ with the indicated
base change of $C_S$.  Work in the regular local domains
$R=\OO_{S_{\rm red},s}$ and $B=\OO_{U_{\rm red},u}$.
The map $R\to B$ is flat and local.  Put $T=\operatorname{tors}_R C$.
A single nonzero element of $R$ kills the finite module $T$, so
$T\otimes_R B$ is torsion over $B$.  On the other hand, $C/T$
embeds in a finite free $R$-module.  Flatness preserves this injection,
so $(C/T)\otimes_R B$ is torsion-free.  Exactness now proves
\[
 \operatorname{tors}_B(C\otimes_R B)=T\otimes_R B.
\]
For any finite module $T$, choose generators $t_1,\ldots,t_e$.
Its annihilator is the kernel of
$R\to T^e$, $r\mapsto(rt_1,\ldots,rt_e)$.
Tensoring this map with the flat algebra $B$ proves
\[
 (\operatorname{Ann}_R T)B
       =\operatorname{Ann}_B(T\otimes_R B).
\]
These local identities give the asserted sheaf and full-scheme
identities.  The support map is a smooth base change.
\end{proof}

\subsection{Symmetric conormal presentations and intrinsic torsion}

\begin{proposition}[The exact symmetric-presentation criterion]
\label{prop:symmetric-conormal}
The conormal module of the smooth reduction of a hypersurface
Jacobian scheme locally has a symmetric square presentation.
At a marked point it has such a presentation of size
$\nu=\dim_{\mathbb C}(C_S\otimes\mathbb C_s)$, all of whose
matrix entries vanish at that point.

Conversely, let $Z_0$ be a smooth affine complex variety and let $H$
be a symmetric $m\times m$ matrix of regular functions on $Z_0$,
where $m\geq1$.  After the smooth base change
\[
 Z=Z_0\times\mathbb A^{\binom{m+2}{3}},
\]
the module $\operatorname{coker}H$ is the full conormal module of
the reduction of an explicit Jacobian scheme $S$.  Its reduction is
exactly $Z$ and its nilradical satisfies $\mathcal N^3=0$.
The pointed full scheme $S$ can further be transferred to an
individual cubic orbit closure with every ambient property of
Corollary~\ref{cor:connected-jacobian-transfer}.
\end{proposition}
\begin{proof}
For the first assertion write the hypersurface as $f=0$ in a smooth
ambient variety $V$, let $J=(f,df)$ be its Jacobian ideal, and let
$I=\sqrt J$ define the smooth variety $Z$.  The conormal exact sequence
for the smooth closed immersion $Z\subset V$ identifies $I/I^2$
with a subbundle of $\Omega_V|_Z$.  Since $f|_Z=df|_Z=0$, it follows
that $f\in I^2$.  Its quadratic normal term defines a symmetric
normal Hessian
\[
 H:(I/I^2)^\vee\longrightarrow I/I^2.
\]
In local coordinates $(x,z)$ with $I=(z)$, write
$f=\tfrac12 z^TH(x)z\pmod{I^3}$.
The normal derivatives have linear terms $Hz$, while $f$ and the
tangent derivatives lie in $I^2$.  Consequently
\begin{equation}\label{eq:normal-hessian-cokernel}
 C_S=I/(I^2+J)=\operatorname{coker}H.
\end{equation}
Over the residue field choose a basis separating the nondegenerate
part of $H(s)$.  Its lifted block is invertible locally.  Symmetric
block elimination replaces $H$ by that invertible block and its
symmetric Schur complement.  The invertible block has zero cokernel;
the remaining matrix has size $\nu$ and zero value at $s$.

For the converse introduce variables $z_1,\ldots,z_m$ and one variable
$a_\alpha$ for each multi-index $\alpha$ with $|\alpha|=3$.  On
$Z_0\times\mathbb A_a^{\binom{m+2}{3}}\times\mathbb A_z^m$ put
\begin{equation}\label{eq:universal-symmetric-potential}
 F=\frac12 z^TH(x)z+
                   \sum_{|\alpha|=3}a_\alpha z^\alpha.
\end{equation}
In its full zero-fibre Jacobian ring $B$, the derivatives
$\partial F/\partial a_\alpha=z^\alpha$ kill $(z)^3$.
Every Jacobian equation belongs to $(z)$, and the quotient by $(z)$
is the smooth ring $\OO(Z_0)[a]$.  Thus $(z)$ is exactly the
nilradical and its cube is zero.  Modulo $(z)^2$, the complete
relations are the linear terms $Hz$ of the $z$ derivatives; all
other derivatives have $z$-order at least two.  Therefore
\begin{equation}\label{eq:exact-symmetric-conormal}
 B_{\rm red}=\OO(Z_0)[a],\qquad
 \mathcal N/\mathcal N^2
   \simeq(\operatorname{coker}H)\otimes_{\OO(Z_0)}\OO(Z_0)[a].
\end{equation}
This computation includes every relation, because reduction modulo
$(z)^2$ replaces the coefficient of each linear relation by its
constant term in $z$.
In fact
\[
 2F=\sum_i z_i\frac{\partial F}{\partial z_i}
       -\sum_{|\alpha|=3}a_\alpha
                         \frac{\partial F}{\partial a_\alpha},
\]
so this source is also the full critical scheme $V(dF)$.
For a polynomial affine base, apply
Corollary~\ref{cor:connected-jacobian-transfer} to $F$ at $z=a=0$.
For a general smooth affine base first use the exact
regular-function reduction of Corollary~\ref{cor:regular-function},
and then the same transfer.  The function $F$ is nonzero, and both
its value and its differential vanish at the marked point.
Smooth compatibility transfers the asserted conormal module,
smoothness of the reduction, and the nilpotence bound.
\end{proof}

The Hessian presentation in
\eqref{eq:normal-hessian-cokernel} is the normal part of the
standard symmetric Hessian complex of a critical locus
\cite[Examples~1.4--1.5]{BehrendFantechi}.
Here the converse fixes its whole cokernel while enforcing a
cube-zero thickening and the prescribed tensor host.
No selected presentation enters the intrinsic definition
\eqref{eq:intrinsic-module-pair}.

\begin{lemma}[Every finite module as intrinsic torsion of a symmetric cokernel]
\label{lem:padded-transpose}
Let $R_0$ be a domain and let
\[
 R_0^a\xrightarrow{A_0}R_0^b\longrightarrow M\longrightarrow0,
 \qquad b\geq1,
\]
be a finite presentation.  Set $R=R_0[u,v]$ and
\begin{equation}\label{eq:padded-symmetrization}
 A=[\,A_0\ \ uI_b\ \ vI_b\,],\qquad
 H=\begin{pmatrix}0&A\\A^T&0\end{pmatrix}.
\end{equation}
View $M$ as an $R$-module by letting $u$ and $v$ act as zero.
Then
\[
 \operatorname{tors}_R(\operatorname{coker}H)\simeq M,
 \qquad
 \operatorname{Ann}_R M=(\operatorname{Ann}_{R_0}M,u,v).
\]
The first assertion identifies $M$ with the intrinsic torsion
submodule; it does not require a summand to be marked.
\end{lemma}
\begin{proof}
Block exchange gives
\[
 \operatorname{coker}H\simeq M\oplus\operatorname{coker}A^T .
\]
The first summand is killed by $u$. To see that the second is
torsion-free, take $t\in\operatorname{Frac}(R)^b$ with
$A^Tt\in R^{a+2b}$. Its last blocks give $ut,vt\in R^b$.
Modulo $u$ we have $v(ut)=u(vt)=0$. Since $v$ is regular
modulo $u$, we get $ut\in uR^b$ and hence $t\in R^b$.
Thus the image of $A^T$ is saturated. This identifies the torsion
intrinsically, and reduction modulo $(u,v)$ gives its annihilator.
\end{proof}

\begin{theorem}[Intrinsic coherent-module universality at minimal border rank]
\label{thm:coherent-universality}
Fix $k,q\geq0$.  Let $(Y,y)$ be a pointed complex affine scheme of
finite type, and let $M$ be a coherent faithful $\OO_Y$-module.
There are concise cubics $P,Q$ in $N$ variables, each of ordinary
and Waring border rank exactly $N$ and with an invertible contraction,
such that $Q\in X=\overline{\GL_N\cdot P}$ and
\begin{equation}\label{eq:pair-universality}
 \bigl(D_{\rm tor}(\mathfrak S(X)),\mathcal U_{\mathfrak S(X)};Q\bigr)
                  \sim_{\rm sm}(Y,M;y).
\end{equation}
Simultaneously, near $Q$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $X$ is a normal factorial terminal hypersurface germ of
      multiplicity two, with $k$-rational singularities and a
      $q$-connected local regular locus;
\item the reduction of $S=\mathfrak S(X)$ is smooth, and its
      nilradical satisfies $\mathcal N^3=0$;
\item the full support scheme and its faithful module in
      \eqref{eq:pair-universality} are determined intrinsically
      by $(X,Q)$, without a chosen action, summand, rank index,
      or marked subvariety.
\end{enumerate}

Quantitatively, present $M$ over $\mathbb C[x_1,\ldots,x_n]$ by an
$b\times a$ matrix computed by a joint division-free circuit of
$t$ gates, and put $m=a+3b$.  One may take
\begin{equation}\label{eq:module-size}
                N=O\bigl((n+t+m^3+k+q+1)^4\bigr).
\end{equation}
The construction has polynomial arithmetic cost.  For rational
input circuits all of whose gates vanish at the marked origin,
the cubics are rational and the construction has polynomial binary
cost, with $k,q$ charged by their values.
\end{theorem}
\begin{proof}
Choose an affine embedding $Y\subset\mathbb A^n$ with coordinate
ring $R_0/I$, where $R_0=\mathbb C[x_1,\ldots,x_n]$.
The finite $R_0$-module $M$ admits a presentation as in
Lemma~\ref{lem:padded-transpose}; faithfulness over $R_0/I$
means exactly that $\operatorname{Ann}_{R_0}M=I$.
If a presentation over $R_0/I$ is initially given, lift its matrix
and append the relations $f_jI_b$ for any finite generating set
$I=(f_j)$.  This yields the required ambient presentation.

Form $H$ in \eqref{eq:padded-symmetrization}, of size $m=a+3b$,
and then form $F$ in \eqref{eq:universal-symmetric-potential}.
Put $c_m=\binom{m+2}{3}$.  Proposition~\ref{prop:symmetric-conormal}
and Lemma~\ref{lem:padded-transpose} give
\begin{equation}\label{eq:source-pair-product}
 \bigl(D_{\rm tor}(\mathfrak S(\{F=0\})),
              \mathcal U_{\mathfrak S(\{F=0\})}\bigr)
       \simeq (Y,M)\times\mathbb A^{c_m}.
\end{equation}
Indeed, the smooth reduced ring is $R_0[u,v,a_\alpha]$;
the torsion module is $M\otimes_{\mathbb C}\mathbb C[a_\alpha]$;
and its full annihilator ideal is $(I,u,v)$.
All assertions remain valid when $I=0$ or $Y$ is nonreduced.

Mark the chosen point of $Y$ and set the added variables to zero.
Apply Corollary~\ref{cor:connected-jacobian-transfer} to $F$.
It gives the asserted ambient, rank and contraction properties and
common pointed smooth comparisons of the full Jacobian schemes.
Lemma~\ref{lem:fitting-smooth} transfers the smooth reduction
and the cube-zero bound.  Lemma~\ref{lem:torsion-smooth}
transfers the entire intrinsic coherent pair.  Composing the source
comparison with the projection in
\eqref{eq:source-pair-product} proves
\eqref{eq:pair-universality}.

The polynomial $F$ uses $n+2+m+c_m$ variables and
$t+O(m^3+1)$ gates.  Computing its quadratic terms includes all
$ab$ entries of the original matrix, and $ab\leq m^2$.
The quartic transfer bound gives \eqref{eq:module-size}.
When the supplied gates vanish at the marked point, every new
nonconstant intermediate gate can also be chosen to vanish there:
the new terms are products of matrix entries, $u,v,z_i$, or
$a_\alpha$ with monomials in $z$.  The only additional numerical
coefficients are bounded rational numbers.  This proves the binary
assertion using the transfer theorem's stated input convention.
\end{proof}

In particular, taking $M=\OO_Y$ realizes every full scheme as the
annihilator support of an intrinsic module, without using a Fitting
index.  More generally the theorem preserves the whole coherent
module, and hence all its Fitting ideals simultaneously under the
same smooth comparisons.  If desired the support can be required
to have any prescribed codimension lower bound in $S_{\rm red}$:
replace $uI_b,vI_b$ by $u_1I_b,\ldots,u_cI_b$, with $c\geq2$.
The saturation proof uses the first two variables, while the
intrinsic support sets all $c$ variables equal to zero.

\subsection{Exact transverse Artin pairs}

\begin{lemma}[Analytic cancellation for a finite coherent pair]
\label{lem:artin-pair-cancellation}
Let $A$ be a finite-dimensional local commutative complex algebra,
let $M$ be a finite $A$-module, and let $(D,T;d)$ be a pointed complex
analytic coherent pair smoothly equivalent to
$(\Spec A,M;\mathfrak m_A)$.
Then $D_{\rm red}$ is smooth near $d$, of some dimension $e$, and
\begin{equation}\label{eq:artin-pair-product}
               (D,T;d)\simeq
                  (\Spec A,M;\mathfrak m_A)\times(\mathbb C^e,0)
\end{equation}
as analytic coherent pairs.  Moreover, if $h_1,\ldots,h_e\in\OO_{D,d}$
reduce to local coordinates on $D_{\rm red}$, then
\begin{equation}\label{eq:transverse-artin-pair}
 \left(\OO_{D,d}/(h_1,\ldots,h_e),\quad
             T_d/(h_1,\ldots,h_e)T_d\right)\simeq(A,M).
\end{equation}
Consequently the isomorphism class of the transverse Artin pair
is independent of the admissible transversal and of the product
presentation.
\end{lemma}
\begin{proof}
A smooth morphism of complex analytic germs is locally a projection
from a product with a polydisc, and its module is pulled back by
hypothesis.  Common smooth comparisons therefore give a stable
isomorphism of pairs
\begin{equation}\label{eq:artin-pair-stable}
 (D,T)\times(\mathbb C^a,0)
        \simeq(\Spec A,M)\times(\mathbb C^b,0).
\end{equation}
A finite chain also gives such an isomorphism by adjoining and
reordering its finitely many smooth factors.
Taking reductions shows
$D_{\rm red}\times\mathbb C^a\simeq\mathbb C^b$.
Thus $D_{\rm red}$ is smooth and $b-a=e\geq0$.

The images $g_1,\ldots,g_a$ of the first product's added coordinates
are elements of $A\{v_1,\ldots,v_b\}$ whose reductions have linearly
independent differentials in the $v$ variables.  Complete them by
linear forms $\ell_{a+1}(v),\ldots,\ell_b(v)$ to an invertible
coordinate system after reduction.  Write
$A=\mathbb C\{x_1,\ldots,x_c\}/J$, and lift the $g_i$ to convergent
series in $(x,v)$.  The analytic map fixing $x$ and taking $v$ to
$(g_1,\ldots,g_a,\ell_{a+1},\ldots,\ell_b)$ has invertible
Jacobian at the origin.  Its analytic inverse also fixes $x$.
It therefore induces an automorphism over $A$, because it fixes
$J\subset\mathbb C\{x\}$.
Quotienting \eqref{eq:artin-pair-stable} by the images of the
first $a$ coordinates gives
\eqref{eq:artin-pair-product}.  This quotient also gives the
claimed module: the coordinate automorphism is over $A$, so it
preserves the pullback of $M$.

In the product \eqref{eq:artin-pair-product}, apply the same
argument to all $e$ functions $h_i$ at once.  Their reduced Jacobian
is invertible, so an automorphism over $A$ takes the smooth coordinates
to these functions.  Quotienting both the algebra and module gives
\eqref{eq:transverse-artin-pair}.  This also proves uniqueness
of the isomorphism class; it does not choose a preferred isomorphism.
\end{proof}

\begin{theorem}[Every finite local module theory in an intrinsic transverse pair]
\label{thm:artin-module-theory}
Fix $k,q\geq0$, a finite-dimensional local commutative complex
algebra $A$, and a finite faithful $A$-module $M$.
There is an individual cubic orbit closure with all the promises of
Theorem~\ref{thm:coherent-universality} for which the intrinsically
defined pair
\[
 (D,T;Q)=
 \bigl(D_{\rm tor}(\mathfrak S(X)),\mathcal U_{\mathfrak S(X)};Q\bigr)
\]
has smooth reduction and intrinsic transverse Artin pair exactly
$(A,M)$, up to isomorphism.  In particular, transverse extraction
recovers:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the graded Yoneda algebra $\Ext_A^*(M,M)$;
\item the derived endomorphism algebra
      $\mathbf R\operatorname{End}_A(M)$ up to quasi-isomorphism,
      and hence its higher operations up to the usual equivalences;
\item the entire module deformation groupoid over local Artinian
      complex coefficient algebras, with $A$ fixed;
\item the simultaneous flat deformation groupoid of the algebra
      and its module.
\end{enumerate}
These data are independent, up to their indicated equivalences,
of the choice of transversal to $D_{\rm red}$.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:coherent-universality} to
$(Y,M)=(\Spec A,M)$, and then apply
Lemma~\ref{lem:artin-pair-cancellation} to its common smooth
comparison.  This gives the actual isomorphism of finite pairs in
\eqref{eq:transverse-artin-pair}.
Transport a projective resolution of $M$ across this isomorphism.
Its endomorphism differential graded algebra is unchanged up to
quasi-isomorphism, and its cohomology with composition is the
Yoneda algebra in~\textup{(i)}.  This proves~\textup{(i)--(ii)}.

For clarity, the groupoid in~\textup{(iii)} assigns to a local
Artinian complex algebra $B$ the finite $B$-flat
$(A\otimes_{\mathbb C}B)$-modules equipped with an identification
of their special fibre with $M$, and isomorphisms preserving that
identification.  Transport of scalars along the extracted pair
isomorphism gives an equivalence of these groupoids, natural in $B$.
For~\textup{(iv)}, allow the algebra as well to be a finite flat
commutative $B$-algebra with identified special fibre $A$, together
with a finite $B$-flat module with identified special fibre $M$.
Transport of the two markings gives the corresponding natural
equivalence.  The uniqueness statement of the cancellation lemma
proves independence of the transversal.  No identification with
the deformation functor of the enclosing orbit closure is required.
\end{proof}

The conclusion is a universality statement for an intrinsic
scheme--module pair extracted from the singular scheme.  It retains
arbitrary nilpotence and arbitrary coherent module structure in the
extracted finite algebra even though the enclosing singular scheme
itself has nilradical cube zero.

\section{Arbitrary transverse dual complexes}
\label{sec:dual-complex}

An isolated transverse factor gives a second topological invariant
that survives the smooth factors in the transfer.  Its resolution
dual complex records how the exceptional divisors intersect.  The
whole finite complex can be prescribed, while the enclosing orbit
germ remains terminal.

\begin{lemma}[An intrinsic isolated transverse factor]
\label{lem:transverse-factor}
Suppose a reduced complex analytic germ $(S,q)$ has a product
presentation
\begin{equation}\label{eq:transverse-product}
 (S,q)\simeq(Z,z)\times(\mathbb C^d,0),
\end{equation}
where $(Z,z)$ is a singular germ with an isolated singularity.
Then $d$ and the analytic isomorphism class of $(Z,z)$ are determined
by $(S,q)$.  They are also recovered by intersecting $S$ with any
local smooth transversal of complementary dimension to its reduced
singular stratum.  A pointed smooth comparison preserves the
analytic isomorphism class of this isolated factor whenever one
side has such a presentation.
\end{lemma}
\begin{proof}
The reduced singular locus in~\eqref{eq:transverse-product}
is $\{z\}\times\mathbb C^d$, so it determines $d$.
For two product presentations, Lemma~\ref{lem:cancel} applied
to their stable isomorphism cancels the equal-dimensional smooth
factors and identifies the isolated factors.

More explicitly, write
$\OO_{S,q}=B\{v_1,\ldots,v_d\}$ with
$B=\OO_{Z,z}$.  Equations $h_1,\ldots,h_d$ of a transversal have
independent linear parts in $v$ modulo the maximal ideal of $B$.
The inverse-function theorem, with an ambient presentation of $B$
as parameters, gives a local automorphism over $B$ taking $v$ to
$h$.  Quotienting by $h$ gives $B$.  This also proves the assertion
for transversals defined inside an ambient smooth space.

Finally a smooth comparison gives a stable analytic product
isomorphism.  Lemma~\ref{lem:cancel}, now with the isolated
factor as its ring $B$, gives a product presentation on the other
side, with the same isolated factor.  Apply this to each comparison
in a chain.
\end{proof}

For a normal isolated algebraic germ $(Z,z)$, let
$\mathcal D\mathcal R(Z,z)$ be the homotopy type of the dual
complex of a resolution whose reduced fibre over $z$ is a simple
normal-crossing divisor.  Its homotopy type is independent of the
resolution.  If $K_Z$ is $\mathbb Q$-Cartier, its minimal dlt dual
complex $\mathcal D\mathcal M\mathcal R(Z,z)$ is defined up to
PL homeomorphism.  We use the conventions of
\cite[Definitions~10--11]{KollarDual} and
\cite[Theorem~1]{dFKX}.
When~\eqref{eq:transverse-product} holds, put
\[
 \mathcal D\mathcal R^{\perp}(S,q):=
   \mathcal D\mathcal R(Z,z),\qquad
 \mathcal D\mathcal M\mathcal R^{\perp}(S,q):=
   \mathcal D\mathcal M\mathcal R(Z,z)
\]
in the respective cases.  Lemma~\ref{lem:transverse-factor}
makes these invariants of the analytic germ $S$, independently of
the product presentation, whenever the isolated factor has an
algebraic representative.  Here is a way to check the independence
within the algebraic category.  Two analytically isomorphic
algebraic factors have isomorphic completed local rings, hence a
common residue-preserving \'etale neighbourhood by
\cite[Corollary~2.6]{ArtinApproximation}.  Pull a resolution,
respectively a dlt modification, back to this neighbourhood.
Its fibre over the marked point and all the intersections of the
components of that fibre are unchanged.  The dlt and relative
nef properties are preserved by \'etale base change.  Thus the
resolution homotopy type and the minimal dlt PL class agree on
the two models.  The superscript indicates that these are
invariants of the isolated transverse germ.  They are not defined
by resolving the inverse image of the point $q$ in the whole
positive-dimensional product $S$.

\begin{theorem}[Every finite connected transverse dual complex]
\label{thm:dual-complex}
Let $C$ be a nonempty finite connected simplicial complex, let
$q\geq\max\{3,\dim C+1\}$, and fix $k\geq0$.
There are concise symmetric cubics $P,Q$ in $N$ variables with
ordinary and Waring border rank exactly $N$ and invertible
contractions such that, for
$X=\overline{\GL_N\cdot P}$ and $S=\Sing(X)_{\mathrm{red}}$,
the following hold near $Q$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Q\in X$, and $X$ is a normal factorial terminal
hypersurface of multiplicity two with $k$-rational singularities;
\item $S$ is normal, its own reduced singular locus is smooth of
codimension $q$ in $S$, and its isolated transverse factor has
Cartier canonical class;
\item $\mathcal D\mathcal M\mathcal R^{\perp}(S,Q)$ is
homeomorphic to $C$, and
$\mathcal D\mathcal R^{\perp}(S,Q)$ is homotopy equivalent to $C$;
\item the point dual complex $\mathcal D\mathcal R(X,Q)$ of the
enclosing orbit germ is contractible.
\end{enumerate}
If $C$ is $\mathbb Q$-acyclic, there is also a choice satisfying
\textup{(i)} and \textup{(iv)} for which $S$ and its isolated
transverse factor are rational, the same codimension conclusion
holds, and a resolution of that factor has dual complex
simplicially isomorphic to $C$.
\end{theorem}
\begin{proof}
By Koll\'ar's realization theorem
\cite[Theorem~4, pp.~58 and 65--66]{KollarDual}, there is a
normal isolated algebraic singularity $(Z,z)$ of dimension $q$
with $K_Z$ Cartier and
$\mathcal D\mathcal M\mathcal R(Z,z)$ homeomorphic to $C$.
For the one-vertex complex, we may instead take an isolated
ordinary quadric of dimension $q$.  It has Cartier canonical class,
is singular and terminal, and its minimal dlt dual complex is a
point by the convention for log-terminal germs in
\cite[paragraph before Theorem~2]{dFKX}.
Choose an affine representative and apply
Theorem~\ref{thm:universality} to $(Z,z)$ and the chosen $k$.
The reduced singular locus of the resulting orbit germ is smoothly
equivalent to $(Z,z)$.  Lemma~\ref{lem:cancel} supplies an
actual analytic product
\[
 (S,Q)\simeq(Z,z)\times(\mathbb C^d,0).
\]
Normality is preserved by this product.  Its reduced singular locus
is $\{z\}\times\mathbb C^d$, of codimension $q$.
Lemma~\ref{lem:transverse-factor} identifies the intrinsic
transverse germ with $(Z,z)$, proving \textup{(ii)} and the first
assertion of \textup{(iii)}.  The minimal dlt dual complex is
homotopy equivalent to the resolution dual complex
\cite[Theorem~1(2)]{dFKX}; this proves the second assertion.

The enclosing germ is terminal by the universality theorem.
After restricting to its terminal neighbourhood, $(X,0)$ is a dlt
pair.  The contractibility theorem of de~Fernex--Koll\'ar--Xu
\cite[Theorem~2]{dFKX} therefore proves \textup{(iv)}.
That theorem allows a nonisolated point, as required here.

For the rational variant, use
\cite[Theorem~3, pp.~58 and 64--65]{KollarDual} to choose an
isolated rational $q$-dimensional germ with a resolution having
dual complex simplicially isomorphic to $C$.  The same transfer
and cancellation give its actual product with a smooth factor;
hence $S$ is rational as well.  If the chosen realization of the
one-vertex complex is smooth, replace it by an isolated ordinary
quadric of dimension $q$, whose blow-up at the vertex has a smooth
irreducible exceptional divisor.  It is rational, and its dual
complex is the one-vertex complex.  This ensures a singular
isolated factor in every case.
\end{proof}

\begin{corollary}[Rational reduced singular loci with prescribed groups]
\label{cor:rational-groups}
Let $G$ be a finitely presented group with
$H_1(G,\mathbb Q)=H_2(G,\mathbb Q)=0$.
For every $q\geq4$ and $k\geq0$, there are complex cubics $P,Q$
with the minimal-border-rank and ambient properties of
Theorem~\ref{thm:dual-complex} such that
$S=\Sing(\overline{\GL_N\cdot P})_{\mathrm{red}}$ is rational
near $Q$, its own reduced singular locus is smooth of codimension
$q$, and
\[
 \pi_1^{\mathrm{reg}}(S,Q)
 \simeq\pi_1\bigl(\mathcal D\mathcal R^{\perp}(S,Q)\bigr)
 \simeq G.
\]
Thus rationality of the reduced singular locus is compatible with
every finitely presented $\mathbb Q$-superperfect group.
\end{corollary}
\begin{proof}
Koll\'ar's theorem
\cite[Theorem~19, p.~66]{KollarDual} realizes $G$ by an
isolated rational $q$-dimensional algebraic singularity $(Z,z)$
whose link and resolution dual complex both have fundamental
group $G$.  Its dimension range is $q\geq4$.
Apply Theorem~\ref{thm:universality} and
Lemma~\ref{lem:cancel} to obtain
$(S,Q)\simeq(Z,z)\times(\mathbb C^d,0)$.
Rationality is preserved by smooth products, and
Lemma~\ref{lem:regular-topology} identifies its local
regular-locus group with the link group of $Z$.
Lemma~\ref{lem:transverse-factor} identifies its transverse
dual complex with that of $Z$.  If the trivial group is realized
by a smooth germ, choose an isolated ordinary quadric instead.
Its link is the real two-frame Stiefel manifold, which is simply
connected for $q\geq3$ by the sphere fibration
$S^{q-1}\to V_2(\mathbb R^{q+1})\to S^q$; its resolution dual
complex is a point.  This ensures the stated singular-stratum
codimension also in that case.
\end{proof}

\begin{corollary}[A fixed rational singular locus with undecidable loops]
\label{cor:rational-fixed-loops}
For every fixed $q\geq4$ and $k\geq0$, there are one pair of
complex cubics $P,Q$ satisfying Corollary~\ref{cor:rational-groups}
and one finite simplicial complex $K$ modelling the stable local
regular locus of
$S=\Sing(\overline{\GL_N\cdot P})_{\mathrm{red}}$ at $Q$
such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item that regular locus has no connected finite topological cover
of degree greater than one;
\item no algorithm decides whether an input based edge loop in
the fixed complex $K$ is null-homotopic.
\end{enumerate}
Here $S$ is rational and its own reduced singular locus is smooth
of codimension $q$.  The enclosing orbit germ is a factorial
terminal hypersurface of multiplicity two with $k$-rational
singularities.  Only the loop varies in \textup{(ii)}.
\end{corollary}
\begin{proof}
Bridson constructs a recursive family of finitely presented
superperfect groups with no nontrivial finite quotients, in which
triviality is undecidable and every nontrivial member has
unsolvable word problem
\cite[Theorem~3.1, p.~10]{BridsonProfinite}.
Fix one nontrivial member $G$; one exists, since otherwise the
triviality problem for the family would be constant.
Apply Corollary~\ref{cor:rational-groups} to this fixed $G$.
A proper finite-index subgroup would give a nontrivial finite
permutation quotient by the coset action.  Thus the local regular
locus has no connected finite cover of degree greater than one.

Choose a finite simplicial model $K$ for the stable local regular
locus as in Lemma~\ref{lem:regular-topology} and the finite
triangulation argument in the proof of
Lemma~\ref{lem:compute-group}.  Only the existence of that
triangulation is used here; it holds for complex coefficients as
well.
Fix a vertex and based edge loops representing generators of
$G\simeq\pi_1(K)$.  Substituting these finitely many edge words
turns every group word effectively into an input loop.  A
null-homotopy decision procedure for those loops would solve the
word problem of $G$.  This proves \textup{(ii)}.  All geometry
and the finite substitution are fixed; the argument requires no
effective construction of the complex coefficients of $P,Q$.
\end{proof}

\begin{remark}[Exact scope of the topological assertion]
The cubics in Theorem~\ref{thm:dual-complex} have complex
coefficients; no arithmetic or size bound is asserted for the
external dual-complex realization.  In the Cartier construction
we use exactly the homeomorphism conclusion of the published
Theorem~4 in~\cite{KollarDual}; we do not strengthen it to a
prescribed simplicial structure or PL identification with $C$.
The rational variant is a separate construction and does not
simultaneously assert Cartier canonical class.  The theorem
prescribes the entire transverse complex, so its homotopy and
cohomology invariants follow together.  It makes no claim that
an arbitrary finite complex is the local regular locus of $S$.
\end{remark}

\section{Universal transverse singularity categories}
\label{sec:categories}

The circuit transfer preserves a hypersurface equation after adding
hyperbolic planes.  These are precisely the additions removed by
Kn\"orrer periodicity.  When the original critical point is isolated,
the smooth factors in the orbit comparison can also be removed by an
intrinsic transversal.  The resulting invariant is an entire category.

For a complete local hypersurface ring $R$, write
\[
 \mathcal D_{\rm sg}^{\rm dg}(R)
   =D^b_{\rm dg}(\operatorname{mod}R)/\operatorname{Perf}_{\rm dg}(R)
\]
for its dg singularity category, with idempotent completion understood.
We use the canonical differential $\mathbb Z$-graded enhancement and
equivalences in its derived Morita category.  Its homotopy category is
the stable category of maximal Cohen--Macaulay modules.  For a
hypersurface presentation it is also the homotopy category of matrix
factorizations.  These identifications and the dg form of Kn\"orrer
periodicity are standard; see \cite[\S\S2, 5.3--5.4]{Dyckerhoff}
and \cite[proof of Theorem~5.9]{HuaKeller}.

If a reduced analytic germ $(X,Q)$ is the product of an isolated
singular germ $(Z,z)$ and a smooth germ, let
\begin{equation}\label{eq:transverse-category}
 \mathcal C^\perp(X,Q)
   :=\mathcal D_{\rm sg}^{\rm dg}(\widehat{\OO}_{Z,z}).
\end{equation}
Lemma~\ref{lem:transverse-factor}, applied to $X$ itself,
makes this a well-defined invariant of the pointed analytic germ.
One obtains $Z$ by any smooth transversal to the reduced singular
stratum of $X$.  Thus a category chosen outside the orbit closure
is not part of the datum in \eqref{eq:transverse-category}.

\begin{theorem}[Universal transverse dg singularity categories]
\label{thm:categorical-universality}
Let $f\in\mathbb C\{x_1,\ldots,x_n\}$, $n\ge1$, satisfy
$f(0)=df(0)=0$ and have an isolated critical point.  Put
$R_f=\mathbb C[[x_1,\ldots,x_n]]/(f)$, and fix $k,q\geq0$.
There are concise cubics $P,Q$ in $N$ variables, both of ordinary
and Waring border rank exactly $N$ and with invertible contractions,
such that $Q\in X=\overline{\GL_N\cdot P}$ and:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Near $Q$, $X$ is a normal factorial terminal hypersurface
      of multiplicity two with $k$-rational singularities, and
      its local regular locus is $q$-connected.
\item The reduced singular locus of $X$ is smooth, and the
      intrinsic isolated transverse factor $Z$ has a completed
      local ring isomorphic to
      \begin{equation}\label{eq:transverse-ring}
      \frac{\mathbb C[[x_1,\ldots,x_n,a_1,b_1,\ldots,a_m,b_m]]}
           {(f+\sum_{i=1}^m a_i b_i)}
      \end{equation}
      for some $m\geq3$.
\item There is an equivalence
      \begin{equation}\label{eq:category-equivalence}
          \mathcal C^\perp(X,Q)
             \simeq \mathcal D_{\rm sg}^{\rm dg}(R_f).
      \end{equation}
      In particular the stable maximal Cohen--Macaulay categories
      are triangle equivalent, including their morphisms and
      composition, and finite collections of objects have the
      same derived endomorphism algebras up to quasi-isomorphism.
\end{enumerate}
The assertion also holds for isolated formal hypersurface germs.
For a polynomial $f$ computed by a circuit with $t$ gates, the
cubics may be constructed with
\[
                 N=O((n+t+k+q+1)^4).
\]
The arithmetic and rational binary bounds are those of the circuit
transfer theorem.
\end{theorem}

\begin{proof}
First suppose $f$ is polynomial.  Apply
Corollary~\ref{cor:connected-jacobian-transfer} to obtain the
rank and enclosing properties and a common smooth comparison with
\[
             H_{f,m}=\{f(x)+\sum_{i=1}^m a_i b_i=0\},
             \qquad m=s+1\geq3.
\]
The derivative equations in the new variables set $a=b=0$;
the remaining derivative equations are $df=0$.  Consequently
$H_{f,m}$ has an isolated singularity at zero.  It is reduced,
normal and singular by the quadratic-rank bound.  Combining the
smooth comparisons analytically gives an isomorphism
\[
 \OO^{\rm an}_{X,Q}\{u_1,\ldots,u_b\}
 \simeq
 \OO^{\rm an}_{H_{f,m},0}\{v_1,\ldots,v_a\}.
\]
Lemma~\ref{lem:cancel} gives $a\geq b$ and the actual
analytic product
\begin{equation}\label{eq:actual-orbit-product}
                 (X,Q)\simeq(H_{f,m},0)\times(\mathbb C^{a-b},0).
\end{equation}
Its reduced singular stratum is the smooth factor.
The uniqueness and transversal assertion in
Lemma~\ref{lem:transverse-factor} identify the intrinsic
factor with $H_{f,m}$.  This proves \textup{(ii)}.

Apply Kn\"orrer periodicity successively to the $m$ hyperbolic
planes in \eqref{eq:transverse-ring}.  The completed finite
matrix-factorization categories are equivalent, and the
equivalence lifts to their dg enhancements
\cite[\S\S5.3--5.4]{Dyckerhoff}.  Passing to the canonical
$\mathbb Z$-graded singularity enhancements gives
\eqref{eq:category-equivalence}.  This passage uses the dg
matrix-factorization/singularity-category identification recalled
in \cite[proof of Theorem~5.9]{HuaKeller}.
An equivalence of dg categories preserves the derived morphism
complexes and their composition.  Applying it to the direct sum
of any finite list of objects proves the endomorphism-algebra
assertion, with quasi-isomorphism interpreted through a common
dg model.  The dimension estimate is the circuit estimate.

An isolated analytic hypersurface germ is finitely right
determined, so it is analytically right equivalent to a sufficiently
high polynomial truncation.  The corresponding formal statement
holds for isolated formal germs.  Apply the polynomial construction
to that truncation.  Right equivalence identifies its completed
hypersurface ring with $R_f$, and remains an equivalence after
adjoining the hyperbolic planes.  This proves the remaining cases.
This standard algebraization step is also used explicitly in
\cite[proof of Theorem~5.9]{HuaKeller}.
\end{proof}

The equivalence can be followed on individual modules.  If
$AB=BA=fI_r$, one hyperbolic plane sends the factorization to
\begin{equation}\label{eq:knorrer-matrices}
 \begin{pmatrix}A&aI_r\\-bI_r&B\end{pmatrix},\qquad
 \begin{pmatrix}B&-aI_r\\bI_r&A\end{pmatrix}.
\end{equation}
Both products are $(f+ab)I_{2r}$.  Iteration and the intrinsic
transverse identification transport the objects to $X$.
Kn\"orrer's theorem supplies the equivalence on all morphisms;
the block multiplication alone is only its object construction.

\begin{corollary}[Categorical recovery of the source singularity]
\label{cor:categorical-torelli}
For the orbit germ in Theorem~\ref{thm:categorical-universality},
\begin{equation}\label{eq:categorical-tjurina}
 HH^0_{\mathbb C}(\mathcal C^\perp(X,Q))
       \simeq \frac{\mathbb C[[x_1,\ldots,x_n]]}
                        {(f,\partial_1f,\ldots,\partial_nf)}.
\end{equation}
Consequently the intrinsic transverse category, together with the
source embedding dimension $n$, determines $R_f$ up to isomorphism.
For two isolated hypersurface germs $f,g$ in the same number of
variables, their constructed transverse categories are derived
Morita equivalent if and only if $R_f\simeq R_g$.
\end{corollary}
\begin{proof}
Hua--Keller's categorical Mather--Yau theorem identifies the zeroth
Hochschild cohomology algebra of the canonical differential
$\mathbb Z$-graded singularity category with the Tjurina algebra
\cite[Theorem~5.9]{HuaKeller}.  Apply it to
\eqref{eq:category-equivalence}; Hochschild cohomology is
invariant under derived Morita equivalence.  This proves
\eqref{eq:categorical-tjurina}.
The formal Mather--Yau theorem, in the same cited result,
recovers the hypersurface ring from this algebra and its dimension.
Thus equivalent transverse categories give isomorphic $R_f,R_g$
when $n$ is fixed.  Conversely an isomorphism of those rings
induces an equivalence of their canonical dg singularity categories,
and \eqref{eq:category-equivalence} identifies the two
transverse categories.
\end{proof}

The grading convention in \eqref{eq:categorical-tjurina} is
part of the definition.  For the differential $\mathbb Z/2$-graded
category with its specified potential, the corresponding Hochschild
algebra is the Milnor algebra
$\mathbb C[[x]]/(\partial f)$
\cite[Corollary~6.5]{Dyckerhoff}.
The $\mathbb Z$-graded enhancement used here makes the reconstruction
intrinsic to the hypersurface ring.  The dimension in the corollary
is required because a hyperbolic suspension preserves the category.

\begin{corollary}[Arbitrarily high higher operations in a terminal orbit germ]
\label{cor:higher-operations}
For every $\ell\geq3$ and $k,q\geq0$, the restricted orbit germs
of Theorem~\ref{thm:categorical-universality} include one whose
transverse category, in its two-periodic matrix-factorization model,
contains an object with a minimal
$\mathbb Z/2$-graded $A_\infty$ endomorphism algebra on
$\mathbb C1\oplus\mathbb Ce$ satisfying
\[
 m_2(e,e)=0,\qquad
 m_j(e,\ldots,e)=0\ (3\leq j<\ell),\qquad
 m_\ell(e,\ldots,e)=\pm1,
\]
where $e$ is odd and the unit is strict.  In particular, the
degree of the first essential higher operation is unbounded
within this class of terminal cubic orbit germs.
\end{corollary}
\begin{proof}
Use $f=x^\ell$ and the stabilization of the residue field over
$\mathbb C[[x]]/(x^\ell)$.  Its minimal endomorphism model has
the displayed operations by the explicit one-variable computation
in \cite[Theorem~5.8]{Dyckerhoff}.
The first nonzero higher operation represents a nonzero Hochschild
class: on $\ell$ copies of the odd generator, the coboundary of a
strictly unital lower cochain cannot have a scalar component,
since $e^2=0$ and multiplication by $e$ has image in $\mathbb Ce$.
It therefore cannot be removed by an $A_\infty$ change of model
which has already killed the lower operations.  The two-periodic
Kn\"orrer equivalence transports this object and its endomorphism
algebra to the matrix-factorization model of the intrinsic transverse
factor.  The same construction imposes
the prescribed values of $k$ and $q$.
\end{proof}

The contribution here is the simultaneous realization in individual
cubic orbit closures at minimal ordinary and Waring border rank,
with the stated birational and connectivity properties.  Kn\"orrer
periodicity, categorical Mather--Yau reconstruction, and the
one-variable higher-operation calculation are the cited inputs.

\section{Full scheme universality in a fixed Jacobian scheme}
\label{sec:fixed-jacobian}

The obstruction-cone construction retains the equations of an arbitrary
scheme on its zero section, but ordinary smooth comparisons need not
transport that section to an intrinsic subscheme of the final orbit.
We repair precisely this issue by carrying a one-dimensional torus through
the construction.  The zero section then becomes a fixed-point scheme,
and every comparison is equivariant at a fixed point.  This gives full
nonreduced scheme universality for \emph{fixed Jacobian schemes}.
It does not assert full scheme universality for unmarked Jacobian schemes.

For a $T=\mathbb G_m$-scheme $Z$, write $Z^T$ for its
scheme-theoretic fixed locus.  On an affine $T$-scheme with graded ring
$A=\bigoplus_{d\in\mathbb Z}A_d$, it is the quotient by the ideal
generated by every $A_d$ with $d\ne0$.  It is not the affine quotient
$\Spec A_0$; these two functors are distinguished explicitly in
\cite[Sections~4.1.1--4.2.1]{R12GAbramovichTemkin}.

\begin{lemma}[Fixed loci of smooth comparisons]
\label{lem:fixed-smooth}
Let $U\to V$ be a $T$-equivariant morphism of complex schemes of finite
type, smooth at a fixed point $u$ mapping to a fixed point $v$.
Then $U^T\to V^T$ is smooth at $u$.  Thus a chain of pointed
$T$-equivariant common smooth comparisons restricts to a chain of
common smooth comparisons of their full fixed-point schemes.
No reducedness hypothesis is required.
\end{lemma}
\begin{proof}
Base change along $V^T\hookrightarrow V$.  The resulting morphism is
smooth near $u$, with a $T$-action over the trivially acted-on base,
and its fixed-point scheme is $U^T$.
For completeness, the formal smoothness argument works even over a
nonreduced base.  Given an infinitesimal lifting problem with a square-zero
ideal, smoothness supplies a lift before imposing equivariance.  The
set of such lifts is a torsor under the module of relative derivations.
The torus action on the torsor is affine with this module as its linear
part.  Since a torus is linearly reductive, invariants are exact and
such an affine torsor has a fixed point: equivalently, its algebraic
one-cocycle is a coboundary.  A fixed lift solves the lifting problem
inside $U^T$.  Formal smoothness and finite presentation give smoothness.
This is the relative form of the classical smoothness theorem for
fixed-point schemes, namely
\cite[Expos\'e~XII, Corollary~9.8, case~(2)]{R12GSGA3Fixed}.
Its base is arbitrary; it does not require the base to be reduced.
\end{proof}

\begin{lemma}[Equivariance of the diagram and symmetric transfers]
\label{lem:equivariant-diagram}
Suppose that a bilinear diagram is equipped with a torus action on
its vertex spaces, that its fixed structural operations are equivariant,
and that a specified target data tuple is fixed.  The rigid-marker and
symmetric transfers of Proposition~\ref{prop:quadratic-port-transfer}
can be performed with a lifted torus action on the final vector space,
fixing the target cubic.  Their common smooth comparisons can all be
chosen pointed and equivariant at fixed points.  If the source data
tuple is fixed as well, the source cubic is fixed by the same action.

If every vertex representation has weights in $\{-1,0,1\}$, the
final vector-space representation can be chosen diagonal with weights
in $\{-4,-3,\ldots,4\}$.  The squared-port size bound and the
arithmetic and rational binary bounds of that proposition are unchanged.
\end{lemma}
\begin{proof}
We check the actual comparison maps; equivariance is not being inferred
from the mere existence of an ordinary smooth comparison.

\emph{Pairings and homogeneous fibres.}
Take every labelled reference, dual and repeated port with its given,
dual or repeated representation.  Evaluation pairings are equivariant.
The port-pairing comparison is a comparison over a homogeneous space
of nondegenerate pairings.  The same observation applies to the
structural-diagram comparison.  In the notation of
Lemma~\ref{ago:lem:homogeneous}, the torus is a subgroup of the
stabilizer $H$ of the chosen structural data.  On its common smooth
cover $G\times F$ use
\[
 t\cdot(g,f)=(tgt^{-1},tf).
\]
Both $(g,f)\mapsto gf$ and $(g,f)\mapsto f$ are equivariant.
If $f_0$ is fixed, $(1,f_0)$ is a fixed point over the two chosen
fixed points.  This proves the required statement without making an
equivariant choice of a local section of $G\to G/H$.

\emph{Rigid quadratic markers.}
In Lemma~\ref{lem:rigid-marker}, let the torus act on each edge
space $A_i$ as prescribed, and trivially on all auxiliary edge and
private lines and on $t_0$.  It preserves every $U_v$ and hence $Q$.
Use the dual action on $Q^*$, so that the canonical tensor
$C\in Q^*\otimes Q$ is invariant.  Thus
\[
 x\longmapsto C+x
\]
is equivariant.  Its intrinsic recovery maps (the square locus,
principal subspace and principal pairing) are equivariant because
they are defined by contractions and incidences.  In the residual
fibre the decomposition $EQ\oplus M$ is torus-stable, and the
comparison is projection from $EQ\times\overline{G_Ax}$.
The point $(0,x_0)$ is fixed when $x_0$ is fixed.  The intervening
homogeneous-fibre comparisons use the preceding conjugation action.

Choose weight bases of the edge spaces and a monomial basis of $Q$.
The nondegenerate sum of coordinate squares still belongs to $Q$;
it need not itself be one of the weight basis elements.  The marker
proof uses its membership in $Q$, not an invariant choice of that
quadratic form.  The coefficient of $y_{t_0^2}t_0^2$ is the fixed
number $1$ and has weight zero.  Fixed derivative pivots can be
chosen weight-homogeneously: use each quadratic basis monomial for
a $Q^*$ derivative and use $e_i y_{e_i^2}$ for the $e_i$ derivative.
These pivots have an invertible constant block-triangular coefficient
matrix for every data value.  Their nonpivot complement is therefore
fixed and torus-stable at every fixed data tuple.

\emph{Terminal algebras and their idealizations.}
An invariant cubic $F$ defines a torus-stable terminal ideal, hence
an action by algebra automorphisms on $A_F$.  Its degree-three
quotient line has weight zero.  The idealization
$B_F=A_F\ltimes A_F^*$ has the induced action and its canonical
Frobenius functional $(a,\phi)\mapsto\phi(1)$ is invariant.  Its
cubic $3\phi(a^2)$ is therefore invariant.  Use a fixed weight basis
in degrees zero, one and two, and the invariant terminal quotient
vector in degree three.  These choices apply to both fixed source
and fixed target.  They do not change any coefficient-height bound.

It remains to check the local comparisons proving the symmetric
transfer.  At a fixed marker $F$, choose the complement of its first
derivatives in $\Sym^2$ torus-stably, as above.  The inverse-system
polynomial $tF+\sum y_jq_j$ is then invariant, taking the dual action
on the $y$ coordinates and weight zero on the variable $t$.
The recovered top factor, supporting flag and highest-part map in
Lemma~\ref{lem:factor} and
Theorem~\ref{thm:inverse-product} are intrinsic and equivariant.
Their vector-bundle comparison is equivariant before choosing local
frames; the homogeneous flag comparison again uses the conjugation
action on its common cover.  Its chosen target point is invariant.
No individual normalizing exponential needs to be equivariant:
the normal-form theorem proves equality of the intrinsic
torus-stable open bundle with the reduced orbit-closure germ, and
the comparison map is its equivariant bundle projection.

For Proposition~\ref{prop:algebra-cover}, let the torus act on
a minimal generator tuple by the given action on the algebra
\emph{and} the inverse action on the source generator space.
Choose the target tuple as an equivariant inclusion of a complement
of the square of the maximal ideal.  This tuple and the projective
Frobenius functional are fixed.  The map taking values on monomials
is equivariant; so is its inverse description as the frame bundle
of the apolar algebra.  Specifically, the apolar identification in
Lemma~\ref{lem:inverse-system} uses the generators $x_i$, $F$
and $q_j$, which are weight vectors with the dual conventions just
specified; it therefore identifies the target apolar algebra
equivariantly with $B_F$.  Both smooth projections give a
pointed equivariant common comparison.  Finally the regular formulas
in Proposition~\ref{prop:cubic-cover} commute with change of
basis.  Their point $(C,e)$ is fixed because the cubic and the unit
are fixed.  This verifies the final comparison.

For the weight bound, the labelled ports and their duals have
weights between $-1$ and $1$.  Thus the marker coordinates in
$E\oplus Q^*$ have weights between $-2$ and $2$.
The terminal algebra has only degrees zero, one, two and an invariant
one-dimensional degree-three quotient, so its weights are between
$-4$ and $4$.  Dualizing in the idealization gives the same bound.
Changing to the dual convention for cubic forms reverses these
weights and does not change their range.  All weight bases here
are explicit monomial bases or fixed rational changes of them;
the size and height estimates in the circuit construction are unchanged.
\end{proof}

\begin{lemma}[A weighted sparse Taylor encoding]
\label{lem:weighted-taylor}
Let $F\ne0$ be a polynomial of ordinary degree at most three in
$m$ variables $X_j$, with $F\in\mathfrak m^2$, and suppose it
is homogeneous of weight one for assigned weights
$w_j\in\{0,1\}$.  For an envelope of $h$ weight-one monomials,
the sparse Taylor construction admits a pointed equivariant
version for the action
\[
 \tau\cdot(t,X_j,u)=(t,\tau^{w_j}X_j,\tau u)
 \quad\hbox{on}\quad Y_F=\{tu=F(X)\}.
\]
Its source and zero target are both fixed.  After rigid-marker and
symmetric transfer it gives cubics $P,Q$ fixed by a common
one-parameter subgroup with weights in $[-4,4]$, common pointed
equivariant smooth comparisons with $(Y_F,0)$, and
$N=O((1+m+h^2)^2)$.  The rational binary construction is polynomial
in the explicit sparse input and envelope.
\end{lemma}
\begin{proof}
The Taylor representation of Lemma~\ref{lem:sparse-orbit}
extends from $H_m$ by the additional torus
\[
 t\mapsto t,\quad X_j\mapsto\tau^{w_j}X_j,\quad
 c_\alpha\mapsto\tau^{1-\sum_jw_j\alpha_j}c_\alpha.
\]
This torus scales the translation parameter $a_j$ by
$\tau^{w_j}$ and commutes with the original torus, so it defines
$\widetilde H_m=\mathbb G_a^m\rtimes
 (\mathbb G_m\times\mathbb G_m)$.
Every nonzero $\partial^\alpha F(0)$ has weighted degree
$\sum_jw_j\alpha_j=1$.  Thus the added torus fixes
$w_F=(1,0,(\partial^\alpha F(0)))$ and does not enlarge its orbit.
The orbit closure and graph equations remain exactly those of
Lemma~\ref{lem:sparse-orbit}; the zero target is fixed as well.

Here is the structural diagram, including its stabilizer.
Add one free character line $R$ to the scalar unit $K_0$ and the
original line $L$.  In each two-dimensional $V_j$, replace the
marked invariant vector by the inclusion
$K_0\otimes R^{w_j}\to V_j$ with image $\mathbb C e_{j,1}$,
where $R^0=K_0$ and $R^1=R$.
Keep the quotient $K_0\otimes V_j\to L$.
The structural stabilizer is exactly
\[
 g_R=\tau,\quad g_L=\lambda,\qquad
 g_{V_j}=\begin{pmatrix}\lambda&0\\ b_j&\tau^{w_j}\end{pmatrix}.
\]
Add duals with their evaluation pairings as before.
The spaces $S_\beta$ and their balanced gluing are unchanged;
their monomials $\xi_0^{3-|\alpha|}\xi^\alpha$ have added weight
$-\sum_jw_j\alpha_j$.
Replace the final twist $L^2\otimes S$ by
$L^2\otimes R\otimes S$, using one intermediate line to keep all
operations bilinear.  The normalized Taylor coordinates then have
exactly the added weights displayed above.  Surjectivity of the
same multiplication maps and joint spanning of children in the
balanced tree prove that there is no additional structural freedom.
This gives precisely $\widetilde H_m$, not an unspecified larger
group.

Every downset exponent lies under a weight-one envelope exponent,
so $\sum_jw_j\alpha_j$ is either zero or one.
All vertex representations used here therefore have weights in
$\{-1,0,1\}$.  There are only $O(m+h)$ extra line occurrences and
bounded-dimensional operations.  The squared-port budget stays
$O(1+m+h^2)$.  Apply
Lemma~\ref{lem:equivariant-diagram} and
Proposition~\ref{prop:quadratic-port-transfer}.
All structural coefficients remain fixed small integers or the
same bounded-degree factorial fractions.  This proves the claims.
\end{proof}

\begin{lemma}[Equivariant circuit suspension]
\label{lem:weighted-circuit}
Let
\[
 f(x,z)=\sum_{j=1}^r z_j f_j(x),\qquad f_j(0)=0.
\]
Given a joint circuit of size $t$ for the $f_j$, the circuit suspension
can be performed with weights zero on $x$, one on $z$, and weights
zero or one on every gate and multiplier variable.  After any
number $s$ of padded gates, its exact polynomial change of coordinates
identifies the weighted suspension with
\begin{equation}\label{eq:weighted-suspension}
 H=\left\{\sum_{j=1}^r z_jf_j(x)+
                   \sum_{i=1}^{s+1}a_ib_i=0\right\},
\end{equation}
where each pair has one coordinate of weight zero and one of
weight one.  The zero point is fixed.  The intermediate nonzero
cubic has $O(n+r+s)$ variables, $O(s+1)$ monomials and is
homogeneous of weight one.  It has the equivariant sparse transfer
of Lemma~\ref{lem:weighted-taylor}.
\end{lemma}
\begin{proof}
Use weight-zero circuits for the $f_j$, multiply their outputs by
the corresponding weight-one variables $z_j$, and add those
weight-one outputs.  All gates are homogeneous of weight
$d_i\in\{0,1\}$; additions only join outputs of the same weight.
Copy gates appended to the final output have weight one.
For the gate equations $y_i-q_i(x,z,y_{<i})$, give the Lagrange
multiplier $\mu_i$ weight $1-d_i$.  The gate potential
\[
 F_0=y_s+\sum_i\mu_i(y_i-q_i)
\]
is homogeneous of weight one and has ordinary degree at most three.
Its unique critical gate and multiplier values over $(x,z)=0$
are fixed by the torus: weight-one gate values are zero, and
weight-one critical multipliers are zero, since the defining
critical-point recursion is equivariant and has a unique solution.
Translating by this fixed critical point preserves the torus
weights and gives the nonzero centred cubic in $\mathfrak m^2$.

The triangular variables $w_i=y_i-q_i$ have weight $d_i$.
The telescoping polynomial identity used in the circuit proof is
\[
 y_s=f(x,z)+\sum_i w_iG_i(x,z,w),
\]
where each $G_i$ may be chosen homogeneous of weight $1-d_i$:
decompose the identity into its weight-one part, or perform its
successive divisions by the homogeneous variables $w_i$.
Consequently $v_i=\mu_i+G_i$ has weight $1-d_i$, and
\[
 F_0=f(x,z)+\sum_iw_iv_i
\]
is an equivariant polynomial coordinate identity.
The critical point maps to $w=v=0$.
In the sparse orbit equation $tu=F$, assign weights zero and one
to $t,u$ and change one sign to obtain the last hyperbolic pair
in~\eqref{eq:weighted-suspension}.
The size and nonzeroness statements are the exact gate construction
of Lemma~\ref{lem:stabilization}.
An empty equation list, or an identically zero potential, is
handled by a zero output followed by copy gates, so that the centred gate potential remains nonzero.
\end{proof}

\begin{theorem}[Full scheme universality in torus-fixed singular schemes]
\label{thm:fixed-universality}
Let $(Y,y)$ be any pointed complex affine scheme of finite type,
with its full possibly nonreduced structure, and fix integers
$k,q\geq0$.  There exist concise symmetric cubics $P,Q$ in $N$
variables and a diagonal one-parameter subgroup
$\rho:\mathbb G_m\to\GL_N$ whose weights belong to
$\{-4,-3,\ldots,4\}$, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Both $P$ and $Q$ are fixed by $\rho$, both have ordinary and
Waring border rank exactly $N$, and both have an invertible contraction.
Also $Q\in X:=\overline{\GL_N\cdot P}$.
\item Near $Q$, the orbit closure $X$ is a normal factorial terminal
hypersurface of multiplicity two with $k$-rational singularities.
Its local regular locus is $q$-connected.
\item The fixed germ $(X^\rho,Q)$ is smooth, and there are common
smooth comparisons of schemes
\begin{equation}\label{eq:fixed-universality}
 \bigl(\mathfrak S(X)^\rho,Q\bigr)\sim_{\mathrm{sm}}(Y,y).
\end{equation}
All nilpotents and embedded scheme structure are retained in this
comparison.  Here $\mathfrak S(X)$ is the intrinsic Jacobian singular
scheme of the hypersurface germ, and the fixed scheme is its
scheme-theoretic intersection with $X^\rho$.
\end{enumerate}
For a presentation of $(Y,y)$ by $r$ equations in $n$ variables
vanishing at the origin, given by a joint circuit of $t$ gates,
one may take
\[
 N=O\bigl((n+r+t+k+q+1)^4\bigr).
\]
The construction has polynomial arithmetic cost.  For rational
input circuits all of whose gates vanish at the origin, $P,Q$ and
the displayed diagonal action are rational and are computable in
polynomial binary time, charging $k,q$ by their values.
Every rational affine scheme with a rational marked point has
such a vanishing-gate presentation using its explicit monomial
coefficient lists.
\end{theorem}
\begin{proof}
Translate $y$ to the origin and choose equations $f_j(0)=0$ defining
the scheme, without taking a radical.  Use the linear multiplier
potential of Lemma~\ref{lem:weighted-circuit}, and pad to
\[
 s\geq\max\{2,k+1,\lceil(q+1)/2\rceil\},
 \qquad s=O(t+r+k+q+1).
\]
The weighted sparse and symmetric transfers give the cubics and
the pointed equivariant common smooth comparisons
\[
 (X,Q)\sim_{\mathrm{sm},\rho}(H,0),
\]
where $H$ is~\eqref{eq:weighted-suspension} and its torus acts
with weight zero on $x$ and on one coordinate of each pair, and
with weight one on $z$ and on the other coordinate of each pair.
The usual quadratic-rank and minimal-exponent proofs in
Theorem~\ref{thm:jacobian-transfer} give all enclosing
singularity promises.  The quadratic rank is at least
$2(s+1)\geq6$; any additional Hessian rank of the linear multiplier
potential causes no difficulty.  The highly connected regular
locus follows from Theorem~\ref{thm:suspension-connectivity}
and invariance under common smooth comparisons.

Lemma~\ref{lem:scheme-pullback} is intrinsic and hence equivariant,
so these comparisons restrict to the full Jacobian singular schemes.
Its exact ideal on $H$, after eliminating every hyperbolic variable,
is
\[
 \left(f_1,\ldots,f_r,
        \sum_jz_j\frac{\partial f_j}{\partial x_1},\ldots,
        \sum_jz_j\frac{\partial f_j}{\partial x_n}\right).
\]
The potential itself is redundant in this ideal.
Taking fixed schemes sets all $z_j$ equal to zero and therefore gives
the \emph{exact} equality
\[
 \mathfrak S(H)^T\simeq
 \Spec\frac{\mathbb C[x_1,\ldots,x_n]}{(f_1,\ldots,f_r)}=Y.
\]
Lemma~\ref{lem:fixed-smooth} now proves
\eqref{eq:fixed-universality}, including nilpotents.
Likewise $H^T$ is affine space: setting the weight-one variables
to zero makes its defining equation identically zero.
Applying the same lemma to the enclosing comparisons shows that
$(X^\rho,Q)$ is smooth.  Fixed schemes of equivariant closed
subschemes are their scheme-theoretic intersections with the fixed
scheme of the ambient space, proving the final description in (iii).

The weighted circuit uses $O(t+r+1)$ initial gates.  Its sparse
cubic has $O(n+r+s)$ variables and $O(s+1)$ monomials.  Its squared
port budget is $O(1+n+r+s^2)$, giving the asserted fourth-power
bound.  The rational coefficient and vanishing-gate centring
arguments are unchanged; the added structural maps have fixed
integer coefficients.  Diagonalizing the already split character
representations uses the explicit weight bases in the proof, not
algebraic-number computations.  With explicit polynomials having
zero constant term, build each nonconstant monomial from the input
variables and use scalar multiplication and addition, so every
gate vanishes at zero.  This proves the last assertion and all
complexity qualifications.
\end{proof}

\begin{corollary}[A fixed finite group, or nine rational eigenvalues]
\label{cor:fixed-thirteen}
In Theorem~\ref{thm:fixed-universality}, the fixed schemes
$X^\rho$ and $\mathfrak S(X)^\rho$ can equivalently be defined
using the fixed finite subgroup $\mu_{13}\subset\mathbb G_m$.
Over $\mathbb C$ this is the fixed scheme of the single linear
automorphism $\rho(\zeta_{13})$ of order thirteen.
They can also be defined as the fixed schemes of the rational
diagonal matrix $\rho(2)$, whose eigenvalues are chosen from the
fixed set
\[
 \{2^{-4},2^{-3},\ldots,2^4\}.
\]
Thus full scheme universality does not require growing torus rank,
unbounded character weights, or an unbounded order of a finite group.
\end{corollary}
\begin{proof}
The ambient cubic space $\Sym^3(\mathbb C^N)^*$ has character
weights between $-12$ and $12$.  In this interval only the weight
zero restricts trivially to $\mu_{13}$, and only weight zero has
eigenvalue one under $\rho(2)$.  The three ambient fixed schemes
are therefore the same linear subspace.  For any invariant closed
subscheme, its fixed scheme is its scheme-theoretic intersection
with that fixed subspace.  Apply this to $X$ and its intrinsic
Jacobian singular scheme near $Q$.  The construction includes a
weight-one character line and its faithful induced action on the
terminal algebra, so the finite automorphism can be taken to have
order exactly thirteen.
\end{proof}

\begin{remark}[Exact scope and the classical input]
The dual obstruction cone and its fibre-scaling fixed zero section
are classical; in the present affine presentation they are exactly
the cone of Jiang--Thomas
\cite[Section~2, equation~(2.7) and Proposition~2.8]{JiangThomas}.
The new assertion is its equivariant
transfer into an \emph{individual} minimal-border-rank cubic orbit
closure, with a bounded-weight one-parameter subgroup, a smooth
fixed enclosing germ, quartic size and the simultaneous terminal,
higher-rationality and connectivity promises.
The torus is additional specified structure.  The theorem does not
replace the reduced qualifier in the unmarked universality theorem,
does not claim that every scheme is itself a zero-fibre Jacobian
scheme, and does not identify $Y$ with the enclosing orbit germ.
The cone depends on the chosen presentation or obstruction theory;
no derived equivalence or preservation of a virtual fundamental
class is asserted.  All conclusions are local near the designated
fixed point $Q$.
\end{remark}

\section{An involution suffices, and an unmarked obstruction}
\label{sec:involution}

The order-thirteen statement distinguished the torus-fixed subspace from
every other weight space in the entire cubic representation.  That
distinction is stronger than the realization needs.  On the actual
source hypersurface, all nonzero variable weights are one.  Restricting
the pointed equivariant comparisons to the subgroup of order two
therefore preserves the desired singularity type, even though it may
enlarge the fixed subspace of the final ambient representation.

\begin{lemma}[Fixed schemes under an involution]
\label{lem:involution-smooth}
Let $U\to V$ be an equivariant morphism of finite-type complex schemes
with involutions, smooth at a fixed point $u$ mapping to a fixed point
$v$.  Then $U^\sigma\to V^\sigma$ is smooth at $u$, including when
the schemes are nonreduced.
Here fixed schemes are equalizers: on an affine chart their ideal
is generated by $a-\sigma(a)$, equivalently by the anti-invariant
elements.  They are not invariant-ring quotients.
\end{lemma}
\begin{proof}
Base change to $V^\sigma$ and shrink to the invariant smooth locus
around $u$.  We have a smooth morphism over a base on which the
involution acts trivially.  In a square-zero infinitesimal lifting
problem, the set of lifts is a nonempty torsor under the module of
relative derivations.  If $\ell$ is one lift, its affine midpoint
with $\sigma\ell$ is a fixed lift, since $2$ is invertible.
Thus the fixed morphism is formally smooth; finite presentation
implies smoothness.  This is also
\cite[Expos\'e~XII, Corollary~9.8, case~(3)]{R12GSGA3Fixed},
applied over the possibly nonreduced fixed base.
\end{proof}

\begin{theorem}[Full scheme universality with one rational involution]
\label{thm:involution-universality}
Let $(Y,y)$ be any complex affine scheme germ of finite type, with
its full scheme structure, and fix integers $k,q\geq0$.  There are
concise symmetric cubics $P,Q$ in $N$ variables and a diagonal
involution
\[
 \sigma=\operatorname{diag}(I_a,-I_b),\qquad a,b\geq1,
 \qquad a+b=N,
\]
such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\sigma P=P$, $\sigma Q=Q$, and
      $Q\in X=\overline{\GL_N\cdot P}$; both cubics have an
      invertible contraction and ordinary and Waring border rank $N$;
\item near $Q$, $X$ is a normal factorial terminal hypersurface of
      multiplicity two with $k$-rational singularities, and its local
      regular locus is $q$-connected;
\item $(X^\sigma,Q)$ is smooth, and
\begin{equation}\label{eq:involution-realization}
 \bigl(\mathfrak S(X)^\sigma,Q\bigr)
       \sim_{\mathrm{sm}}(Y,y)
\end{equation}
      as schemes, retaining nilpotents and embedded structure.
\end{enumerate}
For $r$ equations in $n$ variables, given by a joint circuit of $t$
gates and vanishing at the marked origin, the bound remains
\[
 N=O\bigl((n+r+t+k+q+1)^4\bigr).
\]
The arithmetic construction is polynomial.  Under the vanishing-gate
hypothesis of Theorem~\ref{thm:fixed-universality}, rational
input gives rational $P,Q$ in polynomial binary time, charging $k,q$
by their values.  The matrix $\sigma$ is integral and uses only the
two entries $1,-1$.
\end{theorem}
\begin{proof}
Use the cubics and pointed torus-equivariant common smooth comparisons
constructed in the proof of Theorem~\ref{thm:fixed-universality}.
Their source model is
\[
 H=\left\{\sum_{j=1}^r z_jf_j(x)+\sum_{i=1}^{m}a_ib_i=0\right\},
\]
where $x,a$ have weight zero and $z,b$ have weight one.
Restrict every action and every comparison to $\mu_2$, and put
$\sigma=\rho(-1)$ on the final vector space.
At the source, taking the scheme-theoretic fixed locus kills exactly
$z,b$, so $H^{\mu_2}=\mathbb A^{n+m}$.
The Jacobian ideal additionally kills $a$ and imposes $f_j(x)=0$.
Consequently
\[
 \mathfrak S(H)^{\mu_2}=Y
\]
scheme-theoretically, without taking a radical.
Lemma~\ref{lem:scheme-pullback} restricts the equivariant
comparisons to their Jacobian schemes, and
Lemma~\ref{lem:involution-smooth} restricts them to their
fixed schemes.  This proves~\eqref{eq:involution-realization}
and the smoothness of $(X^\sigma,Q)$.

All assertions about $X,P,Q$ and their size are unchanged, since
the construction of these objects has not changed.  In the explicit
weight basis the diagonal entries of $\rho(-1)$ are $\pm1$.
The terminal algebra contains its invariant unit and the weight-one
character line supplied by the weighted diagram; thus both signs
occur and the involution has order exactly two.
No equality between the torus-fixed and involution-fixed subspaces
of the final cubic representation is needed or asserted.
\end{proof}

\begin{corollary}[Murphy's law over $\mathbb C$ and algebraizable formal rings]
\label{cor:murphy-involution}
For each fixed $k,q$, the class of pointed schemes
$(\mathfrak S(X)^\sigma,Q)$ in
Theorem~\ref{thm:involution-universality} contains every
singularity type of finite type over $\mathbb C$, where singularity
types are taken up to chains of pointed smooth morphisms.
Consequently, for every completion $A=\widehat{\OO}_{Y,y}$ of an
affine complex scheme germ, one obtains a ring
$B=\widehat{\OO}_{\mathfrak S(X)^\sigma,Q}$ and integers $c,d\geq0$
with
\[
 A[[s_1,\ldots,s_c]]\simeq B[[t_1,\ldots,t_d]].
\]
This includes every finite-dimensional local commutative
$\mathbb C$-algebra.  On local Artinian test algebras the corresponding
functors of pointed formal maps are isomorphic after adjoining
these formally smooth parameters.
\end{corollary}
\begin{proof}
Apply the theorem to a finite-type presentation of $A$.
Completing a pointed smooth morphism over $\mathbb C$ adjoins formal
power-series variables.  A finite chain of such stable isomorphisms
combines into the displayed one by adjoining the variables on both
sides at each step.  Continuous local maps from $A[[s_1,\ldots,s_c]]$
to an Artinian local algebra $D$ are a continuous local map from $A$
together with $c$ arbitrary elements of the maximal ideal of $D$.
This proves the functorial assertion.
\end{proof}

The terminology follows Vakil's definition of singularity type
\cite[\S1]{Vakil}, but the base-field qualification is
essential: the corollary is a Murphy's-law statement over
$\mathbb C$, not Vakil's stronger assertion over $\mathbb Z$.
It concerns algebraizable complete local rings, and does not
identify arbitrary abstract derived obstruction theories or
nonalgebraizable formal germs.

\begin{proposition}[Square-zero fat points are excluded without the symmetry]
\label{prop:unmarked-obstruction}
For every $r\geq2$, the scheme germ
\[
 A_r=\Spec\frac{\mathbb C[x_1,\ldots,x_r]}
                         {(x_1,\ldots,x_r)^2}
\]
is not smoothly equivalent to the Jacobian singular scheme of
any hypersurface germ in a smooth complex ambient variety.
The same exclusion holds after arbitrary formal smooth
stabilization.  Thus the unmarked Jacobian schemes of
hypersurfaces do not satisfy Murphy's law over $\mathbb C$,
whereas the involution-fixed Jacobian schemes in
Theorem~\ref{thm:involution-universality} do.
\end{proposition}
\begin{proof}
A common smooth comparison gives a stable isomorphism of completed
local rings.  Adding dummy variables to a function adds the same
formal variables to its zero-fibre Jacobian ring.  It therefore
suffices to rule out an isomorphism
\begin{equation}\label{eq:forbidden-tjurina}
 \frac{\mathbb C[[v_1,\ldots,v_e]]}{(f,\partial_1f,\ldots,\partial_ef)}
 \simeq
 \frac{\mathbb C[[x_1,\ldots,x_r,u_1,\ldots,u_d]]}{(x)^2}
\end{equation}
for any $d\geq0$ and any critical zero-valued formal function $f$.

First reduce the left side to a minimal ambient presentation.
Choose linear coordinates $(v,w)$ so that the $v$-Hessian block is
nonsingular and has rank equal to the full Hessian rank.
The formal implicit-function theorem solves $\partial_v f=0$
uniquely as $v=\phi(w)$.  In the quotient by these equations,
the remaining function and derivatives become
\[
 g(w)=f(\phi(w),w),\qquad
 \partial_wg=(\partial_wf)(\phi(w),w).
\]
The chain rule proves the second equality because
$\partial_vf(\phi(w),w)=0$.  The Hessian of $g$ is the Schur
complement of the chosen block and is zero, by its maximal rank.
Thus $g\in(w)^3$, and $(g,\partial g)\subset(w)^2$.
This is a minimal formal power-series presentation of the left ring.

The presentation on the right of~\eqref{eq:forbidden-tjurina}
is also minimal.  Their number of ambient variables is therefore
the same, namely $r+d$.  Lift an isomorphism of the quotient rings
by choosing power-series representatives of the images of the
ambient variables.  The resulting substitution has invertible
linear part because it induces an isomorphism of cotangent spaces;
hence it is a formal automorphism.  It takes the two defining
ideals to one another.  The formal chain rule, whose Jacobian
matrix is invertible, takes a zero-fibre Jacobian ideal to the
zero-fibre Jacobian ideal of the substituted function.
We are consequently reduced to a formal function $h(x,u)$ satisfying
\[
 (h,\partial_xh,\partial_uh)=(x)^2.
\]
Write $R=\mathbb C[[u]]$ and $I=(x)$ in $R[[x]]$.
Since $h\in I^2$ and every $x$-derivative lies in $I^2$, its
homogeneous transverse quadratic part is zero in characteristic
zero.  Hence $h\in I^3$.  Both $h$ and all $u$-derivatives then
vanish in $I^2/I^3$.  The entire free $R$-module
\[
 I^2/I^3\simeq R^{\binom{r+1}{2}}
\]
would have to be generated by the images of the $r$ derivatives
$\partial_{x_i}h$.  Tensoring with the residue field of $R$
makes this impossible when $\binom{r+1}{2}>r$.
This proves the stable obstruction, and therefore the assertion
for smooth equivalence as well.
\end{proof}

The planar triple point $r=2$ is already excluded by Aluffi
\cite[Example~3.7]{R13GAluffiSingular}, using cotangent-module Tor
constraints.  The argument above supplies an elementary uniform
proof for every $r\ge2$ and every smooth stabilization.

\par\Needspace{8\baselineskip}
\begin{question}[How many negative directions?]\label{q:involution}
Can the negative eigenspace of the involution on the original
$N$-dimensional vector space in
Theorem~\ref{thm:involution-universality} have dimension bounded
independently of the input germ, even for $k=q=0$? Does a single
reflection suffice? The planar obstruction above concerns the
whole Jacobian scheme. A bound here would quantify how little
symmetry is needed to recover arbitrary scheme structure on
taking fixed points.
\end{question}

\section{Universality in the square of the nilradical}
\label{sec:nilpotent-layer}

Full Jacobian schemes can retain arbitrary reduced singularity types
even when their own reductions are smooth.  The information can be
confined to the square of a nilradical whose cube is zero.  The
subscheme that records it is intrinsic, so this construction requires
no chosen symmetry or zero section.

If $S$ is a finite-type scheme with nilradical $\mathcal N$ and
$\mathcal N^3=0$, then $\mathcal N^2$ is naturally an
$\OO_{S_{\mathrm{red}}}$-module.  Define its scheme-theoretic support by
\begin{equation}\label{eq:intrinsic-layer}
 E_2(S):=
 V\!\left(\operatorname{Ann}_{\OO_{S_{\mathrm{red}}}}
                                  (\mathcal N^2)\right)
 \ \subset S_{\mathrm{red}}.
\end{equation}
The annihilator, rather than a radical or a Fitting ideal, specifies
the full scheme structure in this definition.

\begin{lemma}[The exact cubic nilpotent extension]
\label{lem:nilpotent-algebra}
Let $R=\mathbb C[x_1,\ldots,x_n]$, let $g\ne0$ belong to
$(x)^2$, and put $J_g=(g,\partial_1g,\ldots,\partial_ng)$.
For the polynomial
\[
 f(u,x)=u^2(u+g(x)),
\]
its zero-fibre Jacobian ring is exactly
\begin{equation}\label{eq:nilpotent-ring}
 B_g=\frac{R[u]}
 {\bigl(3u^2+2gu,\ ug^2,\ ug\partial_1g,\ldots,ug\partial_ng\bigr)}.
\end{equation}
It has the $R$-module decomposition
\begin{equation}\label{eq:nilpotent-module}
 B_g\simeq R\oplus\bigl(R/(gJ_g)\bigr)u,
 \qquad u^2=-\tfrac23gu.
\end{equation}
Its reduction is $R$, its nilradical $N=(u)$ satisfies
$N^3=0$, and multiplication by $gu$ gives an isomorphism
\begin{equation}\label{eq:square-layer}
 R/J_g\xrightarrow{\ \sim\ }N^2,\qquad
 \overline a\longmapsto agu.
\end{equation}
In particular $E_2(\Spec B_g)=\mathcal T(g)$ exactly, including
its nonreduced structure.
\end{lemma}
\begin{proof}
The original ideal is
$(f,3u^2+2ug,u^2\partial_1g,\ldots,u^2\partial_ng)$.
The identity $3f-u\partial_uf=u^2g$ and then
$u\partial_uf-2u^2g=3u^3$ show that $u^2g$ and $u^3$ belong
to this ideal.  Modulo $3u^2+2gu$, the other relations are
equivalent, by multiplication by nonzero rational constants, to
$ug^2$ and $ug\partial_i g$.  This proves
\eqref{eq:nilpotent-ring} in both directions.

First divide by the monic quadratic $u^2+\tfrac23gu$.
Every element has a unique form $a+bu$ with $a,b\in R$.
The ideal subsequently generated by $gJ_g u$ has no constant
part, and is closed under multiplication by $u$, since
$u^2=-\tfrac23gu$.  Its coefficient submodule is precisely
$gJ_g$.  This proves~\eqref{eq:nilpotent-module}.
It follows that $u^3=\tfrac49g^2u=0$.
Since $B_g/(u)=R$ is reduced, $(u)$ is the full nilradical.
Its square is generated by $gu$.  The kernel of $R\to N^2$ is
$(gJ_g:g)=J_g$, using that $g$ is a nonzerodivisor in $R$.
This proves~\eqref{eq:square-layer} and the support-scheme
identity.  Because $g(0)=dg(0)=0$, this square is nonzero at
the marked point.
\end{proof}

\begin{lemma}[The layer commutes with smooth comparisons]
\label{lem:layer-smooth}
Let $U\to S$ be a smooth morphism of finite-type complex schemes.
Its nilradical is $\mathcal N_U=\mathcal N_S\OO_U$, its reduction
is $U\times_S S_{\mathrm{red}}$, and
$\mathcal N_U^3=0$ if $\mathcal N_S^3=0$.
In this case
\[
 E_2(U)=U_{\mathrm{red}}\times_{S_{\mathrm{red}}}E_2(S).
\]
The induced map is smooth.  The condition $\mathcal N^3=0$
also descends at a faithfully flat pointed smooth comparison.
Consequently $E_2$ transfers through every chain of common smooth
comparisons for which this condition holds at one end.
\end{lemma}
\begin{proof}
The pullback of the nilpotent ideal $\mathcal N_S$ is nilpotent,
and its quotient is smooth over the reduced scheme
$S_{\mathrm{red}}$, hence reduced.  This proves the first two
identities.  Flatness identifies powers and their pulled-back
modules.  In particular, when the cube vanishes,
\[
 \mathcal N_U^2
  =\mathcal N_S^2\otimes_{\OO_{S_{\mathrm{red}}}}
                                      \OO_{U_{\mathrm{red}}}.
\]
Annihilators of finite modules commute with flat base change here.
Indeed, if $m_1,\ldots,m_e$ generate a finite module $M$ over
a ring $A$, its annihilator is the kernel of
$A\to M^e$, $a\mapsto(am_1,\ldots,am_e)$.
Flat base change preserves this kernel and the generating tuple.
Applying this observation proves the displayed equality of schemes.
The restricted morphism is smooth by base change.
Finally a finitely generated module vanishes if its faithfully flat
pullback vanishes, giving descent of $\mathcal N^3=0$.
Apply these statements to each arrow in a common comparison.
\end{proof}

\begin{theorem}[Jacobian universality in the square of a nilradical]
\label{thm:nilpotent-transfer}
Let $g\in\mathbb C[x_1,\ldots,x_n]$ be nonzero with
$g(0)=dg(0)=0$, computed by a division-free circuit of $t$ gates.
Fix $k,q\geq0$.  There are concise cubics $P,Q$ with ordinary
and Waring border rank $N$ and invertible contractions, with
$Q\in X=\overline{\GL_N\cdot P}$, such that the following hold
near $Q$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $X$ is a normal factorial terminal hypersurface of multiplicity
      two with $k$-rational singularities and a $q$-connected local
      regular locus.
\item For $S=\mathfrak S(X)$, the reduction $S_{\mathrm{red}}$
      is smooth, its nilradical $\mathcal N$ satisfies
      $\mathcal N^3=0$, and
\begin{equation}\label{eq:layer-transfer}
 (E_2(S),Q)\sim_{\mathrm{sm}}(\mathcal T(g),0)
\end{equation}
      as full schemes.  Moreover $\mathcal N^2$ is locally an
      invertible $\OO_{E_2(S)}$-module.
\end{enumerate}
One may take
\[
 N=O\bigl((n+t+k+q+1)^4\bigr)
\]
with polynomial arithmetic cost.  Rational circuits all of whose
gates vanish at zero give rational cubics in polynomial binary time,
charging $k,q$ by their values.
\end{theorem}
\begin{proof}
The polynomial $f=u^2(u+g)$ has a circuit of $t+O(1)$ gates,
all vanishing at zero if the input gates do.  Apply
Corollary~\ref{cor:connected-jacobian-transfer} to $f$.
It supplies the enclosing and rank promises and common smooth
comparisons of $S$ with $\Spec B_g$.
The latter has smooth reduction and nilpotent cube zero by
Lemma~\ref{lem:nilpotent-algebra}.  Both properties ascend
and descend along pointed smooth comparisons, after shrinking.
Lemma~\ref{lem:layer-smooth} transfers its exact support
scheme $\mathcal T(g)$ and proves~\eqref{eq:layer-transfer}.
The same lemma transfers the module $N^2\simeq\OO_{\mathcal T(g)}$.
Local freeness of rank one descends under a faithfully flat smooth
cover, giving the asserted invertible module.
The size and coefficient bounds follow from the $O(1)$ added
gates and the quartic transfer bound.
\end{proof}

\begin{corollary}[Universal reduced layers with smooth singular support]
\label{cor:universal-layer}
For each $k,q\geq0$, every reduced complex affine scheme germ
$(Y,y)$ occurs as
\[
 (E_2(\mathfrak S(X))_{\mathrm{red}},Q)
       \sim_{\mathrm{sm}}(Y,y)
\]
for an individual cubic orbit closure with all the promises of
Theorem~\ref{thm:nilpotent-transfer}.
In particular its reduced singular locus is smooth, while its
canonical second nilpotent layer can have arbitrary reduced
singularity type.  For $r$ equations in $n$ variables given by a
joint circuit of $t$ gates, the size is
$N=O((n+r+t+k+q+1)^4)$, with the same rational binary qualification.
\end{corollary}
\begin{proof}
Write $Y=V(f_1,\ldots,f_r)$ with $f_j(0)=0$, and use the
squared multiplier polynomial
$g=\sum_j z_jf_j^2$ of Lemma~\ref{lem:potential}.
If necessary add a dummy variable $w$ and the equation $w=0$
to this presentation; then $g\ne0$ even when the original
equation list is empty or identically zero.
Its zero-fibre Jacobian reduction is exactly
$Y\times\mathbb A^r$, with the harmless added dummy multiplier
if used.  Its circuit size is $O(t+r+1)$, and every gate still
vanishes at zero.  Apply the theorem and reduce the resulting
smooth comparisons.
\end{proof}

\begin{corollary}[Arbitrary groups and undecidability with smooth singular support]
\label{cor:layer-topology}
For every finitely presented group $G$ and fixed $k,q\geq0$, one
can choose rational $P,Q$ as in
Theorem~\ref{thm:nilpotent-transfer} so that
$E=E_2(\mathfrak S(X))_{\mathrm{red}}$ is normal, has a smooth
singular stratum of codimension three, and
\[
 \pi_1^{\mathrm{reg}}(E,Q)\simeq G.
\]
The reduced singular locus of $X$ itself remains smooth, and the
regular locus of $X$ remains $q$-connected.

For fixed $k,q$, no algorithm, on the resulting rational cubic
inputs with their designated points, decides whether this local
regular locus of $E$ is simply connected, or whether it has a
nontrivial connected finite covering.  There is also one fixed
such orbit germ and one fixed finite simplicial model for which
null-homotopy of input edge loops is undecidable.
Computing the Hilbert--Samuel multiplicity
$e(\OO_{E,Q})$ is \textup{\#P}-hard for the polynomial-size
Boolean-formula family of Theorem~\ref{thm:counting}.
This last family retains the smooth-support and enclosing promises;
it is a separate family and is not asserted to have normal $E$.
\end{corollary}
\begin{proof}
Use the same normal three-dimensional isolated source germs and
computable realization of finite group presentations as in
Theorems~\ref{thm:groups} and~\ref{thm:undecidable},
but apply Corollary~\ref{cor:universal-layer} to them.
Its reduced $E$ has the same pointed smooth type as the source.
Normality, the smooth singular stratum and its codimension pass
through these comparisons, as does the stable local regular
homotopy type by Lemma~\ref{lem:regular-topology}.
The original terminating group-to-geometry construction followed
by the present explicit transformation is still total computable;
no polynomial bound in group-presentation length is asserted.
The same group-theoretic undecidability reductions and the fixed
word-problem example in Corollary~\ref{cor:fixed-orbit} apply.
The invariant $E_2$ is specified intrinsically by
\eqref{eq:intrinsic-layer}, so the reduction does not
require additional marked subvarieties as oracle inputs.

For the counting statement, use the same rational union-of-lines
source as in Theorem~\ref{thm:counting}.  The extra polynomial
$u^2(u+g)$ adds only a bounded number of gates.
The final reduced layer is smoothly equivalent to that source,
so its multiplicity is the same, namely the satisfying-assignment
count plus one.  The rational binary bound is unchanged up to
the displayed quartic polynomial.  This proves the stated
oracle hardness under the new smooth-support promise.
\end{proof}

\begin{proposition}[Embedded components of arbitrarily high codimension]
\label{prop:aluffi-embedded}
For every $r\geq2$ there is a hypersurface with smooth reduced
singular locus whose full Jacobian singular scheme has an embedded
associated component of codimension $r$ in that reduced locus.
One may require the hypersurface germ to be normal, factorial,
terminal, of multiplicity two and $k$-rational, with a
$q$-connected local regular locus, and realize it in an individual
minimal-border-rank cubic orbit closure as above.
\end{proposition}
\begin{proof}
Take $R=\mathbb C[z_1,\ldots,z_r]$, $g=q_r=\sum_i z_i^2$,
and $f=u^2(u+q_r)$.  Since $J_g=(z_1,\ldots,z_r)=\mathfrak m$,
Lemma~\ref{lem:nilpotent-algebra} gives
\[
 B_g=\frac{R[u]}{(3u^2+2q_ru,\ uq_rz_1,\ldots,uq_rz_r)},
 \qquad B_g\simeq R\oplus(R/(q_r\mathfrak m))u.
\]
The reduction is the smooth $r$-dimensional affine space.
The element $q_ru$ is nonzero and has annihilator
$(z_1,\ldots,z_r,u)$ in $B_g$.
Thus the origin is an embedded associated point, of codimension
$r$ in the reduced support.  In particular $N^2\simeq\mathbb C$
and $N^3=0$.
The same ring may also have embedded components of codimension one.

Adding sufficiently many hyperbolic pairs and applying the exact
Jacobian transfer gives the stated hypersurface and orbit promises.
Smooth pullback preserves the smooth support of $N^2$ and its
codimension $r$ in the reduction.  The transferred $N^2$ is invertible on this
stratum.  A local generator has its defining prime ideal as
annihilator in the full singular scheme, so it is an embedded
associated component there as well.  All displayed polynomials
have rational coefficients, and the size is
$N=O((r+k+q+1)^4)$.
\end{proof}

Aluffi asks after Example~3.1 whether embedded components of a
singular scheme of a hypersurface must have codimension one
\cite[\S3, Example~3.1]{R13GAluffiSingular}.
Proposition~\ref{prop:aluffi-embedded} answers this question
negatively for every codimension $r\ge2$, even with smooth reduced
singular locus.

\section{Flat families of cubic orbit closures}
\label{geo:sec:families}

A symmetric cubic on an $M$-dimensional vector space is \emph{concise}
if it uses all $M$ variables. Its ordinary tensor border rank and its
Waring border rank are then at least $M$. A contraction is invertible
if contraction by some vector gives a nondegenerate symmetric bilinear
form. Throughout this section, an orbit closure has its reduced
scheme structure.

The construction below retains a function together with all its
parameters. This is the input needed for deformation theory,
Gauss--Manin connections and the arithmetic applications. The number
of cubic variables is fixed throughout each finite family.

\begin{theorem}[Relative hypersurface realization]
\label{geo:thm:relative-host}
Let $K$ be a field of characteristic zero, let $(B,0)$ be a smooth
pointed affine $K$-germ, and let $f(b,x)$ be an algebraic function on
$B\times\mathbb A^n$ such that
\[
 f(0,0)=0,\qquad d_xf(0,0)=0.
\]
Fix $k\geq0$. There are a fixed $M$, a regular family of concise
symmetric cubics $P_b$ in $M$ variables, and a $K$-rational cubic $Q$
with $Q\in\overline{\mathrm{GL}_M P_0}$, satisfying the following
properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every geometric specialization of $P_b$, and $Q$, has an
invertible contraction and has ordinary and Waring border rank $M$.
\item Near $(0,Q)$ the reduced family
\[
 \mathcal X=\overline{\{(b,gP_b):b\in B,\ g\in\mathrm{GL}_M\}}_{\mathrm{red}}
 \longrightarrow B
\]
is flat with geometrically reduced fibers. Its geometric fibers on
this chart are the corresponding open parts of the actual reduced
orbit closures $\overline{\mathrm{GL}_M P_b}$.
\item Put $R=\widehat{\mathcal O}_{B,0}$. For some
$m\geq\max\{3,k+2\}$ and $e\geq0$, there is an isomorphism of
complete local $R$-algebras
\begin{equation}\label{geo:eq:relative-host}
 \widehat{\mathcal O}_{\mathcal X,(0,Q)}\cong
 R[[x,a_1,c_1,\ldots,a_m,c_m,z_1,\ldots,z_e]]
 \big/\left(f(b,x)+\sum_{i=1}^m a_ic_i\right).
\end{equation}
There is a common pointed \'etale ambient comparison over $B$.
Over $\mathbb C$ the comparison is analytic. On the indicated
transversal $z=0$, a chosen defining equation is relatively right
equivalent to $f+\sum a_ic_i$.
\item Each singular fiber germ on the chart is a normal factorial
terminal hypersurface of multiplicity two. Over $\mathbb C$ it has
$k$-rational singularities.
\end{enumerate}
Constant and linear deformation directions are included. The maps
fix the base and hence retain every infinitesimal parameter order.
\end{theorem}

The first step adds one hyperbolic pair for each circuit gate.
The resulting hypersurface is an orbit closure for a solvable group.
A finite bilinear diagram records that action. The marker makes its
labelled spaces intrinsic, so a change of basis of the final cubic
recovers the original diagram. Smoothable Frobenius algebras provide
the passage to symmetric cubics of minimal border rank. The
hyperbolic pairs control the enclosing singularity while their
partial derivatives remove them from its Jacobian scheme.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=12mm and 27mm,>=Stealth,
 every node/.style={align=center,font=\small},
 box/.style={draw,rounded corners=2pt,inner sep=6pt,text width=50mm}]
\node[box] (source) {$f(b,x)+\sum a_ic_i=0$\\source orbit closure};
\node[box,right=of source] (diagram) {bilinear diagram\\labelled vector spaces};
\node[box,below=of diagram] (marked) {marked cubic\\intrinsic flags and pairings};
\node[box,left=of marked] (law) {Frobenius algebra law\\full apolar inverse system};
\node[box,below=of law] (cubic) {symmetric cubic orbit closure\\ordinary and Waring\\border rank $M$};
\node[box,right=of cubic] (slice) {chosen transversal\\$f(b,x)+\sum a_ic_i$};
\draw[<->] (source)--node[above,font=\scriptsize]{smooth covers}(diagram);
\draw[<->] (diagram)--node[right,font=\scriptsize]{smooth covers}(marked);
\draw[<->] (marked)--node[above,font=\scriptsize]{smooth covers}(law);
\draw[<->] (law)--node[left,font=\scriptsize]{smooth covers}(cubic);
\draw[->,dashed] (cubic)--node[above,font=\scriptsize]{cancellation}(slice);
\end{tikzpicture}
\caption{Every solid edge denotes a common smooth comparison of the
corresponding reduced orbit-closure germs over the fixed parameter
base. The final arrow removes the smooth factors and retains the
specified defining equation.}
\label{geo:fig:realization}
\end{figure}

\subsection{Closure matching in a parameter family}

\begin{lemma}[Smooth comparison of reduced closures]
\label{geo:lem:closure}
Let $p:C\to V$ and $q:C\to W$ be smooth maps of finite-type
$K$-schemes. Suppose constructible subsets $D\subset V$ and
$E\subset W$ satisfy $p^{-1}D=q^{-1}E$. Then, with reduced closures,
\[
 p^{-1}\overline D=q^{-1}\overline E.
\]
The restricted maps are smooth. If all schemes and maps are over a
base $B$, flatness and geometric reducedness of fibers descend along
these common smooth covers. Fiberwise density of $D$ on one side
implies fiberwise density of $E$ on the other side on a comparison
chart where both maps are surjective.
\end{lemma}
\begin{proof}
A smooth map is open, so
\[
 p^{-1}\overline D=\overline{p^{-1}D}
 =\overline{q^{-1}E}=q^{-1}\overline E
\]
as topological spaces. Smooth pullback of a reduced finite-type
scheme over a characteristic-zero field is reduced. The equality
therefore holds scheme-theoretically. Restricting a smooth morphism
by base change remains smooth. Flatness and geometric reducedness
descend faithfully flat locally. Apply the same open-map argument to
each geometric fiber to obtain the density assertion.
\end{proof}

\subsection{One circuit for an unfolding}

Choose an acyclic arithmetic circuit
\[
 y_i=q_i(b,x,y_1,\ldots,y_{i-1}),\qquad 1\leq i\leq s,
 \qquad y_s=f(b,x),
\]
whose gates have state-variable degree at most two. The coefficient
functions of $b$ are scalars. The polynomial
\begin{equation}\label{geo:eq:family-circuit}
 F_0=y_s+\sum_{i=1}^s z_i(y_i-q_i)
\end{equation}
has state-variable degree at most three. Set $w_i=y_i-q_i$ and solve
these triangular equations for $y$ in terms of $b,x,w$. The last
equation becomes
\[
 y_s=f(b,x)+\sum_iw_iA_i(b,x,w).
\]
The substitution $v_i=z_i+A_i$ gives the polynomial identity
\begin{equation}\label{geo:eq:family-right}
 F_0=f(b,x)+\sum_iw_iv_i.
\end{equation}
Both substitutions have polynomial inverses and fix every $b_i$.

Evaluate the gates at $x=0$ and determine the multiplier values by
the backward recursion in the circuit. Translation by those values
produces $F(b,X)$ with a critical zero at the central parameter and
with coefficient $1$ at each gate monomial $Z_iY_i$. Consequently
$F_b\ne0$ for every geometric $b$, including parameters at which
$f_b$ vanishes identically. Copy gates increase $s$ as needed.

The sparse Taylor construction of
Lemma~\ref{lem:sparse-orbit} gives a fixed solvable group
and the closed orbit graph
\begin{equation}\label{geo:eq:flat-graph}
 tu=F(b,X),\qquad
 c_0=u,\qquad
 c_\alpha=t^{|\alpha|-1}\partial_X^\alpha F(b,X)\quad(\alpha\ne0).
\end{equation}
The open set $t\ne0$ is one free orbit in every fiber. Since $F_b$ is
nonzero, $tu-F_b$ is irreducible: its coefficients as a polynomial
in $u$ are coprime, and it is linear over the fraction field.
The graph is therefore the reduced closure of this orbit in every
fiber. The single equation $tu-F$ is monic for a term order with
leading monomial $tu$. Monomials not divisible by $tu$ give a basis
over the coefficient ring, proving flatness of the whole graph.

The encoding in Section~\ref{sec:encoding} and the proofs of
Lemma~\ref{lem:sparse-orbit} and Theorem~\ref{thm:quartic-circuit} use
fixed structural operations, fixed marker spaces and fixed invertible
coefficient pivots. This gives the common smooth comparisons over $B$ in
Figure~\ref{geo:fig:realization}.
The proper incidence recovery of the marked spaces has a single
reduced point as its fiber, and its vertical tangent is zero.
Properness makes the incidence morphism finite near the marked
point. Its fibre algebra is the residue field, so Nakayama's lemma
makes the map of local algebras surjective there. The kernel vanishes
on the dense orbit family and hence on its reduced closure. For the homogeneous-space comparisons, the local section
and the inverse $(g,z)\mapsto(g,g^{-1}z)$ also fix $B$.
The generator, functional and frame covers are smooth over the
coefficient base. Lemma~\ref{geo:lem:closure} consequently transfers
flatness, geometric reducedness and the exact orbit-closure fibers
from \eqref{geo:eq:flat-graph} to $\mathcal X$.

The marker coefficient matrix has fixed block-triangular pivots
with constant invertible diagonal. Its distinguished coefficient
$y_0e_1^2$ is $1$. Thus one fixed monomial complement frames the
apolar quotient on the entire coefficient space, including support
drops. The final cubic is polynomial in the input coefficients.
These assertions are proved explicitly in
Lemma~\ref{lem:marker} and
Corollary~\ref{cor:polynomial}.

\subsection{Cancellation of coherent diagrams}

The passage from a smooth comparison to a transverse product can
retain modules and their maps. This strengthening is useful beyond
the orbit construction.

\begin{theorem}[Cancellation for finite coherent diagrams]
\label{geo:thm:cancellation}
Let $K$ be any field. Let $A,B$ be complete Noetherian local
$K$-algebras with residue field $K$, and let $\mathcal D_A,\mathcal D_B$
be finite diagrams of finite modules over them. If
\[
 (A,\mathcal D_A)[[t_1,\ldots,t_a]]
 \cong(B,\mathcal D_B)[[s_1,\ldots,s_b]],
 \qquad \dim A\geq\dim B,
\]
then
\[
 (A,\mathcal D_A)\cong
 (B,\mathcal D_B)[[z_1,\ldots,z_{\dim A-\dim B}]].
\]
The result holds over a fixed complete local base $R$ when the
stabilized comparison is $R$-linear. It allows nonreduced rings and
arbitrary finite modules. For finite analytic diagrams over
$\mathbb C$, the product is analytic.
\end{theorem}
\begin{proof}
We give the diagram extension of Gabber's translation argument
\cite[Theorem~7.1]{gg-BourquiSebag}.

\emph{Splitting a direction.}
Suppose $\mu:A\to A[[T]]$ is a continuous local map with
$\mu|_{T=0}=\mathrm{id}$, and every module $M_i$ has a compatible
$\mu$-semilinear map $\mu_i:M_i\to M_i[[T]]$ equal to the identity
at $T=0$. Assume these maps preserve all arrows. If
$f\in\mathfrak m_A$ has $\partial_T\mu(f)$ invertible, reduction
modulo $f$ gives
\[
 \nu:A\longrightarrow(A/f)[[T]],\qquad
 \nu(f)=Tc(T),\quad c(0)\text{ invertible},
\]
and corresponding maps $M_i\to(M_i/fM_i)[[T]]$.
Their associated-graded maps are
\[
 f^nM_i/f^{n+1}M_i\longrightarrow M_i/fM_i,
 \qquad [f^nm]\longmapsto c(0)^n[m].
\]
An inverse sends $[m]$ to $[f^n\widetilde{c(0)^{-n}m}]$.
Changing a lift changes this expression by $f^{n+1}M_i$.
The displayed map is induced by $\nu_i$, so it is well-defined
without first assuming that $f$ is regular. Completeness and
separatedness for the $f$-adic topology now give
\[
 (A,\mathcal D_A)\cong(A/f,\mathcal D_A/f)[[T]].
\]

\emph{Producing that direction.}
Write $A'=A[[t]]$, $B'=B[[s]]$, and let $\Phi$ be the stabilized
isomorphism, including its module maps. Translation $s_j\mapsto s_j+T$
fixes $B$ and preserves every arrow. Conjugate it by $\Phi$, restrict
to constant series, and evaluate $t=0$. This gives the maps $\mu,\mu_i$
above. A nonzero $s_j$ component of the image of a base cotangent
vector gives an $f$ for which $\partial_T\mu(f)$ is a unit.

\emph{Uniqueness after removing smooth variables.}
Remove formal variables from both diagrams until neither admits a
further such decomposition. If the stabilized isomorphism carried a
base cotangent vector to a vector with a nonzero added-variable
component, the preceding paragraph would remove another variable.
The same argument for $\Phi^{-1}$ shows that the base cotangent
summands agree. Hence the evaluated map
\[
 A\longrightarrow A'\xrightarrow{\Phi}B'\longrightarrow B
\]
is an isomorphism on cotangent spaces. It is surjective on every
maximal-ideal graded piece. The map in the other direction gives
the opposite dimension inequality; thus all these maps are
isomorphisms, and completeness gives $A\cong B$.
The evaluated module maps are isomorphisms modulo the maximal ideal,
hence surjective by Nakayama. Comparing their finite-dimensional
associated-graded pieces with the reverse maps proves injectivity.
They preserve all arrows. Restoring the removed formal variables
and comparing dimensions proves the statement. If the initial
comparison is $R$-linear, the translations, evaluations and all
resulting maps fix $R$.

\emph{Analytic realization.}
Choose minimal analytic presentations $A=\mathbb C\{x\}/(f)$,
$B=\mathbb C\{y\}/(g)$, module presentation matrices $P_i,Q_i$,
and matrices $F_\alpha,G_\alpha$ for the arrows. A formal diagram
isomorphism supplies invertible cover matrices satisfying
\[
\begin{aligned}
 f(\phi)&=Cg,\\
 U_iP_i(\phi)-Q_iV_i&=\sum_\ell g_\ell W_{i\ell},\\
 U_jF_\alpha(\phi)-G_\alpha U_i
   &=Q_jH_\alpha+\sum_\ell g_\ell J_{\alpha\ell}.
\end{aligned}
\]
These are finite analytic equations. Artin approximation
\cite{gg-ArtinAnalytic} gives an exact convergent solution with the
same first jet. The coordinate Jacobian and the constant determinants
of $C,U_i,V_i$ remain invertible, so the solution is an analytic
isomorphism of the whole diagram. Equations fixing a finite-type
analytic base can be included in the same system.
\end{proof}

\subsection{Completion of the relative realization proof}

The common smooth covers constructed above give, over
$R=\widehat{\mathcal O}_{B,0}$,
\[
 \widehat{\mathcal O}_{\mathcal X,(0,Q)}[[u]]
 \cong\left(R[[x,a,c]]/(f+\sum a_ic_i)\right)[[v]].
\]
Semisimple padding of the Frobenius algebra from dimension $L$ to
$M$ adds $M^2-L^2$ smooth variables to its orbit germ. The equal-factor
cubic/algebra-law comparison and
Theorem~\ref{geo:thm:cancellation} give the same padding formula
for cubic orbit germs. Choose enough padding to make the host
dimension at least the source dimension. Cancellation then gives
\eqref{geo:eq:relative-host} over $R$.

The hypersurface presentation descends from completion: the
local-complete-intersection condition descends faithfully flat
locally, independent relative Jacobian rows eliminate the redundant
ambient equations, and the remaining ideal is principal. The formal
ring isomorphism lifts to an ambient substitution with invertible
relative first derivative and an invertible multiplier. Artin's
algebraic approximation theorem \cite{ArtinApproximation},
applied with the equations fixing $b$, gives a common pointed
\'etale ambient neighborhood over $B$. Dividing the transported
hypersurface equation by its multiplier gives the preferred relative
right equivalence on the chosen transversal.

The state Hessian has rank at least $2m$. The controlled suspension
calculation in Theorem~\ref{thm:jacobian-transfer}
gives normality, factoriality, terminality and multiplicity two;
its minimal exponent gives $k$-rationality for $m\geq k+2$.
All these arguments are fiberwise on the same chart. This completes
the proof of Theorem~\ref{geo:thm:relative-host}.

\section{Intrinsic recovery of coherent families}
\label{geo:sec:coherent}

For a hypersurface family, its full relative Jacobian singular
scheme is intrinsic. The following construction uses its nilpotent
structure to recover the complete source scheme and modules.

\begin{theorem}[Coherent families in flat cubic orbit families]
\label{geo:thm:coherent-family}
Let $Y\to B$ be an affine finite-type family over a smooth pointed
characteristic-zero base, with a rational marked point, and let
$(M_i,u_\alpha)$ be a finite coherent diagram on $Y$. Put
$M=\mathcal O_Y\oplus\bigoplus_iM_i$.
For every $k\geq0$, there is a family as in
Theorem~\ref{geo:thm:relative-host} with constant marked section $Q$
whose full relative Jacobian scheme $S$ has smooth reduction $Z$
over $B$ and nilradical $\mathcal N$ with $\mathcal N^3=0$.
The intrinsic pair
\begin{equation}\label{geo:eq:intrinsic-pair}
 C=\mathcal N/\mathcal N^2,\qquad
 T=\ker(C\to C^{\vee\vee}),\qquad
 D=V_Z(\operatorname{Ann}T)
\end{equation}
satisfies, over $\widehat{\mathcal O}_{B,0}$,
\[
 (\widehat{\mathcal O}_{D,Q},\widehat T)
 \cong(\widehat{\mathcal O}_{Y,y}[[z_1,\ldots,z_e]],
                \widehat M[[z_1,\ldots,z_e]])
\]
for some $e\geq0$. A chosen relative transversal recovers $(Y,M)$
exactly. The diagram is recovered by marked summand projectors and
arrows on $T$.

On every geometric fiber in the comparison neighborhood,
recomputing \eqref{geo:eq:intrinsic-pair} gives $(Y_b,M_b)$ with
these smooth directions. The source family and its modules may be
nonflat, nonreduced and non-locally-complete-intersection.
\end{theorem}
\begin{proof}
Write $Y=\operatorname{Spec}(R_0/I)$, where
$R_0=\mathcal O(B)[x]$ is a regular domain locally at the marked
point, and choose a finite presentation
\[
 R_0^a\xrightarrow{A_0}R_0^b\longrightarrow M\longrightarrow0.
\]
Because $M$ contains $\mathcal O_Y$, its annihilator is $I$.
Over $R=R_0[u,v]$ set
\[
 A=[A_0\ \ uI_b\ \ vI_b],\qquad
 K=\begin{pmatrix}0&A\\A^T&0\end{pmatrix}.
\]
Then $\operatorname{coker}K=M\oplus\operatorname{coker}A^T$,
with $uM=vM=0$. The second summand is torsion-free. Indeed, if
$t\in\operatorname{Frac}(R)^b$ has $A^Tt$ integral, then $ut,vt$
are integral. For one coordinate put $r=ut_i$. Since $vr\in uR$
and $v$ is regular modulo $u$, one has $r\in uR$, hence $t_i\in R$.
Thus $\operatorname{im}A^T$ is saturated.

Let $d=a+3b$ and introduce $z_1,\ldots,z_d$ and one independent
state variable $c_\alpha$ for each $|\alpha|=3$. Put
\begin{equation}\label{geo:eq:coherent-potential}
 G=\tfrac12z^TKz+\sum_{|\alpha|=3}c_\alpha z^\alpha.
\end{equation}
Take derivatives in the state variables $x,u,v,z,c$, retaining
$b$ as parameters. The $c$-derivatives kill $(z)^3$. Modulo $(z)$
the Jacobian ring is the smooth ring $R_0[u,v,c]$. Modulo $(z)^2$
its only nonzero relations are $Kz$. Moreover
\[
 2G=\sum_jz_j\partial_{z_j}G-
                   \sum_{|\alpha|=3}c_\alpha\partial_{c_\alpha}G,
\]
so the equation itself belongs to the relative derivative ideal.
Hence the reduction, nilradical and conormal are exactly
\[
 Z_G=\operatorname{Spec}R_0[u,v,c],\qquad
 \mathcal N_G^3=0,\qquad
 \mathcal N_G/\mathcal N_G^2=(\operatorname{coker}K)[c].
\]
Their torsion pair is $(Y,M)\times\mathbb A^{\binom{d+2}{3}}$,
with full annihilator $(I,u,v)$.

Apply Theorem~\ref{geo:thm:relative-host} to $G$. Its zero state is
critical in every coefficient fiber, so the target $Q$ gives a
constant section. Hyperbolic partial derivatives eliminate their
own coordinates. A contact change preserves the full relative
Jacobian ideal because $(wG,d_{/B}(wG))=(G,d_{/B}G)$ for a unit $w$.
The common smooth and \'etale comparisons therefore carry the whole
Jacobian scheme. Torsion and its full annihilator commute with these
smooth extensions: the torsion-free quotient embeds in a finite
free module, and the annihilator is the kernel of scalar
multiplication on a finite list of generators. Flatness preserves
both kernels. The resulting product comparison, followed by
Theorem~\ref{geo:thm:cancellation}, proves the displayed isomorphism.
The product coordinates form a regular sequence on both the support
ring and its module, which supplies the chosen transversal.

For a geometric fiber, the specialized presentation remains
right exact and presents $M_b=\mathcal O_{Y_b}\oplus\bigoplus(M_i)_b$.
Its annihilator is the full specialized ideal $I_b$. The variables
$u,v$ remain independent, so the saturation argument applies over
the fiber's smooth coordinate domain. The cubic derivative
relations remain present. The same direct calculation therefore
recovers $(Y_b,M_b)$. The relative \'etale comparison specializes
to an \'etale comparison on each fiber.

Finally transport the projectors of $M$ and the arrows $u_\alpha$
through the exact pair isomorphism. Their images recover the finite
diagram and every identity among its arrows.
\end{proof}

\begin{corollary}[Entire coherent and deformation categories]
\label{geo:cor:coherent-categories}
After the chosen transversal, the realization identifies the source
family ring, its modules and its parameter maps. It therefore
identifies derived module categories, their coherent and perfect
subcategories, singularity quotients, derived Hom algebras and all
higher compositions. Completed derived base change retains the
whole derived fiber, including every higher Tor group.
\end{corollary}
\begin{proof}
These constructions are functorial under an isomorphism of rings
and its specified module diagram. Apply that isomorphism before
forming the completed derived tensor product.
\end{proof}

For a general derived coefficient change, this statement uses the
base change of the extracted pair. The geometric-fiber conclusion
of Theorem~\ref{geo:thm:coherent-family} is stronger because its
independent calculation recomputes the intrinsic pair in the fiber.

\section{Derived critical loci and coherent categories}
\label{sing:sec:derived}

The multiplier construction preserves the derived zero locus of a
system of equations. This makes the tensor realization available for
nonregular sections and for singularities with higher obstruction
spaces.

\begin{theorem}[Derived critical realization]
\label{sing:thm:shifted}
Let $(\mathcal Y,y)$ be a locally finitely presented quasi-smooth
derived complex scheme germ. There is a minimal-border-rank cubic
orbit germ with the properties of
Theorem~\ref{geo:thm:relative-host}, and a specified transverse
function $H$, such that
\[
 (\widehat{\operatorname{Crit}^{\mathrm{der}}(H)},\omega_H)
 \simeq(\widehat{T^*[-1]\mathcal Y},\omega_{\mathrm{can}})
\]
at the zero section. A transported fiber grading recovers
$\mathcal Y$ as the derived fixed locus. There is an equivalence
\[
 D^b_{\mathrm{coh}}(\widehat{\mathcal Y}_y)
 \simeq\operatorname{MF}^{\mathrm{gr}}_{\mathrm{fib}}(H)
\]
that preserves all closed conical singular-support subcategories
and their differential graded quotients.

Every locally finitely presented $(-1)$-shifted symplectic derived
complex scheme germ also occurs as the derived critical germ of a
specified transverse defining function of such an orbit closure.
\end{theorem}
\begin{proof}
A quasi-smooth germ has a local Koszul presentation
\[
 C_f=\bigl(\mathbb C[x_1,\ldots,x_n]
 [\epsilon_1,\ldots,\epsilon_r],\quad
 |\epsilon_j|=-1,\quad d\epsilon_j=f_j(x)\bigr).
\]
Localization or completion at the marked point is understood. The
sequence $f_1,\ldots,f_r$ can be nonregular. For
$F=\sum_jy_jf_j(x)$, the complete derived critical algebra is
\begin{equation}\label{sing:eq:critical-cdga}
\begin{gathered}
 D_F=\mathbb C[x,y][\epsilon_1,\ldots,\epsilon_r,
                         \xi_1,\ldots,\xi_n],\\
 d\epsilon_j=f_j(x),\qquad
 d\xi_i=\sum_jy_j\partial_i f_j,\qquad dx_i=dy_j=0,
 \qquad |\epsilon_j|=|\xi_i|=-1.
\end{gathered}
\end{equation}
The tangent differential on $C_f$ sends
$\partial_{x_i}$ to $-\sum_j(\partial_i f_j)\partial_{\epsilon_j}$.
After shifting by $[1]$, its sign changes, giving the actual equality
\[
 D_F=\operatorname{Sym}_{C_f}(T_{C_f}[1]).
\]
The symplectic form is
\[
 \omega=\sum_i d_{\mathrm{dR}}\xi_i\wedge d_{\mathrm{dR}}x_i
       +\sum_j d_{\mathrm{dR}}\epsilon_j\wedge d_{\mathrm{dR}}y_j.
\]
It is the differential of the cotangent Liouville form
$\sum_i\xi_i d_{\mathrm{dR}}x_i-\sum_jy_jd_{\mathrm{dR}}\epsilon_j$.
The critical-presentation Liouville form differs by
$d_{\mathrm{dR}}(\sum_jy_j\epsilon_j)$ and gives the same $\omega$.

Apply Theorem~\ref{geo:thm:relative-host} with base a point. Its
preferred transverse function is
$H=F+\sum_\nu a_\nu b_\nu$. One hyperbolic critical factor is
\[
 \mathbb C[a,b][\alpha,\beta],\qquad d\alpha=b,\quad d\beta=a.
\]
Its augmentation is a quasi-isomorphism, so its symplectic critical
factor is the point. Eliminating all these factors proves the
shifted-cotangent assertion. For this multiplier function, a unit
$u$ can be absorbed by the coordinate change
$(x,y,a,b)\mapsto(x,uy,ua,b)$; its derivative at the marked point
is invertible. Thus a contact comparison gives a right comparison.

Give $x_i,\epsilon_j$ weight zero and $y_j,\xi_i$ weight one.
The weight-zero subalgebra of \eqref{sing:eq:critical-cdga}, and its
quotient by the positive-weight ideal, are both $C_f$. Equivariant
derived maps from this homogeneous semifree algebra to an algebra
with trivial action kill the positive-weight generators. Their
mapping spaces are exactly the mapping spaces out of $C_f$.
This proves the derived fixed-locus assertion, with all higher
homotopy sheaves retained.

For the category assertion, double the fiber weights so that the
potential has weight two. The category
$\operatorname{MF}^{\mathrm{gr}}_{\mathrm{fib}}(H)$ consists of
graded coherent factorizations over the completed weight-zero base
and polynomial positive-weight fibers. The differential has weight
one and square $H$; parity is its weight modulo two. Derived linear
Koszul duality identifies this category with the coherent category
of the derived zero locus of the section
$(f_1,\ldots,f_r,b_1,\ldots,b_m)$ over the smooth base $(x,b)$.
The $b$-Koszul factors contract, leaving $\mathcal Y$.
The functor is tensor product with the Koszul factorization.
Its support-compatible form gives the full singular-support
subcategories and hence their quotients
\cite{gg-PadurariuToda,gg-Toda}. A homogeneous entry between finite
weight shifts has only finitely many positive-weight monomials.
The same category is therefore obtained from the rationally graded
formal fiber completion.

Finally, the derived Darboux theorem
\cite[Theorem~5.18]{gg-BravBussiJoyce} presents a
$(-1)$-shifted symplectic derived scheme germ as a critical locus
of a regular function on a smooth algebraic germ. Embed that smooth
germ as a regular complete intersection $h_1=\cdots=h_c=0$ and lift
the function to $\widetilde g$. In local coordinates $(u,h)$,
\[
 \widetilde g(u,h)=g(u)+\sum_\nu h_\nu r_\nu(u,h),
\]
so $\widetilde g+\sum\lambda_\nu h_\nu$ becomes
$g(u)+\sum\lambda'_\nu h_\nu$ after
$\lambda'_\nu=\lambda_\nu+r_\nu$. This polynomial multiplier
stabilization preserves the critical germ and its form. Apply the
relative-host construction and cancel the hyperbolic critical
factors as above.
\end{proof}

The theorem applies, in particular, to derived intersections of
smooth algebraic Lagrangians. It also applies to a derived moduli
problem whenever its specified local chart is a derived scheme
with a nondegenerate $(-1)$-shifted symplectic form. The chart
and transversal are retained in each realization; the
shifted-cotangent realization also retains its fiber grading.

\begin{corollary}[Nonisolated categories and vanishing cycles]
\label{sing:cor:nonisolated}
Let $g$ be an algebraic function germ at a critical point $p$,
with $g(p)=0$. A
specified transverse equation of a restricted cubic orbit germ is
right equivalent to $g+\sum_{i=1}^m a_ib_i$. Its idempotent-completed
two-periodic matrix-factorization category is equivalent to that of
$g$, with the specified local support. Its full integral
constructible vanishing-cycle complex, with monodromy, is retained
under the perverse normalization
\[
 \mathcal V_g=\varphi_g[-1]\mathbb Z_U[\dim_{\mathbb C}U].
\]
Both assertions allow nonisolated critical loci.
\end{corollary}
\begin{proof}
The factorization comparison tensors with the rank-one hyperbolic
factorization for each pair, by relative Kn\"orrer periodicity
\cite{gg-Preygel}. The constructible Sebastiani--Thom theorem
\cite{gg-Massey} identifies the vanishing cycles of the sum with
the derived external product. The normalized vanishing cycles of
one hyperbolic pair are an oriented rank-one integral sheaf at the
origin, with monodromy $+1$. Choosing its orientation gives
$\mathcal V_{g+\sum a_ib_i}\cong\mathcal V_g$.
\end{proof}

For an unfolding, all these comparisons are over the original
parameter base. Relative critical algebras differentiate only in
the state variables. Their free Koszul formulas commute with
completed derived coefficient changes. Each geometric fiber also
has its own full factorization category and the same explicit
comparison functor. This specifies the base-change-indexed system
of categories. For example, $g(x)+b_0$ has a smooth total zero
hypersurface while the fiber $b_0=0$ can be singular; the fiber
category is formed from that fiber function.

\section{Primitive forms and Frobenius manifolds}
\label{sing:sec:frobenius}

Let $f_0:(\mathbb C^n,0)\to(\mathbb C,0)$ have an isolated critical
point and Milnor number $\mu$. A right-miniversal unfolding is
\[
 f(b,x)=f_0(x)+\sum_{\alpha=1}^{\mu}b_\alpha\phi_\alpha(x),
\]
where the $\phi_\alpha$ represent a basis of its Jacobi algebra.
A primitive form determines a Frobenius structure on the miniversal
base. We use the primitive-form axioms and microlocal coefficient
conventions of \cite{gg-SaitoBrieskorn,gg-LiLiSaito}.

\begin{theorem}[Primitive forms and full Frobenius structures]
\label{sing:thm:frobenius}
For every isolated holomorphic function germ $f_0$ and every chosen
formal or analytic primitive form on its right-miniversal unfolding,
one fixed polynomial family of symmetric cubic orbit closures as
in Theorem~\ref{geo:thm:relative-host} realizes the corresponding
Frobenius manifold on a specified transverse miniversal base.
The multiplication, unit, Euler field, flat metric, flat connection
and flat coordinates are preserved. The Frobenius potentials agree
up to their usual quadratic ambiguity.

The realization retains the entire Brieskorn lattice, all parameter
and oscillatory Gauss--Manin connections, the higher residue pairing,
and the integral vanishing-cycle system throughout the unfolding.
This includes nonquasihomogeneous germs.
\end{theorem}

The proof below identifies all normalization factors. We first
work with a polynomial representative. Finite analytic right
determinacy supplies one for every isolated holomorphic germ:
a germ of Milnor number $\mu$ is analytically right equivalent to
its polynomial $(\mu+1)$-jet
\cite[Theorem~I.2.23 and Corollary~I.2.24]{gg-GreuelLossenShustin}.
Pullback by that analytic coordinate equivalence transports its
miniversal germ and every chosen primitive form.

\subsection{The whole quadratic twisted de Rham complex}

The preferred transverse function is
\[
 H(b,x,u,v)=f(b,x)+q(u,v),\qquad q=\sum_{i=1}^m u_iv_i.
\]
Write $z$ for the oscillatory parameter, and set
\[
 D_f=z\,d_x+d_xf\wedge,\qquad
 \mathcal H_f=H^n(\Omega^\bullet_{B[[x]]/B}[[z]],D_f),
 \qquad\mathcal G_f=\mathcal H_f[z^{-1}].
\]
For an isolated miniversal unfolding $\mathcal H_f$ is free of rank
$\mu$. The analytic version uses the microlocal Gevrey-one
coefficient ring. Put
\[
 \Omega_q=du_1\wedge dv_1\wedge\cdots\wedge du_m\wedge dv_m,
 \qquad \mathscr T=
 \exp\!\left(-z\sum_i\partial_{u_i}\partial_{v_i}\right).
\]
The exponential is continuous in the $z$-adic topology; each fixed
output order receives finitely many terms.

\begin{lemma}[Explicit quadratic contraction]
\label{sing:lem:gaussian}
The operator $\mathscr T$ conjugates
$z\,d_{u,v}+dq\wedge$ to $dq\wedge$. Consequently
\[
 S:\mathcal H_f\xrightarrow{\sim}\mathcal H_H,
 \qquad S[\omega]=[\omega\wedge\Omega_q]
\]
is an isomorphism. On a top-quadratic-form coefficient its inverse is
\begin{equation}\label{sing:eq:gaussian-projection}
 \pi(h\Omega_q)=
 \sum_{\alpha\in\mathbb N^m}
       (-z)^{|\alpha|}\alpha!\,[u^\alpha v^\alpha]h.
\end{equation}
These maps extend to a deformation retraction of the full complexes.
\end{lemma}
\begin{proof}
Commuting multiplication through the exponential gives
\[
 \mathscr T u_i\mathscr T^{-1}=u_i-z\partial_{v_i},\qquad
 \mathscr T v_i\mathscr T^{-1}=v_i-z\partial_{u_i}.
\]
The additional derivatives cancel $z\,d_{u,v}$ exactly.
The remaining complex is the cochain Koszul complex of
$(v_1,u_1,\ldots,v_m,u_m)$.
Let $y=(v_1,u_1,\ldots)$ and
$\varepsilon=(du_1,dv_1,\ldots)$. On coefficient degree $d$ and
form degree $p$, its contracting homotopy is
\[
 h_0=\frac{\sum_j\partial_{y_j}\iota_{\varepsilon_j}}{d+2m-p},
\]
with value zero on the constant top form. The denominator is
positive on every other term. The Euler anticommutator gives
$(dq\wedge)h_0+h_0(dq\wedge)=1-\iota\pi_0$.
Conjugate by $\mathscr T$ and tensor with the source complex,
using the tensor-complex sign. Evaluation of the heat operator at
$u=v=0$ gives \eqref{sing:eq:gaussian-projection}.

These formulas also preserve the analytic microlocal class.
For one pair, after division of the output $z^k$ coefficient by
$k!$, the $j$th heat term contributes a factor bounded by
\[
 \binom{a+j}{j}\binom{b+j}{j}\frac{j!(k-j)!}{k!}
 \leq 2^{a+b+2j}.
\]
Shrinking the coefficient radii therefore retains Gevrey-one
bounds. The inverse exponential has the same estimate, and the
Koszul homotopy has at most polynomial coefficient growth.
\end{proof}

\subsection{Connections and the higher residue pairing}

Fix the conventions
\[
 \nabla_{\partial_{b_\alpha}}[\omega]
 =\left[\partial_{b_\alpha}\omega+
               z^{-1}(\partial_{b_\alpha}f)\omega\right],
 \qquad
 \nabla_{\partial_z}[\omega]
 =\left[\partial_z\omega-z^{-2}f\omega\right].
\]
The higher residue pairing $K_f$ is sesquilinear for $z\mapsto-z$;
its leading term is $z^n$ times the Grothendieck residue pairing,
with the factor $(2\pi i)^{-n}$ included.

\begin{proposition}[Exact suspension factors]
\label{sing:prop:connections}
With these conventions,
\begin{align}
 \nabla_b^H S&=S\nabla_b^f,
 &\nabla_z^H S&=S\left(\nabla_z^f+\frac mz\right),
 \label{sing:eq:connection-shift}\\
 K_H(S\alpha,S\beta)&=(-1)^mz^{2m}K_f(\alpha,\beta).
 \label{sing:eq:pairing-shift}
\end{align}
The localized horizontal map is $J=z^mS^{-1}$, and
$J(\mathcal H_H)=z^m\mathcal H_f$.
\end{proposition}
\begin{proof}
The heat operator commutes with the parameter derivatives.
For one pair,
$D_q(u\,dv)=(z+uv)\,du\wedge dv$, so
$[uv\Omega_q]=-z[\Omega_q]$. Summing the pairs gives the
oscillatory shift in \eqref{sing:eq:connection-shift}.
Differentiation of $z^mS^{-1}$ proves horizontality.

The canonical duality-compatible Thom--Sebastiani pairing
\cite[\S4.3]{gg-SaitoBrieskorn} has the external-product rule.
Its scalar is fixed by the leading residue. In the interleaved
coordinate order, the Hessian determinant of $q$ is $(-1)^m$,
which gives \eqref{sing:eq:pairing-shift}. Its quadratic dimension
is even, so the exterior interchange adds no sign.
Sesquilinearity gives the same factor for multiplication by $z^m$,
hence $J$ preserves the full unnormalized pairing.

A parameter-dependent right substitution also preserves these
connections on cohomology. If its extra vertical derivative is a
vector field $W$, the discrepancy is the null-homotopic operator
\[
 \mathcal L_W+z^{-1}W(f)=z^{-1}[D_f,\iota_W].
\]
Coordinate invariance of Grothendieck residue completes the
comparison through the tensor transversal.
\end{proof}

\subsection{Primitive forms and the Frobenius metric}

Write $k_f=z^{-n}K_f$ for the normalized lattice pairing.
Then $k_H(S\alpha,S\beta)=(-1)^mk_f(\alpha,\beta)$.
For a chosen primitive form $\zeta$, set
\begin{equation}\label{sing:eq:primitive-normalization}
 \zeta_H=i^mS\zeta.
\end{equation}
The Jacobi bundle is unchanged because the quadratic derivatives
eliminate $u,v$. Hence the map
$X\mapsto z\nabla_X\zeta\bmod z$ remains an isomorphism, proving
primitivity. The normalized pairings of the base derivatives agree
exactly after \eqref{sing:eq:primitive-normalization}. This retains
orthogonality and the permitted $z$-orders of pairings of second
base derivatives. The mixed oscillatory condition adds only $m$
times an already permitted first-derivative pairing, by
\eqref{sing:eq:connection-shift}, so holonomicity is preserved.

The Euler field has the same Jacobi class because $q$ belongs to
its own gradient ideal. If
$\nabla^f_{z\partial_z+E}\zeta=r\zeta$, then
\[
 \nabla^H_{z\partial_z+E}\zeta_H=(r+m)\zeta_H,
 \qquad (n+2m)-2(r+m)=n-2r.
\]
Thus the conformal charge is unchanged. These operations are
reversible, so they transport every chosen primitive form in its
specified coefficient category.

The multiplication and unit come from the same Jacobi algebra and
Kodaira--Spencer map. The metric
\[
 g_f(X,Y)=k_f(z\nabla_X\zeta,z\nabla_Y\zeta)
\]
is exactly $g_H(X,Y)$. The parameter connection agrees, so the
associated flat connection and flat coordinates agree. Integrating
the common multiplication tensor in matched flat coordinates gives
the same potential up to a polynomial of degree at most two.
This proves Theorem~\ref{sing:thm:frobenius}.

\subsection{Integral variation and Hodge structures}

The relative right equivalence identifies the entire miniversal
critical-value discriminant. Choose compatible Milnor
neighborhoods. Fiberwise Sebastiani--Thom gives the integral
vanishing-cycle local systems and every continuation map, including
braid and Picard--Lefschetz continuation. For an isolated germ,
with $\Lambda_f=\widetilde H_{n-1}(F_f,\mathbb Z)$ and the linking
convention for the Seifert form,
\begin{equation}\label{sing:eq:integral-variation}
 \Lambda_H\cong\Lambda_f,\qquad T_H=T_f,\qquad
 L_H=(-1)^mL_f,\qquad I_H=(-1)^mI_f.
\end{equation}
The homological degree increases by $2m$. One hyperbolic plane has
one vanishing cycle, monodromy $+1$ and Seifert matrix $(-1)$;
Sakamoto's product formula gives \eqref{sing:eq:integral-variation}
\cite{gg-Sakamoto}.

Double suspension gives the Tate twist
\[
 \widetilde H^{n+2m-1}(F_H,\mathbb Q)
 \cong\widetilde H^{n-1}(F_f,\mathbb Q)(-m),
 \qquad F_H^p=F_f^{p-m},\qquad W_j^H=W_{j-2m}^f.
\]
This includes nonsemisimple monodromy by the corrected
Fourier--Laplace comparison of Balnojan--Hertling
\cite[Theorems~4.6 and~6.4]{gg-BalnojanHertling}.
Their normalized polarization is unchanged; the linking matrices
have the signs in \eqref{sing:eq:integral-variation}.

For compatible analytic rapid-decay realizations there is also an
explicit sectorial comparison. Put
$u=(a+ib)/\sqrt2$, $v=(a-ib)/\sqrt2$. On the oriented steepest plane
$(a,b)=e^{i(\arg z+\pi)/2}(s,t)$,
\[
 \int_{\Gamma_q(z)}e^{uv/z}\,du\wedge dv=2\pi i z.
\]
Fubini on product thimbles therefore gives the factor
$(2\pi iz)^m$. It is single-valued and meromorphic, so these
specified analytic realizations have the same Stokes jumps.
The comparison concerns the chosen local unfolding and its Milnor
neighborhood.

\par\Needspace{8\baselineskip}
\begin{question}[Torelli on a transverse slice]\label{q:torelli}
Fix a $\mu$-homotopy class of isolated hypersurface singularities.
For the transverse functions of Theorem~\ref{sing:thm:frobenius},
remove the specified quadratic factors and retain only the
Brieskorn lattice at the central parameter in the marked
Gauss--Manin system. Does equality of these lattices force a right
equivalence respecting the markings up to sign? This is
Hertling's marked Torelli problem \cite[Conjecture~5.3]{he:marked}
on the cubic realizations. No miniversal base or primitive form
is supplied to the reconstruction.
\end{question}

\section{Arbitrary deformation equations and exponential invariants}
\label{sing:sec:complexity}

The exact coherent extraction gives actual deformation bases.

\begin{lemma}[A faithful module with a prescribed deformation base]
\label{sing:lem:module-deformation}
Let $R_0$ be a complete Noetherian local complex algebra with residue
field $\mathbb C$. Set $R=R_0[[u,v]]$ and $M=R\oplus\mathbb C$.
The set-valued functor of marked flat deformations of $M$ over the
fixed algebra $R$ is naturally
\[
 \operatorname{Def}_{R,M}(B)
 =\operatorname{Hom}_{\mathbb C,\mathrm{loc},\mathrm{cont}}(R,B)
\]
for every local Artinian complex algebra $B$.
\end{lemma}
\begin{proof}
Write $R_B=R\widehat\otimes B$, and let $E$ be a marked deformation.
Lift $(1,0)$ to obtain $R_B\to E$. Its associated-graded map for
the nilpotent $\mathfrak m_B$ filtration is the injection of the
free summand tensored with $\operatorname{gr}B$, so it is injective.
The cokernel $L$ is finite over $B$, reduces to $\mathbb C$, and
has $\operatorname{Tor}_1^B(L,\mathbb C)=0$. It is therefore free
of rank one over $B$, with an action map $\varphi:R\to B$.

The elements $u-\varphi(u),v-\varphi(v)$ are a regular sequence
in $R_B$ annihilating $L$. The length-two change-of-rings sequence
gives $\operatorname{Ext}_{R_B}^i(L,R_B)=0$ for $i<2$.
Thus $E\cong R_B\oplus L$. Reduction of any splitting differs
from the marked point summand by a map $\mathbb C\to R$, which
is zero because $u$ is regular. The splitting respects the marking.

The torsion of $E$ with respect to the nonzerodivisors of $R_B$
is exactly $L$: it is killed by $u-\varphi(u)$, while $R_B$ is
torsion-free. Hence $\varphi$ is intrinsic to the marked
deformation. Conversely, $\varphi$ produces $R_B\oplus B_\varphi$.
These constructions commute with maps of Artinian coefficient
algebras, proving the natural identification.
\end{proof}

\begin{theorem}[Universality of intrinsic module deformation spaces]
\label{sing:thm:module-murphy}
Every pointed affine complex scheme of finite type occurs, up to
two smooth parameters, as the prorepresenting germ of the marked
fixed-support deformation functor of an intrinsic transverse
coherent module of a restricted cubic orbit germ. The host can
have any prescribed finite $k$-rationality and local
regular-locus connectivity, while its Jacobian nilradical has
cube zero.
\end{theorem}
\begin{proof}
For the source $(Y,y)$ use
$Y'=Y\times\mathbb A^2$ and
$M'=\mathcal O_{Y'}\oplus\mathcal O_{\{(y,0,0)\}}$.
The coherent realization gives an intrinsic torsion pair stably
isomorphic to $(R,R\oplus\mathbb C)$ after completion, where
$R=\widehat{\mathcal O}_{Y,y}[[u,v]]$.
Its distinguished Fitting ideal satisfies
$\operatorname{Fitt}_1^R(R\oplus\mathbb C)=\mathfrak m_R$.
Consequently the corresponding Fitting stratum in the realized
pair is smooth and records exactly its added smooth directions.

To see that any transversal to that stratum gives the same pair,
write the stable comparison as
$(A,T)[[s]]\cong(R,R\oplus\mathbb C)[[t]]$.
Modulo the Fitting ideal it is an isomorphism of regular power
series rings. The images of $s$ have independent differentials
in $t$. Complete them to coordinates over $R$, using the formal
inverse function theorem, and quotient by them. The same argument
works for every regular parameter system on the Fitting stratum.
It gives the exact pair $(R,R\oplus\mathbb C)$.
Lemma~\ref{sing:lem:module-deformation} computes its entire
set-valued deformation functor.
\end{proof}

\begin{theorem}[Exponential transverse complexity]
\label{sing:thm:exponential}
Fix $k,q\geq0$. For every integer $s\ge2$, there are rational pairs of cubics in
$N_s=O((s+k+q+1)^4)$ variables, with minimal ordinary and Waring
border rank and the prescribed terminal, factorial,
$k$-rational and $q$-connected host properties, whose isolated
transverse hypersurfaces satisfy
\[
 \mu_s=\tau_s=2^s-1,\qquad
 \operatorname{ord}(T_s)=2^s,\qquad
 \det(tI-T_s)=\frac{t^{2^s}-1}{t-1}.
\]
Their semiuniversal hypersurface bases are smooth of dimension
$2^s-1$, and their transverse factorization categories contain
objects whose first essential higher multiplication has arity
$2^s$.

There are also pairs in the same tensor format whose intrinsic
module deformation algebras have dimension two, tangent dimension
three and one Gorenstein defining equation, agree through every
order below $2^s$, and are nonisomorphic. Thus a polynomial in
tensor size cannot bound either first obstruction order or the
jet order needed to classify these deformation germs.
\end{theorem}
\begin{proof}
Repeated squaring computes $x^{2^s}$ with $s$ centered gates.
The quartic circuit-size theorem
\ref{thm:quartic-circuit} gives the asserted format.
Its transverse equation is $x^{2^s}+\sum a_ib_i$. The Jacobi and
Tjurina algebras are both $\mathbb C[[x]]/(x^{2^s-1})$.
The Milnor fiber of $x^{2^s}$ is a cyclically permuted set of
$2^s$ points; reduced homology proves the monodromy formulas.
Its miniversal deformation is
\[
 x^{2^s}+\sum a_ib_i+\sum_{j=0}^{2^s-2}t_jx^j.
\]
The residue-field factorization has first essential multiplication
$m_{2^s}$, as computed in
Corollary~\ref{cor:higher-operations}; the hyperbolic
factorization equivalence transports it.

For the second assertion, realize the module deformation bases
\[
 R_s^- =\mathbb C[[x,u,v]]/(x^{2^s}),\qquad
 R_s^+ =\mathbb C[[x,u,v]]/(x^{2^s+1})
\]
by Theorem~\ref{sing:thm:module-murphy}, and pad the smaller
format by semisimple factors. Both circuits have $s+O(1)$ gates.
Their quotients modulo the $2^s$th maximal-ideal powers agree,
while their nilradicals have different nilpotency indices.
The tangent direction $x=t$ in $R_s^-$ extends through order
$2^s-1$ and fails at order $2^s$.
Finally $N_s=O(s^4)$ makes every fixed polynomial in $N_s$ smaller
than $2^s$ for large $s$.
\end{proof}

\begin{theorem}[Counting hardness of intrinsic algebra invariants]
\label{sing:thm:counting}
Within the same restricted tensor class, computing the
Hilbert--Samuel multiplicity or Cohen--Macaulay type of the
intrinsic annihilator support is $\#\mathrm P$-hard. Deciding
whether its nilradical has nilpotency index at least a given
integer is NP-hard. These conclusions also hold for the actual
fixed-support module deformation bases of
Theorem~\ref{sing:thm:module-murphy}.
\end{theorem}
\begin{proof}
For a finite graph $G$ on $m$ vertices use
\[
 A_G=\mathbb C[x_1,\ldots,x_m]/
          (x_i^2, x_ix_j:\{i,j\}\in E(G)).
\]
Its monomial basis is indexed by independent sets. Therefore its
length is the number of independent sets, its nilpotency index
is $\alpha(G)+1$, and its socle basis consists of the maximal
independent sets. Intrinsic coherent extraction realizes
$(A_G,A_G)$ exactly up to a smooth factor. Multiplicity is its
length and Cohen--Macaulay type is its socle dimension.
The presentation has one generator and $m+|E(G)|$ quadratic
relations with coefficients $0,1$, so the padded symmetric matrix,
its cubic correction potential and its tensor encoding have
polynomial binary size.

Valiant's counting theorem for monotone $2$-SAT counts vertex
covers, whose complements are independent sets
\cite{Valiant}. For the type assertion, attach a private leaf
to each vertex. The map
$I\mapsto I\cup\{i':i\notin I\}$ bijects independent sets of $G$
with maximal independent sets of this enlarged graph. The decision
assertion is the independent-set problem, equivalently Karp's
clique problem on the complementary graph \cite{gg-Karp}.
Finally adjoining $u,v$ and the residue-field module gives the
actual deformation bases, with all these invariants unchanged.
\end{proof}

\section{Bernstein--Sato polynomials and strong monodromy}\label{arith:sec:realization}

A system of equations enters the tensor construction through a single
multiplier potential. This keeps the embedded ideal, and therefore its
Bernstein--Sato polynomial and valuation distribution, throughout the
construction. A quadratic suspension then translates the roots and the
poles by the same integer. The resulting comparison gives an exact
restriction of the Strong Monodromy Conjectures to terminal tensor orbit
germs.

\subsection{The multiplier potential at its zero section}
Let $(U,x)$ be a smooth complex algebraic germ, and let
$0\ne\mathfrak a\subset\mathfrak m_x$ be a coherent ideal. Choose
generators $f_1,\ldots,f_r$ and put
\begin{equation}\label{arith:eq:multiplier}
 F(x,y)=\sum_{j=1}^r y_j f_j(x),\qquad
 q_m(u,v)=\sum_{\nu=1}^m u_\nu v_\nu.
\end{equation}
The ideal polynomial $b_{\mathfrak a,x}$ is the local Bernstein--Sato
polynomial of Budur--Musta\c t\u a--Saito~\cite{ar-BMS}.
For a nonzero function $g$ vanishing at the marked point, write
$\widetilde b_g(s)=b_g(s)/(s+1)$.

\begin{lemma}[Localization at the zero multiplier]\label{arith:lem:zero-multiplier}
The function in \eqref{arith:eq:multiplier} satisfies
\[
 \widetilde b_{F,(x,0)}(s)=b_{\mathfrak a,x}(s).
\]
\end{lemma}
\begin{proof}
Musta\c t\u a's ideal-to-function theorem~\cite[Theorem~1.1]{ar-Mustata}
identifies the two polynomials over the base germ with polynomial
multiplier variables. We verify that passage to the analytic germ at
$y=0$ gives the same functional-equation ideal.

Give $y_j$ weight one and $\partial_{y_j}$ weight minus one, with
all base variables of weight zero. Suppose that a local operator
\[
 P(s)=\sum_{\alpha,\beta}a_{\alpha\beta}(x,y,s)
             \partial_x^\alpha\partial_y^\beta
\]
of finite order satisfies $b(s)F^s=P(s)F^{s+1}$. Replace
$a_{\alpha\beta}$ by its homogeneous Taylor part of degree
$|\beta|-1$ in $y$, interpreted as zero when $|\beta|=0$.
This retains the identity: for every integer $s=\ell\ge0$, it
extracts its homogeneous part of degree $\ell$ in $y$.
After clearing the fixed power of $F$ required by the finitely many
derivatives, equality for all $\ell$ proves the symbolic identity.
The retained operator has polynomial coefficients in $y$.
Thus every local equation at the zero multiplier belongs to the
functional-equation ideal used in Musta\c t\u a's coefficient
comparison. The reverse inclusion follows by localization. The
comparison works over the local base ring, and gives the assertion.
\end{proof}

\begin{theorem}[Ideal Bernstein--Sato realization]\label{arith:thm:bfunction}
Let $(U,x)$ and $\mathfrak a$ be as above. For every $k\ge0$,
there are concise symmetric cubics $P,Q\in\Sym^3(\C^M)^*$,
both of ordinary and Waring border rank $M$ and with invertible
contractions, such that $Q\in X=\overline{\GL_M\cdot P}$ and:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $(X,Q)$ is a normal factorial terminal hypersurface germ of
multiplicity two with $k$-rational singularities;
\item for an integer $m\ge k+2$, a local equation $h$ in a minimal
smooth ambient germ is right equivalent, after adjoining unused
smooth coordinates, to $F+q_m$;
\item its complete Bernstein--Sato polynomial and minimal exponent
satisfy
\begin{align}
 b_{h,Q}(s)&=(s+1)b_{\mathfrak a,x}(s+m),\label{arith:eq:bshift}\\
 \widetilde\alpha_{h,Q}&=m+\lct_x(\mathfrak a).
 \label{arith:eq:lctshift}
\end{align}
\end{enumerate}
All root multiplicities are included in \eqref{arith:eq:bshift}.
\end{theorem}

\begin{proof}
First obtain a polynomial representative of the multiplier potential
on a smooth algebraic germ. Embed a sufficiently small affine
neighbourhood in affine space, choose local normal equations
$g_1,\ldots,g_c$ with an invertible Jacobian minor, and extend the
$f_j$ to polynomial functions on an affine graph embedding. The
polynomial
\[
 G=\sum_j y_j\widetilde f_j+\sum_{\ell=1}^c\lambda_\ell g_\ell
\]
is right equivalent to $F+\sum_{\ell=1}^c u_\ell\lambda_\ell$:
use $u_\ell=g_\ell$ as normal coordinates, expand the first sum
as $F+\sum u_\ell A_\ell$, and replace $\lambda_\ell$ by
$\lambda_\ell+A_\ell$. This also works with algebraic power
series over the coefficient field.

Apply the tensor realization of Theorem~\ref{geo:thm:relative-host}
to this polynomial, with sufficient quadratic and semisimple padding.
It gives the asserted host and a contact comparison
$h\circ\phi=cH$, where $H=F+q_m$ and $c$ is a unit. The map
\begin{equation}\label{arith:eq:unit-absorption}
 (x,y,u,v,z)\longmapsto(x,cy,cu,v,z)
\end{equation}
has invertible Jacobian at the origin and carries $H$ to $cH$.
Its inverse therefore gives the stated right equivalence.

Saito's Thom--Sebastiani theorem~\cite[Theorem~0.8]{SaitoMicrolocal}
applies because $q_m$ is Euler homogeneous. Its reduced polynomial
is $s+m$. In the reduced star product, the multiplicity at a sum
of opposite roots is the maximum of the sums of their
multiplicities minus one. Since $s+m$ has just one simple root,
\[
 \widetilde b_{F+q_m}(s)=\widetilde b_F(s+m).
\]
Lemma~\ref{arith:lem:zero-multiplier} gives
\eqref{arith:eq:bshift}. The largest root of $b_{\mathfrak a,x}$
is $-\lct_x(\mathfrak a)$~\cite{ar-BMS}; translation gives
\eqref{arith:eq:lctshift}.
\end{proof}

The same argument for a nonzero function $f\in\mathfrak m_x^2$
gives the direct-function formula
\begin{equation}\label{arith:eq:function-shift}
 \widetilde b_h(s)=\widetilde b_f(s+m),\qquad
 b_h(s)=(s+1)\frac{b_f(s+m)}{s+m+1}.
\end{equation}
The ideal in Theorem~\ref{arith:thm:bfunction} keeps its embedding
in the smooth ambient germ. In particular, the theorem applies
to arbitrary nonreduced and non-complete-intersection zero schemes.
The integer $m$ and the full reduced polynomial recover the
source polynomial by $b_{\mathfrak a,x}(s)=\widetilde b_h(s-m)$.
The explicit functional-equation transfer of
Casta\~no Dom\'inguez--Narv\'aez Macarro~\cite{ar-CDNM}
also transports operators realizing these equations.

\subsection{The coefficient field and the marked local tube}
A common algebraic
\'etale neighbourhood identifies integral points reducing to the
marked point at every good finite place.

\begin{proposition}[Field-preserving local comparison]\label{arith:prop:field}
Let $K$ have characteristic zero, and let the source germ and its
marked point be defined over $K$, with residue field $K$. In the
explicit polynomial tensor construction, the cubics, marked
degeneration and common henselian contact comparison are defined
over $K$. For a multiplier potential the comparison is a right
equivalence.

If $K$ is a number field, there is a finite set of finite places
$S$ such that, outside $S$ and over every finite extension of the
completion, the comparison identifies the marked residue tubes
and preserves their normalized Haar measures and the defining
function.
\end{proposition}
\begin{proof}
The circuit substitutions, multiplication tables, marker
coefficients and Frobenius forms in the construction use the
input coefficients and rational operations. The complements,
frames and inverse-matrix charts can be chosen over $K$ by
Gaussian elimination. Their specified marked cover points are
$K$-rational. Geometric equality of orbit preimages is checked
after algebraic closure and descends through these charts.
Semisimple padding uses the split algebra $K^{M-L}$.

The common pointed smooth comparisons give stable isomorphisms
of complete local $K$-algebras with residue field $K$. Apply the
cancellation theorem of Theorem~\ref{geo:thm:cancellation} and
the padding construction to obtain
\[
 \widehat{\mathcal O}_{X,Q}
 \cong K[[x,y,u,v,z]]/(H).
\]
The hypersurface property descends from completion. In an
algebraic embedding of $X$, equations with independent
differentials cut out a minimal smooth ambient germ; its
remaining ideal is principal by Nakayama's lemma.
An isomorphism of the completed hypersurface rings lifts to
an invertible formal ambient substitution $\widehat\phi$ and
a formal unit $\widehat c$ with
$h\circ\widehat\phi=\widehat cH$.

Apply algebraic Artin approximation~\cite[Theorem~1.10 and
Corollary~2.6]{ArtinApproximation} to the finite system expressing this
identity, the ambient chart and its unit. Auxiliary graph
coordinates express any regular denominators. Approximation
modulo the square of the maximal ideal retains the invertible
Jacobian and the nonzero constant of the unit. The henselian
inverse-function theorem therefore gives a common pointed
\'etale neighbourhood over $K$. Formula
\eqref{arith:eq:unit-absorption} absorbs the contact unit for
the multiplier potential.

Spread these finitely many equations, sections, Jacobian
inverses and units over $\mathcal O_K[S^{-1}]$. At a place
outside $S$, Hensel's lemma identifies the points reducing to
the selected marked point through either \'etale map. Their
Jacobian determinants have absolute value one on those tubes.
The statement persists over every finite local extension.
Change of variables preserves Haar measure, and unused smooth
coordinates contribute one after tube normalization.
\end{proof}

Let $L$ now be a nonarchimedean local field, with ring of
integers $\mathcal O$, maximal ideal $(\pi)$ and residue
cardinality $q$. Write $n=\dim U$, and give $\mathcal O^n$
Haar measure one. On the marked tube, define
\begin{equation}\label{arith:eq:local-zeta}
 Z_{\mathfrak a}^{\mathrm{loc}}(q^{-s})
 =q^n\int_{x+\pi\mathcal O^n}
       \max_j|f_j(w)|^s\,dw.
\end{equation}
Thus the tube has probability measure one. The same convention
defines $Z_h^{\mathrm{loc}}$. The formulas concern the trivial
multiplicative character. They are identities of rational
functions, and of their expansions in $T=q^{-s}$.

\subsection{A universal quadratic integration formula}
The calculation behind the arithmetic realization is short.
For a fixed vector $u$, the scalar $\sum u_\nu v_\nu$ is
uniform on the ideal generated by the entries of $u$. It
therefore suffices to stratify $u$ by its least valuation.

\begin{lemma}[Hyperbolic integration]\label{arith:lem:integration}
Put
\begin{align*}
 A_m(s)&=\frac{(1-q^{-m})(1-q^{-1})}
 {(1-q^{-(s+m)})(1-q^{-(s+1)})},\\
 B_m(s)&=\frac{q^{-m}(1-q^{-s})(1-q^{-(s+m+1)})}
 {(1-q^{-(s+m)})(1-q^{-(s+1)})}.
\end{align*}
For $a\in\mathcal O$ of valuation $r$,
\begin{equation}\label{arith:eq:hyperbolic-scalar}
 \int_{\mathcal O^{2m}}|a+q_m(u,v)|^s\,du\,dv
 =A_m(s)+B_m(s)q^{-(s+m)r}.
\end{equation}
Consequently, on any compact source domain with probability
measure on which $F$ takes values in $\mathcal O$,
\begin{equation}\label{arith:eq:hyperbolic-potential}
 Z_{F+q_m}(s)=A_m(s)+B_m(s)Z_F(s+m).
\end{equation}
\end{lemma}
\begin{proof}
Write $c_s=(1-q^{-1})/(1-q^{-(s+1)})$. The set
$\min_\nu\ord u_\nu=j$ has measure
$(1-q^{-m})q^{-mj}$. Conditional on such a vector, the scalar
$\sum u_\nu v_\nu$ is uniform on $\pi^j\mathcal O$.
The conditional integral is $q^{-rs}$ if $r<j$, and
$q^{-js}c_s$ if $r\ge j$. Hence the left side of
\eqref{arith:eq:hyperbolic-scalar} equals
\[
 (1-q^{-m})c_s\sum_{j=0}^r q^{-(m+s)j}
      +q^{-m(r+1)}q^{-rs}.
\]
Summing this geometric progression gives the displayed
$A_m$ and $B_m$. Integration over the source proves
\eqref{arith:eq:hyperbolic-potential}. The calculation first
holds for $\Re(s)>0$ and then extends rationally. The case
$a=0$ follows by the convergent limit.
\end{proof}

The transformations compose by addition of hyperbolic pairs.
Writing $\alpha=q^{-m}$, $\beta=q^{-\ell}$ and $T=q^{-s}$,
Fubini gives the rational identities
\begin{align}
 A_{\alpha\beta}(T)&=A_\alpha(T)+B_\alpha(T)A_\beta(\alpha T),
 \label{arith:eq:semigroup-A}\\
 B_{\alpha\beta}(T)&=B_\alpha(T)B_\beta(\alpha T).
 \label{arith:eq:semigroup-B}
\end{align}
This permits any order of the quadratic suspensions in the
geometric construction.

\begin{theorem}[Complete local valuation transfer]\label{arith:thm:zeta}
Suppose that the source data and marked point in
Theorem~\ref{arith:thm:bfunction} are defined over a number
field, with rational marked point over that field. For the
resulting host, at every good place and every finite local extension in
Proposition~\ref{arith:prop:field},
\begin{equation}\label{arith:eq:zeta-transform}
 Z_h^{\mathrm{loc}}(T)=
 \frac{(1-q^{-1})T}{(1-q^{-1}T)(1-q^{-m}T)}
 \left((1-q^{-m})T+(1-T)
              Z_{\mathfrak a}^{\mathrm{loc}}(q^{-m}T)\right).
\end{equation}
The transformation is invertible. The identical formula holds
for the normalized naive motivic local valuation series with
$q$ replaced by the Lefschetz class $\mathbb L$, in the
dimension-completed localized Grothendieck ring.
\end{theorem}
\begin{proof}
All source generators have positive valuation on the marked
tube. For fixed $x$, put $r=\ord\mathfrak a(x)\ge1$.
Writing $y=\pi y'$, an invertible $\mathcal O$-linear
change in $y'$ shows that $\sum y'_jf_j(x)/\pi$ is uniform
on $\pi^{r-1}\mathcal O$. Thus the multiplier integral is
\begin{equation}\label{arith:eq:multiplier-integral}
 Z_F^{\mathrm{loc}}(s)=q^{-s}c_sZ_{\mathfrak a}^{\mathrm{loc}}(s).
\end{equation}
Similarly $u=\pi u'$, $v=\pi v'$ rescales the quadratic
term by $\pi^2$. Since $F$ has valuation at least two,
Lemma~\ref{arith:lem:integration} applied to $F/\pi^2$ gives
\begin{equation}\label{arith:eq:tube-suspension}
 Z_{F+q_m}^{\mathrm{loc}}(s)
 =q^{-2s}A_m(s)+q^{2m}B_m(s)Z_F^{\mathrm{loc}}(s+m).
\end{equation}
Substitute \eqref{arith:eq:multiplier-integral} and cancel
$1-q^{-(s+m+1)}$. The result is
\[
 Z_H^{\mathrm{loc}}(s)=
 \frac{(1-q^{-1})q^{-2s}}
 {(1-q^{-(s+1)})(1-q^{-(s+m)})}
 \left((1-q^{-m})+(q^s-1)Z_{\mathfrak a}^{\mathrm{loc}}(s+m)\right),
\]
which is \eqref{arith:eq:zeta-transform}. The field-preserving
right equivalence identifies this series with that of $h$.

Solving for the source gives
\begin{align}
 Z_{\mathfrak a}^{\mathrm{loc}}(q^{-m}T)
 &=\frac{(1-q^{-1}T)(1-q^{-m}T)}{(1-q^{-1})T(1-T)}
                         Z_h^{\mathrm{loc}}(T)
   -\frac{(1-q^{-m})T}{1-T}.
 \label{arith:eq:zeta-inverse}
\end{align}
The host equation has order at least two, so the division
by $T$ in its power-series interpretation is legitimate.

For the motivic assertion, stratify the finite jet schemes
by the least valuation and the first nonzero leading
coefficient. On each stratum the change of multiplier
coordinates is an algebraic isomorphism. The geometric
progressions in the preceding proof therefore hold with
$q$ replaced by $\mathbb L$. Extracting an initial zero
arc coefficient gives the factors used in tube rescaling.
Formal coordinate isomorphisms preserve every jet scheme
and have unit Jacobian. These facts prove the same identity
for the complete naive motivic series. The inverse exists
in the dimension completion because
$(1-\mathbb L^{-1})^{-1}=\sum_{j\ge0}\mathbb L^{-j}$.
This is the motivic integration convention of
Denef--Loeser~\cite{ar-DenefLoeser}; the multiplier calculation
also appears in~\cite[Theorem~1.4 and Remark~3.1]{ar-Mustata}.
\end{proof}

\begin{corollary}[Every local congruence count]\label{arith:cor:counts}
Let $\psi_\ell$ be a primitive additive character of conductor
$\pi^\ell$, and normalize the marked host tube to probability
measure. For $\ell\ge2$, put
$E_h(\ell)=\int\psi_\ell(h)$. Then
\begin{equation}\label{arith:eq:exponential}
 E_h(\ell)=q^{-m(\ell-2)}
       \Pr(\ord\mathfrak a\ge\ell-1).
\end{equation}
If $N_{\mathfrak a}(j)$ counts source solutions modulo
$\pi^j$ reducing to the marked point, then
\begin{equation}\label{arith:eq:congruence-count}
 N_{\mathfrak a}(j)=q^{(n+m)(j-1)}E_h(j+1),\qquad j\ge1.
\end{equation}
\end{corollary}
\begin{proof}
Normalized additive-character orthogonality gives
\[
 \int_{y_j\in\pi\mathcal O}\psi_\ell(y_jf_j(x))\,dy_j
       =\mathbf1_{\ord f_j(x)\ge\ell-1}.
\]
For a hyperbolic pair, substitution $u=\pi u'$, $v=\pi v'$
and integration in $v'$ force $u'\in\pi^{\ell-2}\mathcal O$.
Its contribution is $q^{-(\ell-2)}$. Multiply over all
generators and all pairs, then integrate $x$. This proves
\eqref{arith:eq:exponential} for $H$ and hence for $h$ under
the actual right equivalence. The marked source domain
has $q^{n(j-1)}$ residue classes modulo $\pi^j$, giving
\eqref{arith:eq:congruence-count}.
\end{proof}

One can also recover the counts directly from the valuation
series. If $S_j=\Pr(\ord\mathfrak a\ge j)$, then
\begin{equation}\label{arith:eq:tails}
 \sum_{j\ge0}S_jT^j
       =\frac{1-TZ_{\mathfrak a}^{\mathrm{loc}}(T)}{1-T}.
\end{equation}
Equations \eqref{arith:eq:zeta-inverse} and
\eqref{arith:eq:tails} determine every $S_j$ and every
$N_{\mathfrak a}(j)$.

\subsection{The Strong Monodromy reduction}
Write $Z_{\mathrm{top},\mathfrak a,x}$ for the local
topological zeta function. Topological specialization of
the motivic formula sends
$(\mathbb L-1)/(\mathbb L^a-1)$ to $1/a$ and applies
Euler characteristic to its constructible coefficients.

\begin{theorem}[Strong monodromy on terminal tensor orbit germs]
\label{arith:thm:monodromy}
For the same source and host,
\begin{equation}\label{arith:eq:topological}
 Z_{\mathrm{top},h,Q}(s)
 =\frac{m+sZ_{\mathrm{top},\mathfrak a,x}(s+m)}{(s+m)(s+1)}.
\end{equation}
Every source pole $\alpha$ gives a host pole $\alpha-m$
of exactly the same order. The only possible additional
pole is $-1$, of order at most one.

For every fixed $k\ge0$, the local Strong Topological
Monodromy Conjecture for all nonzero proper ideal germs
on smooth complex algebraic germs is equivalent to its
restriction to normal factorial terminal multiplicity-two
orbit germs of concise symmetric cubics of minimal ordinary
and Waring border rank, with $k$-rational singularities.
The equivalence includes the assertion that pole order is
at most the corresponding Bernstein--Sato root multiplicity.
The local Igusa version on marked residue tubes has the
same equivalence over number fields, at all good places
and every finite local extension.
\end{theorem}

\begin{proof}
In the topological specialization of
\eqref{arith:eq:zeta-transform}, set $\mathbb L=e^\varepsilon$
in its rational factors. The numerator has leading term
$\varepsilon^2(m+sZ_{\mathrm{top},\mathfrak a,x}(s+m))$;
the denominator has leading term
$\varepsilon^2(s+m)(s+1)$. This proves
\eqref{arith:eq:topological} in the standard motivic
specialization. The log-resolution expression gives
$Z_{\mathrm{top},\mathfrak a,x}(0)=1$, so the apparent
pole at $-m$ cancels.

Every genuine source pole is negative, since its
log-resolution candidate denominators have the form
$N_i s+\nu_i$ with $N_i,\nu_i>0$. At $s=\alpha-m$,
the coefficient $s/((s+m)(s+1))$ of the shifted source
function is finite and nonzero. The other summand is
regular there, proving preservation of the pole order.
The only remaining denominator is the simple factor
$s+1$. Formula \eqref{arith:eq:bshift} translates every
root with its multiplicity, and its added root $-1$ is
simple because every root of $b_{\mathfrak a,x}$ is
negative and $m\ge2$.

For Igusa poles, the same argument uses their negative
real parts. At a shifted source pole, the numerator
$q^s-1$ in the coefficient of the shifted source series
is nonzero. Its possible denominator lines have real
parts $-1$ and $-m$. The latter cancels by
$Z_{\mathfrak a}^{\mathrm{loc}}(0)=1$, including the
imaginary translates arising from the periodicity in
$q^{-s}$. Thus the source pole orders and real parts
transfer exactly, and the only possible additional
real part is $-1$, with order at most one.

Applying the construction to each ideal proves the
forward reduction to the stated tensor class. The
reverse implication follows because a local host
equation is itself a principal ideal on a smooth
ambient germ.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex, node distance=18mm and 35mm,
 every node/.style={font=\small,align=center}]
\node[draw=MidnightBlue,rounded corners,fill=MidnightBlue!4,text width=52mm,minimum height=16mm] (a)
 {$\mathfrak a\subset\mathcal O_{U,x}$\\embedded ideal};
\node[draw=MidnightBlue,rounded corners,fill=MidnightBlue!4,text width=52mm,minimum height=16mm,right=of a] (h)
 {$h=\sum y_jf_j+\sum u_\nu v_\nu$\\local tensor-orbit equation};
\node[below=of a,text width=52mm] (ap)
 {$Z_{\mathrm{top},\mathfrak a}(s)$\quad $b_{\mathfrak a}(s)$\\pole $\alpha$, order $r$};
\node[below=of h,text width=52mm] (hp)
 {$Z_{\mathrm{top},h}(s)$\quad $b_h(s)$\\pole $\alpha-m$, order $r$};
\draw[->,thick,MidnightBlue] (a)--node[above,font=\scriptsize]{realization}(h);
\draw[->] (a)--(ap);
\draw[->] (h)--(hp);
\draw[->,thick,Blue] (ap)--node[above,align=center,font=\scriptsize]{exact transfer\\$s\mapsto s+m$}(hp);
\end{tikzpicture}
\caption{The pole and root comparisons use the same integer
translation and retain multiplicities. The additional root and
possible pole at $-1$ are simple.}
\label{arith:fig:monodromy}
\end{figure}

The theorem identifies a complete test class for the local
conjectures. Its members have all the displayed geometric
regularity properties, while their local arithmetic retains
the complete source ideal. The conjectural assertion to be
proved on this class is the pole--root condition itself.

\appendix

\section{Terminal quotients and the last-layer evaluation map}
\label{sec:evaluation}

Throughout this section $K$ is algebraically closed, with arbitrary
characteristic. Put $S=K[x_1,\ldots,x_k]$, with its standard grading,
and write $S_{<m}=\bigoplus_{j<m}S_j$. The principal component of
$\operatorname{Quot}^t_n(\mathbb A^k)$ is the reduced closure of its
locus of quotients supported at $n$ distinct points. Such a quotient
is specified by distinct points $P_i\in\mathbb A^k$ and nonzero
covectors $v_i\in(K^t)^*$, each taken up to a scalar. Its evaluation
map is
\[
 \ev_{P,v}:S^{\oplus t}\longrightarrow K^n,
 \qquad f\longmapsto\bigl(v_i(f(P_i))\bigr)_{i=1}^n.
\]
The ordered parameter space has dimension $n(k+t-1)$ and is smooth
and irreducible. Permuting the points does not alter the quotient.

For $m\ge1$ put $B=\dim S_{<m}$ and $b=\dim S_m$.
Fix $1\le r\le tb$ and $n=tB+r$. Let $\mathscr E$ be the
open set of reduced quotients where evaluation is injective on
$V_{<m}=(S_{<m})^{\oplus t}$ and surjective on
$V_{\le m}=(S_{\le m})^{\oplus t}$. The induced last-layer quotient is
\begin{equation}\label{eq:last-layer}
 q_{P,v}:(S_m)^{\oplus t}\longrightarrow
 K^n/\ev_{P,v}(V_{<m}).
\end{equation}
It gives a morphism
\[
 \Phi:\mathscr E\longrightarrow
 \Gr\bigl(r,((S_m)^{\oplus t})^*\bigr),
\]
where the Grassmannian parametrizes rank-$r$ quotients of
$(S_m)^{\oplus t}$, or equivalently $r$-planes in its dual.
The open set is nonempty: evaluations at point-covector pairs span the
dual of every finite-dimensional space of polynomial vectors. Starting
with a basis of $V_{<m}$ and adding $r$ degree-$m$ vectors, choose $n$
evaluations giving an invertible matrix. A general such choice has
pairwise distinct support.

\begin{lemma}[The image is the smoothable terminal locus]
\label{lem:last-layer-image}
The closure of $\Phi(\mathscr E)$ is exactly the locus of
codimension-$r$ subspaces $W\subset(S_m)^{\oplus t}$ for which
\[
 N_W=S^{\oplus t}/\bigl(W\oplus(S_{\ge m+1})^{\oplus t}\bigr)
\]
belongs to the principal Quot component. In particular, this locus is
closed and irreducible. For $t=1$, it is the smoothable locus in the
Grassmannian family of terminal algebras.
\end{lemma}
\begin{proof}
The universal rank-$r$ quotient on the Grassmannian, together with
the constant lower pieces, is a flat family of length-$n$ quotients.
The inverse image of the principal Quot component is therefore closed.

For a reduced quotient in $\mathscr E$, filter $K^n$ by the images of
$(S_{\le j})^{\oplus t}$. The filtration is injective below degree
$m$ and exhausted in degree $m$. Its Rees family is flat and has
associated graded module $N_W$, where $W=\ker q_{P,v}$. Equivalently,
dilate all support points by a scalar parameter; in the resulting
relations, the lower-degree correction terms vanish at the special
fibre. Thus every point of $\Phi(\mathscr E)$ is principal.

Conversely, let $N_W$ be principal. Choose $r$ degree-$m$ module
monomials whose images form a basis of its final piece. Together with
all lower-degree module monomials, they give a basis of $N_W$.
On the corresponding open Quot chart this same set remains a basis.
The quotient of the universal module by the span of its lower-degree
basis vectors is a rank-$r$ vector bundle. Evaluation of the
degree-$m$ vectors gives a regular map from this chart to the
Grassmannian. At $N_W$ it has value $W$, and at reduced points it is
\eqref{eq:last-layer}. Since $N_W$ lies in the closure of reduced
quotients within this chart, $W\in\overline{\Phi(\mathscr E)}$.
Irreducibility follows from irreducibility of the reduced parameter
space and hence of $\mathscr E$.
\end{proof}

\begin{lemma}[Cotangent equations for moving support]
\label{lem:evaluation-differential}
At a point of $\mathscr E$, put
$H=\ker(\ev_{P,v}:V_{\le m}\to K^n)$, and choose a basis
$\lambda_1,\ldots,\lambda_r$ of the annihilator of
$\ev_{P,v}(V_{<m})$ in $(K^n)^*$. A cotangent vector to the target
Grassmannian can be written as an $r$-tuple
$h_1,\ldots,h_r\in H$. If it annihilates the differential of $\Phi$,
then for every support index $i$ and every displacement $dP_i$,
\begin{equation}\label{eq:general-cotangent}
 \sum_{a=1}^r\lambda_{a,i}\,
 v_i\bigl((dh_a)_{P_i}(dP_i)\bigr)=0.
\end{equation}
Consequently, if these support-motion equations force every $h_a=0$,
the differential of $\Phi$ is surjective.
\end{lemma}
\begin{proof}
Taking the degree-$m$ part identifies $H$ with $\ker q_{P,v}$:
the lower correction is unique because evaluation on $V_{<m}$ is
injective. The cotangent space of the quotient Grassmannian is
$\Hom(K^n/\ev(V_{<m}),\ker q_{P,v})$, giving the stated description.
For $h\in H$, differentiate its interpolation relation
$\ev_{P,v}(h)=0$ while keeping its degree-$m$ part fixed. The change
of its lower-degree correction is killed by every $\lambda_a$.
Varying only $P_i$, with $v_i$ fixed, leaves the term
$\lambda_{a,i}v_i((dh)_{P_i}(dP_i))$. Pairing with the cotangent
vector gives \eqref{eq:general-cotangent}, up to an irrelevant common
sign from the convention for the Grassmannian tangent map. If the
annihilator of the differential is zero, the differential is surjective.
\end{proof}

\section{The uniform smoothability theorem}

The construction uses the classical hyperplane interpolation lattice
of Chung and Yao \cite{ChungYao1977}. Its separated gradients let us
solve all cotangent equations when the terminal dimension does not
exceed the terminal degree.
\begin{theorem}[Terminal dimension at most the terminal degree]
\label{thm:terminal-range-quot}
Let $K$ be an algebraically closed field of arbitrary characteristic, let
$S=K[x_1,\ldots,x_k]$, and let $k,t,m\geq1$.  Put
\[
 B=\binom{k+m-1}{k},\qquad
 b=\binom{k+m-1}{k-1},\qquad
 1\leq r\leq\min\{m,tb\},\qquad n=tB+r.
\]
For every codimension-$r$ subspace $W\subset(S_m)^{\oplus t}$, the
quotient
\begin{equation}\label{eq:terminal-range-module}
 N_W=S^{\oplus t}/\bigl(W\oplus(S_{\geq m+1})^{\oplus t}\bigr)
\end{equation}
belongs to the principal component of
$\operatorname{Quot}^{t}_{n}(\mathbb A^k)$.
Equivalently, every finite module supported at one point with
maximal-ideal Hilbert function
\[
 \bigl(t\dim S_0,t\dim S_1,\ldots,t\dim S_{m-1},r\bigr)
\]
is a limit of quotients supported at $n$ distinct points.

More precisely, on the open set of reduced quotients where evaluation
is injective on $(S_{<m})^{\oplus t}$ and surjective on
$(S_{\leq m})^{\oplus t}$, the last-layer map to the Grassmannian of
rank-$r$ quotients of $(S_m)^{\oplus t}$ is dominant.  It is smooth on
a nonempty open subset, of relative dimension
\[
 n(k+t-1)-r(tb-r).
\]
\end{theorem}

\begin{proof}
We first record the interpolation data.  Set $M=m+k-1$ and choose
affine linear forms $\ell_1,\ldots,\ell_M$ in general position:
any $k$ of their linear parts are independent, and no $k+1$ of their
zero hyperplanes meet.  For each $k$-subset $I\subset[M]$, let $P_I$
be the intersection of the corresponding hyperplanes, and put
\[
 L_I(x)=\prod_{h\notin I}\ell_h(x),\qquad
 l_I(x)=\frac{L_I(x)}{L_I(P_I)}.
\]
There are $B$ such points.  The polynomials $l_I$ have degree $m-1$
and satisfy $l_I(P_J)=\delta_{IJ}$, so they form a basis of $S_{<m}$.
For each $(k-1)$-subset $K\subset[M]$, put
\[
 g_K(x)=\prod_{h\notin K}\ell_h(x).
\]
These $b$ polynomials form a basis of the kernel of evaluation of
$S_{\leq m}$ at the $B$ lattice points.  They vanish at all those
points, and
\begin{equation}\label{eq:lattice-gradient-separation}
 (dg_K)_{P_I}=
 \begin{cases}
 L_I(P_I)(d\ell_j),&I=K\cup\{j\},\\
 0,&K\not\subset I.
 \end{cases}
\end{equation}
The covectors $d\ell_j$, $j\in I$, are independent.  Thus a linear
relation among the $g_K$, differentiated at every $P_I$, has every
coefficient zero.  Dimension then gives the asserted basis.

Take $t$ such lattices, with superscript $c\in\{1,\ldots,t\}$,
whose point sets are pairwise disjoint.  At the point $P_I^{(c)}$
use the quotient line given by the $c$-th coordinate functional
$e_c^*$.  Evaluation on
\[
 A=(S_{<m})^{\oplus t}
\]
at these $tB$ points is an isomorphism, with cardinal basis
$l_I^{(c)}e_c$.  Add $r$ distinct points $Q_a$ with quotient lines
represented by covectors
$w_a=(w_{a,1},\ldots,w_{a,t})$, all of whose entries are nonzero.

Choose these additional data in the following nonempty open set.
First, evaluation on $U=(S_{\leq m})^{\oplus t}$ at all $n$ points
must be surjective.  This is possible because the kernel of evaluation
at the $tB$ base points has dimension $tb$, and its evaluations at
points and quotient lines span its full dual.  Second, for every
$c$ and every $(k-1)$-subset $K\subset[M]$, the $m\times r$ matrix
\begin{equation}\label{eq:lattice-cotangent-matrix}
 \mathcal M^{(c,K)}_{j,a}
 =\prod_{h\notin K\cup\{j\}}\ell_h^{(c)}(Q_a),
 \qquad j\in[M]\setminus K,\quad 1\leq a\leq r,
\end{equation}
must have rank $r$.  The $m$ polynomial functions indexed by $j$ in
this matrix are linearly independent: restrict a putative relation
to the hyperplane $\ell_j^{(c)}=0$ away from the other hyperplanes
to isolate its $j$-th coefficient.  Since $r\leq m$, their evaluation
at $r$ general points has rank $r$.  All the required conditions are
nonempty open conditions on the same irreducible parameter space.
Their intersection, including pairwise distinctness of the support,
is therefore nonempty.

Let $\lambda_1,\ldots,\lambda_r$ be the following basis for the
annihilator of $\operatorname{ev}(A)$ in $(K^n)^*$:
\begin{equation}\label{eq:lattice-gale-coefficients}
 \lambda_{a,(c,I)}=-w_{a,c}l_I^{(c)}(Q_a),\qquad
 \lambda_{a,Q_b}=\delta_{ab}.
\end{equation}
The formulas follow by applying each functional to the cardinal
basis.  Put $H=\ker(\operatorname{ev}:U\to K^n)$.
A cotangent vector of the target Grassmannian is an $r$-tuple
$h_1,\ldots,h_r\in H$, after using the basis $\lambda_a$ for the
dual terminal quotient.  Differentiating the interpolation equations
shows that its pairing with a variation of the support point $P_i$,
with its quotient covector $v_i$ held fixed, is
\begin{equation}\label{eq:module-gale-cotangent}
 \sum_{a=1}^r\lambda_{a,i}\,
      v_i\bigl((dh_a)_{P_i}(dP_i)\bigr).
\end{equation}
This is the module version of
Lemma~\ref{lem:evaluation-differential}.  One can also obtain
it directly by completing a basis of $A$ to an invertible evaluation
matrix and differentiating that matrix times its interpolation
coefficients.

Suppose the cotangent vector is killed by the differential.  Write
$h_{a,c}$ for the $c$-th component of $h_a$.  Since $h_a\in H$,
$h_{a,c}$ vanishes at every point of the $c$-th base lattice, so
\[
 h_{a,c}=\sum_{|K|=k-1}u_{a,c,K}g_K^{(c)}.
\]
Apply \eqref{eq:module-gale-cotangent} at $P_I^{(c)}$, where
$v_i=e_c^*$.  Equations
\eqref{eq:lattice-gradient-separation} and
\eqref{eq:lattice-gale-coefficients} cancel the nonzero factors
$L_I^{(c)}(P_I^{(c)})$.  Independence of the covectors
$d\ell_j^{(c)}$, $j\in I$, gives
\begin{equation}\label{eq:lattice-coefficient-vanishing}
 \sum_{a=1}^r w_{a,c}u_{a,c,I\setminus\{j\}}
       L_I^{(c)}(Q_a)=0
 \qquad (j\in I).
\end{equation}
Fix $c,K$ and let $I=K\cup\{j\}$ vary.  These are precisely the
equations
\[
 \mathcal M^{(c,K)}
       (w_{1,c}u_{1,c,K},\ldots,w_{r,c}u_{r,c,K})^{\mathsf T}=0.
\]
The matrix has rank $r$, and every $w_{a,c}$ is nonzero.  Hence all
$u_{a,c,K}$ vanish.  This holds for every $c,K$, so all $h_a$ vanish.
The differential is therefore surjective at the constructed reduced
quotient.  The source and target are smooth, which proves smoothness
on a nonempty open set, dominance, and the relative dimension.

For any reduced quotient in the domain, the filtration by images of
$(S_{\leq j})^{\oplus t}$ is injective below degree $m$ and is
exhausted in degree $m$.  Its Rees degeneration is the quotient
\eqref{eq:terminal-range-module} specified by the last-layer map.
The principal component is closed, and the Grassmannian family of all
$N_W$ is projective.  Dominance consequently proves that every $N_W$
is principal.  Finally, the maximal-ideal Hilbert function in the
statement forces the kernel of any minimal $t$-generator presentation
to lie in $(S_{\geq m})^{\oplus t}$ and to contain
$(S_{\geq m+1})^{\oplus t}$.  It therefore has exactly the displayed
form.  Translation handles any support point.
\end{proof}

\begin{remark}[Boundary cases]
The proof includes $m=1$, when each base lattice is a single point,
and $k=1$, when the only index $K$ is empty and the matrices are
univariate Lagrange evaluation matrices. It permits every generator
rank $t$. Only support points of the base lattices are moved in the
surjectivity argument; varying their quotient covectors is unnecessary.
\end{remark}

\begin{corollary}[Action tensors]
\label{cor:module-tensors}
Every module in Theorem~\ref{thm:terminal-range-quot} has action tensor
of border rank exactly $n=tB+r$, when the action is restricted to
$S_{\le m}$. In particular, the multiplication tensor of every cyclic
quotient in this range is concise of format $n\times n\times n$ and
has border rank $n$.
\end{corollary}
\begin{proof}
For a quotient supported at distinct points, its action tensor is
\[
 \sum_{i=1}^n\ev_{P_i}|_{S_{\le m}}\otimes u_i^*\otimes u_i,
\]
where $u_i$ is a basis of the point summand. Thus it has rank at most
$n$. Multiplication by a fixed polynomial is regular on the universal
quotient bundle, so membership in the principal component implies
border rank at most $n$. Contraction with $1$ is the identity matrix,
giving the reverse bound. For a cyclic quotient, restrict the action
along a linear section $N_W\to S_{\le m}$ to obtain multiplication.
The unit makes both input flattenings injective, and multiplication is
surjective, so the tensor is concise.
\end{proof}

\section{Systems of forms and tensor degeneration order}
\label{sec:orbit-order}

We now work over an algebraically closed field of characteristic zero.
A tensor in $E^*\otimes F^*\otimes G$ is \emph{concise} if all three
flattenings are injective. Its border rank $\bR(T)$ is the least $q$
such that it lies in the closure of tensors expressible as a sum of
$q$ pure tensors. A concise tensor of format $N\times N\times N$
has border rank at least $N$. We write $\GL_N^3$ for independent
changes of basis in its three factors, with the contragredient action
in the input factors.

For a finite unital algebra $A$, multiplication is a tensor in
$A^*\otimes A^*\otimes A$. We use two results of Bl\"aser--Lysikov:
between unital algebras, tensor degeneration is equivalent to algebra
degeneration under a single change of basis; and a commutative unital
algebra of dimension $N$ is smoothable if and only if its multiplication
tensor has border rank $N$
\cite[Theorem 3.2 and Corollary 3.3]{BlaserLysikov2016}.
\begin{theorem}[Systems of forms in every larger tensor size]
\label{thm:terminal-system-degenerations}
Let $K$ be algebraically closed of characteristic zero.  Fix
$k\geq1$, $m\geq2$, and
\[
 B=\binom{k+m-1}{k},\qquad
 b=\binom{k+m-1}{k-1},\qquad
 1\leq r\leq b,\qquad n_0=B+r.
\]
For $U\in\Gr(r,S_m^*)$, let $U^\perp\subset S_m$ be its
annihilator and put
\[
 A_U=S/(U^\perp\oplus S_{\geq m+1}).
\]
For every $N\geq n_0$, let $T_{U,N}$ be the multiplication tensor
of $A_U\times K^{N-n_0}$, in any choice of basis.
These are concise $N\times N\times N$ tensors.
For all $U,U'\in\Gr(r,S_m^*)$,
\begin{equation}\label{eq:terminal-system-degeneration-equivalence}
 T_{U',N}\in
 \overline{(\GL_N\times\GL_N\times\GL_N)\cdot T_{U,N}}
 \quad\Longleftrightarrow\quad
 U'\in\overline{\GL_k\cdot U}
      \ \subseteq\Gr(r,S_m^*).
\end{equation}
Thus independent changes in the three tensor factors, and the
addition of arbitrarily many reduced factors, preserve exactly the
orbit-closure order of the terminal systems of forms.
Moreover, $T_{U,N}$ has border rank $N$ if and only if $A_U$
is smoothable.  In particular, all tensors in the family have
minimal border rank when $r\leq m$.
\end{theorem}

\begin{proof}
The unit in each input and surjectivity of multiplication give
conciseness.  The identity slice gives border rank at least $N$.
By \cite[Corollary~3.3]{BlaserLysikov2016}, the border rank equals
$N$ precisely when $A_U\times K^{N-n_0}$ is smoothable.
A product with reduced factors is smoothable if $A_U$ is smoothable.
Conversely, in a finite flat smoothing over a complete local base,
the idempotent selecting $A_U$ lifts; its direct summand smooths
$A_U$.  Thus appending reduced factors preserves smoothability.
The last assertion follows from
Theorem~\ref{thm:terminal-range-quot}.

Suppose first that $U'\in\overline{\GL_k\cdot U}$.
On any standard affine chart of the Grassmannian, trivialize the
universal rank-$r$ quotient of $S_m$.  The vector space
\[
 S_{<m}\oplus K^r
\]
then has the regular family of algebra structures obtained by using
ordinary multiplication below degree $m$, the chosen quotient of
$S_m$ in degree $m$, and zero in higher degrees.  Choose a chart
containing $U'$.  On the dense intersection of $\GL_k\cdot U$ with
its orbit closure in this chart, these algebras are all isomorphic
to $A_U$; at $U'$ the algebra is $A_{U'}$.  Appending fixed reduced
factors is a regular operation on the structure constants.  This
gives the required tensor degeneration.

Conversely, assume the left side of
\eqref{eq:terminal-system-degeneration-equivalence}.  The
equivalence of tensor and algebra degenerations for unital algebras
\cite[Theorem~3.2]{BlaserLysikov2016} gives
\[
 C':=A_{U'}\times K^{N-n_0}
   \in X:=\overline{\GL_N\cdot C},\qquad
 C:=A_U\times K^{N-n_0},
\]
where a single $\GL_N$ acts by changes of basis of an algebra.
Give $X$ its reduced structure.  We recover the terminal quotient
regularly in a neighbourhood of $C'$ in $X$.

For a finite-dimensional commutative unital algebra $D$, consider
the trace pairing
\[
 q_D(a,b)=\operatorname{Tr}(M_{ab}).
\]
Its kernel is the nilradical $\mathfrak r_D$.  To see this, write
$D$ as a product of local algebras.  On a local factor of length
$d$, the trace of multiplication by $a$ is $d$ times its residue.
The induced pairing on the product of residue fields is therefore
diagonal with nonzero entries, because $\operatorname{char}K=0$.
The matrix of $q_D$ is polynomial in the algebra structure
constants.  Its rank at $C'$ equals its rank on the dense orbit,
namely $N-n_0+1$, and all points of $X$ have rank at most this value.
We may restrict to an open neighbourhood of $C'$ where this rank is
constant, obtaining a kernel vector bundle $\mathcal R$.

The bundle $\mathcal R$ is an ideal, and $\mathcal R^{m+1}=0$.
These identities hold on the dense orbit and hence on its reduced
closure.  The ranks of $\mathcal R^j$ at $C'$ agree with the ranks
on that orbit.  After shrinking the neighbourhood finitely many
times, all these powers and their successive quotients are vector
bundles.  In particular,
\[
 \mathcal E=\mathcal R/\mathcal R^2,
       \qquad\mathcal L=\mathcal R^m
\]
have ranks $k$ and $r$, respectively.  Multiplication induces a
surjection
\begin{equation}\label{eq:terminal-system-bundle-quotient}
 \operatorname{Sym}^m\mathcal E\longrightarrow\mathcal L.
\end{equation}
Changing a representative in $\mathcal E$ by an element of
$\mathcal R^2$ changes an $m$-fold product by an element of
$\mathcal R^{m+1}=0$, which proves that this map is well defined.

Trivialize $\mathcal E$ near $C'$.
The annihilator of the kernel of
\eqref{eq:terminal-system-bundle-quotient} now gives a regular map
from this neighbourhood to $\Gr(r,S_m^*)$.  On the dense orbit its
value lies in $\GL_k\cdot U$, and at $C'$ it equals $U'$ up to the
chosen change of basis of $\mathcal E$.  Continuity gives
$U'\in\overline{\GL_k\cdot U}$, as required.
\end{proof}

\begin{remark}[Endpoint Hilbert functions]
The reverse implication uses the equal ranks of the radical and its
powers at the two endpoints. The full tensor orbit closure can contain
points of other Hilbert functions and tensors without a unit. The
theorem identifies its intersections with the stated family.
For $r=1$, it includes the projective degeneration order of individual
forms of arbitrary degree. In three variables, the smoothability range
in the final assertion improves to $r\le m+2$ by
Theorem~\ref{thm:trivariate-conic-terminal}.
\end{remark}

\section{Smooth equivalence of the local orbit closures}
\label{sec:local-transfer}

Retain $k\ge1$, $m\ge2$, $1\le r\le b$, and write $d=B+r$.
All varieties and orbit closures in this section have their reduced
structures. Set
\[
 Y_U=\overline{\GL_k\cdot U},\qquad
 X_{U,N}=\overline{\GL_N^3\cdot T_{U,N}}.
\]
Two pointed varieties have smoothly equivalent singularities if
there is a pointed variety with smooth morphisms to both. For our
varieties this gives an isomorphism of their completed local rings
after adjoining power series variables.

\begin{theorem}[Local singularity transfer]
\label{thm:singularity-transfer}
For every $U'\in Y_U$ and $N\ge d$, there is an isomorphism of
complete local $K$-algebras
\begin{equation}\label{eq:stable-completions}
 \widehat{\OO}_{X_{U,N},T_{U',N}}
 [[u_1,\ldots,u_{k(d-1)}]]
 \cong
 \widehat{\OO}_{Y_U,U'}
 [[v_1,\ldots,v_{3N^2-2N}]].
\end{equation}
The two singularities are smoothly equivalent. They have the same
Cohen--Macaulay defect and the same number of geometric branches.
Normality, Cohen--Macaulayness, and rational singularities hold for
one precisely when they hold for the other.

If $r\le m$, every tensor appearing in this family has border rank
$N$. For $k=3$, the same conclusion holds for $r\le m+2$.
\end{theorem}

We prove the theorem in three steps. The space of unital algebra laws
below records both the bilinear multiplication and its unit vector;
the unit is unique once it exists. Thus a change of basis acts on the
entire underlying vector space and the frame group has dimension $d^2$.

\begin{lemma}[Choosing generators]
\label{lem:generator-frames}
Let $Z_U=\overline{\GL_d\cdot A_U}$ in the space of commutative
associative unital algebra laws on a fixed $d$-dimensional vector space.
For every $U'\in Y_U$,
\begin{equation}\label{eq:algebra-completions}
 \widehat{\OO}_{Z_U,A_{U'}}[[u_1,\ldots,u_{k(d-1)}]]
 \cong
 \widehat{\OO}_{Y_U,U'}[[v_1,\ldots,v_{d^2}]].
\end{equation}
The comparison is induced by a common smooth cover.
\end{lemma}
\begin{proof}
For a commutative algebra $D$ the trace pairing
$q_D(a,b)=\operatorname{Tr}(M_{ab})$ has kernel the radical: on a
local factor of length $e$, its residue pairing is multiplication by
the nonzero scalar $e$. The rank is one on the dense orbit in $Z_U$
and at $A_{U'}$. Near the latter it is therefore constant, and its
kernel is a rank-$(d-1)$ vector bundle $\mathcal R$. The ideal and
nilpotence identities hold on the dense orbit and extend to the reduced
closure. The ranks of all powers at $A_{U'}$ equal the generic ranks.
After restricting to a neighbourhood $Z^\circ$ of that point, all
powers and their successive quotients are vector bundles with the
terminal Hilbert function.

Let $P\to Z^\circ$ parametrize tuples
$(D,a_1,\ldots,a_k)$ with $a_i\in\mathcal R_D$ whose classes form a
basis of $\mathcal R_D/\mathcal R_D^2$. This is an open subset of
$\mathcal R^{\oplus k}$ and is smooth of relative dimension $k(d-1)$.
The chosen generators define a surjection $S\to D$. There are no
relations of degree less than $m$: the degree-$j$ multiplication map
$\Sym^j(K^k)\to\mathcal R_D^j/\mathcal R_D^{j+1}$ is surjective
and has equal source and target dimensions for $j<m$, hence is an
isomorphism. Applying it to the lowest-degree term of a relation proves
the assertion. Since $\mathcal R_D^{m+1}=0$, the kernel is exactly
\[
 W\oplus S_{\ge m+1},\qquad W\subset S_m,\quad
 \operatorname{codim}W=r.
\]
The construction is regular in families, because all multiplication
maps involved have constant rank.

Let $\mathcal A$ be the universal rank-$d$ terminal-algebra bundle on
$\Gr(r,S_m^*)$. A frame of $\mathcal A$ transports its multiplication
and its ordered degree-one generators to the fixed vector space.
Conversely, the preceding construction recovers the terminal quotient
and its frame from an algebra law with generators. These are inverse
regular constructions. Thus the full fixed-Hilbert-function law space
with generators identifies with the frame bundle of $\mathcal A$.
On the dense orbit the corresponding point of the Grassmannian lies
in $\GL_k\cdot U$. Taking reduced closures identifies $P$, near the
chosen point, with an open restriction of that frame bundle over $Y_U$.
One may also use Theorem~\ref{thm:terminal-system-degenerations} to
identify the closed points; both spaces have their reduced structures.
The resulting projection to $Y_U$ is smooth of relative dimension
$d^2$.

Choose the point of this common cover corresponding to the usual
generators of $A_{U'}$. Completion of a smooth morphism at a $K$-point
is a power series extension, giving \eqref{eq:algebra-completions}.
\end{proof}

\begin{lemma}[Appending reduced factors]
\label{lem:padding}
Put $s=N-d$. The algebra orbit-closure germ at
$A_{U'}\times K^s$ is smoothly equivalent to the germ of $Z_U$ at
$A_{U'}$, with additional smooth dimension $N^2-d^2$.
More precisely their completed local rings differ by a power series
extension of that dimension on the $Z_U$ side.
\end{lemma}
\begin{proof}
Near $A_{U'}\times K^s$ the trace pairing in its reduced algebra orbit
closure has constant rank $s+1$. Its kernel and all its powers are
vector bundles. The quotient by this nilpotent radical is a finite
locally free algebra with etale fibres, hence is finite etale after
shrinking. Etale-locally order its primitive idempotents and lift them
uniquely through the nilpotent ideal. The lifted factors have constant
ranks $d,1,\ldots,1$. The rank-$d$ factor is distinguished by its rank,
and the $s$ rank-one factors have their canonical unit vectors. Ordering
the latter uses a finite $\mathfrak S_s$ cover; there are no additional
$\GL_1$ quotients, since the units already fix their bases.

The rank-$d$ factor is a law in $Z_U$, locally: extracting it in a
frame maps the dense orbit to the orbit of $A_U$, so continuity gives
membership in $Z_U$. Conversely, append $s$ fixed reduced factors to a
law in $Z_U$ and transport by any element of $\GL_N$.
After the stated etale ordering, these constructions identify the
relevant open germ with the associated bundle
\[
 \GL_N\times^{\GL_d} Z_U.
\]
Here $\GL_d$ changes the frame of the rank-$d$ summand. Locally the
homogeneous space $\GL_N/\GL_d$ parametrizes that summand and the
ordered rank-one unit vectors, and has dimension $N^2-d^2$.
Its frame torsor is locally trivial, so the associated bundle is locally
a product with a smooth variety of that dimension. Etale localization
at a $K$-point does not change the completed local ring.
\end{proof}

\begin{lemma}[Normalizing two invertible slices]
\label{lem:binding-normalization}
Let $C$ be a commutative unital algebra of dimension $N$, and let $C'$
be a unital point of its algebra orbit closure. Near the multiplication
tensor of $C'$, its tensor orbit closure has the same local singularity
as the algebra orbit closure, with an additional smooth factor of
dimension $2(N^2-N)$.
\end{lemma}
\begin{proof}
Regard a tensor as a bilinear map $T:E\times F\to G$, and fix
$e_1\in E$, $e_2\in F$ corresponding to the unit vectors at the
target. On the open set where the maps
\[
 B_T=T(-,e_2):E\to G,\qquad A_T=T(e_1,-):F\to G
\]
are invertible, set
\[
 c_T=T(e_1,e_2),\qquad
 \mu_T(x,y)=T(B_T^{-1}x,A_T^{-1}y).
\]
Since $B_Te_1=A_Te_2=c_T$, the vector $c_T$ is a two-sided unit for
$\mu_T$.

For completeness, on the dense tensor orbit write
$T(u,v)=h(f(u)g(v))$, where multiplication is that of $C$ and
$f,g,h$ are invertible linear maps. Put $\alpha=f(e_1)$ and
$\beta=g(e_2)$. The invertible slices imply that $\alpha$ and
$\beta$ are units of $C$. If $x=h(p)$ and $y=h(q)$, then
\[
 \mu_T(x,y)=h\bigl(pq(\alpha\beta)^{-1}\bigr).
\]
Hence $p\mapsto h(\alpha\beta p)$ is an algebra isomorphism
$C\to(G,\mu_T,c_T)$. Commutativity and associativity are polynomial
identities and therefore extend to the reduced tensor orbit closure
on this open set. The normalized laws belong to the algebra orbit
closure by continuity.

Conversely, given a law $(\mu,c)$ in that algebra orbit closure and
invertible maps $B:E\to G$, $A:F\to G$ satisfying
$Be_1=Ae_2=c$, the formula
\[
 T(u,v)=\mu(Bu,Av)
\]
reconstructs a tensor in the tensor orbit closure. These constructions
are inverse and regular on the specified opens. For fixed $(\mu,c)$,
each of $A,B$ varies in a smooth open subset of an affine space of
dimension $N^2-N$. The constraints are locally trivial as $c$ varies
among nonzero vectors. Thus the tensor germ is the algebra germ times
a smooth factor of dimension $2(N^2-N)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:singularity-transfer}]
Combine Lemmas~\ref{lem:generator-frames}, \ref{lem:padding}, and
\ref{lem:binding-normalization}. The smooth dimension on the
Grassmannian side is
\[
 d^2+(N^2-d^2)+2(N^2-N)=3N^2-2N,
\]
while the generator space contributes $k(d-1)$ on the tensor side.
This gives \eqref{eq:stable-completions} and the asserted common smooth
local comparison. Normality, Cohen--Macaulayness, and rational
singularities are invariant under these smooth local comparisons.
For Cohen--Macaulay defect, both dimension and depth increase by the
number of power series variables. Geometric branches correspond to
the minimal primes of the completed reduced local ring, so their
number is unchanged. These local rings are excellent, being local
rings of varieties over $K$.

Finally, Theorem~\ref{thm:terminal-system-degenerations} identifies
border rank $N$ with smoothability of $A_{U'}$. Theorems
\ref{thm:terminal-range-quot} and
\ref{thm:trivariate-conic-terminal} give the two stated ranges.
\end{proof}

\newcommand{\uotPS}[1]{[\![\mathbf t_{#1}]\!]}

\section{Polynomial universality of tensor-orbit singularities}
\label{uot:sec:universality}

Throughout this section $K$ is algebraically closed of characteristic
zero, and all orbit closures have their reduced structures. For vector
spaces $A_i$ of positive dimensions $a_i$, put
\[
 G_A=\GL(A_1)\times\GL(A_2)\times\GL(A_3),\qquad
 X_T=\overline{G_A T}\subset A_1\otimes A_2\otimes A_3.
\]
For a complete local ring $R$, write $R\uotPS{c}$ for its extension
by $c$ formal power series variables.

\begin{theorem}[Polynomial universality of tensor-orbit germs]
\label{uot:thm:main}
Fix $a_1,a_2,a_3\ge1$ and put $D=\max_i a_i$. Define
\begin{align*}
 P_{i,+}&=D+2i-1,& P_{i,-}&=D+2i,\\
 b_{i,+}&=P_{i,+}-a_i,&b_{i,-}&=P_{i,-}-a_i,\\
 e_i&=a_i+b_{i,+}+b_{i,-},&n&=1+\sum_i e_i,\\
 R&=1+\sum_i\left\{
    \binom{P_{i,+}+1}{2}+\binom{P_{i,-}+1}{2}
                       -\binom{a_i+1}{2}\right\},\\
 h&=\sum_i\{a_i^2+b_{i,+}^2+b_{i,-}^2
                         +a_i(b_{i,+}+b_{i,-})\},\\
 k&=n+R,&d&=\binom{k+2}{2}+1.
\end{align*}
Finally set
\begin{align}
 q&=\binom{n+2}{3}-[u^3]\left((1+u)
            \prod_{i=1}^3(1+e_i u+b_{i,+}b_{i,-}u^2)\right),
             \label{uot:eq:q-count}\\
 \beta&=k^2-nR-h-2+q.\label{uot:eq:beta}
\end{align}
For every $N\ge d$ there is an explicit regular encoding
$T\mapsto\mathcal T_N(T)$ into $N\times N\times N$ tensors with
the following properties.
\begin{enumerate}
\item Every $\mathcal T_N(T)$ is concise and has border rank $N$.
\item For every pair $T,T'$, including zero or nonconcise tensors,
\begin{equation}\label{uot:eq:order}
 T'\in X_T\quad\Longleftrightarrow\quad
 \mathcal T_N(T')\in\overline{\GL_N^3\mathcal T_N(T)}.
\end{equation}
\item If $T'\in X_T$ and
$\mathcal X_{T,N}=\overline{\GL_N^3\mathcal T_N(T)}$, then
\begin{equation}\label{uot:eq:main-completion}
 \widehat\OO_{\mathcal X_{T,N},\mathcal T_N(T')}
       \uotPS{k(d-1)}
 \ \cong\
 \widehat\OO_{X_T,T'}\uotPS{3N^2-2N+\beta}.
\end{equation}
The two pointed orbit closures admit a common smooth local comparison.
\end{enumerate}
The construction factors through one cubic in $k=O(D^2)$ variables.
Its terminal algebra has Hilbert function
$\bigl(1,k,\binom{k+1}{2},1\bigr)$, and $d=O(D^4)$.
With fixed coordinate choices, the encoding is polynomial in the input
coefficients and uses polynomially many arithmetic operations in the
input dimensions when $N=d$.
\end{theorem}

Thus every individual three-tensor orbit-closure singularity, at every
point of that orbit closure, occurs up to smooth equivalence at a
concise tensor of minimal border rank, with a polynomial dimension
increase. Normality, Cohen--Macaulayness, rational singularities,
Cohen--Macaulay defect and the number of geometric branches transfer.
The assertion concerns the individual orbit closures. It does not
assert that arbitrary schemes occur as such singularities, or identify
the singularity of an ambient secant variety with that of an orbit
subvariety.

\subsection{Local reconstruction and homogeneous fibres}

We first record the two geometric principles used to control the
local schemes, rather than only the closed-point orbit relation.

\begin{lemma}[Proper reconstruction from a reduced point fibre]
\label{uot:lem:proper}
Let $p:Z\to Y$ be a proper surjective morphism of finite-type
$K$-schemes with $Y$ reduced. If the scheme-theoretic fibre over a
closed point $y$ is $\Spec K$, then $p$ is an isomorphism over an
open neighbourhood of $y$.
\end{lemma}
\begin{proof}
A proper morphism is finite near a finite fibre
\cite[Tag 02OH]{Stacks}. After shrinking, write
$\mathcal B=p_*\OO_Z$. The unit map $\OO_Y\to\mathcal B$ is
surjective on the fibre at $y$. Nakayama's lemma makes its cokernel
zero near $y$, so $p$ is a closed immersion there. Surjectivity on
underlying spaces makes the kernel ideal have radical zero. The
reducedness of $Y$ makes the kernel zero.
\end{proof}

A finite-type fibre with one geometric point and zero tangent space
is $\Spec K$: its Artinian local ring has
$\mathfrak m/\mathfrak m^2=0$, so Nakayama gives $\mathfrak m=0$.

\begin{lemma}[Equivariant local product]
\label{uot:lem:associated}
Let $G$ be smooth, let $H\subset G$ be a smooth closed subgroup,
and suppose $G\to G/H$ has Zariski local sections. Let a reduced
$G$-variety $Y$ have a dense orbit $Gx$ and an equivariant morphism
$\pi:Y\to G/H$ with $\pi(x)=eH$. Then, for $F=\pi^{-1}(eH)$,
\[
 Y\simeq G\times^H F.
\]
The fibre is reduced and $Hx$ is dense in it. If $F$ is locally
closed in an $H$-variety $W$, its germ is the germ of
$\overline{Hx}\subset W$. The germ of $Y$ is this germ times a
smooth factor of dimension $\dim G/H$.
\end{lemma}
\begin{proof}
The maps $(g,f)\mapsto(g,gf)$ and
$(g,y)\mapsto(g,g^{-1}y)$ identify $G\times F$ with
$Y\times_{G/H}G$. Descent gives the associated bundle. The latter
pullback is smooth over the reduced scheme $Y$, and hence is reduced;
faithful flatness makes $F$ reduced. The pullback of the dense open
orbit is $G\times Hx$ and is dense, since a smooth surjection is open.
Thus $Hx$ is dense in $F$. A reduced locally closed subvariety is
open in its reduced closure, which here is $\overline{Hx}$.
A local section of $G\to G/H$ gives the claimed product.
\end{proof}

\subsection{Quadratic markers that retain every tensor factor}

Choose spaces $B_{i,\pm}$ of dimensions $b_{i,\pm}$ and set
\begin{align*}
 E_i&=A_i\oplus B_{i,+}\oplus B_{i,-},&
 E_{i,\pm}&=A_i\oplus B_{i,\pm},\\
 E&=Kt\oplus E_1\oplus E_2\oplus E_3,&
 Q&=Kt^2\oplus\bigoplus_{i=1}^3
          \bigl(\Sym^2E_{i,+}+\Sym^2E_{i,-}\bigr)
          \subset\Sym^2E.
\end{align*}
Thus $\dim E=n$ and $\dim Q=R$. We regard the original tensor
space as the multilinear cubic subspace
\[
 M=A_1\otimes A_2\otimes A_3\subset\Sym^3E,
 \qquad T\longmapsto f_T.
\]
Let $I_3=EQ\subset\Sym^3E$ be the image of multiplication.

\begin{lemma}[Marker stabilizer and residual space]
\label{uot:lem:quadratic-markers}
The stabilizer $H_Q\subset\GL(E)$ of $Q$ is
\[
 H_Q=\GL(Kt)\times\prod_{i=1}^3 H_i,
 \qquad
 H_i=\left\{
 \begin{pmatrix}
  g_i&u_{i,+}&u_{i,-}\\
  0&g_{i,+}&0\\
  0&0&g_{i,-}
 \end{pmatrix}\right\},
\]
where the diagonal blocks are invertible and the off-diagonal blocks
are arbitrary. In particular $\dim H_Q=1+h$. Both $M$ and $I_3$
are $H_Q$-invariant, $M\cap I_3=0$, and the action on $M$ is
exactly the original $G_A$ action. Moreover $\dim I_3=q$, with
$q$ as in~\eqref{uot:eq:q-count}.
\end{lemma}
\begin{proof}
The square locus of $Q$ is
\[
 \{[v]\in\mathbb P(E):v^2\in Q\}
 =\{[t]\}\ \sqcup\ \bigsqcup_{i=1}^3
       \bigl(\mathbb P(E_{i,+})\cup\mathbb P(E_{i,-})\bigr).
\]
Indeed, missing cross terms force a vector first to lie in $Kt$ or
one $E_i$, and within $E_i$ to have zero $B_{i,+}$ or zero
$B_{i,-}$ component. Here $2$ is invertible. The seven displayed
projective subspaces are the irreducible components. Their dimensions
are pairwise distinct by the choices of $P_{i,\pm}$, and the two
components within each $E_i$ are incomparable because both
$B_{i,\pm}$ are nonzero. Thus a stabilizer fixes each component,
and recovers
\[
 A_i=E_{i,+}\cap E_{i,-},\qquad E_i=E_{i,+}+E_{i,-}.
\]
This gives the displayed block group; conversely that group preserves
$Q$. Characteristic-zero group schemes are smooth, so there is no
additional infinitesimal stabilizer
\cite[Tag 047N]{Stacks}.

The action on $M$ factors through the three arbitrary blocks $g_i$;
the auxiliary blocks and the unipotent blocks act trivially on $M$.
Choose a basis adapted to the displayed decomposition. Then $Q$ is
spanned by quadratic monomials, and every monomial in $I_3$ has
either two variables in some $E_{i,+}$ or $E_{i,-}$, or a factor
$t^2$. No monomial in $M$ has this property, so $M\cap I_3=0$.

The monomials in $\Sym E/(Q)$ are obtained independently from $t$
and the three $E_i$. The $t$ factor has Hilbert series $1+u$.
The $E_i$ factor has Hilbert series
$1+e_i u+b_{i,+}b_{i,-}u^2$: its only surviving quadratic
monomials use one variable from each $B_{i,+},B_{i,-}$, and no
cubic survives within this factor. Multiplying the four series and
taking the degree-three coefficient gives~\eqref{uot:eq:q-count}.
\end{proof}

The orbit $\GL(E)/H_Q$ has Zariski local sections. Indeed it is
also the orbit of the ordered data $(Kt,E_{i,+},E_{i,-})$, since
these data and $Q$ have the same smooth stabilizer. Choose local
frames for $Kt$ and the intersections $A_i$, local complements in
$E_{i,\pm}$, and frames of those complements. Together they give
a frame of $E$ mapping the fixed data to the varying data.

\subsection{One cubic and its intrinsic auxiliary directions}

Choose a basis $q_0,\ldots,q_{R-1}$ of $Q$, and let
$Y$ have basis $y_0,\ldots,y_{R-1}$. Put
\begin{equation}\label{uot:eq:single-cubic}
 V=E\oplus Y,\qquad
 C=\sum_{j=0}^{R-1}y_jq_j,\qquad
 F_T=C+f_T\in\Sym^3V.
\end{equation}
We choose the basis so that $q_0$ is the sum of the squares of all
coordinate variables of $E$. Starting with the monomial basis of
$Q$, replace $t^2$ by this sum and leave the other basis elements
unchanged. In particular $q_0$ is nondegenerate, and the coefficient
of $y_0t^2$ in every $F_T$ is one. Thus $T\mapsto[F_T]$ is a
regular map to a fixed projective affine chart for every input,
including zero. Write
\[
 Z_T=\overline{\GL(V)[F_T]}\subset\mathbb P(\Sym^3V).
\]

\begin{proposition}[Polynomial cubic local comparison]
\label{uot:prop:single-cubic}
Every $F_T$ is concise as a cubic. For all tensors $T,T'$,
\[
 [F_{T'}]\in Z_T\quad\Longleftrightarrow\quad T'\in X_T.
\]
If these equivalent conditions hold, the two germs have a local
product comparison and
\begin{equation}\label{uot:eq:cubic-completion}
 \widehat\OO_{Z_T,[F_{T'}]}
 \cong\widehat\OO_{X_T,T'}\uotPS{\beta}.
\end{equation}
\end{proposition}
\begin{proof}
The $G_A$ action on $E$ preserves $Q$, and can be extended to $Y$
by the contragredient of its action on $Q$. This fixes $C$ and
sends $F_T$ to $F_{gT}$. Continuity gives the forward construction
of degenerations. We prove the converse and local comparison by
recovering the auxiliary directions scheme-theoretically.

\paragraph{A unique reduced isotropic subspace.}
For $a\in E^*$ and $b\in Y^*$, write $D_{a+b}$ for the
constant directional derivative. The $Y$-linear part of
$D_{a+b}^2F_T$ is
\[
 2\sum_j q_j(a)y_j.
\]
If $D_{a+b}^2F_T=0$, then every element of $Q$ vanishes at $a$.
Since $Q$ contains every coordinate square, this forces $a=0$.
Conversely $D_bD_{b'}F_T=0$ for every $b,b'\in Y^*$.
Consequently $W_0=Y^*\subset V^*$ is the only $R$-dimensional
subspace $W$ such that all $D_wD_{w'}F_T$ vanish.

Consider the closed incidence
\begin{equation}\label{uot:eq:isotropic-incidence}
 \mathcal I=\{([F],W)\in\mathbb P(\Sym^3V)\times\Gr(R,V^*):
            D_wD_{w'}F=0\text{ for all }w,w'\in W\}.
\end{equation}
Its projection to the first factor is proper. We now show that its
scheme-theoretic fibre at every $[F_T]$ is the reduced point $W_0$.
A tangent vector at $W_0$ is a map $A:Y^*\to E^*$. For the graph
$b+\epsilon A(b)$, the first-order isotropy equation is
\begin{equation}\label{uot:eq:isotropic-tangent}
 D_{A(b)}q_{b'}+D_{A(b')}q_b=0,
 \qquad q_b=\sum_j b(y_j)q_j.
\end{equation}
Let $b_0,\ldots,b_{R-1}$ be the basis dual to the $y_j$.
The equation for $b=b'=b_0$ gives $D_{A(b_0)}q_0=0$;
nondegeneracy of $q_0$ gives $A(b_0)=0$. The equations for
$(b_0,b_j)$ then give $D_{A(b_j)}q_0=0$, and hence
$A(b_j)=0$ for every $j$. Thus the tangent space of the fibre is
zero. The unique-point and zero-tangent test above proves that the
fibre is $\Spec K$.

If $[F_{T'}]\in Z_T$, base-change the incidence to the reduced
variety $Z_T$. Its projection is surjective because its proper image
contains the dense orbit. Lemma~\ref{uot:lem:proper} therefore
recovers $W$ regularly near $[F_{T'}]$. Taking translates gives an
invariant open containing the target and the dense orbit. The
recoveries agree on overlaps by uniqueness. We recover
$E=W^\perp\subset V$ on this open.

\paragraph{The recovered principal part.}
The incidence equations imply that $F$ has degree at most one in
the quotient variables $V/E$. Equivalently, it lies in the intrinsic
subspace of $\Sym^3V$ whose associated quotient is
$(V/E)\otimes\Sym^2E$, with kernel $\Sym^3E$.
Its principal part is therefore a regular projective tensor
\[
 [\overline F]\in\mathbb P((V/E)\otimes\Sym^2E).
\]
Its contraction map $(V/E)^*\to\Sym^2E$ has rank $R$ at the
dense orbit and at the target. Restrict to the rank-$R$ open and
let $Q_F$ be its image. The recovered data are
\[
 (E,Q_F,[\overline F]),
\]
with $[\overline F]$ a nondegenerate pairing between $(V/E)^*$
and $Q_F$. Their value at the target is
$b_0=(E,Q,[C])$. Their values lie in the closure of the orbit of
$b_0$. That orbit is open in its closure, so we restrict to its
inverse image, an invariant open still containing the target and
the dense orbit.

\paragraph{The homogeneous base and its stabilizer.}
Let $G=\GL(V)$ and let $H$ stabilize $b_0$. In blocks $E\oplus Y$,
an element of $H$ has arbitrary upper-right block $Y\to E$, its
$E$ block is some $g\in H_Q$, and its $Y$ block is determined by
$g$ and a scalar $c\in K^*$ through
\[
 (g\otimes g\otimes g_Y)C=cC.
\]
More explicitly, if $\rho(g)$ is the matrix of $\Sym^2g$ on $Q$,
then $g_Y=c\rho(g)^{-\mathsf T}$. Thus
\[
 H\simeq\operatorname{Hom}(Y,E)\rtimes(H_Q\times\mathbb G_m),
 \qquad\dim H=nR+h+2.
\]
In particular $H$ is smooth and
\begin{equation}\label{uot:eq:base-dimension}
 \dim G/H=k^2-nR-h-2.
\end{equation}
The quotient map has Zariski local sections. First choose a frame of
$E$ adapted to its quadratic marker data as above, and choose a
local complement of $E$ in $V$. Next choose a local representative
of the projective principal part. Its nondegenerate pairing
determines a frame of $V/E$, which can be lifted to the chosen
complement. These choices give the required local element of $G$.

\paragraph{The exact residual fibre.}
Apply Lemma~\ref{uot:lem:associated} to the recovered-data map.
With the data fixed at $b_0$, every projective cubic in the fibre
has a unique representative $C+f$ with $f\in\Sym^3E$. This
identifies the fixed-data fibre with a locally closed subvariety of
the affine space $\Sym^3E$. This normalization is carried out
directly in projective space; no affine/projective formal variable
is cancelled.

Under $H$, the normalized residual action has the form
\[
 f\longmapsto c^{-1}\bigl((\Sym^3g)f+i\bigr),
 \qquad i\in I_3.
\]
For fixed $g,c$, every $i\in I_3$ occurs: changing the shear
$Y\to E$ gives precisely the image of the surjective multiplication
map $E\otimes Q\to I_3$. By
Lemma~\ref{uot:lem:quadratic-markers}, $M\cap I_3=0$ and $H_Q$
acts on $M$ exactly as $G_A$. Multiplication of a tensor by the
additional scalar $c^{-1}$ is already included in $G_A$. Hence the
normalized $H$-orbit of $f_T$ is exactly
\[
 I_3+G_A f_T\simeq I_3\times G_A T,
\]
and its reduced affine closure is exactly $I_3\times X_T$.
This statement includes $T=0$ and the point corresponding to any
$T'=0$. The associated-bundle lemma now identifies the local fibre
with this orbit-closure germ, and its product with the smooth base
of dimension~\eqref{uot:eq:base-dimension} proves
\eqref{uot:eq:cubic-completion}. It also gives the reverse
degeneration implication.

Finally, $F_T$ is concise. If $D_{a+b}F_T=0$, its $Y$-linear
coefficients give $D_aq_j=0$ for all $j$. The coordinate squares
force $a=0$. Then $q_b=0$, so $b=0$ by independence of the $q_j$.
Thus the first derivative map $V^*\to\Sym^2V$ is injective.
\end{proof}

\subsection{The polynomial-size terminal algebra}

\begin{proof}[Proof of Theorem~\ref{uot:thm:main}]
For the cubic in~\eqref{uot:eq:single-cubic}, put
\[
 S=\Sym(V^*),\qquad
 A_T=S/\bigl((KF_T)^\perp\oplus S_{\ge4}\bigr),
 \qquad U_T=KF_T\in\Gr(1,\Sym^3V).
\]
Here $(KF_T)^\perp\subset S_3$ is the kernel of the differential
pairing with $F_T$. This is the terminal algebra with $m=3$, $r=1$,
embedding dimension $k$, and length
$d=1+k+\binom{k+1}{2}+1=\binom{k+2}{2}+1$.
It is smoothable by Theorem~\ref{thm:terminal-range-quot}.
Let $\mathcal T_N(T)$ be the multiplication tensor of
$A_T\times K^{N-d}$. Its unit makes all three flattenings concise,
and smoothability gives border rank $N$ by
Theorem~\ref{thm:terminal-system-degenerations}.

The same theorem identifies the orbit-closure order of these tensors
with that of the lines $U_T$. Proposition~\ref{uot:prop:single-cubic}
therefore proves~\eqref{uot:eq:order}. Applying
Theorem~\ref{thm:singularity-transfer} with $m=3,r=1$ gives
\[
 \widehat\OO_{\mathcal X_{T,N},\mathcal T_N(T')}
         \uotPS{k(d-1)}
 \cong\widehat\OO_{Z_T,[F_{T'}]}\uotPS{3N^2-2N}.
\]
Substitute~\eqref{uot:eq:cubic-completion} to obtain
\eqref{uot:eq:main-completion}. Every step was induced by a local
product or a common smooth cover, giving the smooth comparison.

We make the regularity and size of the final encoding explicit.
The coefficient of $y_0t^2$ in $F_T$ is the constant one, and this
monomial is disjoint from the input terms $f_T$. For the ordinary
differential pairing choose the fixed element
$p_0=\frac12(y_0^*)(t^*)^2\in S_3$, so that
$\langle p_0,F_T\rangle=1$ for every $T$. On a fixed vector space
use the basis consisting of $1$, all degree-one monomials, all
degree-two monomials, and one final vector $\omega$. Products of
total degree at most two are the usual monomial products. A product
with total degree three is
\[
 p\longmapsto\langle p,F_T\rangle\omega,
\]
and every product of positive-degree factors with total degree at
least four is zero. This is precisely $A_T$, with $\omega$ the
class of $p_0$. Its structure constants are affine-linear in the
coefficients of $T$. Appending the reduced factors is constant in
those coefficients. Consequently this defines a regular tensor
encoding on the entire affine input space with no choice of a
nonvanishing input coefficient.

The displayed marker dimensions give $n=O(D)$ and $R=O(D^2)$,
so $k=O(D^2)$ and $d=O(D^4)$. All marker coefficients are fixed
integers, the normalization uses only the constant $1/2$, and the
remaining coefficients are copied from $T$ with fixed differential
factors. Producing even the full dense multiplication tensor for
$N=d$ therefore uses polynomially many arithmetic operations in
the input dimensions. This is a statement in the algebraic
arithmetic model; no additional assertion about bit complexity or
testing orbit-closure membership is needed.
\end{proof}

\begin{corollary}[Isomorphism reflection and TI-completeness]
\label{uot:cor:ti-complete}
For every pair of tensors of the fixed input format,
\[
 T'\in G_A T
 \quad\Longleftrightarrow\quad
 \mathcal T_d(T')\in\GL_d^3\mathcal T_d(T).
\]
Thus tensor isomorphism restricted to concise tensors of minimal
border rank is polynomially equivalent, in the algebraic arithmetic
model, to unrestricted three-tensor isomorphism. In particular this
promised class is TI-complete. The hardness already holds for the
multiplication tensors of the terminal algebras of Hilbert function
$\bigl(1,k,\binom{k+1}{2},1\bigr)$ constructed above.
\end{corollary}
\begin{proof}
The construction is equivariant up to the indicated changes of basis,
so input isomorphism implies output isomorphism. Conversely, output
isomorphism gives degeneration in both directions. By
\eqref{uot:eq:order}, the same is true of the inputs. Two algebraic
group orbits that lie in each other's closures have the same closure
and are both dense open subsets of it, hence are the same orbit.
The reduction has polynomial size by Theorem~\ref{uot:thm:main};
the reverse reduction simply forgets the minimal-border-rank promise.
The term TI-completeness uses the tensor-isomorphism equivalences
of~\cite{uotGQ}.
\end{proof}

\subsection{Relation to isomorphism reductions}
\label{uot:sec:context}

Grochow and Qiao proved polynomial reductions between tensor
isomorphism and cubic-form equivalence \cite{uotGQ}. An isomorphism
reduction by itself does not identify local orbit-closure schemes.
Here the intrinsic isotropic-subspace incidence has a unique
\emph{reduced} fibre, the marker data form a homogeneous base, and
the exact residual fibre is $I_3\times X_T$. These three facts
prove both degeneration reflection and the local comparison,
uniformly at zero and at every loss of tensor support. The subsequent
terminal layer has fixed degree three and dimension one, which
keeps the smoothability step polynomial in size.

\providecommand{\agoSL}{\operatorname{SL}}
\providecommand{\agoStab}{\operatorname{Stab}}
\providecommand{\agoGm}{\mathbb G_m}
\providecommand{\agops}[1]{[\![\mathbf z_{#1}]\!]}
\section{Universality for affine algebraic-group orbit germs}
\label{ago:sec:main}

Throughout, $\kk$ is algebraically closed of characteristic zero.
Algebraic groups are affine and of finite type. All orbit closures carry
their reduced induced structures. A \emph{common smooth comparison} of
pointed varieties $(X,x)$ and $(Y,y)$ means a pointed finite-type scheme
$(Z,z)$ with morphisms to both varieties which are smooth at $z$ and send
$z$ to the indicated points. A chain of such comparisons gives smooth
equivalence. If the residue fields are $\kk$, a comparison implies an
isomorphism
\[
 \widehat\OO_{X,x}\agops{a}\simeq\widehat\OO_{Y,y}\agops{b}
\]
for some $a,b\geq0$. We use the geometric comparisons themselves and
never infer a comparison by cancelling formal variables. Here
$R\agops{e}$ denotes $R[\![z_1,\ldots,z_e]\!]$ for an integer $e\geq0$.

\begin{theorem}[Universality for algebraic-group orbit germs]
\label{ago:thm:main}
Let $H$ be an affine algebraic group and let $W$ be a finite-dimensional
rational $H$-module. There are integers $k,d>0$, with
\[
 d=\binom{k+2}{2}+1,
\]
and, for every $N\geq d$, an affine-linear map
\[
 \Phi_N:W\longrightarrow \kk^N\otimes\kk^N\otimes\kk^N
\]
with the following properties.
\begin{enumerate}
\item Every $\Phi_N(w)$ is concise and has border rank $N$. It is the
multiplication tensor of a smoothable commutative algebra
$A_w\times\kk^{N-d}$, where $A_w$ has Hilbert function
$\bigl(1,k,\binom{k+1}{2},1\bigr)$.
\item For every $w,w'\in W$,
\[
 w'\in\overline{Hw}\quad\Longleftrightarrow\quad
 \Phi_N(w')\in\overline{\GL_N^3\Phi_N(w)}.
\]
The same map preserves and reflects isomorphism of orbits.
\item Whenever $w'\in\overline{Hw}$, the pointed varieties
\[
 (\overline{Hw},w')\quad\text{and}\quad
 (\overline{\GL_N^3\Phi_N(w)},\Phi_N(w'))
\]
are smoothly equivalent. Their completed local rings become isomorphic
after adjoining finitely many formal variables on the two sides.
\end{enumerate}
The assertions include $w=0$, $w'=0$, nonfaithful representations, and
disconnected or nonreductive $H$.
\end{theorem}

\begin{corollary}[Affine actions]
\label{ago:cor:affine-actions}
Let $H$ act on a reduced affine finite-type $\kk$-scheme $X$. There is a
regular map from $X$ to concise tensors of minimal border rank which
preserves and reflects all its orbit degenerations and all its
orbit-closure germs as in Theorem~\ref{ago:thm:main}.
\end{corollary}
\begin{proof}
Choose a finite-dimensional $H$-stable space of generators of $\kk[X]$.
The dual gives an equivariant closed immersion $X\hookrightarrow W$
into a finite-dimensional rational module. Orbit closures in $X$ and in
$W$ coincide, because $X$ is closed and invariant. Restrict the map of
Theorem~\ref{ago:thm:main}. This uses no assumption that an individual orbit
is affine.
\end{proof}

\begin{corollary}[Projective orbit germs]
\label{ago:cor:projective-actions}
Let $H$ act linearly on $W$. Every individual $H$-orbit-closure germ
in $\mathbb P(W)$ occurs, up to smooth equivalence, at a concise
minimal-border-rank tensor in an individual tensor orbit closure.
The same holds in every equivariantly closed projective subvariety
of $\mathbb P(W)$.
\end{corollary}
\begin{proof}
For nonzero lifts $w,w'$, let $H\times\agoGm$ act on $W$ by
$(h,a)w=ahw$. The affine orbit closure is the reduced cone over
$\overline{H[w]}$. Away from the vertex its map to this projective
orbit closure is a $\agoGm$-torsor, Zariski locally trivial on the usual
projective coordinate charts. Thus its germ at $w'$ differs from
the projective germ at $[w']$ by one smooth variable. Apply
Theorem~\ref{ago:thm:main} to $H\times\agoGm$. An invariant closed
projective subvariety contains each of its orbit closures. This
argument uses vector lifts and does not assert a global regular map
from projective space into the affine tensor space.
\end{proof}

Theorem~\ref{ago:thm:main} is an existence and local-geometry assertion for
general algebraic groups. The group-dependent observable embedding and
the extension of its module may be large. The polynomial bound below
applies when the input is an explicit finite diagram of bilinear maps;
it does not assert an algorithmic bound for arbitrary presentations of
$H$ and $W$.

\subsection{The terminal-algebra input}

We use Theorems~\ref{thm:terminal-range-quot},
\ref{thm:terminal-system-degenerations}, and
\ref{thm:singularity-transfer} in the following cubic case.

\begin{proposition}[Terminal cubic comparison]
\label{ago:prop:terminal-input}
Let $V$ have dimension $k$ and let $0\ne F\in\Sym^3V$. Put
\[
 A_F=\Sym(V^*)/\bigl((\kk F)^\perp\oplus\Sym^{\geq4}(V^*)\bigr).
\]
This is a smoothable algebra of length $d=\binom{k+2}{2}+1$ and Hilbert
function $\bigl(1,k,\binom{k+1}{2},1\bigr)$. For $N\geq d$, let $T_N(F)$
be the multiplication tensor of $A_F\times\kk^{N-d}$. It is concise of
border rank $N$. For nonzero $F,F'$, the tensor degeneration
$T_N(F)\rightsquigarrow T_N(F')$ is equivalent to
$[F']\in\overline{\GL(V)[F]}$. At such a pair there is a common smooth
comparison, and
\begin{equation}\label{ago:eq:terminal-comparison}
 \widehat\OO_{\overline{\GL_N^3T_N(F)},T_N(F')}\agops{k(d-1)}
 \simeq
 \widehat\OO_{\overline{\GL(V)[F]},[F']}\agops{3N^2-2N}.
\end{equation}
If all cubics in a family have one fixed coefficient equal to one, the
terminal multiplication tensors can be written on a fixed vector space
with structure constants affine-linear in the cubic coefficients.
\end{proposition}

All further group encodings and local comparisons are proved below.
They do not require an unproved universality theorem for wild quivers.

\subsection{Two geometric lemmas}

\begin{lemma}[Reconstruction from a reduced point fibre]
\label{ago:lem:proper}
Let $p:Z\to Y$ be proper and surjective, with $Y$ reduced. If the
scheme-theoretic fibre over a closed point $y$ is $\Spec\kk$, then $p$
is an isomorphism over a neighbourhood of $y$.
\end{lemma}
\begin{proof}
A proper morphism is finite near a finite fibre
\cite[Tag 02OH]{Stacks}. After shrinking, the cokernel of
$\OO_Y\to p_*\OO_Z$ vanishes by Nakayama's lemma. Thus $p$ is a closed
immersion. Its kernel has radical zero because the underlying map is
surjective, and is zero because $Y$ is reduced.
\end{proof}

\begin{lemma}[Orbit fibres over a homogeneous base]
\label{ago:lem:homogeneous}
Let $G$ be smooth, let $H\subset G$ be smooth, and let a reduced
$G$-scheme $Y$ have dense orbit $Gy$. Suppose there is an equivariant
map $Y\to G/H$ taking $y$ to $eH$. Then, with $F$ the fibre over $eH$,
\[
 Y\times_{G/H}G\simeq G\times F,
 \qquad (g,f)\longmapsto(g,gf).
\]
The fibre is reduced and $Hy$ is dense in it. Thus, if $F$ is locally
closed in an affine $H$-variety, its germ is that of $\overline{Hy}$.
The maps from $G\times F$ to $Y$ and to $F$ are smooth. If $G\to G/H$
has Zariski local sections, the comparison is a local product by the
smooth base of dimension $\dim G-\dim H$.
\end{lemma}
\begin{proof}
The inverse of the displayed map sends $(g,z)$ to $(g,g^{-1}z)$.
The base change of $G\to G/H$ is smooth, so its source is reduced.
Faithfully flat descent makes $F$ reduced. A smooth surjection is open,
so the inverse image of the dense open orbit is dense. This inverse
image is $G\times Hy$, proving the density assertion. A reduced
locally closed subscheme is open in its reduced closure. Finally,
$G\to G/H$ is a smooth torsor, and a local section gives the asserted
product. Even without a Zariski section the two displayed smooth maps
give the required common comparison.
\end{proof}

\subsection{Cubic encodings with arbitrarily many labelled factors}

The cubic construction used in Theorem~\ref{uot:thm:main} extends to any finite number
of labelled factors. We supply the proof because the extra factors
allow duality constraints and repeated occurrences of a vector space.

Let $A_1,\ldots,A_t$ be positive-dimensional spaces, $a_j=\dim A_j$,
and let
\[
 G_A=\prod_{j=1}^t\GL(A_j).
\]
Let $M$ be a direct sum of selected spaces $A_iA_jA_\ell$ with
$i,j,\ell$ pairwise distinct, viewed as a subspace of
$\Sym^3(\bigoplus A_j)$. Repetitions of the same triple are avoided
by taking distinct labelled copies of its factors when needed.

Put $D=\max a_j$ and choose
\[
 P_{j,+}=D+2j-1,\quad P_{j,-}=D+2j,\quad
 b_{j,\pm}=P_{j,\pm}-a_j>0.
\]
Choose spaces $B_{j,\pm}$ of dimensions $b_{j,\pm}$ and put
\begin{align*}
 E_j&=A_j\oplus B_{j,+}\oplus B_{j,-},
 &E_{j,\pm}&=A_j\oplus B_{j,\pm},\\
 E&=\kk t_0\oplus\bigoplus_j E_j,
 &Q&=\kk t_0^2\oplus\bigoplus_j
       (\Sym^2E_{j,+}+\Sym^2E_{j,-}).
\end{align*}
Write $n=\dim E$, $R=\dim Q$, $k=n+R$, and
\begin{align*}
 h&=\sum_j\bigl(a_j^2+b_{j,+}^2+b_{j,-}^2
                     +a_j(b_{j,+}+b_{j,-})\bigr),\\
 q&=\dim(EQ),\qquad \beta=k^2-nR-h-2+q.
\end{align*}
Let $Y$ have basis $y_0,\ldots,y_{R-1}$. Choose a basis
$q_0,\ldots,q_{R-1}$ of $Q$ in which $q_0$ is the sum of the
coordinate squares of $E$, replacing the monomial $t_0^2$ in a
monomial basis. On $V=E\oplus Y$ put
\begin{equation}\label{ago:eq:cubic}
 C=\sum_j y_jq_j,\qquad F_x=C+x\quad(x\in M).
\end{equation}
In particular the coefficient of $y_0t_0^2$ is one for every $x$.

\begin{proposition}[Labelled cubic local product]
\label{ago:prop:labelled-cubic}
Every $F_x$ is concise. For all $x,x'\in M$,
\[
 x'\in\overline{G_Ax}
 \quad\Longleftrightarrow\quad
 [F_{x'}]\in\overline{\GL(V)[F_x]}.
\]
At such a pair there is a local product comparison and
\begin{equation}\label{ago:eq:labelled-completion}
 \widehat\OO_{\overline{\GL(V)[F_x]},[F_{x'}]}
 \simeq\widehat\OO_{\overline{G_Ax},x'}\agops{\beta}.
\end{equation}
For an explicitly given finite collection of factors and cubic
coefficients, the construction has polynomial size.
\end{proposition}
\begin{proof}
\emph{The quadratic marker.}
The square locus of $Q$ is the union of $[t_0]$ and the projective
subspaces $\mathbb P(E_{j,+})$, $\mathbb P(E_{j,-})$. The missing
cross monomials force this assertion, since $2$ is invertible.
Its components have pairwise distinct dimensions. Therefore the
stabilizer of $Q$ preserves each of them and recovers
$A_j=E_{j,+}\cap E_{j,-}$. It is
\[
 H_Q=\GL(\kk t_0)\times\prod_j
 \left\{\begin{pmatrix}
       g_j&u_{j,+}&u_{j,-}\\0&g_{j,+}&0\\0&0&g_{j,-}
       \end{pmatrix}\right\},
 \qquad\dim H_Q=1+h.
\]
Its action on $M$ is exactly $G_A$. Write $I_3=EQ$. Every monomial
of $I_3$ contains two variables in some $E_{j,+}$ or $E_{j,-}$, or
contains $t_0^2$. Every monomial of $M$ uses three different $A_j$.
Consequently $M\cap I_3=0$. Both spaces are $H_Q$-stable.

\emph{Recovery of the auxiliary directions.}
For $a\in E^*$ and $b\in Y^*$, the $Y$-linear coefficients of
$D_{a+b}^2F_x$ are $2q_j(a)$. Since $Q$ contains all coordinate
squares, vanishing forces $a=0$. Thus $Y^*$ is the unique
$R$-plane $W\subset V^*$ on which every double directional
derivative of $F_x$ vanishes. Consider the proper incidence over
$\mathbb P(\Sym^3V)$ defined by this condition and
$W\in\Gr(R,V^*)$.

A tangent vector to its fibre at $Y^*$ is $A:Y^*\to E^*$, and
the linearized equations are
\[
 D_{A(b)}q_{b'}+D_{A(b')}q_b=0.
\]
Take $b=b'=b_0$, dual to $y_0$. Nondegeneracy of $q_0$ gives
$A(b_0)=0$. Taking $(b_0,b_j)$ then gives $A(b_j)=0$ for every
$j$. The fibre has one point and zero tangent space, so it is the
reduced point $\Spec\kk$. Lemma~\ref{ago:lem:proper}, applied after
base change to the reduced orbit closure, recovers $Y^*$ and its
annihilator $E$ regularly near every encoded target.

\emph{The homogeneous principal data.}
The isotropy equations mean that a recovered cubic has degree at
most one in $V/E$. Its principal part belongs to
$(V/E)\otimes\Sym^2E$. On the open where its contraction has rank
$R$, recover its image $Q_F$ and its projective nondegenerate pairing.
The data $(E,Q_F,[\overline F])$ lie in the closure of the orbit of
$(E,Q,[C])$. Restrict to that orbit, which is open in its closure.
This restriction contains every encoded target. Its stabilizer in
$\GL(V)$ is
\[
 H=\Hom(Y,E)\rtimes(H_Q\times\agoGm),\qquad
 \dim H=nR+h+2.
\]
Indeed a shear is arbitrary, the $E$ block is $g\in H_Q$, and the
$Y$ block is $c\,\rho(g)^{-\mathsf T}$, where $\rho$ is the action
on $Q$ and $c$ is the principal projective scale. The quotient has
Zariski local sections: choose frames for the recovered intersections
$A_j$, complements in $E_{j,\pm}$, and a complement of $E$; a
representative of the projective principal part then determines the
remaining frame.

\emph{The affine residual fibre.}
With the principal data fixed, every projective cubic has a unique
representative $C+f$, with $f\in\Sym^3E$. Its normalized residual
action is
\[
 f\longmapsto c^{-1}\bigl((\Sym^3g)f+i\bigr),\qquad i\in I_3.
\]
All $i\in I_3$ occur because shears give the multiplication map
$E\otimes Q\twoheadrightarrow I_3$. The extra scalar is already in
the $G_A$ orbit on $M$: simultaneous scalar multiplication on all
$A_j$ acts on every residual cubic by its cube, and the field is
algebraically closed. Hence the orbit of $x$ in this fibre is exactly
$I_3\times G_Ax$ and its reduced closure is
$I_3\times\overline{G_Ax}$. Lemma~\ref{ago:lem:homogeneous} gives
\eqref{ago:eq:labelled-completion} and degeneration reflection. Input
degeneration implies output degeneration by the evident extension of
the $G_A$ action to $E\oplus Y$.

Finally, if $D_{a+b}F_x=0$, its $Y$-linear coefficients give
$D_aq_j=0$ for every $j$. The coordinate squares give $a=0$, and
linear independence of the $q_j$ gives $b=0$. Thus $F_x$ is concise.
All padding dimensions and the number of marker coefficients are
polynomial in the number and dimensions of the explicitly listed
factors. This proves the size assertion.
\end{proof}

\subsection{Repeated factors and arbitrary bilinear diagrams}

A finite \emph{bilinear diagram} consists of spaces $V_i$ indexed by a
finite set $I$ and a finite list $\mathcal E$ of ordered triples
$(s(e),t(e),u(e))$. Its parameter space and change-of-basis group are
\[
 \mathcal B=\bigoplus_{e\in\mathcal E}
        \Hom(V_{s(e)}\otimes V_{t(e)},V_{u(e)}),
 \qquad P=\prod_{i\in I}\GL(V_i).
\]
Zero-dimensional vertices and their identically zero incident
operations can be discarded, so we assume the remaining $V_i$ have
positive dimension. If none remain, the parameter space is a point
and a constant encoding suffices.
The three vertices of an operation may coincide, and parallel
operations are allowed. Thus this includes arbitrary nonassociative
algebra laws and diagrams with distinguished elements or linear maps
after adding a one-dimensional unit vertex.

For each vertex $i$, take labelled reference spaces $P_i=V_i$,
$D_i=V_i^*$. For each occurrence of $i$ as an input, take a fresh
labelled copy of $V_i^*$; for each output occurrence take a fresh
labelled copy of $V_i$. These are its input and output ports. Let
$p_i$ be the total number of its ports. Add one further labelled
one-dimensional space $L=\kk\ell$. Every label is distinct, even
when the underlying vector spaces agree.

Let $\mathcal P$ be the sum of the following constant cubic pairings:
\begin{equation}\label{ago:eq:port-pairings}
 \ell\,\langle P_i,D_i\rangle,\qquad
 \ell\,\langle P_i,D_{i,e}\rangle\quad\text{for input ports},
 \qquad
 \ell\,\langle P_{i,e},D_i\rangle\quad\text{for output ports}.
\end{equation}
Each operation $b_e$ is a cubic tensor on its two distinct input ports
and its distinct output port. Define
\begin{equation}\label{ago:eq:residual-diagram}
 r_b=\mathcal P+\sum_e b_e.
\end{equation}
All terms use three different labelled factors. Therefore they lie in
a residual space $M$ of the kind used in
Proposition~\ref{ago:prop:labelled-cubic}. Let $P'$ be the product of the
general linear groups of all these labelled factors, including $L$.

\begin{proposition}[Bilinear diagrams retain their exact orbit germs]
\label{ago:prop:diagram}
For $b,b'\in\mathcal B$,
\[
 r_{b'}\in\overline{P'r_b}
 \quad\Longleftrightarrow\quad b'\in\overline{Pb}.
\]
At every such pair there is a local product comparison, with
\begin{equation}\label{ago:eq:diagram-completion}
 \widehat\OO_{\overline{P'r_b},r_{b'}}
 \simeq\widehat\OO_{\overline{Pb},b'}\agops{\delta_{\rm pair}},
 \qquad
 \delta_{\rm pair}=\sum_i(1+p_i)(\dim V_i)^2.
\end{equation}
The construction is affine-linear and has polynomial size for an
explicit finite bilinear diagram.
\end{proposition}
\begin{proof}
The pairing coordinates and operation coordinates lie in distinct
labelled trilinear summands, all invariant under $P'$. Project to the
pairing coordinates and restrict to the open on which every matrix in
\eqref{ago:eq:port-pairings} is invertible. This open is one $P'$ orbit.
Indeed, for each vertex the graph of its pairings is a tree: one
reference pair, with input ports attached to $P_i$ and output ports to
$D_i$. Successively choose bases using these nondegenerate pairings.
This also gives Zariski local sections. The orbit dimension is
$\delta_{\rm pair}$, the total number of pairing matrix entries.

We compute its stabilizer, including all scalar freedom. Write
$\lambda\in\kk^*$ for the action on $L$ and $G_i$ for that on
$P_i$. Preservation of the reference pairing forces the matrix on
$D_i$ to be $\lambda^{-1}G_i^{-\mathsf T}$. Every input port has
this same matrix, and every output port has matrix $G_i$. Thus the
stabilizer is $\agoGm\times\prod_i\GL(V_i)$. On an operation it acts by
\begin{equation}\label{ago:eq:effective-action}
 b_e\longmapsto\lambda^{-2}G_{u(e)}b_e
                       (G_{s(e)}^{-1}\otimes G_{t(e)}^{-1}).
\end{equation}
Put $a_i=\lambda^2G_i$. Then \eqref{ago:eq:effective-action} is exactly
$a_{u(e)}b_e(a_{s(e)}^{-1}\otimes a_{t(e)}^{-1})$. The $a_i$ are
arbitrary; the remaining one-dimensional kernel acts trivially on
every operation. Therefore the fixed-pairing orbit is precisely
$Pb$, and its reduced closure is precisely $\overline{Pb}$.
Lemma~\ref{ago:lem:homogeneous} proves the local product and the reverse
degeneration implication. Conversely, extend $a_i$ to every primal
port and its dual inverse to every dual port, and fix $\ell$. This
fixes the pairings and induces the original action on operations,
proving the forward implication. All coefficients are fixed pairing
coefficients or input coefficients, and there are three fresh ports
per operation.
\end{proof}

Combining Propositions~\ref{ago:prop:diagram},
\ref{ago:prop:labelled-cubic}, and~\ref{ago:prop:terminal-input} proves:

\begin{theorem}[Polynomial universality for explicit bilinear diagrams]
\label{ago:thm:bilinear}
Every finite bilinear diagram admits an affine-linear encoding into
concise minimal-border-rank tensors which preserves and reflects all
orbit degenerations and preserves all orbit-closure germs up to smooth
equivalence. The output dimension and arithmetic cost are polynomial
in an explicit dense description of the spaces and operations. The
output algebras have terminal Hilbert function
$\bigl(1,k,\binom{k+1}{2},1\bigr)$.
\end{theorem}

In particular, the theorem applies to associative, Lie, Jordan, or
arbitrary nonassociative algebra laws. The polynomial identities
defining any such subclass are closed and invariant, so the closure
of an individual orbit is the same whether computed in that subclass
or in the entire diagram space. The general-group theorem below also
applies directly to modules over a fixed coefficient algebra and to
quivers with relations, using their specified module base-change
groups. This last application does not enlarge module equivalence by
allowing automorphisms of the fixed coefficient algebra.

\subsection{Tensor powers as bilinear diagrams}

Fix a space $U$ of dimension $s\geq1$, integers $d_\alpha\geq0$, and
the $\GL(U)$-module
\[
 \mathcal T=\bigoplus_{\alpha=1}^r U^{\otimes d_\alpha},
 \qquad U^{\otimes0}=\kk.
\]
Let $D=\max(1,d_1,\ldots,d_r)$, and put $W_j=U^{\otimes j}$ for
$0\leq j\leq D$. Construct a bilinear diagram on these vertices with
the following structural operations:
\begin{enumerate}
\item the scalar multiplication $m_0:W_0\otimes W_0\to W_0$;
\item for $2\leq j\leq D$, the canonical tensor-product isomorphism
$m_j:W_{j-1}\otimes W_1\to W_j$.
\end{enumerate}
For each $\alpha$, add a data operation
$c_\alpha:W_0\otimes W_0\to W_{d_\alpha}$ with
$c_\alpha(1,1)=\tau_\alpha$. This gives an affine-linear map
$\tau\mapsto b(\tau)$ into a bilinear diagram space. Parallel
operations and repeated vertices cause no problem in the port
construction.

\begin{proposition}[Exact tensor-product normalization]
\label{ago:prop:tensor-powers}
For any $\tau,\tau'\in\mathcal T$, degeneration of $b(\tau)$ to
$b(\tau')$ under $P=\prod_{j=0}^D\GL(W_j)$ is equivalent to
degeneration of $\tau$ to $\tau'$ under $\GL(U)$. The pointed orbit
closures have a local product comparison, with smooth factor
\[
 \delta_{\rm str}=1+\sum_{j=2}^D s^{2j}.
\]
\end{proposition}
\begin{proof}
Project to the structural operations. The open on which $m_0\ne0$
and every $m_j$ has invertible flattening
$W_{j-1}\otimes W_1\to W_j$ is a single $P$ orbit. Normalize $m_0$
using $\GL(W_0)$, and normalize the $m_j$ successively in increasing
$j$ by choosing the basis of their output. These choices give local
sections, in fact explicit regular choices on the determinant opens.

The stabilizer has $g_0=1$, and
$g_j=g_{j-1}\otimes g_1=g_1^{\otimes j}$, with $g_1$ arbitrary.
Its action on $c_\alpha$ is the usual tensor-power action on
$\tau_\alpha$. Lemma~\ref{ago:lem:homogeneous} therefore identifies the
fixed structural fibre with the required $\GL(U)$ orbit closure.
The base dimension is
\[
 \dim P-\dim\GL(U)=1+\sum_{j=1}^D s^{2j}-s^2
                  =\delta_{\rm str}.
\]
Equivariance gives the other degeneration implication.
\end{proof}

The total spaces in this step may be large if a representation is
specified implicitly. For a dense list of ordinary tensors in tensor
powers, the sum of the dimensions of the chain vertices is bounded
in terms of the largest tensor-power dimension and its degree. The
polynomial claim in Theorem~\ref{ago:thm:bilinear} is made only after
these diagram spaces have been explicitly supplied.

\subsection{Every affine algebraic group: the observable embedding}

We use two classical facts about observable subgroups. A closed subgroup
$H\subset G$ is observable if every finite-dimensional rational
$H$-module embeds as an $H$-submodule of a finite-dimensional rational
$G$-module. Over an algebraically closed field this is equivalent to
$G/H$ being quasi-affine, and to $H$ being the stabilizer of a vector
in some finite-dimensional rational $G$-module
\cite{agoBHM}. The precise embedding statement used next is also
\cite[Proposition 10]{agoGP}.

\begin{lemma}[An observable special-linear envelope]
\label{ago:lem:observable}
For every affine algebraic group $H$ there is a closed embedding
$H\hookrightarrow G=\agoSL_s$ for some $s\geq2$ such that:
\begin{enumerate}
\item $H=\agoStab_G(p)$ for a vector $p$ in a finite-dimensional rational
$G$-module $P_0$;
\item every specified finite-dimensional rational $H$-module $W$
admits an $H$-equivariant linear injection $j:W\hookrightarrow U_0$
into a finite-dimensional rational $G$-module.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose a faithful embedding $H\hookrightarrow\GL_n$.
Chevalley's line-stabilizer theorem gives a $\GL_n$-module and a
line whose stabilizer is $H$. If $\chi$ is the character of $H$ on
that line, replace the embedding by
\[
 h\longmapsto(\chi(h)^{-1},h)\in R=\agoGm\times\GL_n.
\]
The image is the stabilizer of a nonzero vector for the action in
which the first factor multiplies the original module. Embed the
reductive group $R$ in $\agoSL_{n+2}$ by
\[
 (\lambda,g)\longmapsto
      \operatorname{diag}(\lambda,g,(\lambda\det g)^{-1}).
\]
Proposition 10 of~\cite{agoGP} states exactly that the graph embedding
has a vector-stabilizer realization in every algebraic overgroup of
$R$. Thus the resulting subgroup of $G=\agoSL_{n+2}$ is observable.
The defining representation-extension property of observability
gives the injection in (2), and the vector-stabilizer property gives
(1). These statements apply to disconnected groups as well.
\end{proof}

\begin{proposition}[Orbit germs survive observable induction]
\label{ago:prop:observable-induction}
With the data of Lemma~\ref{ago:lem:observable}, put
\[
 Y_w=\overline{G(p,jw)}\subset P_0\oplus U_0,
 \qquad X_w=\overline{Hw}\subset W.
\]
Then $(p,jw')\in Y_w$ if and only if $w'\in X_w$. At every such
pair the two pointed varieties have a common smooth comparison and
\begin{equation}\label{ago:eq:observable-completion}
 \widehat\OO_{Y_w,(p,jw')}\agops{\dim H}
 \simeq\widehat\OO_{X_w,w'}\agops{s^2-1}.
\end{equation}
\end{proposition}
\begin{proof}
Project $Y_w$ to $P_0$. Its image lies in $\overline{Gp}$. The
inverse image of $Gp$ is an invariant open neighbourhood of every
point $(p,jw')$ under consideration. The orbit $Gp$ is the smooth
homogeneous space $G/H$, because all algebraic groups and their
closed subgroups in characteristic zero are smooth.

Apply Lemma~\ref{ago:lem:homogeneous}. The fibre over $p$ is reduced,
and $Hjw$ is dense in it. Since it is closed in the affine space
$U_0$, that fibre is exactly $\overline{Hjw}=jX_w$. The last
equality uses the actual $H$-equivariant injection and the closed
$H$-stable subspace $jW$; a quotient representation would not
suffice here. Hence $G\times X_w$ is a common smooth cover of this
open and $X_w$. Its maps have relative dimensions $\dim H$ and
$\dim G=s^2-1$, respectively, giving
\eqref{ago:eq:observable-completion}. The same fibre argument proves
degeneration reflection; equivariance proves preservation.
No Zariski local section of $G\to G/H$ is required.
\end{proof}

\begin{lemma}[A tensor-power realization with a fixed volume]
\label{ago:lem:volume}
There is a finite direct sum $\mathcal T$ of tensor powers of $\kk^s$
and an affine-linear map $w\mapsto\tau(w)\in\mathcal T$ such that:
\begin{enumerate}
\item degeneration from $\tau(w)$ to $\tau(w')$ under $\GL_s$ is
equivalent to degeneration from $(p,jw)$ to $(p,jw')$ under $\agoSL_s$;
\item the corresponding pointed orbit-closure germs differ by a
smooth factor of dimension one.
\end{enumerate}
\end{lemma}
\begin{proof}
In characteristic zero the $\agoSL_s$-module $P_0\oplus U_0$ is
completely reducible. Each irreducible constituent is the restriction
of a polynomial $\GL_s$-module: lift its dominant highest weight
to a partition with last part zero. Its Schur module is a direct
summand of a tensor power of $\kk^s$, using Young symmetrizers.
Thus, after a choice of lifts for the constituents and copies for
their multiplicities, we obtain a polynomial $\GL_s$-module
extending $P_0\oplus U_0$ and an equivariant linear injection into
a finite direct sum of tensor powers. This is a standard tensor
construction in characteristic zero; compare the tensor realization
in~\cite[Proposition 11]{agoGP}.

Adjoin the nonzero alternating volume tensor
$\omega\in\bigwedge^s\kk^s\subset(\kk^s)^{\otimes s}$, and set
$\tau(w)=(\omega,p,jw)$ under the chosen tensor embeddings.
The $\GL_s$ orbit of $\omega$ is the punctured determinant line,
with stabilizer $\agoSL_s$. Projection to this coordinate and
restriction to the punctured line give a homogeneous base.
The quotient $\GL_s\to\agoGm$ has the section
$a\mapsto\operatorname{diag}(a,1,\ldots,1)$. The fibre is exactly
the $\agoSL_s$ orbit closure by Lemma~\ref{ago:lem:homogeneous}, proving
both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ago:thm:main}]
Starting with $w\in W$, apply successively the observable embedding,
the fixed-volume tensor realization, tensor-product normalization,
the port pairing construction, and the labelled cubic construction.
The resulting cubic $F_w$ is concise, depends affine-linearly on
$w$, and has coefficient one at $y_0t_0^2$ for every $w$.
Every step preserves and reflects degeneration, and every step has
a common smooth comparison or an actual local product at every
encoded target. These assertions are uniform at zero and under
every drop of tensor support or rank.

Apply Proposition~\ref{ago:prop:terminal-input} to $F_w$. To make
affine-linearity on a fixed space explicit, use the element
\[
 p_0=\tfrac12 y_0^* (t_0^*)^2\in\Sym^3(V^*),
 \qquad \langle p_0,F_w\rangle=1.
\]
Give the terminal algebra the fixed basis consisting of $1$, all
degree-one monomials, all degree-two monomials, and one top vector
$\zeta$. Products of degree at most two are the ordinary monomial
products. A degree-three product $p$ is
$\langle p,F_w\rangle\zeta$, and higher positive-degree products
vanish. The structure constants are affine-linear in $w$; there is
no division by an input coefficient. Padding by $\kk^{N-d}$ is
constant. This constructs $\Phi_N$ and proves (1)--(3).

For completeness, let $\delta_{\rm str}$ and
$\delta_{\rm pair}$ be the dimensions in
Propositions~\ref{ago:prop:tensor-powers} and~\ref{ago:prop:diagram}, and
let $\beta$ be the labelled cubic dimension. The composed comparison
can be written without cancellation as
\begin{equation}\label{ago:eq:all-group-completion}
 \begin{split}
 &\widehat\OO_{\overline{\GL_N^3\Phi_N(w)},\Phi_N(w')}
           \agops{k(d-1)+\dim H}\\
 &\hspace{12mm}\simeq
 \widehat\OO_{\overline{Hw},w'}
           \agops{3N^2-2N+\beta+\delta_{\rm pair}
                         +\delta_{\rm str}+s^2}.
 \end{split}
\end{equation}
The one extra variable from the volume line combines with
$s^2-1$ in~\eqref{ago:eq:observable-completion} to give $s^2$.

Input orbit equivalence is preserved by the displayed changes of
basis. If two outputs are in the same orbit, they degenerate to
each other, and hence so do the inputs. Orbits are open in their
closures; two mutually degenerating orbits have the same closure
and their dense open subsets intersect, so they are the same.
This proves isomorphism reflection.
\end{proof}

\subsection{Toric singularities and failure of seminormality}

\begin{corollary}[All affine toric orbit germs]
\label{ago:cor:toric}
Let $S$ be a finitely generated submonoid of a lattice. Every
closed-point germ of $\Spec\kk[S]$ occurs, up to smooth equivalence,
in an individual orbit closure at a concise tensor of minimal border
rank. Saturation or normality of $S$ is not required.
\end{corollary}
\begin{proof}
For generators $a_1,\ldots,a_r$ of $S$, the associated torus acts
diagonally on $\mathbb A^r$ with weights $a_i$. The orbit closure
of $(1,\ldots,1)$ has coordinate ring $\kk[S]$, by the monomial
coordinate map. Apply Theorem~\ref{ago:thm:main} at any point of that
closure.
\end{proof}

\begin{corollary}[Cusp germs with explicit conductors]
\label{ago:cor:cusps}
For coprime integers $2\leq p<q$, there are a concise tensor $T$ of
minimal border rank and a concise minimal-border-rank tensor
$T_0\in\overline{\GL_N^3T}$ such that
\begin{equation}\label{ago:eq:cusp-comparison}
 \widehat\OO_{\overline{\GL_N^3T},T_0}\agops{a}
 \simeq
 \bigl(\kk[\![x,y]\!]/(y^p-x^q)\bigr)\agops{b}
\end{equation}
for some $a,b\geq0$. The target is unibranch and Cohen--Macaulay,
has multiplicity $p$, and is not seminormal. In the displayed
transverse curve model, its normalization is $\kk[\![t]\!]$,
the conductor is $t^{(p-1)(q-1)}\kk[\![t]\!]$, and the normalization
quotient has length $(p-1)(q-1)/2$.
\end{corollary}
\begin{proof}
Use the $\agoGm$ action with weights $p,q$ on $\mathbb A^2$, source
$(1,1)$ and target $(0,0)$. Its orbit closure is the integral plane
curve $y^p=x^q$, parametrized by $(t^p,t^q)$. The theorem gives
\eqref{ago:eq:cusp-comparison} and the common smooth comparison.

The normalization is $\kk[\![t]\!]$ because $p,q$ are coprime.
Here is the elementary numerical-semigroup computation of the
conductor. The least element of $\langle p,q\rangle$ in each
residue class modulo $p$ is one of
$0,q,\ldots,(p-1)q$. These occupy different residue classes. If
$r_j$ is the residue of $jq$, the number of gaps in that class is
$(jq-r_j)/p$. Thus the number of gaps is
\[
 \frac1p\left(q\frac{p(p-1)}2-\frac{p(p-1)}2\right)
 =\frac{(p-1)(q-1)}2.
\]
The greatest gap is $(p-1)q-p=pq-p-q$, so the conductor is
$c=(p-1)(q-1)$. This gives the asserted conductor ideal and length.
The tangent cone is $\kk[x,y]/(y^p)$, so the multiplicity is $p$.
The curve is a one-dimensional hypersurface and is Cohen--Macaulay.

Write $f=c-1\geq1$. Then $t^f$ is not in the curve ring, while
$t^{2f}$ and $t^{3f}$ are in it, since $2f,3f\geq c$. This is an
explicit violation of the square-and-cube criterion for seminormality
\cite{Swan}. The completed curve ring is a domain and its normalization
has one closed point. Unibranchness, Cohen--Macaulayness, multiplicity,
and seminormality are invariant under the common smooth comparisons
used here; for seminormality one uses its etale locality and
invariance under completion and adjoining formal variables
\cite[Corollary 5.3 and Proposition 5.5]{agoGT}.
The conductor and quotient length are stated for the transverse curve
model, not as a finite-length invariant of the higher-dimensional
target local ring.
\end{proof}

For the smallest case $(p,q)=(2,3)$, the failure of seminormality is
already witnessed by $t\notin\kk[\![t^2,t^3]\!]$ but
$t^2,t^3\in\kk[\![t^2,t^3]\!]$. This differs from the separated
spectral crossing models above, which are seminormal.

\subsection{An obstruction for reduced germs}

\begin{proposition}[Formal branch obstruction]
\label{ago:prop:obstruction}
Every closed-point local ring of an orbit closure under a connected
algebraic group in an affine variety has reduced, equidimensional
completion. These two properties are invariant under smooth
equivalence. Consequently neither nonreduced germs nor reduced
germs with unequal-dimensional formal branches can occur up to
smooth equivalence in the tensor orbit closures of this note.
\end{proposition}
\begin{proof}
The reduced closure of the orbit of a connected group is integral.
Its local rings are excellent domains: they are essentially of
finite type over a field. Excellence gives reduced completions.
Such local rings are universally catenary, and Ratliff's theorem
identifies universal catenarity with formal catenarity
\cite[Tag 0AW1]{Stacks}. For a domain, formal catenarity says
precisely that its completion is equidimensional.

At closed points with residue field $\kk$, a smooth local map gives
the corresponding completion as a formal power-series extension.
Reducedness and equidimensionality are each preserved and reflected
by such an extension. A common smooth comparison therefore preserves
both properties.
\end{proof}

For example,
\[
 R=\kk[\![x,y,z]\!]/(xy,xz)
\]
is reduced because $(xy,xz)=(x)\cap(y,z)$. Its two minimal-prime
quotients have dimensions two and one. Thus this explicit reduced
singularity is excluded. Its existence prevents an unrestricted
``every reduced singularity'' assertion even before one asks whether
a wild quiver supplies the necessary source orbit closures.

Universality of quiver Grassmannians or of representation schemes
does not give the missing assertion for a single orbit closure.
Likewise, a representation embedding which reflects isomorphism need
not preserve a local orbit-closure scheme. Hom-controlled functors
can give the required smooth morphisms in specific settings
\cite{agoZwara}, but this is a hypothesis to establish. The present
theorem bypasses that issue for every individual algebraic-group
orbit germ; it makes no assertion that every reduced equidimensional
singularity is such an orbit germ.

Theorem~\ref{thm:universality} gives a different universal
realization: every reduced affine germ occurs as a germ of the
\emph{reduced singular locus} of an individual cubic orbit closure.
In particular the unequal-dimensional example above occurs in that
locus.  The enclosing orbit germ is a normal factorial terminal
hypersurface, so this statement respects the formal-branch
obstruction rather than changing its hypotheses.

\begin{remark}
Two direct calculations illustrate the construction.
For a bilinear law $\mu$ the infinitesimal diagonal action of $L$ is
\[
 L\mu-\mu(L\otimes 1)-\mu(1\otimes L),
\]
by substituting $1+\varepsilon L$ and its inverse $1-\varepsilon L$
over the dual numbers. For coprime positive $p,q$ the monomial
parametrization $x=t^p$, $y=t^q$ has image ideal $(y^p-x^q)$:
reduce to degree below $p$ in $y$ and compare the distinct
residues of $jq$ modulo $p$.
\end{remark}

The explicit bilinear-diagram reduction has polynomial size.
For a general group, the construction also requires an observable
envelope, a stabilizer vector and a module extension, for which the
argument gives no uniform size bound.

\providecommand{\symmetricAnn}{\operatorname{Ann}}
\providecommand{\symmetricAut}{\operatorname{Aut}}
\providecommand{\symmetricDer}{\operatorname{Der}}
\providecommand{\symmetricps}[1]{[\![z_1,\ldots,z_{#1}]\!]}
\section{Symmetric universality at minimal border rank}
\label{sec:symmetric}

Throughout, $\kk$ is algebraically closed of characteristic zero.  All
orbit closures are reduced.  A common smooth comparison of two pointed
varieties is a pointed variety mapping smoothly to both at the indicated
point.  A chain of such comparisons gives smooth equivalence.  For a
local ring $R$, write $R\symmetricps{e}=R[[z_1,\ldots,z_e]]$.  Every comparison below
is constructed geometrically; we never cancel formal power-series variables.

Let $X$ be a $k$-dimensional vector space and $0\ne F\in\Sym^3X$.  The
pairing with $\Sym^3X^*$ is ordinary differentiation.  Set
\begin{equation}\label{eq:terminal}
 A_F=\Sym(X^*)/\bigl((\kk F)^\perp+\Sym^{\geq4}(X^*)\bigr),
 \qquad b=\binom{k+1}{2},\qquad d=b+k+2.
\end{equation}
In the ideal, $(\kk F)^\perp$ means only its degree-three part.  Thus
$h(A_F)=(1,k,b,1)$ for every $F\ne0$.  Let
\[
 B_F=A_F\ltimes A_F^*,\qquad
 (a,f)(a',f')=(aa',af'+a'f),\qquad L=2d.
\]
The functional $\lambda(a,f)=f(1)$ is Frobenius: the pairing
$\lambda(uv)$ on $B_F$ is nondegenerate.  Its symmetric multiplication
cubic is
\begin{equation}\label{eq:frobenius-cubic}
 C_F(z)=\lambda(z^3),\qquad
 C_F(a,f)=3f(a^2).
\end{equation}
Different frames for $B_F$ change this cubic by $\GL_L$.  For $M\geq L$,
write $C_{F,M}=C_F+w_1^3+\cdots+w_{M-L}^3$.

Define
\begin{equation}\label{eq:counts}
 \begin{split}
 s&=b-k,\qquad v=b+1,\qquad a=(v+1)(L-1),\\
 \alpha&=ks+2k+s+\binom{k+3}{3}-1+s(b+k)+\binom{v+2}{2}.
 \end{split}
\end{equation}

\begin{theorem}[Symmetric transfer]\label{thm:symmetric-transfer}
Suppose $F,F'\in\Sym^3X$ are concise and irreducible.  Then
$C_{F,M}$ and $C_{F',M}$ are concise
cubics with symmetric border rank and ordinary three-tensor border rank
both equal to $M$, and
\[
 C_{F',M}\in\overline{\GL_M C_{F,M}}
 \quad\Longleftrightarrow\quad
 [F']\in\overline{\GL(X)[F]}.
\]
Whenever these equivalent conditions hold, their pointed orbit closures
have a common smooth comparison with the projective cubic orbit closure
of $F$ at $[F']$.  More precisely,
\begin{equation}\label{eq:main-completion}
 \widehat\OO_{\overline{\GL_M C_{F,M}},C_{F',M}}\symmetricps{M+a}
 \simeq
 \widehat\OO_{\overline{\GL(X)[F]},[F']}\symmetricps{M^2+M+\alpha}.
\end{equation}
The same construction preserves and reflects isomorphism orbits.
The construction is regular on a fixed coefficient chart of the cubic
space; on any affine-linear family with a fixed nonzero coefficient used
to frame the terminal quotient, $F\mapsto C_F$ is affine-linear.
\end{theorem}

The smoothability input in this theorem is the terminal smoothability
theorem (Theorem~\ref{thm:terminal-range-quot}): a terminal quotient with degree
$m$ and terminal dimension $r\leq m$ is smoothable.  Here $m=3,r=1$.
Sections~\ref{sec:inverse}--\ref{sec:frobenius} prove all the additional
local statements needed for the symmetric upgrade.

The relationship between smoothable algebras and multiplication tensors
of minimal border rank is established by Bl\"aser--Lysikov
\cite{BlaserLysikov2016}.  The Gorenstein case and its symmetric tensor
interpretation are part of the dictionary in
Jelisiejew--Landsberg--Pal \cite[Sections~2.3--2.4]{JelisiejewLandsbergPal}.
Grochow--Qiao \cite{uotGQ} give polynomial reductions for tensor
and cubic-form isomorphism.  The additional assertion here is the
uniform idealization local product, followed by common smooth
comparisons for individual orbit closures, with the output lying at
minimal symmetric border rank.  The inverse-system action used in
the proof is Jelisiejew's explicit action \cite{Jelisiejew}; the removal
of all lower terms is proved below for this particular family.

\subsection{Idealization, smoothability, and inverse systems}\label{sec:inverse}

\begin{lemma}[Idealization preserves smoothability]\label{lem:smoothable}
If a finite-dimensional commutative unital algebra $A$ of dimension $d$
is smoothable, then $A\ltimes A^*$ is smoothable of dimension $2d$.
Its Frobenius cubic is concise and has both border ranks equal to $2d$.
\end{lemma}
\begin{proof}
On a fixed framed vector space, idealization is a polynomial operation
on structure constants.  It is equivariant for the change of basis
$g\mapsto g\oplus(g^{-1})^*$.  A degeneration from $\kk^d$ to $A$
therefore gives a degeneration from
\[
 \kk^d\ltimes(\kk^d)^*\simeq
 \prod_{i=1}^d\kk[\epsilon_i]/(\epsilon_i^2)
\]
to $A\ltimes A^*$.  Each dual-number factor is the limit of
$\kk[\epsilon]/(\epsilon^2-u\epsilon)$, which is reduced for $u\ne0$.
Transitivity of orbit-closure containment proves smoothability.

For a Frobenius algebra $B$ of dimension $N$, contraction of its cubic
with the unit is the nondegenerate Frobenius pairing.  Hence the cubic
is concise and its ordinary border rank is at least $N$.  In a smoothing
of $B$, extend the Frobenius functional as a linear functional in a local
frame.  Nondegeneracy is open and holds on the generic fibre.  On a reduced
generic fibre $\kk^N$, the cubic is a sum of $N$ cubes with nonzero
coefficients.  Over the algebraically closed field those coefficients
have cube roots.  Thus its Waring border rank is at most $N$.  Ordinary
border rank is no greater than Waring border rank, proving both equalities.
\end{proof}

Write $J_F=\langle\partial_{x_1}F,\ldots,\partial_{x_k}F\rangle
\subset\Sym^2X$.  Concision means $\dim J_F=k$.  Choose a complement
$Q_F=\langle q_1,\ldots,q_s\rangle$ to $J_F$.  Introduce a variable $t$
and variables $y_1,\ldots,y_s$, and put
\[
 H=X\oplus\kk t,\qquad Y=\langle y_1,\ldots,y_s\rangle,
 \qquad V=H\oplus Y.
\]
The inverse-system polynomial for a local Artinian algebra is paired with
the differential operators on $V$; factorials are therefore included in
the ordinary polynomial coefficients.

\begin{lemma}[A minimal inverse system]\label{lem:inverse-system}
The polynomial
\begin{equation}\label{eq:P}
 P_F=tF+\sum_{j=1}^s y_jq_j
\end{equation}
has apolar algebra isomorphic to $B_F$.  It is a minimal inverse system:
its embedding dimension is $v=b+1$, its length is $L=2d$, and its
maximal-ideal Hilbert function is
\begin{equation}\label{eq:hilbert}
 (1,b+1,b+k,k+1,1).
\end{equation}
\end{lemma}
\begin{proof}
View $A_F^*$ as the inverse-system module
$\Sym^{\leq2}X\oplus\kk F$.  In $B_F$, choose as algebra generators the
degree-one generators of $A_F$, the element $t=F\in A_F^*$, and the
elements $q_j\in A_F^*$.  Multiplication by the degree-one generators is
differentiation on this module.  The elements $x_it$ span $J_F$; hence
$t,q_1,\ldots,q_s$ generate $A_F^*$ as an $A_F$-module, by Nakayama.
For the Frobenius functional $\lambda(a,f)=f(1)$, the generating function
of its values on monomials in these generators is exactly
$tF+\sum y_jq_j$: a product containing two elements of $A_F^*$ vanishes,
and a product containing none has $\lambda$-value zero.  The kernel of
the resulting map from the power-series ring to $B_F$ is precisely the
apolar ideal, since $\lambda$ is Frobenius.  This proves the isomorphism.

For completeness, if $\mathfrak n$ is the maximal ideal of $A_F$ and
$\mathfrak m$ that of $B_F$, then
\[
 \mathfrak m^j=\mathfrak n^j\oplus\mathfrak n^{j-1}A_F^*\quad(j\geq1).
\]
Concision gives
$\dim\symmetricAnn_{A_F}(\mathfrak n)=s+1$,
$\dim\symmetricAnn_{A_F}(\mathfrak n^2)=b+1$, and
$\symmetricAnn_{A_F}(\mathfrak n^3)=\mathfrak n$.
Since $(\mathfrak n^j A_F^*)^\perp=\symmetricAnn_{A_F}(\mathfrak n^j)$, the
successive dimensions of the powers of $\mathfrak m$ give
\eqref{eq:hilbert}.  In particular the displayed generators are minimal.
The Hilbert function need not be symmetric: $B_F$ is not being asserted
to be graded by its maximal-ideal filtration.
\end{proof}

\subsection{A uniform normal form for the full inverse system}

Let $S=\Sym(V^*)/\mathfrak m^5$ and let
$\mathbb G=\symmetricAut(S)\ltimes S^\times$.  The automorphism group and unit
group act on inverse polynomials of degree at most four, and hence on
their projective space.  Two minimal inverse systems define isomorphic
local algebras exactly when they are in the same $\mathbb G$-orbit;
see \cite[Proposition~2.14]{Jelisiejew}.  We will also construct the
smooth comparison with algebra laws, so this orbit statement alone is
not being used as a local-geometric substitute.

We use the following elementary formula.  If a derivation $D$ of $S$
has $D(\alpha_i)=\delta_i\in\mathfrak m^2$, then its dual action is
\begin{equation}\label{eq:dual-derivation}
 D^\vee P=\sum_i z_i(\delta_i\circ P).
\end{equation}
Here $z_i$ is dual to $\alpha_i$, and $\circ$ denotes differentiation.
The derivation raises order and is nilpotent; thus $\exp D$ is a finite
polynomial coordinate change.  Its dual is $\exp(D^\vee)$.  Formula
\eqref{eq:dual-derivation} follows directly by pairing $D(\alpha^a)$
with $P$; it also appears in \cite[Proposition~2.10]{Jelisiejew}.
Consequently every removal below is an actual coordinate change,
including its lower-degree error terms.

\subsubsection{Recovering the top factor and its support}

\begin{lemma}[Regular factor recovery]\label{lem:factor}
Near a quartic $[tF]$ with $F$ concise and irreducible and $t\notin X$,
the reduced locus of quartics in the closure of the $\GL(V)$-orbit of
$[tF]$ has regular recovered data: its unique linear factor $\kk t$,
its cubic factor $[F]$, and the $k$-plane $X$ supporting that factor.
After restriction to the open locus where the cubic factor remains
concise and irreducible, the pointed top-quartic orbit closure is locally
a smooth flag bundle over the pointed projective $\GL(X)$-orbit closure
of $[F]$.  The flag dimension is $ks+2k+s$.
\end{lemma}
\begin{proof}
The multiplication map
$\mathbb P(V)\times\mathbb P(\Sym^3V)\to\mathbb P(\Sym^4V)$ is proper.
Over $[tF]$ its fibre consists of one point, since $F$ has no linear
factor.  Its vertical tangent is zero: an infinitesimal relation
$aF+tG\in\kk tF$, reduced modulo $t$, forces $a\in\kk t$; then
$G\in\kk F$.  Thus this fibre is one reduced point.  A proper map to
a reduced image with one reduced-point fibre is an isomorphism near
that fibre after restricting to its image: it is finite nearby, and
Nakayama makes its finite algebra generated by $1$, hence a quotient of
the reduced target algebra; dominance makes the kernel zero.  This
proves regular factor recovery.  Support is the image of the second
derivative map $\Sym^2V^*\to V$ of the cubic, so it is a regular Grassmannian map where
its rank is $k$.  This rank condition is open in the closure, since it
equals the source rank and cannot increase there.

The data are a $k$-plane $X\subset V$ and a line $\kk t$ not contained
in $X$.  They form a homogeneous smooth flag space with local sections
for $\GL(V)$, of dimension
$k(v-k)+(v-1)=ks+2k+s$.  Over a fixed flag, the top form is precisely a
projective cubic in $X$.  The stabilizer acts through $\GL(X)$ on that
projective cubic.  Taking the closure over the open flag orbit therefore
gives the asserted local product, including its reduced structure.
\end{proof}

\subsubsection{The exact cubic space}

For a fixed recovered flag $X\subset H=X\oplus\kk t\subset V$, define
\begin{equation}\label{eq:admissible}
 \mathcal C_F=X\Sym^2H\oplus Y(XH)\subset\Sym^3V.
\end{equation}
It depends on the flag, not on the coefficients of $F$ except through
that flag.  Its intrinsic expression, independent of the complement
$Y$, is
\[
 \mathcal C_F=(\Sym^3H+V\Sym^2H)\cap X\Sym^2V.
\]
Thus a cubic in this space has $Y$-degree at most one, every monomial
contains an $X$-variable, and
\begin{equation}\label{eq:cubic-dim}
 \dim\mathcal C_F=\binom{k+3}{3}-1+s(b+k).
\end{equation}

The derivative spaces of $P_4=tF$ are
\begin{equation}\label{eq:derivative-spaces}
 D^2P_4=tX\oplus J_F,\qquad D^3P_4=H.
\end{equation}
The second equality uses concision, equivalently surjectivity of the
second catalecticant $\Sym^2X^*\to X$ of $F$.  Let
\[
 K_F=\ker(\Sym^2X^*\longrightarrow X,\ \theta\longmapsto\theta\circ F).
\]
It has dimension $s$, and differentiation gives a perfect pairing of
$K_F$ with $\Sym^2X/J_F$.  In particular,
\begin{equation}\label{eq:kernel-pairing}
 K_F\longrightarrow Y,\qquad
 \theta\longmapsto\theta\circ\sum_jy_jq_j
\end{equation}
is an isomorphism.

For $P_3\in\mathcal C_F$, its $Y$-linear coefficients determine a map
\begin{equation}\label{eq:principal-pairing}
 Y^*\longrightarrow (XH)/(tX+J_F)\simeq\Sym^2X/J_F.
\end{equation}
Call $P_3$ admissible when this map is invertible.  This is an open
condition, satisfied by the cubic part of \eqref{eq:P}.

\begin{proposition}[Uniform full normal form]\label{prop:normal-form}
Fix a concise irreducible cubic $F$.  Among projective inverse polynomials
with top part $tF$, the locus
\begin{equation}\label{eq:normal-form-locus}
 P=tF+P_3+P_2+P_1+P_0,
 \qquad P_3\in\mathcal C_F\text{ admissible},
 \quad P_j\in\Sym^jV\ (j\leq2),
\end{equation}
is a single orbit of the subgroup preserving the top form $[tF]$.
Every polynomial in it is equivalent to $P_F$ in \eqref{eq:P}.
All normalizing operations can be chosen algebraically on open charts
as $F$ varies through the concise irreducible locus.
\end{proposition}
\begin{proof}
First choose a representative for the top projective form by a nonzero
coefficient, and choose the complement $Q_F$ locally algebraically.
The rank-$k$ condition on $J_F$ makes both operations regular on suitable
open charts.

An invertible linear change of the $Y$ variables normalizes
\eqref{eq:principal-pairing} to the chosen basis $q_1,\ldots,q_s$.
The remaining $Y$-linear coefficients lie in $tX+J_F=D^2P_4$.
Quadratic coordinate changes targeted at the $y_j$ variables have, by
\eqref{eq:dual-derivation}, precisely the cubic effects
$Y D^2P_4$; use them to remove those coefficients.  These changes can
affect terms of degree at most two, which will be dealt with later.

The remaining pure-$H$ cubic lies in $X\Sym^2H$.  Linear shears
$y_j\mapsto y_j+\ell_j(H)$ contribute $H Q_F$.  Quadratic coordinate
changes targeted at $H$ contribute $H D^2P_4$.  Their sum is
\[
 H(Q_F+J_F+tX)=H(\Sym^2X+tX)=X\Sym^2H.
\]
They therefore remove the entire pure-$H$ cubic.  This proves that
$P_3$ can be normalized to $\sum y_jq_j$.

Next consider an arbitrary quadratic part.  Coordinate derivations of
degree three have quadratic effect $V D^3P_4=VH$, so remove every
quadratic term containing an $H$ variable.  The remaining part is in
$\Sym^2Y$.  For each $j$, take a quadratic derivation targeted at $y_j$
with $\delta_{y_j}\in K_F$.  It annihilates $P_4$ identically, fixes the
cubic part, and has quadratic effect
$y_j(\delta_{y_j}\circ\sum y_iq_i)$.  By
\eqref{eq:kernel-pairing}, these effects span all of $\Sym^2Y$.
They remove the remaining quadratic part.  Their higher exponential
terms do not reintroduce a quadratic or higher term: each operation
lowers degree, and its first action on $P_4$ is zero.

Degree-four coordinate derivations, applied to $P_4$, produce every
linear form, because some fourth derivative of $P_4$ is nonzero.
They remove $P_1$ without altering higher parts.  Finally multiplication
by a unit $1+\theta$ with $\theta$ of degree four changes only the
constant term, and removes $P_0$.

These are finite exponentials of nilpotent derivations or invertible
linear changes.  At each step the required map of coefficient bundles
has constant rank on the concise locus.  Choose a nonvanishing maximal
minor to obtain an algebraic right inverse.  The inverse of the pairing
matrix is regular on its determinant-open locus.  Thus all parameters
of the successive operations are regular functions on open charts,
uniformly in $F$, including at every prescribed degeneration target.
This proves the statement about actual orbits and algebraic uniformity.
\end{proof}

\subsubsection{Equality with the reduced orbit closure}

\begin{theorem}[Inverse-system local product]\label{thm:inverse-product}
If $F'$ is concise and irreducible and
$[F']\in\overline{\GL(X)[F]}$, then
\begin{equation}\label{eq:inverse-product}
 \widehat\OO_{\overline{\mathbb G[P_F]},[P_{F'}]}
 \simeq
 \widehat\OO_{\overline{\GL(X)[F]},[F']}\symmetricps{\alpha},
\end{equation}
with $\alpha$ as in \eqref{eq:counts}.  Geometrically, the left-hand
pointed variety is, on an open chart, an open subset of a vector bundle
over the top-quartic orbit closure.  In particular the statement is a
full orbit-closure germ equality, not only an orbit parametrization.
\end{theorem}
\begin{proof}
Recover the flag and the top cubic by Lemma~\ref{lem:factor}, and use
local sections to fix their ambient vector spaces.  Projection to the
highest homogeneous part is regular on the locus of degree-four inverse
polynomials.  On the original $\mathbb G$-orbit, its cubic part lies in
\eqref{eq:admissible}: linear changes preserve the recovered flag, the
nonlinear action on the cubic is $V D^2P_4$, and a unit's linear term
adds a first derivative of $P_4$.  All these contributions belong to
$\mathcal C_F$.  The first derivatives are $F$ and $tJ_F$, which also
lie in $X\Sym^2H$.  The admissible cubic condition is preserved because
the induced map in \eqref{eq:principal-pairing} changes only by
invertible transformations.  Hence the closed vector-subbundle condition
$P_3\in\mathcal C_F$ persists on the reduced orbit closure.

Restrict to the determinant-open locus of
\eqref{eq:principal-pairing}, which contains $P_{F'}$.  Above the
top-quartic orbit closure, let $\mathcal Z$ be the locus
\eqref{eq:normal-form-locus}.  It is an open subset of a vector bundle,
with fibre dimension
\[
 \dim\mathcal C_F+\dim\kk[V]_{\leq2}
 =\binom{k+3}{3}-1+s(b+k)+\binom{v+2}{2}.
\]
The preceding paragraph gives inclusion of the restricted reduced
orbit closure in $\mathcal Z$.  Conversely,
Proposition~\ref{prop:normal-form} shows that every fibre over the dense
top orbit is in the original $\mathbb G$-orbit.  The bundle projection
is smooth and open, so the inverse image of this dense orbit is dense
in $\mathcal Z$.  Thus $\mathcal Z$ is contained in the reduced orbit
closure.  Both reduced closed subsets coincide on the indicated chart.
Adding the flag dimension from Lemma~\ref{lem:factor} proves
\eqref{eq:inverse-product}.  The proof also gives reflection of
degenerations and of isomorphisms by projection to the recovered cubic.
\end{proof}

\subsection{Smooth comparison with algebra laws}

Let $\mathcal A_L$ denote the affine scheme of commutative associative
unital algebra laws on a fixed $L$-dimensional vector space, including
the unit as a coordinate.  Write $\mathcal X_F=\overline{\GL_L B_F}$,
with its reduced structure.

\begin{proposition}[Generator and functional cover]\label{prop:algebra-cover}
At the indicated points there is a common smooth comparison giving
\begin{equation}\label{eq:algebra-cover}
 \widehat\OO_{\mathcal X_F,B_{F'}}\symmetricps{a}
 \simeq
 \widehat\OO_{\overline{\mathbb G[P_F]},[P_{F'}]}\symmetricps{L^2},
 \qquad a=(v+1)(L-1).
\end{equation}
\end{proposition}
\begin{proof}
First restrict to the open part of the local-algebra locus with Hilbert
function \eqref{eq:hilbert}, nilpotence $\mathfrak m^5=0$, and
one-dimensional socle.  This restriction is legitimate in the orbit
closure near $B_{F'}$.  Indeed locality is closed in a fixed unital
algebra-law space: in characteristic zero the residue character is
$\epsilon(u)=L^{-1}\operatorname{tr}(m_u)$, and the identities saying
that $u-\epsilon(u)1$ is nilpotent cut out the local locus set-theoretically.
There the radical is the regular rank-$(L-1)$ bundle $\ker\epsilon$.
The identity $\mathfrak m^5=0$ is closed.  The ranks of the multiplication
maps defining the powers of $\mathfrak m$ cannot increase in a limit;
the source ranks are attained at $B_{F'}$, so their equality is open
near it in the reduced closure.  Socle dimension one is likewise open.

Over this open algebra-law locus add an ordered minimal generating
$v$-tuple in the radical and a projective Frobenius functional.  The
generating condition is open in $\mathfrak m^{\oplus v}$, and the
Frobenius condition is open in $\mathbb P(B^*)$.  This cover is smooth
of relative dimension
$v(L-1)+(L-1)=a$.
The functional's values on monomials of the generators form a
projective inverse polynomial of degree at most four.  Its apolar
kernel is exactly the kernel of the map to the algebra, by the
Frobenius pairing.  Conversely, on the constant-length inverse-system
locus, the apolar quotient is a rank-$L$ vector bundle.  Choosing its
frame gives exactly this common parameter space, with smooth fibre
$\GL_L$ of dimension $L^2$.

The dense-orbit matching is exact.  Changes of a minimal generating
tuple lift to automorphisms of $S$, and two Frobenius functionals on
one algebra differ by multiplication by a unit.  Thus the preimage of
the algebra-law orbit corresponds to the preimage of the inverse-system
orbit.  Since both displayed projections are smooth and open, taking
their reduced closures preserves this identity near the chosen points.
They yield the common smooth comparison and \eqref{eq:algebra-cover}.
\end{proof}

\subsection{The Frobenius cubic comparison}\label{sec:frobenius}

\begin{proposition}[Cubic and algebra-law orbit germs]\label{prop:cubic-cover}
Let $B$ and $B'$ be commutative Frobenius algebras of dimension $N$,
with $B'\in\overline{\GL_N B}$.  Choose any Frobenius functionals and
their cubics $C,C'$.  Then
\begin{equation}\label{eq:cubic-cover}
 \widehat\OO_{\overline{\GL_N C},C'}\symmetricps{N}
 \simeq
 \widehat\OO_{\overline{\GL_N B},B'}\symmetricps{N},
\end{equation}
by a common smooth comparison.  Degenerations and isomorphisms are
reflected on this Frobenius locus.
\end{proposition}
\begin{proof}
Polarize cubics as symmetric trilinear forms, so that
$c(u,v,w)=\lambda(uvw)$.  Consider pairs $(c,e)$ for which
$B_e(u,v)=c(e,u,v)$ is nondegenerate.  There is a regular uniquely
defined commutative product $\mu$ satisfying
\begin{equation}\label{eq:reconstruction}
 B_e(\mu(u,v),w)=c(u,v,w).
\end{equation}
Its unit is $e$.  Associativity is closed on this inverse-matrix chart.
If associative, the functional $\lambda(v)=c(e,e,v)$ is Frobenius and
$c(u,v,w)=\lambda(\mu(\mu(u,v),w))$.  These formulas are mutually
inverse to the construction of $(c,e)$ from a unital Frobenius algebra
and its Frobenius functional.  They are scheme-theoretic regular
isomorphisms on the indicated charts.

For a cubic from $B$, nondegeneracy of $B_e$ means that $e$ is a unit
of $B$.  The reconstructed multiplication is $u\star v=e^{-1}uv$,
which is isomorphic to $B$ by multiplication by $e^{-1}$.  Conversely,
all Frobenius functionals on a fixed finite commutative algebra are
$\lambda(u\,\cdot)$ with $u\in B^\times$.  Every unit of $B$ has a cube
root: use roots on its semisimple quotient and the finite binomial
series on its nilpotent radical.  Multiplication by such a cube root
shows that these functionals all give cubics in the same $\GL_N$-orbit.
Consequently the two dense orbit preimages agree exactly.

Projection from pairs $(c,e)$ to the cubic is smooth of relative
dimension $N$, since allowed $e$ form an open subset of the vector
space.  Under \eqref{eq:reconstruction}, projection to the algebra law
is the open bundle of Frobenius functionals, also smooth of relative
dimension $N$.  Associativity holds on the original cubic orbit and
therefore on its reduced closure on this chart.  Taking reduced
closures under these smooth open projections gives the asserted common
smooth comparison.  The same reconstruction proves orbit and
degeneration reflection; no cancellation in \eqref{eq:cubic-cover} is
made.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:symmetric-transfer}]
Theorem~\ref{thm:inverse-product}, Proposition~\ref{prop:algebra-cover},
and Proposition~\ref{prop:cubic-cover} give, for $M=L$,
\[
 \widehat\OO_{\overline{\GL_L C_F},C_{F'}}\symmetricps{L+a}
 \simeq
 \widehat\OO_{\overline{\GL(X)[F]},[F']}\symmetricps{L^2+L+\alpha}.
\]
For $M>L$, pad the algebra by $\kk^{M-L}$.  Near the padded target the
local length-$L$ factor and its rank-one factors are recovered
\'etale-locally by primitive idempotents.  Ordering the rank-one factors
is a finite \'etale permutation cover, and the factors have their
canonical unit vectors.  The space of ordered complementary subspaces
has dimension $M^2-L^2-(M-L)$; choosing a nonzero unit in each of the
$M-L$ lines adds $M-L$ dimensions.  Thus the total smooth factor has
dimension $M^2-L^2$.  This is the same idempotent
decomposition argument as for the ordinary tensor transfer; it also
follows directly from the homogeneous space of ordered decompositions
of the underlying vector space.  Hence
\[
 \widehat\OO_{\overline{\GL_M(B_F\times\kk^{M-L})},
                         B_{F'}\times\kk^{M-L}}
 \simeq
 \widehat\OO_{\mathcal X_F,B_{F'}}\symmetricps{M^2-L^2}.
\]
Combining with the cubic comparison in dimension $M$ gives
\eqref{eq:main-completion}.  The same covers and the recovered top
cubic give both reflection statements.

The terminal smoothability theorem applies to $A_F$; Lemma
\ref{lem:smoothable} then gives both minimal border ranks for $C_F$.
The padded algebra is again smoothable and Frobenius, so the same
argument gives both ranks equal to $M$ after padding.

Finally, on a coefficient chart choose a degree-three differential
operator $\tau$ pairing to $1$ with $F$.  The fixed basis
$1,x_i,x_ix_j,\tau$ frames $A_F$.  Its multiplication coefficients are
linear in the coefficients of $F$ once the selected coefficient is
fixed.  Idealization and \eqref{eq:frobenius-cubic} are linear in these
structure coefficients.  This proves the regularity and affine-linearity
statements.
\end{proof}

\subsection{Symmetric universality and polynomial size}

The cubic-marker construction of Theorem~\ref{uot:thm:main} has the form
\begin{equation}\label{eq:marker}
 F_T=\sum_{j=0}^{R-1}y_jq_j+f_T\in\Sym^3(E\oplus Y),
 \qquad k=\dim E+R.
\end{equation}
Here the fixed independent quadrics $q_j$ span a subspace containing
the square of every coordinate of $E$, $q_0$ is the sum of those squares,
and $f_T\in\Sym^3E$ depends linearly on the input tensor.  The
construction preserves and reflects all input tensor orbits and
degenerations, including zero and support drops, and gives a smooth
comparison of every input orbit-closure germ with that of $[F_T]$.
For a three-tensor with total input dimension $D$, $k=O(D^2)$.
The affine-group extension uses the same marker shape after its
observable-module and labelled-diagram construction.

\begin{lemma}[Uniform hypotheses for the markers]\label{lem:marker}
Every $F_T$ in \eqref{eq:marker} is concise and irreducible, independently
of $T$.  A complement of $J_{F_T}$ in $\Sym^2(E\oplus Y)$ can be chosen
once for the entire affine input family.  A nonzero cubic coefficient
can likewise be fixed once for the entire family.
\end{lemma}
\begin{proof}
The $Y$-derivatives are the independent quadrics $q_j$.  If a directional
derivative in $E$ vanishes in the $Y$-linear part, it annihilates every
coordinate square and is zero.  Thus all first derivatives are
independent, proving concision.

Over the fraction field $\kk(E)$, the polynomial is nonconstant linear
in the $Y$ variables, hence irreducible.  Its coefficients are primitive
in $\kk[E]$: the $q_j$ have greatest common divisor $1$, since their
span contains all coordinate squares and $\dim E\geq2$.  Gauss's lemma
proves irreducibility in $\kk[E,Y]$ for every residual $f_T$.

Choose $R$ fixed monomial pivots in $\Sym^2E$ for the independent
quadrics $q_j$.  The remaining first derivatives, indexed by coordinates
$e_i$ of $E$, have coefficients $2\delta_{ii'}$ on the monomials
$e_{i'}y_0$.  All $Y$-derivatives have coefficient zero there.
Consequently the first-derivative coefficient matrix on these
$R+\dim E$ pivots is block triangular with fixed invertible diagonal,
for every $T$.  The span of the nonpivot quadratic monomials is the
required fixed complement.  Finally the coefficient of, for example,
$y_0e_1^2$ is $1$ for every $T$, independently of the residual.
\end{proof}

\begin{corollary}[Polynomial symmetric tensor universality]
\label{cor:polynomial}
For each three-tensor format of total input dimension $D$, there is an
affine-linear encoding into symmetric cubics in
\[
 L=2\left(\binom{k+2}{2}+1\right)=O(D^4)
\]
variables, with all of the following properties: the output is concise
and has ordinary and Waring border rank $L$; isomorphism and degeneration
are preserved and reflected; and every individual input orbit-closure
germ, including every zero target, has a common smooth comparison with
its output cubic orbit-closure germ.  The same holds in every number of
variables $M\geq L$ by adding $M-L$ cubes.  All algebraic choices are
regular on the entire input affine space.  In a fixed algebraic
computational model, the map is explicitly polynomial-size and
affine-linear.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:marker} and Theorem~\ref{thm:symmetric-transfer} to
the existing polynomial cubic-marker encoding.  Its fixed nonzero
coefficient frames the terminal quotient uniformly.  Thus the final
cubic coefficients are affine-linear functions of the original tensor
coefficients on the whole affine input space.  The two successive
common smooth comparisons compose.  Their orbit and degeneration
reflection statements compose as well.  The displayed size follows
from $k=O(D^2)$.  No choice of a cube root is needed to construct the
encoding; cube roots were used only to prove the orbit identity for
Frobenius functionals.
\end{proof}

\begin{corollary}[All affine algebraic-group orbit germs]
\label{cor:all-groups}
Let $H$ be an affine algebraic group and $W$ a finite-dimensional
rational $H$-module.  For suitable $L$ there is an affine-linear map
$W\to\Sym^3(\kk^L)^*$ whose values are concise cubics of minimal
Waring border rank $L$, which preserves and reflects orbit degeneration
and isomorphism and transfers every individual orbit-closure germ by
common smooth comparisons.  The statement includes nonreductive and
disconnected $H$, and also orbit germs in affine $H$-varieties through
equivariant closed embeddings into modules.  No uniform polynomial
complexity assertion is made for the preliminary representation-theoretic
construction for arbitrary groups.
\end{corollary}
\begin{proof}
Use the affine-group cubic-marker encoding of Theorem~\ref{ago:thm:main}, which
has form \eqref{eq:marker}, followed by the present transfer.  The
existence, all-input scope, and complexity qualification are inherited
from that construction; the new symmetric step has length exactly
twice its terminal algebra length.
\end{proof}

\begin{corollary}[Universality in smoothable Gorenstein socle degree four]
\label{cor:gorenstein-four}
Let $H$ be an affine algebraic group and $W$ a finite-dimensional
rational $H$-module.  There are $k\geq3$,
$b=\binom{k+1}{2}$, and $L=2(b+k+2)$, and an affine-linear family of
commutative unital algebra laws $w\mapsto B_w$ on $\kk^L$ such that
every $B_w$ is local, Gorenstein, and smoothable, with maximal-ideal
Hilbert function
\[
 (1,b+1,b+k,k+1,1).
\]
The family preserves and reflects isomorphism orbits and orbit
degeneration.  For every $w'\in\overline{Hw}$, the germ of
$\overline{Hw}$ at $w'$ and the germ of
$\overline{\GL_L B_w}$ at $B_{w'}$ are related by common smooth
comparisons.  The same conclusion holds for orbit germs in affine
$H$-varieties.  This is a statement about individual algebra-law orbit
closures, not the local singularities of an entire Hilbert scheme.
\end{corollary}
\begin{proof}
Apply the affine-group cubic-marker construction and
Lemma~\ref{lem:marker}, followed by
Theorem~\ref{thm:inverse-product} and
Proposition~\ref{prop:algebra-cover}.  The intervening algebras are
$B_w=A_{F_w}\ltimes A_{F_w}^*$.  Their asserted Hilbert function and
Gorenstein property are Lemma~\ref{lem:inverse-system}; their
smoothability is Lemma~\ref{lem:smoothable} and the terminal
smoothability input.  The fixed coefficient chart proves
affine-linearity on the entire input space.  The recovered cubic and
the same smooth covers give both orbit reflection statements.
Equivariant closed embeddings of affine $H$-varieties into rational
modules give the final assertion.
\end{proof}

\begin{remark}[Consequences and limits]
This places the previously constructed cusp germs, exact many-branch
germs, and unbounded Cohen--Macaulay defects inside individual
$\GL$-orbit closures of concise symmetric cubics at minimal Waring
border rank.  Ordinary and Waring border rank are equal on this family.
The theorem makes no general assertion equating ordinary and Waring
rank, or their border versions.  Nor does it transfer these germs to the ambient
minimal-border-rank secant variety.  The construction preserves the
same reduced-orbit restrictions as the ordinary theorem; it does not
claim universality for arbitrary nonreduced or arbitrary reduced
singularity germs.
\end{remark}

\providecommand{\suspGa}{\mathbb G_a}
\providecommand{\suspGm}{\mathbb G_m}
\providecommand{\suspMCM}{\operatorname{MCM}}
\providecommand{\suspMax}{\mathfrak m}
\providecommand{\suspPS}[1]{[\![#1]\!]}
\section{Polynomial-size hypersurface suspension universality}
\label{susp:sec:main}
\subsection{Statement}

All fields in the algebraic statements are algebraically closed of
characteristic zero.  All orbit closures carry their reduced induced
scheme structures.  A common smooth comparison of pointed varieties
is a pointed finite-type scheme with maps to both varieties smooth at
the indicated point.  A chain of comparisons implies an isomorphism
of completed local rings after adjoining finitely many formal variables
on both sides.  We will use a special cancellation lemma, proved below,
when one side is an isolated hypersurface singularity.

We use the symmetric transfer of Corollary~\ref{cor:all-groups}
and the socle-four algebra-law comparison of
Corollary~\ref{cor:gorenstein-four}.  For a fixed rational
$H$-module these give an affine-linear encoding, preserve and reflect
isomorphism and orbit degeneration, and provide common smooth
comparisons.  The explicit construction below supplies a polynomial
size bound for the particular solvable group needed here.

Write $\mathcal P_{n,d}=\suspMax^2\cap\kk[x_1,\ldots,x_n]_{\leq d}$, where
$\suspMax=(x_1,\ldots,x_n)$, $n\geq1$ and $d\geq2$.

\begin{theorem}[Uniform hypersurface suspension universality]
\label{susp:thm:main}
For each $n,d$ there are
\[
 L=O\!\left(\binom{n+d}{d}^{\!4}\right)
\]
and, for every $M\geq L$, an affine-linear
map
\[
 f\longmapsto P_f\quad\text{from }\mathcal P_{n,d}
 \text{ to }\Sym^3(\kk^M)^*,
\]
and a fixed cubic $Q\in\Sym^3(\kk^M)^*$, with the following properties.
\begin{enumerate}
\item Every $P_f$ and $Q$ is concise and has ordinary and Waring border
rank $M$.  For every $f$, $Q\in\overline{\GL_M P_f}$.
\item If $f\ne0$, the germ of $\overline{\GL_M P_f}$ at $Q$ is smoothly
equivalent to the hypersurface germ
\[
 Y_f=\{tu=f(x_1,\ldots,x_n)\}\quad\text{at }0.
\]
In particular, with $A_f=\widehat\OO_{\overline{\GL_M P_f},Q}$, there
are $a,b\geq0$ such that
\begin{equation}\label{susp:eq:stable}
 A_f\suspPS{s_1,\ldots,s_b}\simeq
 \frac{\kk\suspPS{x_1,\ldots,x_n,t,u,z_1,\ldots,z_a}}{(f-tu)}.
\end{equation}
\item If $f=0$ has an isolated singularity at the origin, then there
is $r_f\geq0$ and an actual one-sided product
\begin{equation}\label{susp:eq:product}
 A_f\simeq
 \left(\frac{\kk\suspPS{x_1,\ldots,x_n,t,u}}{(f-tu)}\right)
 \suspPS{z_1,\ldots,z_{r_f}}.
\end{equation}
Here $r_f=\dim\overline{\GL_M P_f}-(n+1)$.  Over $\kk=\mathbb C$,
there is also an isomorphism of complex analytic germs with
$(Y_f,0)\times(\mathbb C^{r_f},0)$.
\end{enumerate}
At the initial output dimension $L$, the construction has polynomial
arithmetic cost in the dense coefficient count $B=\binom{n+d}{d}$,
in a fixed algebraic computational model.  Padding to a prescribed
$M\geq L$ has polynomial cost in $B+M$.
For $f\ne0$, the target orbit germ is normal and is a hypersurface
singularity of multiplicity two.  Over $\kk=\mathbb C$, this germ
has rational singularities for every $f\ne0$.  The same singularity
statements hold for the individual orbit closures in the smoothable
local Gorenstein socle-four algebra family supplied by
Corollary~\ref{cor:gorenstein-four}.
\end{theorem}

The map exists on the entire affine coefficient space, including the
zero polynomial.  The hypersurface formula is asserted only for
$f\ne0$: $tu=0$ is reducible and is not the orbit closure occurring
at $f=0$.  In this theorem the word ``hypersurface'' concerns a local
minimal embedding of the orbit germ, not its codimension in the full
space of cubics.

\subsection{A fixed solvable group and a uniform linear representation}

Let
\[
 H_n=\suspGa^n\rtimes\suspGm,
 \qquad \lambda a\lambda^{-1}=\lambda^{-1}a.
\]
Thus the torus acts on the additive factor with weight $-1$.  For a
multi-index $\alpha$, write $|\alpha|=\sum_i\alpha_i$ and
$\alpha!=\prod_i\alpha_i!$.  Put
\[
 \mathcal A_{n,d}=\{\alpha\in\mathbb Z_{\geq0}^n:|\alpha|\leq d\},
 \qquad
 W_{n,d}=\kk t\oplus\kk^n_x\oplus
          \bigoplus_{\alpha\in\mathcal A_{n,d}}\kk c_\alpha.
\]
In particular,
\begin{equation}\label{susp:eq:Wdim}
 \dim W_{n,d}=n+1+\binom{n+d}{d}.
\end{equation}
The symbols in this display denote linear coordinates on the
representation; put $u=c_0$.

For $a\in\kk^n$, define the following linear transformation:
\begin{equation}\label{susp:eq:additive}
 t\longmapsto t,\qquad
 x\longmapsto x+at,\qquad
 c_\alpha\longmapsto
 \sum_{\substack{\beta\geq0\\|\alpha+\beta|\leq d}}
       \frac{a^\beta}{\beta!}c_{\alpha+\beta}.
\end{equation}
For $\lambda\in\kk^*$, define
\begin{equation}\label{susp:eq:torus}
 t\longmapsto\lambda t,\qquad x\longmapsto x,\qquad
 c_\alpha\longmapsto\lambda^{|\alpha|-1}c_\alpha.
\end{equation}

\begin{lemma}[The linear representation]
\label{susp:lem:representation}
Equations~\eqref{susp:eq:additive}--\eqref{susp:eq:torus} define a
rational representation of $H_n$ on $W_{n,d}$.
\end{lemma}
\begin{proof}
The coefficient of $c_{\alpha+\gamma}$ in the composition of two
additive transformations is
\[
 \sum_{\beta+\eta=\gamma}\frac{a^\beta b^\eta}{\beta!\eta!}
 =\frac{(a+b)^\gamma}{\gamma!}.
\]
This proves the additive group law; the $x$ coordinates obey the same
law.  Conjugating~\eqref{susp:eq:additive} by
\eqref{susp:eq:torus} replaces $a$ by $a/\lambda$, in both the $x$
and $c$ coordinates.  This is the stated semidirect product.  All
matrix coefficients are polynomials in $a$ and Laurent polynomials
in $\lambda$, so the representation is rational.
\end{proof}

For any polynomial $f$ of degree at most $d$, let
\begin{equation}\label{susp:eq:source}
 w_f=\bigl(t=1,\ x=0,\ c_\alpha=\partial^\alpha f(0)\bigr)
 \in W_{n,d}.
\end{equation}
The map $f\mapsto w_f$ is affine-linear.  If $f(0)=0$ and $df(0)=0$,
all its nonzero coordinates other than $t$ have positive torus weight.
Consequently $0\in\overline{H_nw_f}$, by letting $\lambda\to0$ in
\eqref{susp:eq:torus}.

\begin{proposition}[An exact orbit closure]
\label{susp:prop:orbit}
Let $0\ne f\in\kk[x_1,\ldots,x_n]$ have degree at most $d$.  There
is an equivariant closed embedding
\begin{equation}\label{susp:eq:embedding}
 \begin{split}
 \iota_f:Y_f&\longrightarrow W_{n,d},\\
 (t,x,u)&\longmapsto
 \left(t,x,c_0=u,
 c_\alpha=t^{|\alpha|-1}\partial^\alpha f(x) (\alpha\ne0)\right),
 \end{split}
\end{equation}
whose image is exactly $\overline{H_nw_f}$.  The open subset $t\ne0$
is a single free $H_n$-orbit.  If $f\in\suspMax^2$, then $\iota_f(0)=0$.
\end{proposition}
\begin{proof}
The exponents $|\alpha|-1$ in~\eqref{susp:eq:embedding} are
nonnegative.  Thus the map is polynomial.  The coordinates $t,x,u$
are retained, and the remaining coordinates are their polynomial
graphs, so this is a closed embedding.

For the additive action on $Y_f$ define
\begin{equation}\label{susp:eq:nonlinear-action}
 t\longmapsto t,\quad x\longmapsto x+at,\quad
 u\longmapsto u+
       \sum_{0<|\beta|\leq d}\frac{a^\beta}{\beta!}
                    t^{|\beta|-1}\partial^\beta f(x).
\end{equation}
The sum is polynomial and equals
$(f(x+at)-f(x))/t$ on $t\ne0$.  Taylor's formula, as a polynomial
identity, shows that $tu=f(x)$ is preserved.  The corresponding
torus action is $(t,x,u)\mapsto(\lambda t,x,\lambda^{-1}u)$.
Taylor's formula for every derivative $\partial^\alpha f$ proves
equivariance of~\eqref{susp:eq:embedding} for the additive action;
the powers of $t$ prove equivariance for the torus.

On $t\ne0$, the equation determines $u=f(x)/t$, so this open subset
is $\suspGm\times\mathbb A^n$.  Starting from
$(1,0,f(0))$, first scale to $(t,0,f(0)/t)$ and then translate with
$a=x/t$.  This reaches $(t,x,f(x)/t)$ uniquely.  Hence the open
subset is one free orbit and contains $w_f$ after the embedding.

Finally, $tu-f(x)$ is irreducible.  Indeed it is primitive as a
polynomial of degree one in $u$ over the unique factorization domain
$\kk[t,x]$: the coefficients $t$ and $-f(x)$ are relatively prime.
It is irreducible over the fraction field and therefore in the
polynomial ring.  Thus $Y_f$ is integral, $t\ne0$ is dense, and its
closed image is exactly the reduced orbit closure.  For $f\in\suspMax^2$
the coordinates of~\eqref{susp:eq:embedding} at $t=x=u=0$ all vanish.
\end{proof}

\begin{remark}[Relation to existing suspension constructions]
The locally nilpotent vector fields
\[
 t\frac{\partial}{\partial x_i}
 +\frac{\partial f}{\partial x_i}\frac{\partial}{\partial u}
\]
on $tu=f(x)$ are classical.  Flenner--Zaidenberg use precisely these
fields for the rationality of isolated suspension singularities
\cite[p.~3 and Theorem~1.12]{SUSPFZ}.  The role of the preceding
proposition is to place all degree-bounded equations in one explicit
finite-dimensional linear representation, with an affine-linear
source vector and a fixed zero target.  Combined with the symmetric
transfer, this supplies the uniform tensor statement.
\end{remark}

\subsection{Polynomial size without a general representation extension}

We now realize this particular $H_n$-module by a small explicit
bilinear diagram.  This avoids the group-dependent existence
construction in Corollary~\ref{cor:all-groups}.

\begin{lemma}[Balanced symmetric powers]
\label{susp:lem:balanced}
Let $U$ have dimension $q\geq2$, let $d\geq2$, and put
$B=\dim\Sym^dU$.  The representation $\Sym^dU$ can be forced by
a bilinear structural diagram, together with a scalar unit, whose
total vertex dimension is at most $8B+1$, with $O(\log d)$
vertices and operations.  Its structural stabilizer is exactly
$\GL(U)$, acting on each vertex $\Sym^jU$ in the prescribed way.
The sum of all input and output port dimensions is $O(B)$.
\end{lemma}
\begin{proof}
Starting with $d$, repeatedly include $\lfloor j/2\rfloor$ and
$\lceil j/2\rceil$ for each included $j\geq2$, keeping one vertex
$S_j=\Sym^jU$ per distinct positive degree.  Include the canonical
surjections
\[
 \mu_j:S_{\lfloor j/2\rfloor}\otimes S_{\lceil j/2\rceil}
             \longrightarrow S_j.
\]
Scalar multiplication on $S_0=\kk$ fixes its change-of-basis
scalar to $1$.  An induction on $j$ shows that a stabilizer has
$g_j=\Sym^j(g_1)$: the already determined input actions induce
$\Sym^j(g_1)$ on the surjective multiplication map, which uniquely
determines the output action.  Conversely these actions preserve
every multiplication.

At depth $h$ in the halving tree there are at most two distinct
positive degrees, between $\lfloor d/2^h\rfloor$ and
$\lceil d/2^h\rceil$.  For $1\leq j\leq d$, since $q\geq2$,
\[
 \frac{\dim\Sym^jU}{\dim\Sym^dU}
 =\prod_{i=1}^{q-1}\frac{j+i}{d+i}
 \leq\frac{j+1}{d+1}.
\]
With $J=\lceil\log_2d\rceil\leq d-1$, the sum of the vertex
dimensions is therefore at most
\[
 \frac{2B}{d+1}\sum_{h=0}^{J}(d/2^h+2)
 \leq \frac{4B(d+J+1)}{d+1}<8B.
\]
This overcounts repeated vertices and is thus a valid bound.
A degree $j$ can occur as an input only for parent degrees
$2j-1,2j,2j+1$, with at most four input occurrences in all; it
occurs as an output at most once.  Thus the total port dimension
is bounded by five times the total positive vertex dimension.
\end{proof}

Let $U$ have basis $e_0,e_1,\ldots,e_n$, let $L_1=\kk\ell$, and
let $\pi:U\to L_1$ send $e_0$ to $\ell$ and $e_i$ to zero for
$i\geq1$.  The simultaneous stabilizer of the ordered vectors
$e_1,\ldots,e_n$ and the quotient map $\pi$, in
$\GL(U)\times\GL(L_1)$, consists of
\begin{equation}\label{susp:eq:small-H}
 g_U=\begin{pmatrix}\lambda&0\\ b&I_n\end{pmatrix},
 \qquad g_{L_1}=\lambda.
\end{equation}
This is $H_n$, with the already specified actions on the $t,x$
coordinates of $U$.

\begin{lemma}[The Taylor module in symmetric powers]
\label{susp:lem:taylor-module}
As an $H_n$-module,
\[
 W_{n,d}\simeq U\oplus
      \bigl(L_1^{\otimes(d-1)}\otimes\Sym^dU^*\bigr).
\]
In particular, no large exterior power or full ordinary tensor
power of $U$ or $U^*$ is required.
\end{lemma}
\begin{proof}
Let $\xi_0,\xi_1,\ldots,\xi_n$ be the dual basis of $U^*$.
The $c$ coordinates correspond to
\begin{equation}\label{susp:eq:c-identification}
 \ell^{d-1}\otimes
 \sum_{|\alpha|\leq d}
 \frac{(-1)^{|\alpha|}c_\alpha}{\alpha!}
       \xi_0^{d-|\alpha|}\xi_1^{\alpha_1}\cdots\xi_n^{\alpha_n}.
\end{equation}
For an additive matrix in~\eqref{susp:eq:small-H},
$\xi_0\mapsto\xi_0$ and $\xi_i\mapsto\xi_i-b_i\xi_0$.
Expanding~\eqref{susp:eq:c-identification} gives
$c_\alpha\mapsto\sum_\beta b^\beta c_{\alpha+\beta}/\beta!$.
For the diagonal torus, $\xi_0$ has weight $-1$ and the other
$\xi_i$ have weight zero.  The twist by $\ell^{d-1}$ gives the
coefficient $c_\alpha$ weight
$(d-1)-(d-|\alpha|)=|\alpha|-1$.
These are exactly~\eqref{susp:eq:additive}--\eqref{susp:eq:torus}.
\end{proof}

\begin{proposition}[An effective small diagram]
\label{susp:prop:small-diagram}
Put $B=\binom{n+d}{d}$.  The entire $H_n$-module $W_{n,d}$ has
an affine-linear encoding into an explicit bilinear diagram with
the following properties: it preserves and reflects every orbit
degeneration and isomorphism, and every corresponding orbit-closure
germ has a common smooth comparison.  The total dimension of its
vertices and ports is $O(B)$, and their number is
$O(n+\log d)$.
\end{proposition}
\begin{proof}
Take a scalar unit vertex $K_0=\kk$ with its multiplication.
Include $U,L_1,U^*$, the $n$ structural maps
$K_0\otimes K_0\to U$ with values $e_i$, the structural quotient
$K_0\otimes U\to L_1$ with value $\pi$, and the evaluation pairing
$U^*\otimes U\to K_0$.  The unit forces the scalar action on
$K_0$ to be $1$; the next maps force~\eqref{susp:eq:small-H}; and
evaluation forces the action on $U^*$ to be the dual inverse.

Add the balanced symmetric-power diagram of
Lemma~\ref{susp:lem:balanced} on $U^*$, up to degree $d$.
Separately form $L_1^{\otimes(d-1)}$ by a balanced multiplication
diagram of one-dimensional spaces, omitting this step when $d=2$.
Finally mark the tensor-product isomorphism
\[
 L_1^{\otimes(d-1)}\otimes\Sym^dU^*\longrightarrow D,
 \qquad \dim D=B.
\]
The structural stabilizer is now exactly $H_n$: every later
action is uniquely determined by the surjective structural maps.
Add two data operations $K_0\otimes K_0\to U,D$, with their
values given by the two components of $w\in W_{n,d}$ under
Lemma~\ref{susp:lem:taylor-module}.

Here is the local-geometric justification.  Let $P$ be the
product of the general linear groups of the diagram vertices and
$\sigma$ its fixed structural tuple.  Project the orbit closure
of $(\sigma,w)$ to the structural coordinates, and restrict to
the inverse image of the smooth orbit $P\sigma=P/H_n$.  This is
an open neighbourhood of every point $(\sigma,w')$ under
consideration, since $P\sigma$ is open in its own reduced closure.
Its pullback to $P$ is
\[
 P\times\overline{H_nw}.
\]
Indeed the pullback is a product with the fixed structural fibre;
smooth openness and density of the original orbit identify that
reduced fibre with $\overline{H_nw}$.  This gives the two smooth
maps of the common comparison and both directions of degeneration
reflection.  The same stabilizer calculation gives orbit
reflection.  This uses neither an ambient open orbit for all
possible multiplication maps nor a quotient in place of the
required representation.

The balanced symmetric-power vertices and ports have total
dimension $O(B)$.  All line-power spaces have dimension one,
and their number is $O(\log d)$.  The $n$ fixed-vector operations
use $n(n+1)+2n$ port dimensions.  Since
\[
 B\geq\binom{n+2}{2},\qquad B\geq d+1,
\]
this is also $O(B)$.  The remaining evaluations, quotient, final
tensor product and two data maps use $O(B)$ port dimensions.
Their total number is $O(n+\log d)$ as asserted.
\end{proof}

\begin{proposition}[Quantitative port and cubic-marker comparison]
\label{susp:prop:size}
The initial map $\Psi_L$ in the proof of
Theorem~\ref{susp:thm:main} can be chosen by explicit bilinear
diagram, labelled-port, and cubic-marker operations, with
$L=O(B^4)$ for $B=\binom{n+d}{d}$ and polynomial arithmetic cost.
\end{proposition}
\begin{proof}
Use Proposition~\ref{susp:prop:small-diagram}.  Recall precisely
the relevant sizes in Proposition~\ref{ago:prop:diagram}, the established labelled-port construction.
For each diagram vertex take a primal and a dual copy; for each
operation take two fresh input ports and one fresh output port.
A scalar tag multiplies fixed nondegenerate pairings between the
reference copies and their ports.  The stabilizer of the pairings
induces exactly the original diagram base-change action, with a
one-dimensional trivial kernel.  Projection to the pairing orbit
gives the established common smooth comparison.  Thus the sum
$P$ of the dimensions of all labelled factors is $O(B)$ and their
number $h$ is $O(n+\log d)$.

We may choose the distinct marker-plane dimensions more
economically than a common-maximum padding.  For each labelled
factor $A_i$ of dimension $a_i$, two marker-plane dimensions
$p_{i,+},p_{i,-}$ are needed, each strictly greater than $a_i$;
all $2h$ dimensions must be distinct.  Sort the $2h$ required
lower bounds $a_i+1$ and choose the dimensions greedily in
increasing order.  At the $j$th place the chosen value is at
most the corresponding $a_i+j$.  Hence every padding dimension
$p_{i,\pm}-a_i$ is at most $2h$, and the marker space $E$ has
\[
 \dim E\leq1+P+4h^2=O(B).
\]
The last equality uses $n^2=O(B)$ and $\log^2d=O(d)=O(B)$.

For clarity, this altered padding changes none of the recovery
proof: the square locus of the fixed quadratic marker is the
union of the one-dimensional tag and the distinct-dimensional
planes $A_i\oplus B_{i,\pm}$, and their intersections recover
the labelled $A_i$.  The residual trilinear tensors use three
distinct labelled factors, so they have zero intersection with
the shear space $EQ$.  The proper-incidence recovery of
Proposition~\ref{ago:prop:labelled-cubic} and its
fixed-principal-part argument therefore give the established
local comparison for every data value, including zero.

The quadratic space $Q\subset\Sym^2E$ has dimension at most
$\binom{\dim E+1}{2}=O(B^2)$.  The concise irreducible cubic
marker lives on $E\oplus Q^*$, of dimension $k=O(B^2)$, and has
one fixed nonzero coefficient.  Apply Proposition~\ref{ago:prop:terminal-input} and
Theorem~\ref{thm:symmetric-transfer}.  The symmetric output
length is
\[
 L=2\left(\binom{k+2}{2}+1\right)=O(B^4).
\]
All structural coefficients, pairings, marker quadrics and
frame choices are fixed.  The only variable coefficients are
linear in $w$; the terminal multiplication and its Frobenius
cubic are affine-linear on the fixed coefficient chart.  The
monomial lists, multiplication tables, pairings and paddings
have polynomial size in $B$, as does the dense output.  This
proves the arithmetic bound without constructing any exterior
power or exponentially large ordinary tensor power.
\end{proof}

\subsection{Cancellation with an isolated transverse singularity}

General cancellation of formal variables is not assumed.  The
following special statement uses the intrinsic singular locus.

\begin{lemma}[Isolated hypersurface cancellation]
\label{susp:lem:cancellation}
Let $A$ and $B$ be complete equicharacteristic Noetherian local
$\kk$-algebras with residue field $\kk$.  Assume that they arise as
completions of finite-type local algebras.  Suppose $B$ is a singular
hypersurface with an isolated singularity, and
\[
 A\suspPS{s_1,\ldots,s_b}\simeq B\suspPS{z_1,\ldots,z_a}.
\]
Then $a\geq b$ and
\[
 A\simeq B\suspPS{z_1,\ldots,z_{a-b}}.
\]
The analogous conclusion holds for complex analytic local algebras
and convergent power series.
\end{lemma}
\begin{proof}
First $A$ is a hypersurface.  Take a minimal Cohen presentation
\[
 A=\kk\suspPS{v_1,\ldots,v_e}/I,\qquad I\subset(v)^2.
\]
After adjoining the $s$ variables this remains a minimal regular
presentation.  Isomorphisms between such complete local quotients
lift to isomorphisms of their minimal power-series presentations,
by lifting a basis of the cotangent space and applying the formal
inverse-function theorem.  The other side has a principal defining
ideal, so $I\suspPS{s}$ is principal.  Nakayama's lemma gives that $I$
is principal.  The common embedding codimension is one, so $A$ is
singular as well.

Let $J_A$ and $J_B$ denote the Jacobian ideals in these hypersurface
rings.  They are the intrinsic Fitting ideals of the continuous
K\"ahler differential modules in the relevant dimensions.  They
are therefore preserved under isomorphism and extend on adjoining
formal variables.  Because the singularity of $B$ is isolated,
$\sqrt{J_B}=\suspMax_B$.  Put $C=A/\sqrt{J_A}$.  Passing to the reduced
singular-locus rings gives
\begin{equation}\label{susp:eq:sing-locus}
 C\suspPS{s_1,\ldots,s_b}\simeq\kk\suspPS{z_1,\ldots,z_a}.
\end{equation}
Consequently $C$ is regular, of dimension $a-b$, and $a\geq b$.

Let $h_j\in B\suspPS{z_1,\ldots,z_a}$ be the image of $s_j$.  In
\eqref{susp:eq:sing-locus}, their reductions modulo $\suspMax_B$ have
independent linear parts: the classes of $s_1,\ldots,s_b$ are
independent in the cotangent space of the regular ring $C\suspPS{s}$.
Choose $a-b$ linear forms in $z$ completing these linear parts to
a basis.  Over the complete local coefficient ring $B$, the
substitution which takes the first $b$ new coordinates to the
$h_j$ and the others to those chosen linear forms is an
automorphism of $B\suspPS{z}$.  This is the formal inverse-function
theorem over $B$; its Jacobian modulo $\suspMax_B$ is invertible, and
the constant terms of the $h_j$ belong to $\suspMax_B$.
Quotient by the images of $(s_1,\ldots,s_b)$.  The left quotient is
$A$, while the right quotient is $B\suspPS{z_1,\ldots,z_{a-b}}$.

For analytic algebras the same argument applies to the intrinsic
analytic singular locus.  The required coordinate change follows
from the holomorphic implicit-function theorem with the coordinates
of an ambient representative of $B$ as parameters, and restricts to
$B$.  Thus it is convergent, not merely formal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{susp:thm:main}]
Apply the explicit version of Corollary~\ref{cor:all-groups}
to $(H_n,W_{n,d})$ supplied by
Proposition~\ref{susp:prop:size}.  Set
\[
 P_f=\Psi_M(w_f),\qquad Q=\Psi_M(0).
\]
Affineness of $f\mapsto w_f$ and of $\Psi_M$ proves the asserted
affine-linearity.  The ranks and concision follow from the transfer
input, as does $Q\in\overline{\GL_M P_f}$ because $0$ is a torus
limit of $w_f$.  Proposition~\ref{susp:prop:orbit} identifies the
entire source orbit closure with $Y_f$ for $f\ne0$.  The common
smooth comparisons give~\eqref{susp:eq:stable}.

If $f$ has an isolated hypersurface singularity at $0$, the
Jacobian ideal of $f-tu$ is generated by
\[
 t,\ u,\ \partial_{x_1}f,\ldots,\partial_{x_n}f
\]
in its hypersurface ring.  Thus $Y_f$ has an isolated singularity
at $0$.  Lemma~\ref{susp:lem:cancellation} proves
\eqref{susp:eq:product}, with the stated dimension difference.
Over $\mathbb C$, smooth morphisms are locally analytic products;
the chain of common comparisons gives an analytic stable product.
The analytic part of the same lemma supplies the asserted analytic
product.

For arbitrary $f\ne0$ in $\suspMax^2$, $Y_f$ is normal.  It is an
integral hypersurface and hence satisfies Serre's condition $S_2$.
Its singular set lies in
\[
 \{t=u=0,\ f=0,\ df=0\},
\]
of dimension at most $n-1$, whereas $\dim Y_f=n+1$.  The Jacobian
criterion gives regularity in codimension one, and Serre's
criterion proves normality.  The lowest nonzero homogeneous part
of $f-tu$ has degree two, so its local multiplicity is two.
Normality, the hypersurface property, and multiplicity are
unchanged by formal smooth variables and descend along the common
smooth comparisons.  They therefore hold for the target germ.

Over $\kk=\mathbb C$, Corollary~\ref{cor:one-pair-rational}
gives rationality of $Y_f$ for every $f\ne0$.  Rationality ascends
and descends through the common smooth comparisons by
Lemma~\ref{lem:properties}, so it holds for the target orbit
germ without an isolatedness assumption.  The established
algebra-law comparison in
Corollary~\ref{cor:gorenstein-four} gives the same conclusions
for the stated algebra-law orbit closures.
\end{proof}

\subsection{All isolated hypersurfaces and their invariants}

\begin{corollary}[Formal and analytic hypersurfaces]
\label{susp:cor:all-hypersurfaces}
Let $0\ne f\in\kk\suspPS{x_1,\ldots,x_n}$ define an isolated singular
hypersurface germ.  There is an individual orbit closure of a
concise minimal-Waring-border-rank cubic whose completed local ring
at another such cubic is
\[
 \frac{\kk\suspPS{x_1,\ldots,x_n,t,u,z_1,\ldots,z_r}}{(f-tu)}
\]
for some $r\geq0$.  In the complex analytic case there is the
corresponding product of analytic germs.  Thus the hyperbolic
suspension is an actual formal, respectively analytic, transverse
slice of the target orbit germ.
\end{corollary}
\begin{proof}
An isolated hypersurface has finite contact determinacy; in
particular it is contact equivalent to a polynomial truncation
\cite[Theorems~1.5 and~4.8]{SUSPGP}.  The classical analytic
statement gives a convergent contact equivalence over $\mathbb C$.
Apply Theorem~\ref{susp:thm:main} to that polynomial.  Contact
equivalence is compatible with hyperbolic suspension: if
$f(x)=e(x)g(\phi(x))$ with $e$ a unit, then
\[
 f(x)-tu=e(x)\bigl(g(\phi(x))-t(u/e(x))\bigr).
\]
This is a contact equivalence after an invertible change in the
$u$ coordinate.  The displayed completed local ring and its
analytic counterpart follow.
\end{proof}

For a hypersurface equation $f$, write
\[
 \mathcal T_f=\kk\suspPS{x}/(f,\partial_{x_1}f,\ldots,\partial_{x_n}f),
 \qquad
 \mathcal M_f=\kk\suspPS{x}/(\partial_{x_1}f,\ldots,\partial_{x_n}f)
\]
for its Tjurina and Milnor algebras.  The latter is attached to the
function, while the Tjurina algebra is attached to the hypersurface
germ.  Both are finite-dimensional in the isolated characteristic-zero
case.

\begin{corollary}[Exact transverse moduli algebras]
\label{susp:cor:tjurina}
In~\eqref{susp:eq:product}, the completed intrinsic Jacobian scheme
of the orbit closure at $Q$ has ring
\[
 \mathcal T_f\suspPS{z_1,\ldots,z_{r_f}}.
\]
Its reduced support is smooth of dimension $r_f$, and its
Hilbert--Samuel multiplicity is the Tjurina number
$\tau(f)=\dim_\kk\mathcal T_f$.  The transverse suspension has
exactly the same Tjurina and Milnor algebras as $f$:
\[
 \mathcal T_{f-tu}\simeq\mathcal T_f,
 \qquad \mathcal M_{f-tu}\simeq\mathcal M_f.
\]
In particular every Tjurina algebra of an isolated complex
hypersurface occurs in this way.  Together with the original
dimension, it determines the original analytic hypersurface germ.
\end{corollary}
\begin{proof}
The two derivatives with respect to $t,u$ are $-u,-t$.  Taking
the indicated quotients eliminates $t,u$ and gives both algebra
isomorphisms.  The formal product in~\eqref{susp:eq:product}
adjoins the $z$ variables to the intrinsic Jacobian algebra.
Its radical quotient is $\kk\suspPS{z}$, and its multiplicity is the
length of its Artinian coefficient ring, namely $\tau(f)$.
The final analytic determination statement is the Mather--Yau
theorem \cite{SUSPMY}.
\end{proof}

\begin{corollary}[Kn\"orrer universality on transverse slices]
\label{susp:cor:knorrer}
Every stable category of maximal Cohen--Macaulay modules of an
isolated complete local hypersurface over $\kk$ occurs as the
stable maximal Cohen--Macaulay category of a formal transverse
slice in the orbit closures of
Theorem~\ref{susp:thm:main}.  More explicitly, if
$R_f=\kk\suspPS{x}/(f)$ and $A_f$ is as in~\eqref{susp:eq:product},
then
\[
 \underline{\suspMCM}(R_f)
 \simeq
 \underline{\suspMCM}\left(\kk\suspPS{x,t,u}/(f-tu)\right),
\]
and, for the entire completed orbit germ,
\[
 \underline{\suspMCM}\left(R_f\suspPS{z_1,\ldots,z_{r_f}}\right)
 \simeq\underline{\suspMCM}(A_f).
\]
\end{corollary}
\begin{proof}
Apply Kn\"orrer periodicity \cite[Theorem~3.1]{SUSPKnorrer}.  On matrix
factorizations its functor is given explicitly by
\[
 (A,B)\longmapsto
 \left(
 \begin{pmatrix}A&tI\\uI&B\end{pmatrix},
 \begin{pmatrix}B&-tI\\-uI&A\end{pmatrix}
 \right),
 \qquad AB=BA=fI.
\]
Both new products are $(f-tu)I$.  Kn\"orrer's theorem gives the
equivalence, not merely this construction on objects.  Apply it
also over the complete regular ring $\kk\suspPS{x,z}$ and use
\eqref{susp:eq:product} for the second assertion.
\end{proof}

\begin{remark}[Intrinsic transverse categories]
The displayed hyperbolic suspension preserves the matrix-factorization
category by Kn\"orrer periodicity. The intrinsic isolated transverse
factor of the orbit germ removes the smooth factor in
\eqref{susp:eq:product}. Theorem~\ref{thm:categorical-universality}
gives the corresponding canonical dg singularity category with all
the enclosing regularity and connectivity properties, and
Corollary~\ref{cor:categorical-torelli} recovers the source ring
in fixed embedding dimension.
\end{remark}

\section{Conic contact in three variables}

We work in characteristic zero. A configuration adapted to a conic
gives two additional terminal dimensions. The essential calculation
is the following matrix lemma.
\begin{lemma}[Squared differences]
\label{lem:conic-squared-differences}
Let $z_1,\ldots,z_q$ be distinct elements of a field of characteristic
zero, with $q\geq3$, and put $L_{ij}=(z_i-z_j)^2$.  Let $U$ be a
$q\times q$ matrix with zero diagonal, and write
$c_j=\sum_i U_{ij}$ for its column sums.
\begin{enumerate}
\item If $q\neq4$ and
\begin{equation}\label{eq:conic-full-matrix}
 LU^{\mathsf T}=2(L\circ U)-L\operatorname{diag}(c),
\end{equation}
where $\circ$ denotes entrywise multiplication, then $U=0$.
\item Designate one index by $0$, and write $J$ for the other
$r=q-1$ indices.  Suppose $r\geq3$, the row $U_{0j}$ is zero,
\eqref{eq:conic-full-matrix} holds in every column $j\in J$, and
\begin{equation}\label{eq:conic-omitted-pairs}
 L_{0j}U_{ij}+L_{0i}U_{ji}=0
 \qquad(i,j\in J,\ i\neq j).
\end{equation}
Then $U=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For each column $j$ in which \eqref{eq:conic-full-matrix} holds, set
\[
 A_j=\sum_h U_{jh},\qquad B_j=\sum_h z_hU_{jh},\qquad
 C_j=\sum_h z_h^2U_{jh}.
\]
Thus $(LU^{\mathsf T})_{ij}=z_i^2A_j-2z_iB_j+C_j$.
The diagonal equation says
$z_j^2A_j-2z_jB_j+C_j=0$.  Factoring this quadratic at $z_j$ in
the off-diagonal equations gives
\begin{equation}\label{eq:conic-Cauchy-columns}
 U_{ij}=d_j+\frac{e_j}{z_i-z_j}\quad(i\neq j),\qquad
 d_j=\frac{c_j+A_j}{2},\qquad e_j=z_jA_j-B_j.
\end{equation}

For the first assertion, put
\[
 D=\sum_jd_j,\quad F=\sum_jz_jd_j,\quad
 G=\sum_jz_j^2d_j,\quad E=\sum_je_j,\quad H=\sum_jz_je_j.
\]
Using \eqref{eq:conic-Cauchy-columns}, the diagonal equations become
\[
 0=\sum_j(z_i-z_j)^2U_{ij}
   =z_i^2D+z_i(E-2F)+G-H.
\]
This quadratic vanishes at at least three distinct $z_i$, so
$D=0$ and $E=2F$.  On the other hand,
\[
 e_i=\sum_{j\neq i}(z_i-z_j)U_{ij}
     =z_iD-F+E-e_i,
\]
whence $2e_i=F$.  Summing gives $2E=qF$, and therefore
$(q-4)F=0$.  Since $q\neq4$, all $e_i$ vanish.  Now
$U_{ij}=d_j$ off the diagonal, $A_i=D-d_i=-d_i$, and
$c_i=(q-1)d_i$.  The definition of $d_i$ gives
$(q-4)d_i=0$, proving $U=0$.

For the second assertion, translate the $z_i$ so that $z_0=0$.
For $j\in J$, the zero row and
\eqref{eq:conic-Cauchy-columns} give $e_j=z_jd_j$, hence
\[
 U_{ij}=\frac{z_i d_j}{z_i-z_j}\qquad(i,j\in J,\ i\neq j).
\]
Substitution in \eqref{eq:conic-omitted-pairs} shows that all
$z_jd_j$ have one common value $e$.  Consequently,
\[
 e_j=e,\qquad
 U_{ij}=\frac{e z_i}{z_j(z_i-z_j)}\quad(i,j\in J,\ i\neq j).
\]
Write $a_i=U_{i0}$ and $T=\sum_{j\in J}z_j^{-1}$.  The identity
$e_i=z_iA_i-B_i$ now says
\[
 e=e z_i\sum_{\substack{j\in J\\j\neq i}}z_j^{-1}+z_i a_i,
 \qquad\text{so}\qquad a_i=2e/z_i-eT.
\]
Finally, the diagonal equation for $i\in J$ is
\[
 0=z_i^2a_i+
   \sum_{\substack{j\in J\\j\neq i}}(z_i-z_j)^2U_{ij}
   = e z_i(2-r).
\]
Here $z_i\neq0$ and $r\geq3$, so $e=0$.  All entries of $U$
therefore vanish.
\end{proof}

\begin{theorem}[Two additional terminal dimensions in three variables]
\label{thm:trivariate-conic-terminal}
Let $K$ be algebraically closed of characteristic zero and
$S=K[x_1,x_2,x_3]$.  For every $m\geq1$, put
\[
 B=\binom{m+2}{3},\qquad b=\binom{m+2}{2},\qquad
 1\leq r\leq\min\{m+2,b\},\qquad n=B+r.
\]
Every algebra
\[
 S/(W\oplus S_{\geq m+1}),\qquad W\subset S_m,
       \quad\operatorname{codim}W=r,
\]
is smoothable.  The last-layer map from reduced configurations to
$\Gr(r,S_m^*)$ is dominant and smooth on a nonempty open subset,
of relative dimension $3n-r(b-r)$.
\end{theorem}

\begin{proof}
The range $r\leq m$ is
Theorem~\ref{thm:terminal-range-quot}.  We prove the two additional
cases by an explicit configuration.  Put $M=m+2$, choose distinct
positive rational numbers $z_1,\ldots,z_M$, and set
\begin{equation}\label{eq:conic-contact-hyperplanes}
 \ell_i(x)=x_2-2z_i x_1+z_i^2+z_i^3x_3,
 \qquad Q_i=(z_i,z_i^2,0).
\end{equation}
Any three linear parts of the $\ell_i$ are independent: their
determinant is a nonzero constant times the Vandermonde determinant
times the sum of the three corresponding $z_i$.  No four of the
hyperplanes meet, since a polynomial
$x_3z^3+z^2-2x_1z+x_2$ cannot have four distinct roots.
Thus their triple intersections form a Chung--Yao lattice of $B$
distinct base points.  Moreover,
\[
 \ell_i(Q_j)=L_{ij}:=(z_i-z_j)^2.
\]
Each $Q_i$ lies on exactly one hyperplane and is distinct from every
base point.

For $i<j$, put
\[
 g_{ij}=\prod_{h\notin\{i,j\}}\ell_h,
 \qquad G_i=\prod_{h\neq i}L_{hi}\neq0.
\]
The $g_{ij}$ form a basis of the degree-at-most-$m$ polynomials
vanishing on the base lattice.  Their additional evaluations are
\begin{equation}\label{eq:conic-contact-evaluations}
 g_{ij}(Q_a)=
 \begin{cases}
 G_i/L_{ij},&a=i,\\
 G_j/L_{ij},&a=j,\\
 0,&a\notin\{i,j\}.
 \end{cases}
\end{equation}
First add all $M$ points $Q_i$.  Evaluation through degree $m$ is
surjective: after rescaling its rows and columns, the extra
evaluation matrix has columns $e_i+e_j$, which span $K^M$ when
$M\geq3$.  Alternatively, omit one point $Q_0$ and add the other
$M-1$ points.  In this case the columns $g_{0i}$ already span the
extra evaluations.  Evaluation below degree $m$ is injective in both
cases, because it is an isomorphism on the base lattice.

Use the cardinal interpolation basis at the base points and the Gale
coefficients of \eqref{eq:lattice-gale-coefficients}, with $t=1$.
A cotangent vector killed by the differential consists of polynomials
$h_a$ vanishing at every base and extra point, one for each extra
point.  Write
\[
 h_a=\sum_{i<j}u_{a,ij}g_{ij}.
\]
The base-point equations
\eqref{eq:lattice-coefficient-vanishing} say, for every distinct
$i,j,a$, that
\begin{equation}\label{eq:conic-base-relation}
 \frac{G_a u_{a,ij}}{L_{ia}L_{ja}}
 +\frac{G_i u_{i,ij}}{L_{ji}L_{ai}}
 +\frac{G_j u_{j,ij}}{L_{ij}L_{aj}}=0.
\end{equation}
If $Q_0$ has been omitted, set $h_0=0$ and $u_{0,ij}=0$; then
\eqref{eq:conic-base-relation} remains valid for all indices,
including $a=0$.

Introduce a zero-diagonal $M\times M$ matrix $U$ by
\[
 U_{ij}=\frac{G_i u_{i,ij}}{L_{ij}^2}\qquad(i\neq j),
\]
where $u_{i,ij}$ uses the unordered pair $\{i,j\}$.
Since $L$ is symmetric, \eqref{eq:conic-base-relation} becomes
\begin{equation}\label{eq:conic-all-coefficients}
 G_a u_{a,ij}
 =-L_{ij}\bigl(L_{aj}U_{ij}+L_{ai}U_{ji}\bigr)
 \qquad(a\notin\{i,j\}).
\end{equation}
Thus $U$ determines every coefficient of every $h_a$.
Let $c_j=\sum_i U_{ij}$.  Using
\eqref{eq:conic-contact-evaluations} and
\eqref{eq:conic-all-coefficients}, the equation $h_a(Q_b)=0$
for $a\neq b$ is, after multiplication by $G_a/G_b$,
\[
 0=L_{ab}U_{ab}
    -\sum_{j\notin\{a,b\}}L_{aj}U_{bj}
    -L_{ab}\sum_{j\notin\{a,b\}}U_{jb}
   =2L_{ab}U_{ab}-(LU^{\mathsf T})_{ab}-L_{ab}c_b.
\]
For $a=b$, the equation is $(LU^{\mathsf T})_{aa}=0$.

When all $M$ extra points are used, these are exactly
\eqref{eq:conic-full-matrix}.  If $m\geq3$, then $M\geq5$,
so Lemma~\ref{lem:conic-squared-differences}(1) gives $U=0$.
When $Q_0$ is omitted, $U_{0j}=0$, and the evaluation equations give
\eqref{eq:conic-full-matrix} in all columns indexed by the retained
extra points.  Setting $a=0$ in
\eqref{eq:conic-all-coefficients} gives
\eqref{eq:conic-omitted-pairs}.  If $m\geq2$, there are
$r=M-1\geq3$ retained points, and
Lemma~\ref{lem:conic-squared-differences}(2) again gives $U=0$.
All $h_a$ therefore vanish.  This proves surjectivity of the
differential; only variations of the base points were needed.

The source and target are smooth.  The same Rees degeneration and
closedness argument as in
Theorem~\ref{thm:terminal-range-quot} now proves dominance and
smoothability of every terminal quotient in these ranges.
For $m=1$, the quotients have square-zero maximal ideal of dimension
$r\leq3$; after a linear change of coordinates they are limits of
the $r+1$ points $0,te_1,\ldots,te_r$ as $t\to0$.
The remaining case $(m,r)=(2,4)$ is the known smoothability of
all algebras with Hilbert function $(1,3,4)$
\cite[Proposition~4.14]{cartwright-erman-velasco-viray}.
Lemma~\ref{lem:last-layer-image} supplies dominance in these cases as well.  In characteristic
zero, dominance gives smoothness on a nonempty open subset and the
stated relative dimension.
\end{proof}

\begin{remark}[The exceptional matrix size and positive characteristics]
The full-point matrix calculation has an exceptional size $q=4$;
its proof uses the factor $q-4$. The case $(m,r)=(2,4)$ is therefore
supplied by the cited smoothability theorem for Hilbert function
$(1,3,4)$, not by that calculation. For $m\ge3$, the conic proof also
works over algebraically closed fields whose characteristic does not
divide $2(m-1)(m-2)$, choosing the $z_i$ generally and avoiding zero
triple sums.
\end{remark}

\section{Sharp smoothability ranges}
Return to the notation of Theorem~\ref{thm:terminal-range-quot},
with $B=\dim S_{<m}$ and $b=\dim S_m$.

\begin{proposition}[The dimension obstruction]
\label{prop:dimension-obstruction}
For cyclic quotients of length $n=B+r$, the smoothable terminal locus
in $\Gr(r,S_m^*)$ has dimension at most $k(n-1)-1$. In particular, if
\begin{equation}\label{eq:dimension-obstruction}
 r(b-r)\ge k(n-1),
\end{equation}
a general terminal algebra with this Hilbert function is not smoothable.
\end{proposition}
\begin{proof}
The last-layer quotient is unchanged when all support points are
translated by a common vector: translation changes the degree-$m$
polynomials only by terms of lower degree. It is also unchanged by
common dilation. On ordered configurations of at least two distinct
points, the translation-dilation group has dimension $k+1$ and trivial
stabilizer. Consequently the image of the $kn$-dimensional reduced
configuration space has dimension at most $kn-k-1$.
Lemma~\ref{lem:last-layer-image} identifies its closure with the
smoothable terminal locus. Since the Grassmannian has dimension
$r(b-r)$, condition \eqref{eq:dimension-obstruction} makes that locus
proper. Its complement is dense and open.
\end{proof}

\begin{corollary}[Uniform optimality]
\label{cor:uniform-sharp}
The bound $r\le m$ in Theorem~\ref{thm:terminal-range-quot} cannot be
enlarged uniformly in $k$ and $t$, even in characteristic zero.
For $m\ge2$, failure already occurs for cyclic quotients at $r=m+1$
whenever
\begin{equation}\label{eq:uniform-obstruction}
 \binom{k+m-1}{k-1}\ge km+(m+1)^2.
\end{equation}
For example, $k=3m+3$ satisfies this inequality for every $m\ge2$.
\end{corollary}
\begin{proof}
The identity $kB=mb$, with $r=m+1$ and $n=B+r$, gives
\[
 r(b-r)-k(n-1)=b-km-(m+1)^2.
\]
Proposition~\ref{prop:dimension-obstruction} therefore applies under
\eqref{eq:uniform-obstruction}. If $k=3m+3$, then
$b\ge\binom{k+1}{2}$ and
\[
 \binom{k+1}{2}-km-(m+1)^2=\frac{m^2+11m+10}{2}>0.
\]

For $m=1$, take the quotient of $K[x_1,x_2,x_3,x_4]^{\oplus2}$
with basis $e_1,e_2$ in degree zero and $f_1,f_2$ in degree one,
whose only nonzero variable actions are
\[
 x_1e_1=f_1,\qquad x_2e_2=f_1,\qquad
 x_3e_1=f_2,\qquad x_4e_2=f_2.
\]
It has Hilbert function $(2,2)$. The identity and the four variable
actions are linearly independent. At a quotient supported at four
distinct points all these operators lie in a four-dimensional diagonal
algebra. The condition that their span has dimension at most four is
closed, being given by the $5\times5$ minors of their vectorizations
in local frames of the universal quotient. It holds on the principal
component and fails for the displayed module. This is the commuting
matrix obstruction described in \cite{JelisiejewSivic2022}.
\end{proof}

\begin{corollary}[Exact initial consecutive ranges]
\label{cor:fixed-sharp}
In characteristic zero the following hold.
\begin{enumerate}
\item If $k\ge4$ and $m\ge5$, every cyclic terminal quotient with
$1\le r\le m$ is smoothable, and a general one with $r=m+1$ is not.
\item If $k=3$ and $m\ge12$, every cyclic terminal quotient with
$1\le r\le m+2$ is smoothable, and a general one with $r=m+3$ is not.
\end{enumerate}
These are the exact initial consecutive ranges of universal
smoothability.
\end{corollary}
\begin{proof}
The positive statements are
Theorems~\ref{thm:terminal-range-quot} and
\ref{thm:trivariate-conic-terminal}. Put
\[
 f_m(k)=\binom{k+m-1}{m}-km-(m+1)^2.
\]
Then
\[
 f_m(4)=\frac{m(m^2-25)}6,\qquad
 f_m(k+1)-f_m(k)=\binom{k+m-1}{m-1}-m.
\]
For $m\ge5$, the first quantity is nonnegative and the second is
positive for $k\ge4$. Corollary~\ref{cor:uniform-sharp} proves the
first negative statement.

For $k=3$, put $b=\binom{m+2}{2}$, $B=\binom{m+2}{3}$,
$r=m+3$, and $n=B+r$. Using $3B=mb$ gives
\[
 r(b-r)-3(n-1)=\frac{m^2-9m-24}{2}\ge0\qquad(m\ge12).
\]
Proposition~\ref{prop:dimension-obstruction} proves the second.
\end{proof}

\section{Arbitrary corank and quadratic Cohen--Macaulay defect}
\label{sec:qd-quadratic-defect}

The field $\kk$ is algebraically closed of characteristic zero. All orbit
closures are reduced. For a Noetherian local ring, the
\emph{Cohen--Macaulay defect} is its dimension minus its depth.
The Hilbert--Samuel series means
$\sum_{j\ge0}\dim_{\kk}(\fm^j/\fm^{j+1})t^j$.
All completed tensor products below are over $\kk$.

For $h\ge2$ put
\begin{equation}\label{eq:qd-block}
 B_h=\kk[[u_1,\ldots,u_h,v_1,\ldots,v_h]]/
                  (u_i v_j:1\le i,j\le h).
\end{equation}
This is the union of two smooth $h$-dimensional formal spaces meeting
only at their origins. Set $B_h^{(p)}=B_h\widehat\otimes\cdots
\widehat\otimes B_h$, with $p$ factors.

Let $n=2p+s$, and let $(e_1,\ldots,e_s)$ be the balanced list of
nonnegative integers of sum $p$: its entries differ by at most one.
For $e\ge1$ let
\[
 L_e(x,y)=\begin{pmatrix}
 x&y&0&\cdots&0\\
 0&x&y&\ddots&\vdots\\
 \vdots&\ddots&\ddots&\ddots&0\\
 0&\cdots&0&x&y
 \end{pmatrix}_{e\times(e+1)},\qquad
 K_e=\begin{pmatrix}0&L_e^{\mathsf T}\\L_e&0\end{pmatrix}.
\]
The block $K_0$ is the zero pencil on a one-dimensional space. Write
$K_{p,s}=\bigoplus_{i=1}^s K_{e_i}$ and
\[
 X_{p,s}=\overline{\GL_n\cdot K_{p,s}}
       \ \subset (\Sym^2\kk^{n*})^{\oplus2},
\]
where the action is simultaneous congruence. Choose distinct
$\lambda_1,\ldots,\lambda_p\in\kk$ and put
\begin{equation}\label{eq:qd-target}
 Q_{p,s}=0_s\oplus\bigoplus_{i=1}^p(x+\lambda_i y)H_2,
 \qquad H_2=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\end{equation}

\begin{theorem}[Exact arbitrary-corank pencil model]\label{thm:qd-pencil}
For $p\ge1$, $s\ge1$, the target $Q_{p,s}$ belongs to $X_{p,s}$ and
\begin{equation}\label{eq:qd-pencil-model}
 \widehat{\OO}_{X_{p,s},Q_{p,s}}
 \simeq B_{s+1}^{(p)}[[z_1,\ldots,z_{4p^2+2ps}]].
\end{equation}
In particular,
\[
 \dim X_{p,s}=4p^2+3ps+p,
 \qquad \dim-\depth=ps,
 \qquad \edim-\dim=p(s+1),
 \qquad e=2^p.
\]
The normalization is smooth above $Q_{p,s}$ and has $2^p$ points above
it. Two formal branches whose signs differ in $j$ blocks meet in
codimension $j(s+1)$ in either branch.
\end{theorem}

For a two-dimensional subspace $U\subset\Sym^2\kk^{n*}$ define the
graded unital algebra
\begin{equation}\label{eq:qd-terminal-algebra}
 A_U=\kk[x_1,\ldots,x_n]/
       (U^\perp+\kk[x_1,\ldots,x_n]_{\ge3}).
\end{equation}
Here $U^\perp$ is taken in degree two. Its Hilbert function is $(1,n,2)$
and its dimension is $d=n+3$. For $N\ge d$, let $T_{U,N}$ be the
multiplication tensor of $A_U\times\kk^{N-d}$. Theorem~\ref{thm:terminal-range-quot} proves that every algebra \eqref{eq:qd-terminal-algebra}
is smoothable, and Theorem~\ref{thm:singularity-transfer} gives
\begin{equation}\label{eq:qd-transfer-input}
 \widehat{\OO}_{\overline{\GL_N^3 T_{U,N}},T_{U',N}}
       [[a_1,\ldots,a_{n(n+2)}]]
 \simeq
 \widehat{\OO}_{\overline{\GL_n U},U'}
       [[b_1,\ldots,b_{3N^2-2N}]]
\end{equation}
whenever $U'\in\overline{\GL_nU}$ in $\Gr(2,\Sym^2\kk^{n*})$.

\begin{theorem}[Quadratic tensor defect]\label{thm:qd-tensor}
Let $p\ge2$, $s\ge1$ and $N\ge2p+s+3$. Let $U$ and $U'$ be the
coefficient spans of $K_{p,s}$ and $Q_{p,s}$, and put
$Z=\overline{\GL_N^3\cdot T_{U,N}}$, $q=T_{U',N}$. Both tensors are
concise and have border rank $N$, and $q\in Z$. There is an isomorphism
\begin{equation}\label{eq:qd-tensor-model}
 \widehat{\OO}_{Z,q}[[a_1,\ldots,a_{n(n+2)+4}]]
 \simeq B_{s+1}^{(p)}
       [[b_1,\ldots,b_{3N^2-2N+4p^2+2ps}]].
\end{equation}
Writing
\begin{equation}\label{eq:qd-tensor-D}
 D=3N^2-2N-n-(p+s)(s+1)-4,
\end{equation}
the local ring $R=\OO_{Z,q}$ has
\begin{gather*}
 \dim R=D,\qquad \depth R=D-ps,\qquad \edim R=D+p(s+1),\\
 e(R)=2^p,\qquad H_R(t)=\frac{[2-(1-t)^{s+1}]^p}{(1-t)^D}.
\end{gather*}
There are $2^p$ formal branches, and the normalization is smooth above
$q$. The model is seminormal and regular in codimension $s$, while its
failure of normality occurs in codimension $s+1$.
\end{theorem}

\begin{corollary}[Optimization in tensor size]\label{cor:qd-optimized}
For every $N\ge9$ there is a concise tensor of border rank $N$ in
$(\kk^N)^{\otimes3}$ whose orbit closure has a concise point of border
rank $N$ with Cohen--Macaulay defect
\begin{equation}\label{eq:qd-quadratic-bound}
 \left\lfloor\frac{(N-3)^2}{8}\right\rfloor.
\end{equation}
At $N=8$, the construction gives defect $2$.
\end{corollary}

For the classification of generic pencils of bounded rank see
\cite{qdDeTeranDopico2008,qdDTDD2020}. We construct the resolution
that determines the local ring at the specified target.

\subsection{The balanced incidence resolution}

\begin{lemma}[Balanced rectangular pencils]\label{lem:qd-balanced}
Let $C=\bigoplus_iL_{e_i}$, with $e_i$ balanced, $\sum_i e_i=p$ and
$s$ blocks. Its orbit under $\GL_p\times\GL_{p+s}$ is open in the
space of $p\times(p+s)$ pencils. Every symmetric pencil
\begin{equation}\label{eq:qd-anti-triangular}
 \begin{pmatrix}A&C\\C^{\mathsf T}&0\end{pmatrix}
\end{equation}
is congruent to $\begin{psmallmatrix}0&C\\C^{\mathsf T}&0\end{psmallmatrix}$.
\end{lemma}
\begin{proof}
For a homomorphism from the rectangular pair $L_e$ to $L_f$, write its
two matrices as $P\in\operatorname{Mat}_{f\times e}$ and
$R\in\operatorname{Mat}_{(f+1)\times(e+1)}$. Comparing the coefficients
of $PL_e=L_fR$ shows that successive rows of $R$ are successive shifts
of one row, with zeros imposed at the two ends. Thus the space has
dimension $\max(e-f+1,0)$. This includes $e=0$ or $f=0$; for example,
when $f=0$, $R$ is an arbitrary row of length $e+1$.
If the balanced list has $a$ entries $q$ and $b$ entries $q+1$, the
endomorphism dimension is $a^2+b^2+2ab=s^2$. The differential of the
orbit map consequently has rank
\[
 p^2+(p+s)^2-s^2=2p(p+s),
\]
the full dimension of the rectangular-pencil space. In characteristic
zero the orbit is therefore open.

To remove $A$, it suffices to show that
\[
 R\longmapsto(C_0R+R^{\mathsf T}C_0^{\mathsf T},
               C_1R+R^{\mathsf T}C_1^{\mathsf T})
\]
surjects onto two symmetric $p\times p$ matrices. A vector in its dual
kernel is a pair of symmetric matrices $D_0,D_1$ satisfying
$D_0C_0+D_1C_1=0$. Let $J$ be the direct sum of the superdiagonal
nilpotent Jordan matrices of sizes $e_i>0$. Comparing the columns in
each block gives
\[
 D_0=-D_1J,\qquad D_1v_i=0,
\]
where $v_i$ is the last basis vector of that block. Symmetry of $D_0$
gives $D_1J=J^{\mathsf T}D_1$. Hence $D_1J^jv_i=0$ for every $i,j$.
These vectors span $\kk^p$, so $D_1=D_0=0$. The dual kernel vanishes,
proving surjectivity. A congruence by
$\begin{psmallmatrix}I&0\\R&I\end{psmallmatrix}$ now removes $A$.
\end{proof}

Set $d_0=p+s$ and consider the incidence variety
\begin{equation}\label{eq:qd-incidence}
 \widetilde X_{p,s}=
 \{(Q,W):W\in\Gr(d_0,\kk^n),\ Q_0|_{W\times W}
                  =Q_1|_{W\times W}=0\}.
\end{equation}

\begin{proposition}\label{prop:qd-resolution}
Projection $\pi:\widetilde X_{p,s}\to X_{p,s}$ is a proper birational
morphism from a smooth irreducible variety, and
\begin{equation}\label{eq:qd-dimension}
 \dim X_{p,s}=n(n+1)-(p+s)(s+1)=4p^2+3ps+p.
\end{equation}
\end{proposition}
\begin{proof}
Over $\Gr(d_0,\kk^n)$ the incidence variety is the kernel bundle of the
surjective restriction map from two ambient symmetric forms to two
symmetric forms on the tautological subspace. It is smooth and
irreducible. Its dimension is
\[
 n(n+1)-d_0(d_0+1)+d_0(n-d_0)
       =n(n+1)-d_0(s+1).
\]
The projection is proper because the Grassmannian is projective.

For a fixed $W$, choose a complement of dimension $p$. Every pencil in
the incidence fibre has the form \eqref{eq:qd-anti-triangular}.
Lemma~\ref{lem:qd-balanced} shows that the open condition that $C$ lie in
the balanced rectangular orbit makes the entire symmetric pencil
congruent to $K_{p,s}$. This is a dense open subset of the incidence
variety. Properness therefore identifies its image with $X_{p,s}$.

For every nonzero coefficient combination of $K_{p,s}$ the rank is
$2p$ and the radical has dimension $s$. A simultaneous isotropic
$d_0$-plane must contain each such radical: in the nondegenerate
$2p$-dimensional quotient its image has dimension at most $p$.
In a block $K_e$, the radical vectors have coordinates
\[
 (y^e,-xy^{e-1},\ldots,(-x)^e,0,\ldots,0).
\]
As $[x:y]$ varies these span its $(e+1)$-dimensional first summand;
$K_0$ contributes its fixed radical line. The span of all the radicals
is therefore a $d_0$-plane, and is the unique possible $W$. The
stabilizer fixes this plane, so the incidence orbit maps isomorphically
to the pencil orbit. This proves birationality.
\end{proof}

\subsection{The exact local model}

\begin{proof}[Proof of Theorem~\ref{thm:qd-pencil}] The subspace consisting of the common
radical and one isotropic line in each hyperbolic block proves that
$Q_{p,s}$ lies in the incidence image.

Every pencil in that image has each coefficient of rank at most $2p$.
At $Q_{p,s}$ the first coefficient has rank exactly $2p$. The stratum
of symmetric forms of this rank is smooth of dimension
\begin{equation}\label{eq:qd-first-factor}
 \frac{2p(2n-2p+1)}2=2p^2+2ps+p.
\end{equation}
An \'etale local choice of congruence fixes the first form to
$A=0_s\oplus H$ on $R\oplus E$, where $\dim R=s$ and $\dim E=2p$.
This splits off the smooth factor \eqref{eq:qd-first-factor}. Write the
second coefficient uniquely as
\begin{equation}\label{eq:qd-B}
 B=\begin{pmatrix}D&U^{\mathsf T}H\\HU&HT\end{pmatrix},
 \qquad D=D^{\mathsf T},\quad U\in\operatorname{Hom}(R,E),
 \quad T\in\SA(E,H).
\end{equation}
Here $\SA(E,H)$ denotes the self-adjoint endomorphisms.

The first isotropy condition is scheme-theoretically equivalent to
$W=R\oplus L$ with $L$ maximal $H$-isotropic. Indeed, in a graph chart
at $R\oplus L$, the graph map from $R$ to the opposite isotropic
summand is forced to be zero by its pairings with $L$, and the remaining
graph matrix is skew-symmetric. The second condition becomes exactly
\begin{equation}\label{eq:qd-conditions}
 D=0,\qquad U(R)\subset L,\qquad TL\subset L.
\end{equation}

Decompose $E=\bigoplus_{i=1}^pE_i$ into the two-dimensional eigenspaces
at the target. Their eigenvalues are distinct. For clarity, the
spectral splitting can be made \'etale by an explicit derivative
calculation. Take the subspace of $H$-skew-adjoint matrices with zero
diagonal blocks, of dimension $2p^2-2p$, and its Cayley chart
\[
 g(X)=(I-X/2)^{-1}(I+X/2).
\]
The map
\[
 (X,(T_i))\longmapsto
 g(X)\operatorname{diag}(T_i)g(X)^{-1}
\]
to self-adjoint matrices has invertible derivative at the target. On
each off-diagonal block the derivative is multiplication by a nonzero
eigenvalue difference. The dimensions agree, so this is an \'etale
coordinate chart. Conjugating $U$ by $g(X)^{-1}$ splits off the same
$2p^2-2p$ smooth coordinates from \eqref{eq:qd-conditions}.

In the resulting local neighborhood, the characteristic polynomials of
different blocks are relatively prime. Their polynomial spectral
projectors preserve every invariant $L$. Thus $L=\bigoplus_iL_i$, and
maximal isotropy forces each $L_i$ to be an isotropic line. This
statement also holds in the graph charts over local Artin bases, since
the projectors are polynomials in $T$ with invertible resultant
denominators.

In a hyperbolic basis of $E_i$ write
\[
 T_i=\begin{pmatrix}\alpha_i&\beta_i\\\gamma_i&\alpha_i\end{pmatrix},
 \qquad
 U_i=\begin{pmatrix}u_{i1}&\cdots&u_{is}\\
                    v_{i1}&\cdots&v_{is}\end{pmatrix}.
\]
There are exactly two maximal isotropic lines. Their incidence images
are defined respectively by
\[
 (\gamma_i,v_{i1},\ldots,v_{is})=0
 \quad\hbox{or}\quad
 (\beta_i,u_{i1},\ldots,u_{is})=0.
\]
The product of the two coordinate ideals equals their intersection.
The sum of these products over the blocks is a squarefree monomial
ideal, hence radical. It cuts out the incidence image set-theoretically
by the spectral splitting. Since the chart is \'etale over the reduced
orbit closure, these equations also give its scheme structure. Each block has local ring $B_{s+1}$, with the trace coordinate
$\alpha_i$ free. Different blocks are independent. The total smooth
dimension is
\[
 (2p^2+2ps+p)+(2p^2-2p)+p=4p^2+2ps,
\]
which proves \eqref{eq:qd-pencil-model}. The incidence fibre is finite,
with $2^p$ points. Properness and upper semicontinuity of fibre
dimension give a neighborhood on which the incidence map is finite.
Being finite, birational and normal on the source, it is the
normalization there. This proves the asserted smoothness of the
normalization.
\end{proof}

\subsection{Local algebra and tensor transfer}

\begin{lemma}\label{lem:qd-block-invariants}
For $h\ge2$,
\[
 \dim B_h=h,\qquad\depth B_h=1,\qquad\edim B_h=2h,
 \qquad e(B_h)=2,
 \qquad H_{B_h}(t)=\frac{2-(1-t)^h}{(1-t)^h}.
\]
For $B_h^{(p)}$ these give dimension $ph$, depth $p$, embedding
dimension $2ph$, multiplicity $2^p$, and the $p$th power of the
displayed Hilbert series.
\end{lemma}
\begin{proof}
The exact sequence
\begin{equation}\label{eq:qd-block-exact}
 0\longrightarrow B_h\longrightarrow
 \kk[[u_1,\ldots,u_h]]\oplus\kk[[v_1,\ldots,v_h]]
 \xrightarrow{(f,g)\mapsto f(0)-g(0)}\kk\longrightarrow0
\end{equation}
identifies its normalization and gives its Hilbert series. The depth
lemma gives depth $1$; equivalently the connecting homomorphism gives
a nonzero first local-cohomology module and zero zeroth module.

Here is one explicit argument that depth adds in the products. Over the
regular polynomial ring in the $2h$ variables, the ideal
$(u_1,\ldots,u_h)(v_1,\ldots,v_h)$ has the tensor product of the two
truncated Koszul resolutions of the maximal ideals. Appending the ring
gives a minimal resolution of the quotient of length $2h-1$.
Tensoring these resolutions for $p$ disjoint variable blocks gives a
minimal resolution of length $p(2h-1)$; its final module is nonzero and
all differentials have entries in the homogeneous maximal ideal.
Completion preserves this resolution. Auslander--Buchsbaum gives
depth $2ph-p(2h-1)=p$. The other assertions follow from the tensor
product grading and from the coordinate-branch description.
\end{proof}

The normalization of $B_h^{(p)}$ is the direct sum of $2^p$ formal power
series rings, one for each sign choice. Its conductor is the product of
the $p$ ideals generated by both sets of variables in the corresponding
block. To see this, a monomial involving at least one variable from
every block is supported on a unique branch and hence can be multiplied
by every branch idempotent. A monomial missing a block has identical
restrictions on two branches and fails that test. This also describes
the conductor by intersection of these $p$ block ideals.

The ring is seminormal. One elementary verification uses its embedding
in its normalization: its tuples of functions are exactly the tuples
whose restrictions agree on all pairwise coordinate-branch
intersections. This follows monomial by monomial. If a tuple's square
and cube have this compatibility, so does the tuple, since the
intersection rings are reduced and $a^2=b^2$, $a^3=b^3$ imply $a=b$ in
every reduced ring. The nonnormal locus is the union of the loci where
both coordinate sets in one block vanish. Its codimension is $h$; away
from it exactly one smooth branch remains. These statements persist
under formal smooth extension.

\begin{proof}[Proof of Theorem~\ref{thm:qd-tensor}] The coefficient forms of
$K_{p,s}$ are independent. The target forms are independent precisely
because $p\ge2$ and the $\lambda_i$ are distinct. The group $\GL_2$
of pencil-coordinate changes preserves the source congruence orbit.
For an elementary verification, $L_e$ is, in binomially normalized
bases, the map
\[
 \Sym^e\kk^2\longrightarrow\Sym^{e-1}\kk^2,
 \qquad e^{-1}(x\partial_u+y\partial_v),
\]
for $e>0$. A linear change of $x,y$ is absorbed by invertible changes
of these two symmetric-power bases, and $K_0$ is unchanged. Applying
this to every block proves the assertion.

Let $Y=\overline{\GL_nU}$ in the Grassmannian. The map from independent
ordered coefficient pairs to their span is the frame bundle with fibre
$\GL_2$, of dimension $4$. Because the source orbit is invariant under
this group, the preimage of $Y$ is exactly the restriction of $X_{p,s}$
to independent pairs. This follows either by local trivialization of
the frame bundle or by taking the closure of the frame-invariant orbit.
Consequently
\[
 \widehat{\OO}_{X_{p,s},Q_{p,s}}
       \simeq\widehat{\OO}_{Y,U'}[[c_1,c_2,c_3,c_4]].
\]
Combine this identity, \eqref{eq:qd-pencil-model} and
\eqref{eq:qd-transfer-input} to obtain \eqref{eq:qd-tensor-model}.
The multiplication tensors are concise because the algebras are unital.
Smoothability gives border rank at most $N$; conciseness gives the
opposite inequality, so both border ranks are $N$.

Dimension, depth and embedding dimension each increase by the number
of added formal variables. Multiplicity and the number of branches do
not change; Hilbert--Samuel series acquire a factor $(1-t)^{-1}$ per
variable. Thus the invariants follow directly from
\eqref{eq:qd-tensor-model} and Lemma~\ref{lem:qd-block-invariants}. In
particular
\[
 D=\dim X_{p,s}+3N^2-2N-n(n+2)-4
   =3N^2-2N-n-(p+s)(s+1)-4.
\]
The normalization is regular above the point because
its formal smooth stabilization is regular. The remaining local
properties follow from the same model.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:qd-optimized}]
Put $n=N-3$ and choose $p$ maximizing $p(n-2p)$ among integers
$p\ge2$ with $n-2p\ge1$. If $n=4q+r$ with $0\le r\le3$, take
\[
 p=\begin{cases}q,&r=0,1,\\q+1,&r=2,3,\end{cases}
 \qquad s=n-2p.
\]
For $n\ge6$ these choices are admissible (at $n=6$ this gives
$p=s=2$), and direct substitution gives
$ps=\lfloor n^2/8\rfloor$. The real quadratic $p(n-2p)$ is at most
$n^2/8$, so this is the exact optimum within the construction. For
$N=8$, use $p=2$, $s=1$.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[The largest depth defect]\label{q:defect}
Let $\Delta_N$ be the maximum of $\dim R-\operatorname{depth}R$
for local rings $R$ of $\GL_N^3$-orbit closures at degenerations
of complex $N\times N\times N$ tensors, both tensors concise of
border rank $N$. Is
\[
                 \limsup_{N\to\infty}\Delta_N/N^2=1/8 ?
\]
The optimization above proves the lower bound even with smooth
normalization above the marked point. An upper bound would have
to control orbit closures outside the pencil construction.
\end{question}

\section{Exponential branching from a symmetric pencil}
\label{sec:pencils}

In the case $p=a$ and $s=1$, write
$\mathcal X_a=X_{a,1}$, $V=\kk^{2a+1}$ and
$\mathcal P=(\Sym^2 V^*)^{\oplus2}$. A direct degeneration will identify
the first examples. Here $K_a$ is the single symmetric block constructed
from $L_a$ in Appendix~\ref{sec:qd-quadratic-defect}.

\begin{lemma}[The rectangular normal form]
\label{lem:rectangular}
Every $a\times(a+1)$ pencil $C(x,y)$ having rank $a$ at every
$[x:y]\in\mathbb P^1$ is equivalent to $L_a$ under constant changes
of its row and column bases. Such pencils form a nonempty open set.
For any symmetric $a\times a$ pencil $D$, the symmetric pencil
\[
 \begin{pmatrix}0&L_a^{\mathsf T}\\L_a&D\end{pmatrix}
\]
is congruent to $K_a$.
\end{lemma}
\begin{proof}
Full rank everywhere is open because the locus of pairs
$(C,[x:y])$ with deficient rank is closed and its projection is closed
by properness of $\mathbb P^1$. The pencil $L_a$ belongs to this open
set. A full-rank pencil gives an exact sequence on $\mathbb P^1$
\[
 0\longrightarrow\OO(-a-1)\longrightarrow
 \OO(-1)^{a+1}\xrightarrow{C}\OO^a\longrightarrow0.
\]
The kernel line bundle follows from the determinant. Dualizing and
twisting by $\OO(-1)$ gives
\[
 0\longrightarrow\OO(-1)^a\xrightarrow{C^{\mathsf T}}
 \OO^{a+1}\longrightarrow\OO(a)\longrightarrow0.
\]
Since both $H^0(\OO(-1))$ and $H^1(\OO(-1))$ vanish, the $a+1$
sections defining the final map are a basis of $H^0(\OO(a))$.
A constant column change makes this the usual monomial basis. Its
degree-one syzygies are the adjacent relations
$yX^{a-i}Y^i-xX^{a-i-1}Y^{i+1}$; they form a basis of the displayed
kernel bundle. A constant row change therefore gives $L_a$, up to
the harmless reversal and signs of the chosen bases.

For the second statement use a constant shear
$\left(\begin{smallmatrix}I&R\\0&I\end{smallmatrix}\right)$, where
$R$ has size $(a+1)\times a$. It replaces $D$ by
$D+L_aR+R^{\mathsf T}L_a^{\mathsf T}$. The linear map
\[
 R\longmapsto L_aR+(L_aR)^{\mathsf T}
\]
has equal source and target dimensions $a(a+1)$ and is injective.
Indeed, if it vanishes, the first $a$ rows of $R$ form a skew-symmetric
matrix, and the last $a$ rows do as well. Writing the entries as
$r_{ij}$, with rows $0,\ldots,a$ and columns $0,\ldots,a-1$, the two
conditions imply
\[
 r_{i+1,j}=r_{i,j+1}\qquad(0\le i,j\le a-2).
\]
Thus the first square block is constant along antidiagonals and hence
symmetric. Being also skew-symmetric, it vanishes. The skew condition
on the last square block then forces the final row to vanish. The map
is therefore an isomorphism, so a unique $R$ removes $D$.
\end{proof}

\begin{proposition}[An incidence resolution]
\label{prop:pencil-resolution}
Let $G=\Gr(a+1,V)$ and set
\[
 \widetilde{\mathcal X}_a=
 \{((B_0,B_1),W)\in\mathcal P\times G:
                 B_0|_{W\times W}=B_1|_{W\times W}=0\}.
\]
Projection to $\mathcal P$ is a proper birational morphism
\[
 \pi:\widetilde{\mathcal X}_a\longrightarrow\mathcal X_a
\]
with smooth irreducible source of dimension $4a(a+1)$. Over the orbit
of $K_a$ the simultaneous isotropic subspace $W$ is unique.
\end{proposition}
\begin{proof}
Take $p=a$ and $s=1$ in Proposition~\ref{prop:qd-resolution}.
The span of the radicals over $\mathbb P^1$ is the unique plane $W$.
\end{proof}

Fix pairwise distinct scalars $\lambda_1,\ldots,\lambda_a$, and put
\begin{equation}\label{eq:semisimple-target}
 Q_a(x,y)=0_1\oplus\bigoplus_{i=1}^a(x+\lambda_i y)H_2,
 \qquad H_2=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\end{equation}

\begin{proposition}[The normalization fibre]
\label{prop:normalization-fibre}
The point $Q_a$ belongs to $\mathcal X_a$. The reduced fibre of $\pi$
over $Q_a$ is
\[
 \prod_{i=1}^a\OGr(1,2),
\]
a set of exactly $2^a$ points. The normalization of $\mathcal X_a$
has exactly $2^a$ points over $Q_a$ and is smooth at each of them.
The variety $\mathcal X_a$ has exactly $2^a$ geometric branches there.
\end{proposition}
\begin{proof}
By \eqref{eq:qd-conditions} each plane contains the radical and is
specified by one isotropic line in each hyperbolic block. Each line
scheme is a reduced pair of points. The normalization and branch
counts follow from the finite incidence chart of
Theorem~\ref{thm:qd-pencil}.
\end{proof}

\begin{remark}[An explicit degeneration]
\label{rem:explicit-pencil-degeneration}
The inclusion $Q_a\in\mathcal X_a$ also has a direct one-parameter
realization. Let $C_\varepsilon$ have rows indexed by $1,\ldots,a$
and columns indexed by $0,\ldots,a$, with entries
\[
 (C_\varepsilon)_{i,i-1}=\varepsilon y,
 \qquad (C_\varepsilon)_{i,i}=x+\lambda_i y,
\]
and all other entries zero. For $\varepsilon\ne0$ and $y\ne0$,
its first $a$ columns have determinant $(\varepsilon y)^a$.
At $y=0$, its last $a$ columns have determinant $x^a$.
It therefore has full rank everywhere on $\mathbb P^1$, and
Lemma~\ref{lem:rectangular} shows that
\[
 \begin{pmatrix}0&C_\varepsilon^{\mathsf T}\\
                 C_\varepsilon&0\end{pmatrix}
\]
is congruent to $K_a$ for $\varepsilon\ne0$. At $\varepsilon=0$
it is $Q_a$, after reordering the coordinates.
\end{remark}

\subsection{From pencils to systems of quadrics and to tensors}

For $a\ge2$, the two coefficient forms of both $K_a$ and $Q_a$ are
linearly independent. Let $U_a,U'_a\subset\Sym^2V^*$ be their
spans. In characteristic zero the usual perfect pairing identifies
$\Sym^2V^*$ with the dual of $\Sym^2V$, so these are terminal systems
with $k=2a+1$, $m=r=2$.

\begin{lemma}\label{lem:pencil-frame-quotient}
The Grassmannian orbit closure $Y_a=\overline{\GL(V)\cdot U_a}$ has
the same local singularity at $U'_a$, up to a smooth factor, as
$\mathcal X_a$ at $Q_a$. In particular it has exactly $2^a$
geometric branches at $U'_a$.
\end{lemma}
\begin{proof}
The frame bundle in the proof of Theorem~\ref{thm:qd-tensor}
has fibre $\GL_2$. Apply Proposition~\ref{prop:normalization-fibre}.
\end{proof}

\begin{theorem}[Exponential branching at minimal border rank]
\label{cor:exponential-branches}
For every $a\ge2$ and every $N\ge2a+4$, the tensors $T_{U_a,N}$
and $T_{U'_a,N}$ are concise of border rank $N$, and
\[
 T_{U'_a,N}\in\overline{\GL_N^3\cdot T_{U_a,N}}.
\]
This orbit closure has exactly $2^a$ geometric branches at
$T_{U'_a,N}$, and its normalization has $2^a$ points above that tensor.
Thus for each $N\ge8$ there is such an orbit closure with exactly
$2^{\lfloor(N-4)/2\rfloor}$ branches at a tensor of minimal border rank.
\end{theorem}
\begin{proof}
Take $p=a$, $s=1$ in Theorem~\ref{thm:qd-tensor}. For the last claim
choose $a=\lfloor(N-4)/2\rfloor$.
\end{proof}

\paragraph{The first example.}
In five variables take
\[
 U_2=\langle z_0w_0+z_1w_1,\ z_1w_0+z_2w_1\rangle,
 \qquad U'_2=\langle x_1x_2,x_3x_4\rangle,
\]
where the fifth target variable is unused. These are the coefficient
spans of $K_2$ and a target $Q_2$: two distinct eigenvalues make its
span equal to the span of the two split block forms. The associated
algebras have Hilbert function $(1,5,2)$ and length eight. Both
multiplication tensors have border rank eight, and the source orbit
closure has exactly four geometric branches at the target.
Theorem~\ref{thm:tensor-defect} computes its local dimension $161$,
embedding dimension $165$, depth $159$ and multiplicity four. Adjacent
branches meet in dimension $159$, and opposite branches meet in
dimension $157$. The restriction $a\ge2$ matters: for $a=1$ the coefficients of the chosen
semisimple target are proportional, so it leaves the terminal
two-plane stratum.

\section{Exact local equations and unbounded Cohen--Macaulay defect}
\label{sec:local-equations}

We compute the conductor, the branch intersections and the graded
resolution at the point $Q_a$ of Appendix~\ref{sec:pencils}. Set
\begin{equation}\label{eq:model}
 R_a=
 \frac{\kk[[x_i,y_i,z_i,w_i:1\le i\le a]]}
 {(x_i z_i,x_i w_i,y_i z_i,y_i w_i:1\le i\le a)}.
\end{equation}
Let $A_a$ be the quotient of
$S_a=\kk[x_i,y_i,z_i,w_i:1\le i\le a]$ by the same monomials.

\begin{theorem}[Exact pencil local equations]\label{thm:local-model}
The point $Q_a$ belongs to $\cX_a$, and there is an isomorphism of complete
local $\kk$-algebras
\begin{equation}\label{eq:pencil-completion}
 \widehat{\OO}_{\cX_a,Q_a}
 \simeq R_a[[\eta_1,\ldots,\eta_{f_a}]],
 \qquad f_a=4a^2+2a.
\end{equation}
In fact this model is obtained by an \'etale coordinate chart. In that
chart the normalization is the disjoint union of the $2^a$ coordinate
branches of the model.
\end{theorem}

\begin{proof}
In Theorem~\ref{thm:qd-pencil} and its spectral chart put $p=a$,
$s=1$. Each block has two pairs of variables
$(\beta_i,u_{i1})$ and $(\gamma_i,v_{i1})$. Their pairwise products
are the four equations of \eqref{eq:model}. The remaining $4a^2+2a$
coordinates are smooth. The coordinate branches are normal and their
disjoint union maps finitely and birationally to the chart.
\end{proof}

\subsection{Exact invariants of the crossing algebra}

For a local $\kk$-algebra $(R,\fm)$ with residue field $\kk$, our
Hilbert--Samuel series convention is
\[
 H_R(t)=\sum_{j\ge0}\dim_\kk(\fm^j/\fm^{j+1})t^j.
\]

For $\epsilon=(\epsilon_1,\ldots,\epsilon_a)\in\{+,-\}^a$, let
\[
 P_\epsilon=
 \kk[[v_{i,1},v_{i,2}:1\le i\le a]],\qquad
 (v_{i,1},v_{i,2})=
 \begin{cases}(x_i,y_i),&\epsilon_i=+,\\
               (z_i,w_i),&\epsilon_i=-.
 \end{cases}
\]
The quotient map $R_a\to P_\epsilon$ kills the other pair of
variables in each block. Denote its kernel by $\fp_\epsilon$ and put
$\fm_i=(x_i,y_i,z_i,w_i)R_a$.

\begin{proposition}[Normalization and conductor]\label{prop:conductor}
The normalization of $R_a$ is
\[
 \overline R_a=\prod_{\epsilon\in\{+,-\}^a}P_\epsilon.
\]
The conductor is the radical ideal
\begin{equation}\label{eq:conductor}
 \fc_a=(R_a:\overline R_a)
       =\bigcap_{i=1}^a\fm_i
       =\prod_{i=1}^a\fm_i.
\end{equation}
On the component $P_\epsilon$, its image is
\begin{equation}\label{eq:component-conductor}
 \fc_a P_\epsilon
 =\prod_{i=1}^a(v_{i,1},v_{i,2})P_\epsilon.
\end{equation}
The algebra $R_a$ is seminormal and regular in codimension one.
The singular and nonnormal loci coincide with
$\bigcup_i V(\fm_i)$ and have pure codimension two.
\end{proposition}

\begin{proof}
The defining ideal of $R_a$ is the intersection of the $2^a$
coordinate primes $\fp_\epsilon$. Each quotient $P_\epsilon$ is
regular, so the product is its normalization.

We use the following explicit description of the inclusion in this
product: its image consists exactly of tuples whose restrictions
agree on every pairwise coordinate intersection. For a proof, expand
each component in monomials. A monomial surviving in $R_a$ uses
variables from at most one of the two pairs in any block. It survives
on precisely the components agreeing with these pair choices at the
blocks where it has positive degree. The pairwise compatibility
condition says exactly that its coefficient is identical on all
those components. The coefficients thus lift uniquely to a formal
series in $R_a$. This argument also works in the polynomial ring
and after adding any number of common formal variables.

If $f$ is in the conductor, multiply its image in the normalization
by the idempotent of a single component $\epsilon$. Compatibility
with an adjacent component differing only at $i$ forces
$f_\epsilon$ to vanish when its $i$th coordinate pair is zero.
Consequently
\[
 f_\epsilon\in\bigcap_i(v_{i,1},v_{i,2})
                   =\prod_i(v_{i,1},v_{i,2}).
\]
Conversely, a monomial having positive degree in every block survives
on only one component. Such monomials can be lifted with arbitrary
coefficients independently on all components, and their multiples
have the same property. They therefore give the conductor. This
proves \eqref{eq:conductor} and \eqref{eq:component-conductor}.
The equality between product and intersection follows either from
these monomials or from the disjoint variable sets. Each $\fm_i$ is
radical because $R_a/\fm_i\simeq R_{a-1}$ is reduced, so the
conductor is radical.

For seminormality, use the square-and-cube criterion
\cite{Swan}. Suppose $b$ in the total ring of fractions satisfies
$b^2,b^3\in R_a$. It is integral and hence belongs to
$\overline R_a$. On a pairwise coordinate intersection, its two
restrictions have equal squares and equal cubes. This intersection
is a regular integral formal power-series ring. In an integral
domain equal squares and equal cubes imply equality. Thus the
restrictions agree, and the compatibility description gives
$b\in R_a$.

Away from $\bigcup_iV(\fm_i)$, a nonzero coordinate in every block
forces the opposite pair to vanish. The algebra is then regular.
At a point with at least one zero block, at least two distinct
branches meet, so it is neither normal nor regular. Each locus
$V(\fm_i)$ has codimension two. These observations also prove
regularity in codimension one.
\end{proof}

\begin{proposition}[Intersections of branches]\label{prop:intersections}
For a nonempty set of branches $\Sigma\subseteq\{+,-\}^a$, let
$h(\Sigma)$ be the number of coordinates $i$ on which both signs
occur among members of $\Sigma$. Their scheme-theoretic intersection
is regular of dimension $2a-2h(\Sigma)$. After adjoining $f$ common
formal variables its dimension is $f+2a-2h(\Sigma)$.
In particular two branches at Hamming distance $h$ meet in
codimension $2h$ in each branch.
\end{proposition}

\begin{proof}
The ideal of this intersection is $\sum_{\epsilon\in\Sigma}
\fp_\epsilon$. A block at which the signs disagree has all four
variables killed; a block with a fixed sign retains exactly its
chosen two variables. The resulting quotient is the stated regular
power-series ring.
\end{proof}

\begin{proposition}[Hilbert series and homological defect]
\label{prop:homological}
The dimension, embedding dimension, depth and multiplicity of $R_a$
are respectively
\[
 2a,\qquad 4a,\qquad a,\qquad 2^a.
\]
Its Hilbert--Samuel series is
\begin{equation}\label{eq:hilbert-series}
 H_{R_a}(t)=\frac{(1+2t-t^2)^a}{(1-t)^{2a}}.
\end{equation}
The minimal graded free resolution of $A_a$ over $S_a$ has Betti
polynomial
\begin{equation}\label{eq:betti}
 \sum_{p,q}\beta_{p,q}(A_a)u^pt^q
       =(1+4ut^2+4u^2t^3+u^3t^4)^a.
\end{equation}
For $R_a[[\eta_1,\ldots,\eta_f]]$, dimension and depth both increase
by $f$, embedding dimension increases by $f$, and multiplicity stays
$2^a$. Its Cohen--Macaulay defect remains exactly $a$.
\end{proposition}

\begin{proof}
For one block there is an exact sequence of graded modules
\[
 0\longrightarrow A_1\longrightarrow
 \kk[x,y]\oplus\kk[z,w]\longrightarrow\kk\longrightarrow0,
\]
where the last arrow takes the difference of constant terms. Hence
$H_{A_1}(t)=2/(1-t)^2-1=(1+2t-t^2)/(1-t)^2$.
The variables in distinct blocks are independent, so their Hilbert
series multiply, proving \eqref{eq:hilbert-series}. This gives
dimension $2a$ and multiplicity $2^a$. There are no linear relations,
so the embedding dimension is $4a$.

For completeness, a minimal free resolution of one block is
\begin{equation}\label{eq:one-resolution}
 0\longrightarrow S_1(-4)
 \xrightarrow{D_3}S_1(-3)^4
 \xrightarrow{D_2}S_1(-2)^4
 \xrightarrow{D_1}S_1\longrightarrow A_1\longrightarrow0,
\end{equation}
with
\[
 D_1=\begin{pmatrix}xz&xw&yz&yw\end{pmatrix},\quad
 D_2=\begin{pmatrix}
 y&w&0&0\\0&-z&y&0\\-x&0&0&w\\0&0&-x&-z
 \end{pmatrix},\quad
 D_3=\begin{pmatrix}w\\-y\\-z\\x\end{pmatrix}.
\]
Its exactness follows by tensoring over $\kk$ the two short Koszul
resolutions of the ideals $(x,y)$ and $(z,w)$, and then splicing
their product ideal into $S_1$. All entries of the differentials
are in the homogeneous maximal ideal, so the resolution is minimal.
Tensoring these resolutions over $\kk$ gives a minimal resolution
of $A_a$ of length $3a$ and proves \eqref{eq:betti}.
Auslander--Buchsbaum \cite[Tag 090V]{Stacks} gives
$\depth R_a=4a-3a=a$.
Adjoining formal variables supplies a regular sequence and multiplies
the Hilbert series by $(1-t)^{-f}$, proving the remaining assertions.
\end{proof}

\begin{corollary}[Pencil invariants]\label{cor:pencil-invariants}
At $Q_a$, the orbit closure $\cX_a$ has
\[
 \begin{array}{lc}
 \text{invariant}&\text{value}\\[2pt]
 \text{dimension}&4a^2+4a\\
 \text{embedding dimension}&4a^2+6a\\
 \text{depth}&4a^2+3a\\
 \text{Cohen--Macaulay defect}&a\\
 \text{multiplicity}&2^a\\
 \text{number of formal branches}&2^a.
 \end{array}
\]
Its tangent cone is
$\Spec A_a\times\mathbb A^{4a^2+2a}$. Every formal branch is smooth.
Its conductor and every scheme-theoretic branch intersection are
given by Propositions~\ref{prop:conductor} and
\ref{prop:intersections}, with the same smooth factor. In an \'etale
neighbourhood it is seminormal and regular in codimension one,
while it fails Serre's condition $S_2$.
\end{corollary}

\begin{proof}
The numerical and tangent-cone statements follow immediately from
Theorem~\ref{thm:local-model} and Proposition~\ref{prop:homological}.
For the $S_2$ assertion, at a generic codimension-two component of
the conductor exactly one crossing block remains and has depth one.
The \'etale model gives the stated local properties directly.
\end{proof}

\subsection{Deficiency modules and the canonical module}

The calculation works for every corank. Let $h=s+1\ge2$,
$S_i=\kk[u_{i1},\ldots,u_{ih},v_{i1},\ldots,v_{ih}]$ and
$A_i'=S_i/(u_{ij}v_{ik}:1\le j,k\le h)$. Put
\[
 S=\bigotimes_{i=1}^p S_i,\qquad A=\bigotimes_{i=1}^p A_i',\qquad
 W_i=\kk[u_{i1},\ldots,u_{ih}](-h)\oplus
     \kk[v_{i1},\ldots,v_{ih}](-h).
\]
All tensor products here are over $\kk$. Let $\kk_i$ denote the
graded residue field of $S_i$. Thus $A$ gives $A_a$ when $p=a,h=2$.

\begin{proposition}[All deficiency modules]\label{prop:deficiency}
For $0\le j\le p$,
\begin{equation}\label{eq:deficiency}
 \Ext^{ph+j(h-1)}_{S}(A,S(-2ph))\simeq
 \bigoplus_{\substack{J\subseteq\{1,\ldots,p\}\\|J|=j}}
 \left(\bigotimes_{i\in J}\kk_i\right)
 \otimes_\kk\left(\bigotimes_{i\notin J}W_i\right).
\end{equation}
All other Ext modules vanish. This module is supported where at
least $j$ blocks vanish, in pure dimension $(p-j)h$. In particular,
$\omega_A$ is the direct sum of the canonical modules of the
normalization components and
\begin{equation}\label{eq:end-canonical}
 \End_A(\omega_A)\simeq\overline A.
\end{equation}
These identities persist under completion and formal smooth extension.
\end{proposition}
\begin{proof}
Apply $\Ext^\bullet_{S_i}(-,S_i(-2h))$ to the graded version of
\eqref{eq:qd-block-exact}. The two coordinate rings are complete
intersections of codimension $h$ and the residue field has codimension
$2h$. The only contributions for $A_i'$ are $W_i$ in degree $h$
and $\kk_i$ in degree $2h-1$. Tensoring the dual free resolutions
and applying K\"unneth gives \eqref{eq:deficiency}, including its
support. At $j=0$ the summands are the component rings shifted by
$-ph$. Every map between different components vanishes since a
variable killing the source acts injectively on the target.
This proves \eqref{eq:end-canonical}. Flat base change on the finite
resolutions gives the completed and extended formulas.
\end{proof}

\begin{corollary}[Normalization from the canonical module]\label{cor:qd-canonical}
For the local tensor orbit ring $R=\OO_{Z,q}$ in
Theorem~\ref{thm:qd-tensor}, one has
$\End_R(\omega_R)=\overline R$ inside the fraction field.
The same formula holds for the pencil orbit ring.
\end{corollary}
\begin{proof}
The canonical module of the integral local ring $R$ is torsion-free
of rank one. Its endomorphism ring is a finite birational algebra,
hence lies in the normalization. The inclusion becomes an equality
after completion and adjoining the variables of
\eqref{eq:qd-tensor-model} by Proposition~\ref{prop:deficiency}.
Indeed, canonical modules commute with these extensions by their Ext
description, and normalization commutes with them by excellence.
Faithful flatness gives equality over $R$. Use
\eqref{eq:qd-pencil-model} for the pencil case.
\end{proof}

\subsection{The tensor local model}

For $a\ge2$, use the coefficient two-planes $U_a,U'_a$ of
Appendix~\ref{sec:pencils}. Their terminal algebras have
$k=2a+1$, $m=r=2$ and $d=2a+4$. The frame-bundle argument of
Lemma~\ref{lem:pencil-frame-quotient} gives the exact local relation
\begin{equation}\label{eq:frame}
 \widehat{\OO}_{\cX_a,Q_a}
 \simeq\widehat{\OO}_{Y_{U_a},U'_a}[[q_1,q_2,q_3,q_4]].
\end{equation}
Combine this with the smooth transfer of
Theorem~\ref{thm:singularity-transfer}.

\begin{theorem}[Unbounded defect at minimal border rank]
\label{thm:tensor-defect}
For every $a\ge2$ and $N\ge2a+4$, the tensors $T_{U_a,N}$ and
$T_{U'_a,N}$ are concise of border rank $N$, and
$T_{U'_a,N}\in X_{U_a,N}$. Put
\[
 D_{a,N}=3N^2-2N-4a-7.
\]
The local ring of $X_{U_a,N}$ at $T_{U'_a,N}$ has dimension
$D_{a,N}$, embedding dimension $D_{a,N}+2a$, depth $D_{a,N}-a$,
and multiplicity $2^a$. Its Hilbert--Samuel series is
\begin{equation}\label{eq:tensor-HS}
 \frac{(1+2t-t^2)^a}{(1-t)^{D_{a,N}}}.
\end{equation}
More precisely, there is a stable formal isomorphism
\begin{equation}\label{eq:tensor-model}
 \widehat{\OO}_{X_{U_a,N},T_{U'_a,N}}
 [[u_1,\ldots,u_{4a^2+8a+7}]]
 \simeq
 R_a[[v_1,\ldots,v_{3N^2-2N+4a^2+2a}]].
\end{equation}
It has $2^a$ smooth formal branches. Branches may be labeled by
$\{+,-\}^a$ so that the scheme-theoretic intersection of a nonempty
collection $\Sigma$ is regular of dimension
$D_{a,N}-2h(\Sigma)$. Its normalization is smooth above the chosen
point. The conductor is radical; after the displayed smooth
extensions it is exactly \eqref{eq:conductor}.

For every $N\ge8$ this yields such a tensor orbit closure with
Cohen--Macaulay defect
$\lfloor(N-4)/2\rfloor$ and multiplicity
$2^{\lfloor(N-4)/2\rfloor}$ at a concise tensor of border rank $N$.
\end{theorem}

\begin{proof}
Smoothability and the minimal-border-rank assertion follow from
Theorem~\ref{cor:exponential-branches}. Put $h=k(d-1)=(2a+1)(2a+3)=4a^2+8a+3$ and
$p=3N^2-2N$. Adjoin four formal variables to
\eqref{eq:stable-completions}, use \eqref{eq:frame}, and then use
Theorem~\ref{thm:local-model}. The result is
\[
 \widehat{\OO}_{X_{U_a,N},T_{U'_a,N}}[[u_1,\ldots,u_{h+4}]]
 \simeq R_a[[v_1,\ldots,v_{p+f_a}]],
\]
which is \eqref{eq:tensor-model}. We do not cancel variables from
this isomorphism.

Dimension, depth and embedding dimension each increase by the
number of adjoined formal variables. Applying
Proposition~\ref{prop:homological} to the right side therefore gives
\[
 \dim=2a+p+f_a-(h+4)=3N^2-2N-4a-7,
\]
and the other stated formulas. Likewise, the Hilbert--Samuel series
of a formal extension is divided by $(1-t)$ for each adjoined
variable. Multiplying this identity by $(1-t)^{h+4}$ gives
\eqref{eq:tensor-HS}; it uses only Hilbert series, not cancellation
of complete local algebras.

Minimal primes of a formal power-series extension of these excellent
complete reduced local rings are the extensions of the original
minimal primes. Quotienting by one such prime, or by a sum of them,
commutes with the extension. The corresponding quotient on the
right is a regular formal power-series ring by
Proposition~\ref{prop:intersections}. Regularity descends from a
formal extension, as follows also by subtracting the same number
from dimension and embedding dimension. This gives the branch and
intersection assertions and their dimensions. Their regular
normalization components show that normalization is smooth above
the chosen point, by excellence and the algebraically closed
characteristic-zero ground field.

Normalization commutes with these formal smooth extensions: the
finite normal component extensions give the integral closure after
base change. The conductor is the annihilator of the finite
normalization quotient and therefore also commutes with this flat
base change. Proposition~\ref{prop:conductor} identifies its
extension, and faithful flatness descends radicality. Finally take
$a=\lfloor(N-4)/2\rfloor$, for which $N\ge2a+4$.
\end{proof}

\begin{remark}[Seminormality and the tangent cone after transfer]
The completed tensor local ring is seminormal: if a fraction has
its square and cube in that ring, the same is true after formal
extension, where Proposition~\ref{prop:conductor} applies; faithful
flatness then descends membership. It is regular in codimension
one and fails $S_2$, as can equally be read on the common smooth
covers in the transfer theorem. The associated graded ring satisfies
the precise stable identity
\[
 \operatorname{gr}_{\fm}\OO_{X_{U_a,N},T_{U'_a,N}}
 [u_1,\ldots,u_{4a^2+8a+7}]
 \simeq
 A_a[v_1,\ldots,v_{3N^2-2N+4a^2+2a}].
\]
This statement determines its Hilbert series and tangent-cone
singularity up to the displayed affine factors.
\end{remark}

\section*{Acknowledgments}
ChatGPT assisted with mathematical exploration, proof development, review and exposition.

\end{document}